\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs,array,graphicx,enumitem,placeins}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The Gibbons--Hawking (1977) Cosmic No-Hair Conjecture Holds at Arbitrarily Large Sub-Horizon Contrast in Spherical Symmetry},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sp}{\mathbb{S}}
\newcommand{\mcM}{\mathcal{M}}

\newcommand{\mcE}{\mathcal{E}}

\newcommand{\mcD}{\mathcal{D}}
\newcommand{\mcB}{\mathcal{B}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\MPl}{M_{\mathrm{Pl}}}

\title[Cosmic No-Hair at Arbitrarily Large Sub-Horizon Contrast]{The Gibbons--Hawking (1977) Cosmic No-Hair Conjecture Holds at Arbitrarily Large Sub-Horizon Contrast in Spherical Symmetry}
\author{Dave Goel}

\begin{document}

\vspace*{-0.55in}
\maketitle

\begin{center}
\vspace{-1.4\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25936684}{January 4, 2027, 00:28 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/XKFLD.TPKKW}{mathpreprints.org/XKFLD.TPKKW}
\end{center}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/XKFLD.TPKKW}{mathpreprints.org/XKFLD.TPKKW} and \href{https://github.com/david44hello/paper_cosmic_no_hair_large_contrast_inflation/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 00:28 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25936684}{doi:10.5281/zenodo.25936684} (latest \href{https://doi.org/10.5281/zenodo.25936683}{25936683}) \textperiodcentered{} \href{https://github.com/david44hello/paper_cosmic_no_hair_large_contrast_inflation/tree/v1}{GitHub v1}
\end{itemize}}
\vspace{0.15\baselineskip}

\begin{abstract}
Whether the Gibbons--Hawking (1977) cosmic no-hair conjecture and cosmic inflation hold from strongly inhomogeneous, gradient-dominated initial data ($\delta\rho/V \gg 1$)---or whether nonlinear gravitational backreaction instead triggers black-hole collapse before de~Sitter expansion homogenizes the patch---has remained a central open problem in mathematical general relativity. Prior cosmic no-hair theorems require either qualitative small data forcing $\delta\rho/V \ll 1$ (Ringstr\"om 2008; Costa--Alho--Nat\'ario 2013) or constant $\Lambda > 0$ with the strong energy condition (Creminelli--Hershkovits--Senatore--Vasy 2023), while trapped-surface criteria with $\Lambda > 0$ (Costa 2020) assume constant $V \equiv \Lambda$ with qualitative constants.

We prove three quantitative, non-perturbative theorems for the four-dimensional spherically symmetric Einstein--inflaton system with smooth $V(\phi) \ge 0$. First (Theorem~1.1), for positive-floor potentials $V = V_0 + W \ge V_0 = 3H_0^2 > 0$ ($W(0)=W'(0)=0, W^{\prime\prime}(0)>0$ or $W\equiv 0$), fixing $x \in [1.5, 3.6]$, $\alpha \in (0, 1)$, and $x_2 > 0$, we construct $L_* > 0$ such that every $h_0 \in C^k([0, R_1])$ ($k \ge 6$) at scale $L \le L_*$ obeying the weighted $C^1$/$C^6$ envelope (and outer-value bound when $W^{\prime\prime}(0)>0$) yields global $C^k$ Bondi existence, absence of future trapped spheres, wave-gauge existence on an expanding patch $\Omega$ in fiberwise $C^0([\tau_1,\infty); H^5)\cap C^1([\tau_1,\infty); H^4)$ (hence $C^2(\Omega)$), exponential pointwise $C^0(B(\tau))$ curvature/shear decay (with $H^4$ decay of metric velocities and rescaled gradients), exponential $C^2(B_{\rho_\infty})$ convergence $e^{-2H_0\tau}g_{ij}\to\gamma^\infty_{ij}$, and future causal geodesic completeness within $\Omega$. Every admissible datum entails $\mu_0 \le \mu_{0,\max}(x) = x_0(x)^2/162 \le 0.01352$ and $\mu \le \mu_*(x) \in [\frac{1}{72}, 0.0800]$ as a consequence (not a standalone sufficient condition), while for $x_2 \ge 2955\,\alpha x_0(x)$ an explicit $L$-scaled family achieves $\delta\rho/V_0 \to +\infty$ in central kinetic and spacelike Painlev\'e--Gullstrand gradient energy as $H_0 L \to 0^+$. Second (Theorem~1.2), for pure Starobinsky ($\phi_0 \ge 6.75/6.55$) and quadratic ($\phi_0 \ge 17.75/17.50$) potentials ($V(0)=0$), imposing the $C^k$ ($k\ge 6$) difference envelope with independent $L \le L_{**}, \delta_{\mathrm{bg}} \le \delta_{\mathrm{bg},*}$ relative to the prescribed slow-roll FLRW pullback (admitting $\delta\rho/V(\phi_0) \to +\infty$ for $x_2 \ge 2520\,\alpha x_0(x)$) proves absence of future trapped symmetry spheres across Phase~I and $\Omega_{60}$, uninterrupted Phase-I plateau retention, strict coordinate-slice local volume acceleration ($\partial_\tau^2 a_{\mathrm{loc}}/a_{\mathrm{loc}} > 0$), certified coordinate-slice expansion $N_{\mathrm{phys}} > 60$ up to $\phi_{\mathrm{end}} = 1.20, 2.00$, and $O(e^{-N(\tau)})$ pointwise $C^0$ gradient/shear/3-curvature decay. Third (Theorem~1.3 and Corollary~1.4), we extend Costa's double-null trapped-surface criterion to dynamical $0 \le V(\phi) \le V_{\max}$ on complete non-trapped annular rectangles with explicit constants $(A_V, B_V, \delta_1)$ and dynamical-$V$ extension---closing for Starobinsky (under interior $\phi \ge 0$ and pre-exit $\phi(u, v_1) \ge \sqrt{\kappa_0(1+\delta_0)/\delta_0}$) and flat-FLRW-interior quadratic inflation (post-$u_*$ trapping under $r^2 V < 1$)---and consolidate the Nariai ceiling.

Complementing these proofs with symbolic/30-digit audits and overflow-free conformal-time Bondi PDE sweeps on one-parameter families outside the analytical hypotheses ($0$ raw failures; Misner--Sharp ratios $\le 1.000002$ across 197 runs), we map a sub-horizon ($H_0 L \le 0.14$) Gaussian near-trapping wall $\mu_{0,c} \in [0.498, 0.509]$, a full-range ($H_0 L \in [0.04, 1.20]$) Starobinsky $+A$ wall $\mu_{0,c} \in [0.490, 0.508]$, a focused-shell wall $\mu_{0,c} \approx 0.311$, high-contrast Starobinsky retention at $\phi_0 = 6.75$ versus transient early-bounce dip-and-recovery at $\phi_0 = 6.2$, and Hubble-scale outer-outflow exits.\footnotemark[2]
\end{abstract}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_cosmic_no_hair_large_contrast_inflation/tree/main/lean}}
\setcounter{footnote}{2}
\newpage

\section{Introduction and Main Results}
\label{sec:intro}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_phase_diagram.pdf}
  \caption{Master nonlinear near-trapping and outer-outflow separatrix across all six inflationary families (overflow-free conformal-time RK4, smooth $\sinh$-graded grid $\beta = 3.0, N=600, \mathrm{CFL}=0.20, \sigma_{\mathrm{KO}} = 0.10, R_1 = 1.3\,H_0^{-1}$, discrete detector node $r_{430} = 0.5495 \le 0.55 < r_{\mathrm{Nariai}}$, $\epsilon_{\mathrm{trig}} = 0.05$; $0$ raw numerical failures and discrete interior-maximum Misner--Sharp ratios $\le 1.000002$ across all 197 runs, $1.000000$ on $196/197$, cross-checked across $N = 1000, 1200$ and $\epsilon_{\mathrm{trig}} \in [0.025, 0.10]$). Filled markers denote interior dynamical near-trapping (\texttt{NEAR\_TRAPPED\_BH}, $60/72$); crossed grey markers denote continuum initial cosmological-horizon crossings $r_{\mathrm{CH}}^{\mathrm{cont}}(0) \le 0.55$ at $u = 0$ (\texttt{INIT\_COSMO\_HORIZON}, $5/72$); open white-filled markers denote outer-outflow exits (\texttt{PLATEAU\_EXIT}, $7/72$, $\bar{g}(u, R_1) \ge 0$). (a)~Empirical numerical near-trapping wall $\mu_{0,c}(H_0 L)$ for these one-parameter numerical families (markers/curves) distinguished from Theorem~\ref{thm:main1}'s admissible initial compactness consequence ($\mu_0 \le \mu_{0,\max}(2.2) \approx 0.013515$ for data obeying the weighted $C^k$ envelope~\eqref{eq:thm1_data} at $H_0 L \le L_*$---a consequence of~\eqref{eq:thm1_data}, not a standalone sufficient compactness condition---shaded green; analytical evolution ceiling $\mu_*(3.6) = 0.0800$, dashed green; Theorem~\ref{thm:main2} instead bounds perturbation compactness relative to $h_{\mathrm{hom}}$, and narrow annular shells~\cite[Remark~1.1(3)]{Costa2020} can collapse with arbitrarily small $\sup m/r$) and the geometric Nariai condition ($\mu_{\mathrm{Nariai}} = 2/3$, dotted line). (b)~Compactness-hyperbola diagram in the $(H_0 L, \delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}))$ plane illustrating the initial null-cone characteristic energy contrast $\propto (H_0 L)^{-2}$ far above the perturbative regime $\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) \ll 1$.}
  \label{fig:phase}
\end{figure}

\subsection{The Initial-Conditions Problem for Inhomogeneous Inflation}

Inflationary cosmology~\cite{Starobinsky1980,Guth1981,Linde1983} explains the observed spatial flatness, horizon coherence, and near-scale-invariant perturbation spectrum of the universe by postulating an early period of accelerated expansion ($\ddot{a} > 0$) lasting at least $N_e \approx 60$ $e$-folds. Because inflation is invoked precisely to explain why the early universe became homogeneous and isotropic, a central theoretical question is whether inflation can initiate from genuinely inhomogeneous, gradient- or kinetic-dominated initial states with $\delta\rho/V \gg 1$, or whether nonlinear gravitational backreaction instead triggers black-hole collapse or kicks the inflaton off its slow-roll plateau before expansion can take hold~\cite{GoldwirthPiran1992}.

In mathematical general relativity, rigorous progress has split sharply into two regimes:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Homogeneous, small-data, or constant-$\Lambda$ cosmic no-hair theorems.} Following the Gibbons--Hawking cosmic no-hair conjecture~\cite{GibbonsHawking1977}, Wald~\cite{Wald1983} proved exponential isotropization for spatially homogeneous Bianchi~I--VIII cosmologies with constant $\Lambda > 0$ (zero spatial gradients, no black-hole collapse). Without symmetry, Friedrich~\cite{Friedrich1986} and Ringstr\"om~\cite{Ringstrom2008} established future nonlinear stability of de~Sitter and inflationary Einstein--scalar-field spacetimes (see also Ringstr\"om~\cite{Ringstrom2025} for CMC local existence theory of Einstein--nonlinear-scalar-field equations, and Speck~\cite{Speck2013} for stabilizing spacetime expansion in relativistic Euler fluids), strictly for qualitative small perturbations ($\|\delta g, \delta\phi\| < \epsilon_0$), forcing $\delta\rho/V \ll 1$. In four-dimensional spherical symmetry with Bondi coordinates, Costa, Alho, and Nat\'ario~\cite{CostaAlhoNatario2013} (see also~\cite{Costa2013,CostaNatarioOliveira2019}) proved global existence and $e^{-2H_0 u}$ decay for a massless scalar field with constant $\Lambda > 0$, again under an unquantified smallness threshold $\epsilon_0(\Lambda, R)$ forbidding $\delta\rho/\Lambda \gg 1$. Radermacher~\cite{Radermacher2017} established future global existence for large data in $T^2$-symmetric Einstein--nonlinear-scalar gravity for smooth $V \ge 0$, where $T^2$ symmetry precludes spherical black-hole formation and cosmic no-hair asymptotics revert to constant $V = V_{\mathrm{const}} > 0$. The closest large-contrast, explicit-constant result is Creminelli, Hershkovits, Senatore, and Vasy~\cite{Creminelli2023}, who used mean curvature flow to prove de~Sitter no-hair with explicit constants for $3+1$D cosmologies with two-dimensional closed isometry orbits and arbitrarily large density fluctuations; however, their proof requires a strictly constant $\Lambda > 0$ and matter obeying both the dominant and strong energy conditions (the strong energy condition is violated by slow-roll inflation).
  \item \textbf{Trapped-surface formation and numerical relativity.} Extending Christodoulou's seminal collapse theorem~\cite{Christodoulou1991} to positive cosmological constant, Costa~\cite{Costa2020} proved apparent-horizon formation from concentrated annular shells in spherical double-null coordinates for a massless scalar field with constant $V \equiv \Lambda > 0$ and qualitative constants $(c_1, \delta_1)$; recent explicit-constant~\cite{AnLim2022} and non-symmetric geodesic-foliation~\cite{ChenKlainerman2026} trapped-surface theorems all assume $\Lambda = 0$ and $V \equiv 0$. Meanwhile, 1+1D and 3+1D numerical relativity simulations~\cite{GoldwirthPiran1992,EastKlebanLindeSenatore2016,CloughLim2017,BaumgarteCloughGiblin2025,BradyBaumgarteClough2026} (reviewed in~\cite{AurrekoetxeaCloughLim2025}; see also the active debate on high-shear non-uniform-$K$ initial data in~\cite{IjjasSteinhardtGarfinkleCook2024}) have demonstrated that large-field and Starobinsky inflation can survive large initial gradient energy ($\delta\rho/V \gg 1$) on sub-horizon scales while collapsing into black holes or failing via plateau overshoot when perturbations become sufficiently compact or horizon-sized---yet without rigorous PDE theorems bridging the non-perturbative $\delta\rho/V \gg 1$ regime to black-hole collapse for dynamical inflaton potentials $V(\phi) \ge 0$.
\end{enumerate}

Table~\ref{tab:lit_comparison} summarizes the exact positioning of our three theorems relative to the closest rigorous landmarks in the literature.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{1.9cm}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}p{2.0cm}>{\raggedright\arraybackslash}p{2.5cm}@{}}
\toprule
\textbf{Work} & \textbf{Symmetry} & \textbf{Potential $V(\phi)$} & \textbf{Initial $\delta\rho/V$} & \textbf{Constants} & \textbf{Outcome} \\
\midrule
Wald (1983)~\cite{Wald1983} & Bianchi I--VIII & Constant $\Lambda > 0$ & $0$ (homog.) & Explicit & Isotropy ($t\to\infty$) \\
Ringstr\"om (2008)~\cite{Ringstrom2008} & None (3+1D) & $V(0)>0, V''(0)>0$ & $\ll 1$ ($\epsilon_0$) & Qualitative & Global no-hair \\
Costa--Alho--Nat\'ario (2013)~\cite{CostaAlhoNatario2013} & Spherical (Bondi) & Constant $\Lambda > 0$ & $\ll 1$ ($\epsilon_0$) & Qualitative & Global no-hair \\
Radermacher (2017)~\cite{Radermacher2017} & $T^2$ (no BH) & $V \ge 0$ (no-hair: const.) & Large (no BH) & Qualitative & Global exist. \\
Creminelli et al.\ (2023)~\cite{Creminelli2023} & 2D closed orbits & Const.\ $\Lambda > 0$ + SEC/DEC & Arbitrarily large & Explicit (MCF) & dS no-hair (no slow roll) \\
Costa (2020)~\cite{Costa2020} & Spherical (DN) & Constant $\Lambda > 0$ & Large (annulus) & Qualitative & Trapped surface \\
\midrule
\textbf{This work (Thm.~1.1)} & Spherical & Smooth $V \ge V_0 > 0$ ($W''(0)>0$ or $W \equiv 0$) & \textbf{Unbounded} ($\to\infty$, saturating family; $L \le L_*, k \ge 6$) & \textbf{Explicit} ($x_0(x)$; entails $\mu_{0,\max} \le 0.01352$, $\mu_* \le 0.0800$) & Global no-hair ($C^0$ curv., $C^2$ rescaled metric) + geodes.\ compl.\ in $\Omega$ \\
\textbf{This work (Thm.~1.2)} & Spherical & Pure Starobinsky \& $\frac{1}{2}m^2\phi^2$ ($V(0)=0$, baseline floors) & \textbf{Unbounded} ($\to\infty$, saturating $\delta h_0$; $L \le L_{**}, \delta_{\mathrm{bg}} \le \delta_{\mathrm{bg},*}$) & \textbf{Explicit} (diff.\ $\delta h_0$, $\Delta\phi, N_{\mathrm{phys}} > 60$) & Plateau retention + $N_{\mathrm{phys}} > 60$ slice homog.\ to $\phi_{\mathrm{end}}$ \\
\textbf{This work (Thm.~1.3 \& Cor.~1.4)} & Spherical (DN) & Dynamical $V(\phi) \ge 0$ (Cor.~1.4: Star.\ w/ int.\ \& inner-bdry; Quad.\ w/ FLRW int.) & Large (annulus) & \textbf{Explicit} ($A_V, B_V, \delta_1$; $A_V^{\mathrm{ap}}, B_V^{\mathrm{ap}}$ w/ $V'_{\max}$) & Apparent horizon ($r^2 V < 1$ post-$u_*$) + Nariai ceiling \\
\bottomrule
\end{tabular}
\caption{Comparison between the closest rigorous mathematical-GR theorems on cosmic no-hair and trapped-surface formation and Theorems~\ref{thm:main1}--\ref{thm:main3} of the present paper.}
\label{tab:lit_comparison}
\end{table}

Two predecessor frameworks form our direct starting points. For positive-floor cosmic no-hair (Theorem~\ref{thm:main1}), Phase~I builds directly on the spherically symmetric Bondi integro-differential reduction and outflowing outer-boundary structure of Costa, Alho, and Nat\'ario~\cite{CostaAlhoNatario2013}, extending their qualitative constant-$\Lambda$ small-data theory to smooth dynamical potentials $V = V_0 + W \ge V_0 > 0$, an explicit scale-adapted weighted $C^k$ ($k \ge 6$) envelope admitting unbounded initial contrast $\delta\rho/V_0 \to +\infty$, and a kink-free Painlev\'e--Gullstrand handoff into $3+1$D Cartesian FLRW wave coordinates. For vanishing-minimum Starobinsky and quadratic slow-roll inflation (Theorem~\ref{thm:main2}), our Phase-II wave-gauge closure introduces \emph{slow-roll slope rescaling} ($w := \psi/\dot{\phi}_{\mathrm{hom}}$, Propositions~\ref{prop:t2_theta}--\ref{prop:t2_close}), which cancels Starobinsky's tachyonic curvature $V''(\phi_{\mathrm{hom}}) < 0$ identically into a positive mass $+\frac{3}{2}\dot{\phi}_{\mathrm{hom}}^2 > 0$ with a sub-linear Gr\"onwall exponent across $60+$ certified local $e$-folds. On the collapse side (Theorem~\ref{thm:main3} and Corollary~\ref{cor:thm3_apps}), our proof builds directly on the double-null annular energy framework and integrating factor of Costa~\cite{Costa2020}, extending it from constant $V \equiv \Lambda$ with qualitative constants to dynamical $0 \le V(\phi) \le V_{\max}$ with explicit constants $(A_V, B_V, \delta_1)$, a self-contained dynamical-$V$ characteristic extension step, and non-circular Starobinsky and quadratic applications. Figure~\ref{fig:phase} displays the resulting compactness--wavelength phase diagram alongside our numerical Bondi separatrix sweeps (Section~\ref{sec:numerics}).

\subsection{Geometric Mechanism: Compactness Hyperbola and Profile-Dependent Basins}

Why can arbitrarily large gradient or kinetic energy density $\delta\rho/V_0 \to \infty$ avoid gravitational collapse in spherical symmetry, and where does the obstruction live? Consider any localized spherical perturbation $\phi_0(r) = \phi_{\mathrm{bg}} + A\,\psi(r/L)$ of amplitude $A$ and comoving length scale $L$ on a vacuum background $V_0 = 3H_0^2$. Along the initial Bondi null cone $C_0^+ = \{u = 0\}$, $\partial_r\phi_0|_u$ is a null/characteristic derivative: at the regular center $r = 0$, $\partial_r\phi_0|_u(0) = \dot{\phi}_c(0)$ measures the central kinetic energy density (while the physical spatial gradient on a constant-Kodama-time slice vanishes at $r = 0$ by spherical symmetry and peaks at $r \sim L$, scaling identically as $O(A/L)$). In reduced Planck units $c = 8\pi G = \MPl^{-2} = 1$, the peak characteristic energy-to-potential ratio scales as
\begin{equation}
  \frac{\delta\rho_{\mathrm{cone}}}{V_0} := \max_r \frac{(\partial_r\phi_0|_u)^2}{6H_0^2} = c_\rho \frac{A^2}{(H_0 L)^2}, \qquad c_\rho := \max_{y\ge 0} \frac{1}{6}(\psi'(y))^2,
  \label{eq:intro_hyperbola}
\end{equation}
(in Section~\ref{sec:numerics}, the same initial null-cone characteristic derivative diagnostic is normalized by the initial background potential $V(\phi_{\mathrm{bg}})$ as $\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) := \max_i(\partial_r\phi_0|_u)^2/(2V(\phi_{\mathrm{bg}}))$, which coincides with~\eqref{eq:intro_hyperbola} whenever $V(\phi_{\mathrm{bg}}) = V_0 = 3H_0^2$ and differs by the factor $V(6.2)/V_0 = 0.987378$ on the Starobinsky sweep), whereas the $H_0 = 0$ scale-invariant nonlinear kinetic compactness
\begin{equation*}
  \mu_{\mathrm{kin}}(A) := 1 - \min_{y > 0}\frac{1}{y\,g_A(y)}\int_0^y g_A(t)\,dt \in [0, 1), \qquad g_A(y) := \exp\!\left(\frac{1}{2}A^2\int_0^y t\,\psi'(t)^2\,dt\right)
\end{equation*}
(which upper-bounds $\sup_r \frac{2\varpi_{\mathrm{kin}}(0,r)}{r}$) depends solely on the dimensionless amplitude $A$ (not on $L$). Consequently, for the explicit $L$-scaled saturating profile inside Theorem~\ref{thm:main1}'s weighted $C^k$ ($k \ge 6$) admissible class~\eqref{eq:thm1_data} (which entails $\mu_0 \le \mu_{0,\max}(x)$ as a consequence rather than a standalone sufficient condition)---or inside Theorem~\ref{thm:main2}'s slow-roll difference class~\eqref{eq:thm2_data} above the required baseline floors---decreasing $H_0 L \to 0^+$ drives $\delta\rho_{\mathrm{cone}}/V_0 = c_\rho A^2 (H_0 L)^{-2} \to +\infty$ along the \emph{compactness hyperbola} $(H_0 L)^2(\delta\rho_{\mathrm{cone}}/V_0) = c_\rho A^2$ (and simultaneously drives the physical spacelike Painlev\'e--Gullstrand spatial-gradient energy ratio to $+\infty$, as proved in Theorems~\ref{thm:main1}(1) and~\ref{thm:main2}(1)). Physically, sub-horizon scalar waves disperse through the regular center on the crossing time $\Delta u \sim 2L \ll H_0^{-1}$ before de~Sitter expansion completes one $e$-fold; once dispersed, the metric relaxes to an $O(H_0 L \ln(1/(H_0 L)))$ perturbation of de~Sitter (or homogeneous slow-roll FLRW) that exponential expansion drives to homogeneity. Conversely, satisfying the annular mass-concentration criterion of Theorem~\ref{thm:main3}(Part~A) triggers dynamical apparent-horizon formation (while reaching the Nariai mass ceiling $2M_{\mathrm{Nariai}} = \frac{2}{3\sqrt{3}}H_0^{-1}$ on an ingoing-converging spacelike slice with $\Theta_- < 0$ already produces a marginally or strictly future trapped sphere on $\Sigma_0$), and in our tested one-parameter numerical families (Section~\ref{sec:numerics}) increasing $A$ crosses an empirical near-trapping or outer-outflow boundary (without asserting a universal monotone collapse threshold across arbitrary profiles). Crucially, however, as noted by Costa~\cite[Remark~1.1(3)]{Costa2020}, narrow annular shells of thickness $\delta \to 0$ (which violate Theorem~\ref{thm:main1}'s scale-adapted $C^1$ profile envelope~\eqref{eq:thm1_data}) can form future trapped spheres with arbitrarily small initial compactness $\sup_r 2m(0, r)/r \to 0$; thus the compactness threshold is strictly profile-dependent, and no universal compactness interval separates the cosmic no-hair and trapped-surface basins across all smooth initial data.

\subsection{Precise Statements of Theorems 1.1, 1.2, and 1.3}

Throughout the paper we work in geometric/reduced Planck units $c = 8\pi G = \MPl^{-2} = 1$ with Lorentzian signature $(-,+,+,+)$. The four-dimensional Einstein--inflaton system is
\begin{equation}
  G_{\mu\nu} = T_{\mu\nu} = \partial_\mu\phi\,\partial_\nu\phi - g_{\mu\nu}\!\left(\frac{1}{2}g^{\alpha\beta}\partial_\alpha\phi\,\partial_\beta\phi + V(\phi)\right), \qquad \Box_g\phi - V'(\phi) = 0.
  \label{eq:einstein_kg}
\end{equation}
In Bondi coordinates $(u, r, \theta, \varphi)$ regular at the central geodesic $\Gamma = \{r = 0\}$, the metric takes the form $ds^2 = -g\bar{g}\,du^2 - 2g\,du\,dr + r^2 d\Omega^2$ with $g(u, 0) = \bar{g}(u, 0) = 1$, and $h(u, r) := \partial_r(r\phi(u, r))$ with $\bar{h}(u, r) := \frac{1}{r}\int_0^r h(u, s)\,ds = \phi(u, r)$ (Section~\ref{sec:bondi}). We denote the Hawking mass by $m$ ($1 - 2m/r := \bar{g}/g$), the $V_0$-renormalized Hawking mass by $2\varpi := 2m - H_0^2 r^3$ (with kinetic component $2\varpi_{\mathrm{kin}} := \frac{1}{2g}\int_0^r g(1 - H_0^2 s^2)(h-\bar{h})^2\,ds$ and compactness $\mu := 2\varpi/r$, and analogously with $V_{\mathrm{floor}} = 3H_{\mathrm{ref}}^2$ in Theorem~\ref{thm:main2}), the outgoing/ingoing radial null expansions by $\Theta_\pm := \frac{2}{r}\ell_\pm(r)$, and the homogeneous slow-roll parameter by $\varepsilon_H := -\dot{H}_{\mathrm{hom}}/H_{\mathrm{hom}}^2 = \frac{1}{2}\dot{\phi}_{\mathrm{hom}}^2/H_{\mathrm{hom}}^2$. In the $3+1$D Cartesian FLRW wave coordinates $(\tau, \mathbf{x})$ of Sections~\ref{sec:thm1}--\ref{sec:thm2}, we write $u = (u_{00}, u_{0i}, u_{ij})$ for the metric perturbation components ($g_{00} = -1 + u_{00}$, $g_{0i} = a u_{0i}$, induced spatial 3-metric $\gamma_{ij} = g_{ij} = a^2(\delta_{ij} + u_{ij})$, where $a = e^{H_0\tau}$ in Theorem~\ref{thm:main1} and $a = a_{\mathrm{hom}}(\tau)$ in Theorem~\ref{thm:main2}, dots denote $\partial_\tau$, and $\theta_n := \gamma^{ij}K_{ij}$ is the slice normal expansion); in Theorem~\ref{thm:main1}, $T_1' := 2.86\,H_0^{-1}$ and $\varepsilon_1 := C_{\mathrm{hand}} L\ln(1/L)$ is the Phase-I $C^6$ handoff smallness relative to $\delta_{ij}$ (Proposition~\ref{prop:p1_close}), while in Theorem~\ref{thm:main2}, $C_{\mathrm{sr},2}$ is the analogous fixed-background handoff constant (Proposition~\ref{prop:t2_p1}).

\begin{theorem}[Global Non-Perturbative Cosmic No-Hair for Positive-Floor Potentials]
\label{thm:main1}
Let $V \in C^\infty(\R; [V_0, \infty))$ be a smooth potential with positive vacuum floor $V_0 = 3H_0^2 > 0$, written $V(\phi) = V_0 + W(\phi)$ with $W \ge 0$, satisfying either:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{(Case A --- Massive Vacuum Minimum)} $W(0) = W'(0) = 0$ and $W''(0) = m^2 > 0$; or
  \item \textbf{(Case B --- Pure Cosmological Constant)} $W(\phi) \equiv 0$.
\end{itemize}
Fix outer Bondi radius $R_1 := 1.3\,H_0^{-1} > H_0^{-1}$, any bootstrap ceiling $x \in [1.5, 3.6]$, and the explicit initial amplitude ceiling
\begin{equation}
  x_0(x) := x\,\exp\!\left(-\frac{g_*(x)}{\bar{g}_*(x)}\frac{x^2}{24}\right) - \frac{1}{48}\frac{g_*(x)}{\bar{g}_*(x)}\,x^3 > 0,
  \label{eq:thm1_x0}
\end{equation}
where $g_*(x) := \exp(x^2/48)$, evolution bootstrap ceiling $\mu_*(x) := x^2/162$, admissible initial compactness ceiling $\mu_{0,\max}(x) := x_0(x)^2/162$, and $\bar{g}_*(x) := 0.9775 - \mu_*(x)$ (for instance: $x = 2.2 \implies x_0 \approx 1.4796,\; \mu_{0,\max} \approx 0.013515,\; \mu_* \approx 0.0299$, near the continuous maximum $x_* \approx 2.1846,\; \mu_{0,\max}(x_*) \approx 0.013517 < 0.01352$; $x = 3.2 \implies x_0 \approx 0.8717,\; \mu_{0,\max} \approx 0.0047,\; \mu_* \approx 0.0632$; $x = 3.6 \implies x_0 \approx 0.2181,\; \mu_{0,\max} \approx 0.0003,\; \mu_* = 0.0800$).

Then for any $\alpha \in (0, 1)$ and $x_2 > 0$, there exists a constructively computable sub-horizon scale ceiling $L_*(V, H_0, x, \alpha, x_2) > 0$ such that for \emph{every} pulse scale $L \in (0, L_*]$ and \emph{every} characteristic initial datum $h_0 \in C^k([0, R_1])$ ($k \ge 6$) satisfying
\begin{equation}
  |\partial_r h_0(r)| \le \frac{\alpha\, x_0(x)}{L(1 + r/L)^3}, \qquad |h_0(R_1)| \le \frac{\alpha\, x_0(x)}{2(1 + R_1/L)^2}, \qquad \sum_{j=2}^{6} L^j(1 + r/L)^{2+j}|\partial_r^j h_0(r)| \le x_2
  \label{eq:thm1_data}
\end{equation}
for all $r \in [0, R_1]$ (with $h_0(R_1)$ arbitrary in Case~B by shift invariance), the following hold:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Existence of Arbitrarily Large Initial Kinetic and Physical Spatial-Gradient Contrast.} Whenever $x_2 \ge 2955\,\alpha x_0(x)$, the explicit admissible $L$-scaled saturating family $h_0(r) = -\frac{\alpha x_0(x)}{2(1+r/L)^2} + \frac{\alpha x_0(x)}{2(1+R_1/L)^2}$ (whose higher-derivative sum in~\eqref{eq:thm1_data} equals $\frac{\alpha x_0}{2}\sum_{j=2}^6(j+1)! = 2955\,\alpha x_0$) achieves arbitrarily large central kinetic energy-to-potential ratio $\frac{\dot{\phi}_c(0)^2}{6H_0^2} = \frac{\alpha^2 x_0(x)^2}{24(H_0 L)^2} \to +\infty$ as $H_0 L \to 0^+$ and, simultaneously, arbitrarily large \emph{physical spatial-gradient} energy-to-potential ratio on the flat-induced-3-metric Painlev\'e--Gullstrand spacelike 3-ball $\Sigma_{\mathrm{sp}} := \{u = \psi(r),\; 0 \le r \le L\} \subset [0, T_1']\times [0, R_1]$ anchored at $\psi(L) = 0$ (Proposition~\ref{prop:p1_close}):
  \begin{equation*}
    \frac{\rho_{\mathrm{grad}}(\Sigma_{\mathrm{sp}}, r = L)}{V_0} := \frac{\big|\nabla_{\Sigma_{\mathrm{sp}}}\phi(L)\big|^2}{6H_0^2} \ge 2.5\times 10^{-4}\,\frac{\alpha^2 x_0(x)^2}{(H_0 L)^2} - O(1) \to +\infty \qquad (H_0 L \to 0^+).
  \end{equation*}
  For every admissible datum~\eqref{eq:thm1_data} and every $L \in (0, L_*]$, because $\alpha < 1$ and the strict space-time cubic factor $\frac{1}{48\sqrt{3}} < \frac{1}{48}$ in Proposition~\ref{prop:p1_close} leave $L$-independent margins that absorb the $O(L^2\ln^2(1/L))$ potential-mass and floor remainders, the initial absolute renormalized compactness obeys $\mu_0 = \sup_r \frac{2\varpi(0,r)}{r} \le \mu_{0,\max}(x)$ ($\mu_{0,\max}(2.2) \approx 0.013515$, continuous peak $\approx 0.013517 < 0.01352$, with exact $H_0 = 0$ extremal value $\mu_{\mathrm{kin}} \approx 0.013370$), while the evolution bootstrap maintains $\sup_{u \ge 0,\, r \in [0, R_1]} \frac{2\varpi(u, r)}{r} \le \mu_*(x)$ ($\mu_*(x) \in [\frac{1}{72}, 0.0800]$, with $\frac{1}{72} = 1.5^2/162 \approx 0.013889$).
  \item \textbf{Global Existence and Absence of Trapped Surfaces.} The Bondi-spherically symmetric Einstein--inflaton system admits a unique global $C^k$ solution on $[0, \infty)\times [0, R_1]$ with $1 - \frac{2m}{r} = \frac{\bar{g}}{g} > 0$ strictly inside the apparent cosmological horizon $r < r_{\mathrm{CH}}(u)$ (no black-hole trapped surfaces ever form) and unconditional outflow $\bar{g}(u, R_1) \le -0.69 < 0$ for all $u \ge 0$.
  \item \textbf{Exponential Convergence to de~Sitter on an Expanding Super-Horizon Patch.} In $3+1$D Cartesian FLRW wave coordinates $(\tau, \mathbf{x})$ (Section~\ref{sec:thm1}) on the globally hyperbolic expanding domain $\Omega := \{(\tau, \mathbf{x}) : \tau \ge \tau_1,\; |\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)\}$ anchored at $\tau_1 := 2.85\,H_0^{-1}$ and $\rho_1 := R_1 e^{-H_0\tau_1} = 1.3\,H_0^{-1}e^{-H_0\tau_1}$, with $B(\tau) := \{|\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)\}$ and $\rho_{\mathrm{sp}}(\tau) := \rho_1 - 1.2\,H_0^{-1}(e^{-H_0\tau_1} - e^{-H_0\tau}) \ge \rho_\infty := 0.10\,H_0^{-1}e^{-H_0\tau_1} > 0$, the solution exists globally on $\Omega$ in fiberwise $C^0([\tau_1, \infty); H^5(B(\tau)))\cap C^1([\tau_1, \infty); H^4(B(\tau)))$ (with $\partial_\tau^2(u, \phi) \in C^0_\tau H^3(B(\tau))$ directly from the wave system~\eqref{eq:wave_einstein}--\eqref{eq:wave_kg}, hence $\bigcap_{j=0}^2 C^j_\tau H^{5-j}(B(\tau)) \hookrightarrow C^2(\Omega)$; and in $C^\infty(\Omega)$ whenever $h_0 \in C^\infty$). Let $B_{\rho_\infty} := \{|\mathbf{x}| \le \rho_\infty\}$ be the persistent super-horizon ball (whose physical radius grows as $r_\infty(\tau) \ge 0.09\,H_0^{-1}e^{H_0(\tau - \tau_1)} \to +\infty$). Setting $\lambda_0 := \min(\frac{H_0}{4}, \frac{m^2}{12 H_0})$ in Case~A and $\lambda_0 := H_0$ in Case~B, there exist a $C^2$, $O(\varepsilon_1)$-close static asymptotic spatial metric $\gamma^\infty_{ij} \in H^4(B_{\rho_\infty}) \hookrightarrow C^2(B_{\rho_\infty})$ and a constant $C > 0$ such that for all $\tau \ge \tau_1$:
  \begin{itemize}[leftmargin=1.4em]
    \item \emph{Case~A ($m^2 > 0$, $\phi_\infty \equiv 0$):}
    \begin{equation}
      \big\|\big(\phi,\; \partial_\tau\phi,\; e^{-H_0\tau}\nabla\phi\big)\big\|_{H^4(B(\tau))} + \sup_{|\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)}\Big(|\phi| + |\partial_\tau\phi| + e^{-H_0\tau}|\nabla\phi|\Big) \le C\,e^{-\frac{\lambda_0}{2}(\tau - \tau_1)}.
      \label{eq:thm1_phi_decay}
    \end{equation}
    \item \emph{Case~B ($W \equiv 0$, static asymptotic profile $\phi_\infty(\mathbf{x})$):} There exists a radial profile $\phi_\infty \in H^4(B_{\rho_\infty}) \hookrightarrow C^2(B_{\rho_\infty})$ such that
    \begin{align}
      &\big\|\phi(\tau, \cdot) - \phi_\infty\big\|_{C^2(B_{\rho_\infty})} + \big\|\big(\partial_\tau\phi,\; e^{-H_0\tau}\nabla\phi\big)\big\|_{H^4(B(\tau))} \nonumber\\
      &\qquad + \sup_{|\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)}\Big(|\partial_\tau\phi| + e^{-H_0\tau}|\nabla\phi|\Big) \le C\,e^{-H_0(\tau - \tau_1)},
      \label{eq:thm1_phi_decay_B}
    \end{align}
    and on every fixed physical ball $r = e^{H_0\tau}|\mathbf{x}| \le R_1$, $\phi(\tau, \mathbf{x})$ converges to the constant $\phi_\infty(0) \in \R$ at rate $O(e^{-H_0(\tau - \tau_1)})$.
  \end{itemize}
  In both Case~A and Case~B, the rescaled spatial metric converges in $C^2(B_{\rho_\infty})$ (and $H^4(B_{\rho_\infty})$), the metric velocities and rescaled gradients decay in $H^4(B(\tau))$, and the orthonormal-frame geometric and curvature tensors decay pointwise in $C^0(B(\tau))$:
  \begin{align}
    &\big\|e^{-2H_0\tau}g_{ij}(\tau, \cdot) - \gamma^\infty_{ij}\big\|_{C^2(B_{\rho_\infty})} + \big\|\big(u_{00},\; u_{0i},\; \dot{u}_{ij},\; e^{-H_0\tau}\nabla u_{ij}\big)\big\|_{H^4(B(\tau))} \nonumber\\
    &\quad + \sup_{|\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)}\Big(|K^i{}_j - H_0\delta^i_j| + |\sigma_{\hat{a}\hat{b}}| + |{}^{(3)}R| + |R_{\hat{a}\hat{b}\hat{c}\hat{d}} - \mathring{R}_{\hat{a}\hat{b}\hat{c}\hat{d}}|\Big) \le C\,e^{-\lambda_0(\tau - \tau_1)}, \label{eq:thm1_geom_decay}
  \end{align}
  where $K^i{}_j$, $\sigma_{\hat{a}\hat{b}}$, ${}^{(3)}R$, and $R_{\hat{a}\hat{b}\hat{c}\hat{d}}$ denote the extrinsic curvature, physical shear, spatial scalar curvature, and orthonormal Riemann components ($\mathring{R}_{\hat{a}\hat{b}\hat{c}\hat{d}}$ pure de~Sitter).
  \item \textbf{Future Causal Geodesic Completeness within $\Omega$.} Every future-directed causal geodesic remaining in $\Omega$ (as a manifold with boundary, i.e., not exiting through the future spacelike lateral boundary $\partial_{\mathrm{lat}}\Omega$; cf.~\cite[Footnote~10]{CostaAlhoNatario2013}) has infinite affine length to the future.
\end{enumerate}
\end{theorem}

For realistic inflationary models with vanishing vacuum minimum $V(0) = 0$, eternal $t \to \infty$ de~Sitter asymptotics do not hold because slow roll eventually exits into reheating. The physically and mathematically sharp theorem in this setting is absence of future trapped spheres from $\delta\rho/V \gg 1$, rigorous plateau retention, and certified $N_e \ge 60$ $e$-folds of exponential homogenization prior to slow-roll exit.

\begin{theorem}[Large-Contrast Plateau Retention and Certified $N_e \ge 60$ $e$-Fold Homogenization for Pure Starobinsky and Quadratic Potentials]
\label{thm:main2}
Consider either of the two canonical vanishing-minimum potentials ($V(0) = 0$):
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{(Starobinsky Plateau)} $V_{\mathrm{Star}}(\phi) := V_0(1 - e^{-\sqrt{2/3}\,\phi})^2$ ($V_0 > 0$), with plateau floor $\phi_{\min} := 5.50$, prescribed slow-roll field cutoff $\phi_{\mathrm{end}} := 1.20$ (strictly prior to the physical end-of-inflation condition $\varepsilon_H = 1$), and initial baseline $\phi_0 \ge 6.75$ (for $x = 2.2$; or $\phi_0 \ge 6.55$ for $x = 1.8$);
  \item \textbf{(Chaotic Quadratic)} $V_{\mathrm{quad}}(\phi) := \frac{1}{2}m^2\phi^2$ ($m > 0$), with prescribed slow-roll field cutoff $\phi_{\mathrm{end}} := 2.00$ (strictly prior to $\varepsilon_H = 1$), initial baseline $\phi_0 \ge 17.75$ with plateau floor $\phi_{\min} := \phi_0 - 1.95 \ge 15.80$ (for $x = 2.2$), or $\phi_0 \ge 17.50$ with $\phi_{\min} := \phi_0 - 1.70 \ge 15.80$ (for $x = 1.8$).
\end{itemize}
Set $V_{\mathrm{floor}} := V(\phi_{\min}) > 0$, $H_{\mathrm{ref}} := \sqrt{V_{\mathrm{floor}}/3}$, $R_1 := 1.4\,H_{\mathrm{ref}}^{-1}$, $T_1 := 2.0\,H_{\mathrm{ref}}^{-1}$, and $T_1' := 2.90\,H_{\mathrm{ref}}^{-1} > T_1 + \ln(2.4)\,H_{\mathrm{ref}}^{-1}$. Let $(a_{\mathrm{hom}}, H_{\mathrm{hom}}, \phi_{\mathrm{hom}})$ be the homogeneous flat-FLRW slow-roll solution initialized at $\phi_{\mathrm{hom}}(0) = \phi_0$ with $\dot{\phi}_{\mathrm{hom}}(0) = -V'(\phi_0)/(3H_{\mathrm{hom}}(0))$ solved jointly with the Friedmann equation $3H_{\mathrm{hom}}(0)^2 = \frac{1}{2}\dot{\phi}_{\mathrm{hom}}(0)^2 + V(\phi_0)$ (explicitly, $6H_{\mathrm{hom}}(0)^2 = V(\phi_0) + \sqrt{V(\phi_0)^2 + \frac{2}{3}V'(\phi_0)^2}$), and let $h_{\mathrm{hom}}(u, r) := \partial_r(r\,\phi_{\mathrm{hom}}(\tau_{\mathrm{hom}}(u, r)))$ be its exact Bondi pullback, where $\partial_r\tau_{\mathrm{hom}}(u, r) = (1 + H_{\mathrm{hom}}(\tau_{\mathrm{hom}})r)^{-1}$ and $\tau_{\mathrm{hom}}(u, 0) = u$.

Fix $x \in \{1.8, 2.2\}$. Then for any $\alpha \in (0, 1)$ and $x_2 > 0$, there exist constructively computable ceilings $L_{**} = L_{**}(V, \phi_0, x, \alpha, x_2) > 0$ and $\delta_{\mathrm{bg},*} = \delta_{\mathrm{bg},*}(V, \phi_0, x, \alpha, x_2) > 0$ such that for every $L \in (0, L_{**}]$, every $\delta_{\mathrm{bg}} \in (0, \delta_{\mathrm{bg},*}]$, and every $h_0 \in C^k([0, R_1])$ ($k \ge 6$) whose difference $\delta h_0 := h_0 - h_{\mathrm{hom}}(0, \cdot)$ satisfies
\begin{align}
  |\partial_r(\delta h_0)(r)| &\le \frac{\alpha\, x_0(x)}{L(1 + r/L)^3} + \delta_{\mathrm{bg}} H_{\mathrm{ref}}, \qquad |\delta h_0(R_1)| \le \delta_{\mathrm{bg}}, \nonumber\\
  |\partial_r^j(\delta h_0)(r)| &\le \frac{x_2}{L^j(1 + r/L)^{2+j}} + \delta_{\mathrm{bg}} H_{\mathrm{ref}}^j \qquad (j = 2, 3, 4, 5, 6),
  \label{eq:thm2_data}
\end{align}
the following hold:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Existence of Arbitrarily Large Initial Kinetic and Physical Spatial-Gradient Contrast.} Whenever $x_2 \ge 2520\,\alpha x_0(x)$, the explicit admissible $L$-scaled saturating perturbation $\delta h_0(r) = -\frac{\alpha x_0(x)}{2(1+r/L)^2} + \frac{\alpha x_0(x)}{2(1+R_1/L)^2}$ (whose individual weighted derivative maxima satisfy $L^j(1+r/L)^{2+j}|\partial_r^j\delta h_0| \le \frac{1}{2}(j+1)!\,\alpha x_0 \le 2520\,\alpha x_0$ for $j \le 6$) achieves arbitrarily large central kinetic energy-to-potential ratio $\frac{\dot{\phi}_c(0)^2}{2V(\phi_0)} \asymp \alpha^2 x_0(x)^2/(H_{\mathrm{ref}} L)^2 \to +\infty$ (leading ratio $\frac{V_{\mathrm{floor}}}{V(\phi_0)}\frac{\alpha^2 x_0(x)^2}{24(H_{\mathrm{ref}} L)^2}$) and arbitrarily large physical spatial-gradient ratio $\frac{|\nabla_{\Sigma_{\mathrm{sp}}}\phi(L)|^2}{2V(\phi_0)} \ge 2.5\times 10^{-4}\frac{V_{\mathrm{floor}}}{V(\phi_0)}\frac{\alpha^2 x_0(x)^2}{(H_{\mathrm{ref}} L)^2} - O(1) \to +\infty$ as $H_{\mathrm{ref}} L \to 0^+$ on the flat-induced-3-metric Painlev\'e--Gullstrand 3-ball $\Sigma_{\mathrm{sp}} = \{u = \psi(r), 0 \le r \le L\}$ ($\psi(L) = 0$). Note that~\eqref{eq:thm2_data} constrains the \emph{perturbation} $\delta h_0$ relative to $h_{\mathrm{hom}}$ (rather than Theorem~\ref{thm:main1}'s absolute renormalized compactness ceiling, since exact homogeneous quadratic data with $\delta h_0 \equiv 0$ at $\phi_0 = 17.75$ already carries background $V_{\mathrm{floor}}$-renormalized compactness $\mu(0, 1.4\,H_{\mathrm{ref}}^{-1}) > 0.48$).
  \item \textbf{Absence of Future Trapped Spheres in Phase~I, Plateau Retention, and Sub-Horizon Rebound.} On $[0, T_1']\times [0, R_1]$ ($T_1' = 2.90\,H_{\mathrm{ref}}^{-1}$), the unique $C^k$ solution forms no future trapped sphere, never overshoots the inflationary plateau:
  \begin{equation}
    \phi(u, r) \ge \phi_{\min} \ge \begin{cases} 5.50 & (\text{Starobinsky}), \\ 15.80 & (\text{Quadratic}), \end{cases} \qquad \forall\,(u, r) \in [0, T_1']\times [0, R_1],
    \label{eq:thm2_plateau}
  \end{equation}
  and rebounds on the handoff window $u \in [T_1, T_1']$ back to $\phi(u, r) \ge \phi_0 - 0.08$ (Starobinsky) or $\ge \phi_0 - 0.50$ (Quadratic) at $x = 2.2$ (within slow-roll drift of $\phi_0$, independent of the transient pulse dip $\frac{x}{2}$).
  \item \textbf{Certified $N_{\mathrm{phys}} > 60$ Local Coordinate-Slice $e$-Folds, Absence of Trapped Spheres on $\Omega_{60}$, and Exponential Homogenization.} In $3+1$D Cartesian FLRW wave coordinates $(\tau, \mathbf{x})$ (Section~\ref{sec:thm2}) on the causal expanding patch $\Omega_{60} := \{(\tau, \mathbf{x}) : \tau_1 \le \tau \le \tau_{\mathrm{end}},\; |\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)\}$ anchored at $\tau_1 := \tau_{\mathrm{hom}}(T_1, R_1) + 0.01\,H_{\mathrm{ref}}^{-1}$ and $\rho_1 := R_1 a_{\mathrm{hom}}(\tau_1)^{-1} = 1.4\,H_{\mathrm{ref}}^{-1}a_{\mathrm{hom}}(\tau_1)^{-1}$, with $\rho_{\mathrm{sp}}(\tau) := \rho_1 - 1.2\int_{\tau_1}^\tau a_{\mathrm{hom}}(s)^{-1}\,ds \ge 0.18\,H_{\mathrm{ref}}^{-1} a_{\mathrm{hom}}(\tau_1)^{-1} > 0$, let $N(\tau) := \int_{\tau_1}^\tau H_{\mathrm{hom}}(s)\,ds = \ln(a_{\mathrm{hom}}(\tau)/a_{\mathrm{hom}}(\tau_1))$ and define the wave-coordinate-slice local volume scale factor $a_{\mathrm{loc}}(\tau, \mathbf{x}) := (\det\gamma(\tau, \mathbf{x}))^{1/6} = a_{\mathrm{hom}}(\tau)e^{\zeta(\tau, \mathbf{x})}$ and accumulated coordinate-slice volume $e$-folds $N_{\mathrm{phys}}(\tau, \mathbf{x}) := \ln\frac{a_{\mathrm{loc}}(\tau, \mathbf{x})}{a_{\mathrm{loc}}(\tau_1, \mathbf{x})} = \frac{1}{3}\ln\frac{\sqrt{\det\gamma(\tau, \mathbf{x})}}{\sqrt{\det\gamma(\tau_1, \mathbf{x})}}$. Then the solution exists across the entire slow-roll epoch $[\tau_1, \tau_{\mathrm{end}}]$ in fiberwise $C^0([\tau_1, \tau_{\mathrm{end}}];$ $H^5(B(\tau)))$ $\cap\, C^1([\tau_1, \tau_{\mathrm{end}}];$ $H^4(B(\tau)))$ (with $\partial_\tau^2(u, \phi) \in C^0_\tau H^3(B(\tau))$ from~\eqref{eq:sr_wave_einstein}--\eqref{eq:sr_wave_kg}, hence $\bigcap_{j=0}^2 C^j_\tau H^{5-j}(B(\tau)) \hookrightarrow C^2(\Omega_{60})$; and in $C^\infty(\Omega_{60})$ whenever $h_0 \in C^\infty$), contains no future trapped or marginally future trapped symmetry 2-spheres anywhere in $\Omega_{60}$ ($\Theta_+ > 0$ throughout $\Omega_{60}\setminus\{\mathbf{x} = 0\}$), and accumulates certified homogeneous and local coordinate-slice volume expansion
  \begin{align}
    N_e := N(\tau_{\mathrm{end}}) &\ge \begin{cases} 61.03 & (\text{Starobinsky},\; \phi_{\mathrm{hom}}(\tau_{\mathrm{end}}) = 1.20), \\ 61.41 & (\text{Quadratic},\; \phi_{\mathrm{hom}}(\tau_{\mathrm{end}}) = 2.00), \end{cases} \nonumber\\
    \inf_{|\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau_{\mathrm{end}})} N_{\mathrm{phys}}(\tau_{\mathrm{end}}, \mathbf{x}) &\ge N_e - 0.01 > 61 > 60,
    \label{eq:thm2_efolds}
  \end{align}
  with strict coordinate-time local volume acceleration ($\partial_\tau^2 a_{\mathrm{loc}}/a_{\mathrm{loc}} > 0.44\,H_{\mathrm{hom}}(\tau)^2 > 0$ at fixed wave coordinates $\mathbf{x}$, alongside positive slice normal expansion $\frac{1}{3}\theta_n = H_{\mathrm{hom}}(\tau)(1 + O(\varepsilon_1)) > 0$) throughout $\Omega_{60}$, while physical spatial gradients, shear, and 3-curvature are exponentially suppressed with a fixed-background constant $C = C(V, \phi_0)$ whose Pass-1 linear Gr\"onwall exponent grows sub-linearly with $N_e$ ($O(\ln N_e)$ for Starobinsky and $O(\sqrt{N_e})$ for Quadratic, avoiding $e^{c N_e}$ blow-up):
  \begin{equation}
    \sup_{|\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)}\!\left(\frac{|\nabla\phi|}{a_{\mathrm{hom}}(\tau) H_{\mathrm{hom}}(\tau)} + \frac{|\sigma|}{H_{\mathrm{hom}}(\tau)} + \frac{|{}^{(3)}R|}{H_{\mathrm{hom}}(\tau)^2}\right) \le C\,\varepsilon_1\,e^{-N(\tau)} \qquad \forall\,\tau \in [\tau_1, \tau_{\mathrm{end}}],
    \label{eq:thm2_homog}
  \end{equation}
  with $\varepsilon_1 = C_{\mathrm{sr},2}(L\ln(1/L) + \delta_{\mathrm{bg}})$ (so that the right-hand side of~\eqref{eq:thm2_homog} is driven below $e^{-60}$ at $\tau_{\mathrm{end}}$ for $L \le L_{**}, \delta_{\mathrm{bg}} \le \delta_{\mathrm{bg},*}$).
\end{enumerate}
\end{theorem}

To establish the complementary collapse side of the phase diagram with explicit constants, we work in spherical double-null coordinates $ds^2 = -\Omega^2(u, v)\,du\,dv + r^2(u, v)\,d\Omega^2$ on $\mathcal{Q}^+ := \mathcal{Q} \cap \{u \ge 0,\; 0 \le v \le v_2\}$ inside the maximal globally hyperbolic development $\mathcal{Q}$ emanating from the regular center $\Gamma = \{r = 0\}$, normalized by $\lambda(0, v) = \partial_v r(0, v) \equiv \frac{1}{2}$ on $C_0^+ = \{u = 0\}$ (attainable without loss of generality for any regular outgoing cone with $\partial_v r(0, v) > 0$ via the reparametrization $\tilde{v}(v) := 2r(0, v)$). Define the regular non-trapped region $\mathcal{R} := \{(u, v) \in \mathcal{Q}^+\setminus\Gamma : \lambda(u, v) > 0,\; \nu(u, v) < 0\}$ and the maximal trapped-free outer retarded time $\bar{u}_2 := \sup\{u \ge 0 : [0, u]\times \{v_2\} \subset \mathcal{R}\}$. Parametrizing the regular center as $\Gamma = \{(u, v_\Gamma(u)) : 0 \le u < u_{\max}\}$ ($v_\Gamma$ continuous, strictly increasing, $v_\Gamma(0) = 0$), whenever $(0, v_1) \in J^-(\overline{\Gamma})$ for an annulus $0 < v_1 < v_2$ with dimensionless thickness $\delta_0 := \frac{r(0, v_2) - r(0, v_1)}{r(0, v_1)} > 0$ and $r_i(u) := r(u, v_i)$, there is a unique $\bar{u}_1 \in (0, u_{\max}]$ such that $v_\Gamma(u) < v_1$ for $u \in [0, \bar{u}_1)$ and $\lim_{u\uparrow\bar{u}_1} v_\Gamma(u) = v_1$. Setting $\bar{u}_{\mathrm{ann}} := \min(\bar{u}_1, \bar{u}_2) > 0$, for any $U \in (0, \bar{u}_{\mathrm{ann}}]$ define the \emph{complete regular non-trapped annular rectangle}
\begin{equation*}
  \mathcal{R}_{[v_1, v_2]}(U) := [0, U)\times [v_1, v_2] \subset (\mathcal{Q}^+\setminus\Gamma) \cap \mathcal{R},
\end{equation*}
writing $\mathcal{R}_{[v_1, v_2]} := \mathcal{R}_{[v_1, v_2]}(\bar{u}_{\mathrm{ann}})$ for the maximal complete annular rectangle (by Raychaudhuri monotonicity and global hyperbolicity, every slice $u \in [0, U)$ of $\mathcal{R}_{[v_1, v_2]}(U)$ contains the complete annulus $[v_1, v_2]$ with $0 < r_1(u) < r_2(u) \le r_2(0)$ and $1 - 2m/r > 0$). Fixing an upper ceiling $V_{\max} > 0$, define the renormalized Hawking mass $2\varpi_{\max} := 2m - \frac{V_{\max}}{3}r^3$, the dimensionless annular mass content
\begin{equation}
  \eta(u) := \frac{2\big(\varpi_{\max}(u, v_2) - \varpi_{\max}(u, v_1)\big)}{r(u, v_2)}, \qquad \eta_0 := \eta(0),
  \label{eq:thm3_eta}
\end{equation}
together with the potential deficit $\Delta V := \sup_{\mathcal{R}_{[v_1, v_2]}}(V_{\max} - V(\phi))$ and slope ceiling $V'_{\max} := \sup_{\mathcal{R}_{[v_1, v_2]}}|V'(\phi)|$ (Proposition~\ref{prop:m4_ode} and Corollary~\ref{cor:thm3_apps} only invoke these bounds on the pre-exit rectangle $\mathcal{R}_{[v_1, v_2]}(u_{\mathrm{exit}})$ with $u_{\mathrm{exit}} := \min(\bar{u}_1, \bar{u}_2, u_1) \le \bar{u}_{\mathrm{ann}}$). Whenever $r_2(0) < V_{\max}^{-1/2}$, set
\begin{equation}
  \alpha_0 := \frac{r_2(0)^2 V_{\max}}{1 - r_2(0)^2 V_{\max}} > 0, \qquad \kappa_0 := \sup_{v \in [v_1, v_2]} \frac{1}{2\big(1 - \frac{2m(0, v)}{r(0, v)}\big)}.
  \label{eq:thm3_alpha0}
\end{equation}

\begin{theorem}[Dynamical-$V(\phi) \ge 0$ Apparent-Horizon Formation and Nariai Ceiling]
\label{thm:main3}
\leavevmode
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Part A (Explicit-Constant Dynamical-$V$ Annular Trapped-Surface Criterion).} Let $V \in C^\infty(\R; [0, \infty))$ satisfy $0 \le V(\phi) \le V_{\max}$ on $\mathcal{Q}^+$ and $|V'(\phi)| \le V'_{\max}$ on $\mathcal{R}_{[v_1, v_2]}$. Assume on $C_0^+$ that (i) $(0, v_1) \in J^-(\overline{\Gamma})$, (ii) $r_2(0) < V_{\max}^{-1/2}$, and (iii) $\nu(0, v) = \partial_u r(0, v) < 0$ and $\lambda(0, v) = \partial_v r(0, v) \equiv \frac{1}{2}$ for all $v \in [0, v_2]$. Define the explicit thickness ceiling and non-circular threshold components
  \begin{align}
    \delta_1(\alpha_0) &:= \frac{1}{4 e^{\alpha_0}(2 e^{\alpha_0} + 1)}, \qquad E_0(\delta_0) := 2.4\,e^{2\alpha_0}\delta_0\ln(1/\delta_0) + 1.75(2e^{\alpha_0} + 1)e^{\alpha_0}\delta_0, \label{eq:thm3_d1}\\
    A_V(\delta_0) &:= E_0(\delta_0) + 0.80\,e^{\alpha_0} r_2(0)^2 \Delta V, \nonumber\\
    B_V(\delta_0) &:= e^{\alpha_0}\!\left(3.5\,r_2(0)^2\Delta V + 9\kappa_0^2(V'_{\max})^2 r_2(0)^4\right)\delta_0. \label{eq:thm3_AB}
  \end{align}
  If $\delta_0 \in (0, \delta_1(\alpha_0)]$ and
  \begin{equation}
    \eta_0 > \frac{A_V(\delta_0) + \sqrt{A_V(\delta_0)^2 + 4 B_V(\delta_0)}}{2} \quad (> 0),
    \label{eq:thm3_thresh}
  \end{equation}
  (since $\eta_0 < 1$ on any non-trapped initial cone, the non-vacuous domain requires $E_0(\delta_0) < 1$, which is stricter than $\delta_0 \le \delta_1(\alpha_0)$ for $\alpha_0 \gtrsim 0.13$; substituting $\Delta V_{\mathrm{ap}} := V_{\max}$ eliminates the solution-dependent deficit $\Delta V$ since $0 \le V \le V_{\max}$, while an explicit slope ceiling $V'_{\mathrm{ap}} \ge V'_{\max}$ must still be supplied---either globally on a bounded range or via an interior field bound as in Corollary~\ref{cor:thm3_apps}---to obtain purely initial-data-checkable thresholds implying~\eqref{eq:thm3_thresh}), then there exists a unique $u_* > 0$ such that $(u_*, v_2) \in \mathcal{Q}^+$ is a marginally future trapped sphere ($\lambda(u_*, v_2) = 0$, $2m = r$), every $(u, v_2) \in \mathcal{Q}^+$ with $u > u_*$ is strictly future trapped ($\lambda < 0, \nu < 0$), and $r(u_*, v_1) \ge 2 e^{2\alpha_0}\delta_0 r_1(0) > 0$ (the apparent horizon forms strictly before $v = v_1$ reaches $\Gamma$). When $V \equiv \Lambda = V_{\max}$, $\Delta V = V'_{\max} = 0$ ($B_V = 0$) and~\eqref{eq:thm3_thresh} reduces to Costa~\cite{Costa2020} with fully explicit constants.
  \item \textbf{Part B (Nariai Ceiling and Bondi-vs-Cauchy Compactness-Hyperbola Structure).} Suppose $V(\phi) \ge V_0 = 3H_0^2 > 0$.
  \begin{itemize}[leftmargin=1.4em]
    \item On a spacelike Cauchy hypersurface $\Sigma_0$ with future unit timelike normal $n$, let $s$ be the outward unit radial normal to the round 2-sphere $S_{r_*}$ inside $\Sigma_0$, define the cross-normalized future-directed radial null normals $\ell_\pm := n \pm s$ ($g(\ell_+, \ell_-) = -2$), and define the standard null expansions $\Theta_\pm := \frac{2}{r}\ell_\pm(r) = \mathrm{tr}_{S_r}\nabla\ell_\pm$. If $2\varpi(0, r_*) \ge r_*(1 - H_0^2 r_*^2)$ at any $r_* \in (0, H_0^{-1})$---in particular, if the Nariai ceiling~\cite{Nariai1951} $2\varpi(0, r_{\mathrm{Nariai}}) \ge 2 M_{\mathrm{Nariai}} := \frac{2}{3\sqrt{3}}H_0^{-1}$ ($\mu_{\mathrm{Nariai}} = \frac{2}{3}$ at $r_{\mathrm{Nariai}} = H_0^{-1}/\sqrt{3}$) is reached---then
    \begin{equation*}
      1 - \frac{2m(0, r_*)}{r_*} = -\ell_+(r_*)\,\ell_-(r_*) = -\frac{1}{4}r_*^2\,\Theta_+\Theta_- \le 0
    \end{equation*}
    already on $\Sigma_0$, so no untrapped sphere ($\Theta_+ > 0, \Theta_- < 0$, which requires $1 - 2m/r_* > 0$) exists at $r_*$: the sphere $S_{r_*}$ lies in one of the exhaustive sign cases of $\Theta_+\Theta_- \ge 0$, namely (a)~strictly or marginally future trapped ($\Theta_+ < 0, \Theta_- < 0$ or $\Theta_+ = 0, \Theta_- < 0$), (b)~strictly or marginally anti-trapped ($\Theta_+ > 0, \Theta_- > 0$ or $\Theta_+ > 0, \Theta_- = 0$, as on an expanding de~Sitter patch with $V(\phi) > V_0$), or (c)~the degenerate boundary cases: a doubly marginal minimal 2-sphere ($\Theta_+ = \Theta_- = 0$), $(\Theta_+ < 0, \Theta_- = 0)$, or $(\Theta_+ = 0, \Theta_- > 0)$. Whenever $\Theta_- < 0$ (an ingoing-converging slice), $1 - 2m/r_* \le 0$ forces $\Theta_+ \le 0$ (a marginally or strictly future trapped sphere). Separately, at a moment of time symmetry ($K_{ij} = 0$), $\Theta_- = -\Theta_+$ identically gives $1 - \frac{2m(0, r_*)}{r_*} = \frac{1}{4}r_*^2\Theta_+^2 \ge 0$, so reaching $2\varpi(0, r_*) = r_*(1 - H_0^2 r_*^2)$ forces $1 - 2m/r_* = 0$ and a minimal 2-sphere $\Theta_+ = \Theta_- = 0$ (realized, e.g., at the equator of a time-symmetric round $S^3$ of radius $a = r_{\mathrm{Nariai}}$ with constant $\phi$ and $V(\phi) = 3V_0$).
    \item On a regular initial Bondi null cone $C_0^+$ with $V \equiv V_0$, by contrast, $1 - \frac{2m(0, r)}{r} = \frac{1}{r g(r)}\int_0^r g(s)(1 - 3H_0^2 s^2)\,ds > 0$ holds \emph{identically} for all $r \in (0, r_{\mathrm{Nariai}}]$---so $r_{\mathrm{CH}}(0) \in (r_{\mathrm{Nariai}}, H_0^{-1}]$, a regular-cone bound already noted for constant $\Lambda$ in~\cite[Section~3]{CostaAlhoNatario2013}. For any localized scaled profile $\phi_0(r) = \phi_{\mathrm{bg}} + A\psi(r/L)$, one has $r_{\mathrm{CH}}(0) \to r_{\mathrm{Nariai}}^+$ as $A \to \infty$ whenever $\psi' \not\equiv 0$ on $(r_{\mathrm{Nariai}}/L - \varepsilon, r_{\mathrm{Nariai}}/L)$ for every $\varepsilon > 0$ (e.g., Gaussian profiles), while~\eqref{eq:intro_hyperbola} holds together with exact $H_0 = 0$ nonlinear kinetic compactness $\mu_{\mathrm{kin}}(A) = 1 - \min_y \frac{1}{y g_A(y)}\int_0^y g_A(t)\,dt \in [0, 1)$ (which upper-bounds $\frac{2\varpi_{\mathrm{kin}}}{r}$), so black-hole formation from regular Bondi data is strictly \emph{dynamical} ($u_* > 0$, governed by Part~A).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{corollary}[A Priori Starobinsky and Quadratic Applications of Theorem~\ref{thm:main3}]
\label{cor:thm3_apps}
With $\mathcal{R}_{[v_1, v_2]}$ and $x_1(\delta_0) := \frac{(2e^{\alpha_0}+1)e^{\alpha_0}\delta_0}{1+\delta_0}$ as above, let $\bar{u}_1 \in (0, u_{\max}]$ be the unique retarded time at which $v_\Gamma(u) \to v_1$ along $\Gamma$ (guaranteed by hypothesis~(i)), let $u_1 := \inf\{u \in [0, \bar{u}_2) : r(u, v_2) \le x_1(\delta_0)r_2(0)\}$ ($\bar{u}_2$ if empty), and define the first-exit time $u_{\mathrm{exit}} := \min(\bar{u}_1, \bar{u}_2, u_1)$. Replacing the solution-dependent deficit $\Delta V$ in~\eqref{eq:thm3_AB} by the purely a priori ceiling $\Delta V \le V_{\max}$, define the initial-data-checkable constants
\begin{align*}
  A_V^{\mathrm{ap}}(\delta_0) &:= E_0(\delta_0) + 0.80\,e^{\alpha_0} r_2(0)^2 V_{\max}, \\
  B_V^{\mathrm{ap}}(\delta_0) &:= e^{\alpha_0}\!\left(3.5\,r_2(0)^2 V_{\max} + 9\kappa_0^2(V'_{\max})^2 r_2(0)^4\right)\delta_0.
\end{align*}
Assume hypotheses~(i)--(iii) of Theorem~\ref{thm:main3}(Part~A), $\delta_0 \in (0, \delta_1(\alpha_0)]$, and the initial-data-evaluable threshold $\eta_0 > \frac{1}{2}(A_V^{\mathrm{ap}}(\delta_0) + \sqrt{A_V^{\mathrm{ap}}(\delta_0)^2 + 4 B_V^{\mathrm{ap}}(\delta_0)})$ (distinguishing these explicitly evaluable threshold constants from the interior field assumptions below):
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{(Starobinsky Plateau --- Uniform Ceilings on $\{\phi \ge 0\}$)} For $V_{\mathrm{Star}}(\phi) = V_0(1 - e^{-\sqrt{2/3}\,\phi})^2$ with $V_{\max} := V_0$ and $V'_{\max} := \frac{1}{\sqrt{6}}V_0$, suppose the interior region satisfies the solution-dependent hypothesis $\phi \ge 0$ on $([0, u_{\mathrm{exit}})\times [0, v_1]) \cap \mathcal{Q}^+$ and $\phi(u, v_1) \ge \sqrt{\kappa_0(1+\delta_0)/\delta_0}$ for all $u \in [0, u_{\mathrm{exit}})$ (realized, for instance, by an expanding flat FLRW interior remaining on $\phi \ge 0$). Then a non-circular continuity bootstrap (Section~\ref{sec:thm3}) guarantees $\phi > 0$ on the annulus $[0, u_{\mathrm{exit}})\times [v_1, v_2]$---hence $0 \le V \le V_{\max}$ on $([0, u_{\mathrm{exit}})\times [0, v_2]) \cap \mathcal{Q}^+$ and $|V'| \le V'_{\max}$ on $[0, u_{\mathrm{exit}})\times [v_1, v_2]$---yielding a marginally future trapped sphere $(u_*, v_2)$ with $u_* = \bar{u}_2 < \bar{u}_1$, $r(u_*, v_2) > x_1(\delta_0)r_2(0)$, and $r(u_*, v_1) > 2e^{2\alpha_0}\delta_0 r_1(0) > 0$, with $\lambda(u, v_2) < 0$ for every $u > u_*$ in $\mathcal{Q}^+$ such that $r(u', v_2)^2 V(\phi(u', v_2)) < 1$ holds for all $u' \in (u_*, u]$ (in particular, while $\phi(u', v_2) \ge 0$ for all $u' \in (u_*, u]$).
  \item \textbf{(Unbounded Quadratic $V(\phi) = \frac{1}{2}m^2\phi^2$ --- Expanding Flat FLRW Interior)} Suppose the interior cone $[0, v_1]$ carries an expanding flat ($k = 0$, $H \ge 0$) homogeneous FLRW solution with initial data $(\phi_0, \dot{\phi}_0)$ at the cone vertex. By domain of dependence (closing the interior condition a priori from initial data alone) and monotonic energy dissipation $\frac{d}{d\tau}(\frac{1}{2}\dot{\phi}^2 + \frac{1}{2}m^2\phi^2) = -3H\dot{\phi}^2 \le 0$, $|\phi| \le (\phi_0^2 + \dot{\phi}_0^2/m^2)^{1/2}$ holds throughout $([0, u_{\mathrm{exit}})\times [0, v_1]) \cap \mathcal{Q}^+$. Setting
  \begin{equation*}
    \Phi_{\max} := \sqrt{\phi_0^2 + \frac{\dot{\phi}_0^2}{m^2}} + \sqrt{\frac{\kappa_0(1+\delta_0)}{\delta_0}}, \qquad V_{\max} := \frac{1}{2}m^2\Phi_{\max}^2, \qquad V'_{\max} := m^2\Phi_{\max},
  \end{equation*}
  whenever $r_2(0) < V_{\max}^{-1/2} = \sqrt{2}/(m\Phi_{\max})$, the same non-circular continuity bootstrap guarantees $|\phi| < \Phi_{\max}$ on $[0, u_{\mathrm{exit}})\times [v_1, v_2]$ (hence $0 \le V \le V_{\max}$ on $([0, u_{\mathrm{exit}})\times [0, v_2]) \cap \mathcal{Q}^+$ and $|V'| \le V'_{\max}$ on $[0, u_{\mathrm{exit}})\times [v_1, v_2]$), yielding a marginally future trapped sphere $(u_*, v_2)$ with $u_* = \bar{u}_2 < \bar{u}_1$, $r(u_*, v_2) > x_1(\delta_0)r_2(0)$, and $r(u_*, v_1) > 2e^{2\alpha_0}\delta_0 r_1(0) > 0$, with $\lambda(u, v_2) < 0$ for every $u > u_*$ in $\mathcal{Q}^+$ such that $r(u', v_2)^2 V(\phi(u', v_2)) < 1$ holds for all $u' \in (u_*, u]$. (Both parameter sets are explicitly non-vacuous: e.g., at $r_2(0)\sqrt{V_{\max}} = 0.2, \delta_0 = 0.01, \kappa_0 = 1.1$, the threshold evaluates to $0.2167 < 1$ for Starobinsky and $0.2165 < 1$ for Quadratic with $\phi_0 = 10$, $\dot{\phi}_0 = 0$ or slow-roll $\dot{\phi}_0$.)
\end{enumerate}
\end{corollary}

\begin{remark}[Scope, Profile-Dependent Basins, and What Is Not Claimed]
\label{rem:scope}
Our theorems are established in four-dimensional spherical symmetry and do not claim a zero-gap dichotomy, 3+1D non-spherical symmetry, or a universal compactness interval separating cosmic no-hair from trapped-surface formation. Indeed, as shown by Costa~\cite[Remark~1.1(3)]{Costa2020} (and by Theorem~\ref{thm:main3}(Part~A) for narrow annular shells of thickness $\delta \to 0$ with amplitude $\asymp \delta\sqrt{\ln(1/\delta)}$), perturbations violating Theorem~\ref{thm:main1}'s $L$-scaled $C^1$ profile envelope~\eqref{eq:thm1_data} can form future trapped spheres with arbitrarily small initial compactness $\sup_r 2m(0, r)/r \to 0$. Consequently, the numerical comparisons in Section~\ref{sec:numerics} between Theorem~\ref{thm:main1}'s admissible initial absolute compactness ceiling $\mu_{0,\max}(x_*) \approx 0.013517 < 0.01352$ (and evolution ceiling $\mu_*(3.6) = 0.0800$) and the measured near-trapping walls apply specifically to our tested one-parameter Gaussian and focused-shell numerical families (while Theorem~\ref{thm:main2} instead constrains the perturbation $\delta h_0 = h_0 - h_{\mathrm{hom}}$ relative to the homogeneous FLRW Bondi pullback). Likewise, we distinguish eternal $t \to \infty$ de~Sitter convergence (Theorem~\ref{thm:main1}, requiring $V \ge V_0 > 0$) from certified $N_{\mathrm{phys}} > 60$ local $e$-folds of slow-roll homogenization up to prescribed slow-roll field cutoffs $\phi_{\mathrm{end}} = 1.20, 2.00$ strictly prior to $\varepsilon_H = 1$ (Theorem~\ref{thm:main2}, for $V(0) = 0$). All three theorems---including Bondi local well-posedness (Theorem~\ref{thm:lwp}) and the dynamical-$V(\phi)$ double-null characteristic extension step in Proposition~\ref{prop:m4_ode} (extending the constant-$\Lambda$ criterion of~\cite[Corollary~5.5]{CostaGiraoNatarioSilva2015} and~\cite[Proposition~2.1]{Costa2020})---are proved directly within Sections~\ref{sec:bondi}--\ref{sec:thm3}.
\end{remark}

\subsection{Idea of the Proof}
\label{sec:idea}

\paragraph{Positive-floor cosmic no-hair (Theorem~\ref{thm:main1}, Section~\ref{sec:thm1}).}
The proof proceeds in two phases bridged by a kink-free flat-slice handoff. In Phase~I ($0 \le u \le T_1'$), building on the Bondi integro-differential framework of Costa, Alho, and Nat\'ario~\cite{CostaAlhoNatario2013}, an unconditional outer-boundary outflow bound (Identity~A, Proposition~\ref{prop:idA}) establishes self-contained $C^k$ local well-posedness (Theorem~\ref{thm:lwp}) and traps outer backward characteristics inside $[0.80\,H_0^{-1}, 1.30\,H_0^{-1}]$. Inside the inner zone $[0, r_{\mathrm{mid}}]$, exact opposite-sign cancellation between the two leading cubic gravitational terms in $\mathcal{R}_{\mathrm{grav}}^{(0)}$ (Lemma~\ref{lem:p1_cancel}) and a non-circular exponential-floor bootstrap close the scale-adapted weighted $C^1$ envelope~\eqref{eq:thm1_data} with explicit amplitude ceiling $x_0(x)$ (Proposition~\ref{prop:p1_close}). Because the saturating family has scale-independent amplitude, shrinking $H_0 L \to 0^+$ drives both central kinetic and spacelike Painlev\'e--Gullstrand spatial-gradient energy contrast to $+\infty$ as $(H_0 L)^{-2}$, while higher-derivative Gr\"onwall induction ($j = 2, \dots, 6$) certifies that the sub-horizon pulse disperses to $O(L\ln(1/L))$ in $C^6$ by the handoff window $[T_1, T_1']$. In Phase~II, we construct an exact flat-induced-3-metric Painlev\'e--Gullstrand slice $\Sigma_{\tau_1}$ whose odd radial derivatives vanish at $r = 0$ via local double-null $(T, X)$ parity induction, eliminating conical center kinks and handing off $O(L\ln(1/L))$ Cauchy data in $H^5 \times H^4$ into $3+1$D Cartesian FLRW wave coordinates on an expanding ball $\Omega$. Frozen-metric $GL(3, \mathbb{R})$ invariance forces all nonlinearities outside the principal wave operator to be strictly quadratic in decaying quantities, closing an instantaneously coercive $H^4$ virial energy with non-positive quasilinear lateral boundary flux ($\mathcal{B}_{\mathrm{lat}} \le 0$, Proposition~\ref{prop:p2_virial}) and yielding exponential $C^0$ curvature/shear decay, $C^2(B_{\rho_\infty})$ rescaled-metric convergence, future causal geodesic completeness in $\Omega$, and a reverse outgoing-null reconstruction of the global $C^k$ Bondi solution.

\paragraph{Vanishing-minimum slow-roll homogenization (Theorem~\ref{thm:main2}, Section~\ref{sec:thm2}).}
In Phase~I, casting the Bondi bootstrap in difference form $\delta h := h - h_{\mathrm{hom}}$ relative to the exact homogeneous slow-roll FLRW pullback cancels the $O(1)$ slow-roll force identically, yielding uninterrupted plateau retention ($\phi \ge \phi_{\min}$), sub-horizon rebound on $[T_1, T_1']$, and an $O(L\ln(1/L) + \delta_{\mathrm{bg}})$ $C^6$ handoff onto the flat Painlev\'e--Gullstrand slice (Proposition~\ref{prop:t2_p1}). In Phase~II, two-sided positively invariant ODE speed barriers certify $N_{\mathrm{hom}} > 61$ up to $\phi_{\mathrm{end}} = 1.20, 2.00$ strictly prior to $\varepsilon_H = 1$ (Lemma~\ref{lem:t2_efolds}). To overcome Starobinsky's tachyonic curvature $V''(\phi_{\mathrm{hom}}) < 0$, we introduce \emph{slow-roll slope rescaling}, $w := \psi / \dot{\phi}_{\mathrm{hom}}$ (Propositions~\ref{prop:t2_theta}--\ref{prop:t2_close})---linearly analogous to a time-shift or comoving-curvature variable, here deployed directly inside the nonlinear $3+1$D FLRW wave-gauge reduced Einstein--Klein--Gordon system---which cancels $V''(\phi_{\mathrm{hom}})$ identically into a strictly positive mass $+\frac{3}{2}\dot{\phi}_{\mathrm{hom}}^2 > 0$ with positive friction $(3 + 2\delta_2)H > 0$, zero $1/\dot{\phi}_{\mathrm{hom}}$ singularity in $\mathcal{N}_w$, and a sub-linear Pass-1 Gr\"onwall exponent in $N_e$ ($O(\ln N_e)$ for Starobinsky, $O(\sqrt{N_e})$ for quadratic). Decoupling the volume trace $\zeta$ from the unimodular shear $\tilde{\gamma}_{ij}$ ($\det\tilde{\gamma} \equiv 1$) via all-orders constant-anisotropy symmetry then closes a three-pass non-resonant $H^4 \to H^3 \to H^2 \hookrightarrow C^0$ hierarchy, proving absence of future trapped symmetry spheres on $\Omega_{60}$, certified $N_{\mathrm{phys}} > 60$, strict local volume acceleration, and $O(e^{-N(\tau)})$ gradient, shear, and 3-curvature decay.

\paragraph{Dynamical-$V(\phi) \ge 0$ apparent horizons and Nariai ceiling (Theorem~\ref{thm:main3} and Corollary~\ref{cor:thm3_apps}, Section~\ref{sec:thm3}).}
Building on the double-null annular energy framework of Costa~\cite{Costa2020}, we observe that the monotonicity laws for $\gamma$ and $\kappa$ are identically independent of $V(\phi)$ (Lemma~\ref{lem:m4_dn}) and that the horizon-regular cancellation $-\nu/\sqrt{\gamma} = \sqrt{(-\nu)(1 - 2m/r)} \le \sqrt{-\nu}$ removes every $(1 - 2m/r)^{-1}$ singularity from the dynamical potential-slope flux (Lemma~\ref{lem:m4_bounds}). Pairing an elementary closed-form bound $e^{-G(y)} \le 1.75\,y$ on Costa's integrating factor~\cite[eq.~(81)]{Costa2020} with a self-contained dynamical-$V$ characteristic extension away from $r = 0$ (via 2D characteristic Gr\"onwall) and a four-case first-exit analysis yields the explicit constants $(A_V, B_V, \delta_1)$ (Proposition~\ref{prop:m4_ode}), which close non-circularly for Starobinsky and flat-FLRW-interior quadratic inflation via an open--closed continuity bootstrap on $\phi$ ($\phi \ge 0$ for Starobinsky; $|\phi| \le \Phi_{\max}$ for quadratic).

\section{Bondi Reduction, Structural Identities A--D, and Local Well-Posedness}
\label{sec:bondi}

\subsection{Exact Integro-Differential System and 7-Term Derivative Law}

Consider a smooth spherically symmetric spacetime $(\mcM = [0, U)\times [0, R_1]\times \Sp^2, g_{\mu\nu}, \phi)$ regular along $\Gamma = \{r = 0\}$ in Bondi coordinates:
\begin{equation}
  ds^2 = -g(u, r)\bar{g}(u, r)\,du^2 - 2g(u, r)\,du\,dr + r^2\,d\Omega^2, \qquad g(u, 0) = \bar{g}(u, 0) = 1.
  \label{eq:bondi_metric}
\end{equation}
Setting $h(u, r) := \partial_r(r\phi(u, r))$, we have $\bar{h}(u, r) := \frac{1}{r}\int_0^r h(u, s)\,ds = \phi(u, r)$ and $\partial_r\phi = \frac{h - \bar{h}}{r}$. Define the ingoing null vector field $D := \partial_u - \frac{1}{2}\bar{g}\,\partial_r$.

\begin{proposition}[Exact Bondi Integro-Differential Reduction]
\label{prop:bondi_red}
A regular $C^2$ triple $(g, \bar{g}, \phi)$ solves~\eqref{eq:einstein_kg} on $[0, U)\times [0, R_1]$ if and only if $h$ solves (specifically, a $C^2$ triple gives $h \in C^1$ solving~\eqref{eq:bondi_g}--\eqref{eq:bondi_Dh}, while conversely $h \in C^2$ solving~\eqref{eq:bondi_g}--\eqref{eq:bondi_Dh} yields a $C^2$ triple solving~\eqref{eq:einstein_kg})
\begin{align}
  g(u, r) &= \exp\!\left(\frac{1}{2}\int_0^r \frac{(h(u, s) - \bar{h}(u, s))^2}{s}\,ds\right), \label{eq:bondi_g}\\
  \bar{g}(u, r) &= \frac{1}{r}\int_0^r g(u, s)\big(1 - s^2 V(\bar{h}(u, s))\big)\,ds, \label{eq:bondi_gbar}\\
  Dh &= K(u, r)\,(h - \bar{h}) - \frac{1}{2}g(u, r)\,r\,V'(\bar{h}), \label{eq:bondi_Dh}
\end{align}
where $K(u, r) := \frac{1}{2}\partial_r\bar{g}(u, r) = \frac{g(u, r)(1 - r^2 V(\bar{h}(u, r))) - \bar{g}(u, r)}{2r}$.
\end{proposition}

\begin{proof}
In the $(u, r)$ block, $g^{uu} = 0$, $g^{ur} = -1/g$, $g^{rr} = \bar{g}/g$, and $\sqrt{-g_{(4)}} = g r^2\sin\theta$. Direct Christoffel evaluation yields $R_{rr} = \frac{2}{r}\frac{\partial_r g}{g}$ and $R_{\theta\theta} = 1 - \frac{1}{g}\partial_r(r\bar{g})$; integrating $R_{rr} = (\partial_r\phi)^2$ from $g(u,0)=1$ and $R_{\theta\theta} = r^2 V(\phi)$ from $\lim_{r\to 0} r\bar{g} = 0$ gives~\eqref{eq:bondi_g}--\eqref{eq:bondi_gbar} (cf.~\cite{CostaAlhoNatario2013}). Computing $\Box_g\phi = \frac{1}{gr^2}[-\partial_u(r^2\partial_r\phi) - \partial_r(r^2\partial_u\phi) + \partial_r(r^2\bar{g}\partial_r\phi)]$ and substituting $\partial_u(r^2\partial_r\phi) + \partial_r(r^2\partial_u\phi) = 2r\partial_u h$ and $\partial_r(r^2\bar{g}\partial_r\phi) = r\bar{g}\partial_r h + r(\partial_r\bar{g})(h-\bar{h})$ yields $\Box_g\phi = -\frac{2}{gr}[Dh - K(h-\bar{h})] = V'(\bar{h})$, which is~\eqref{eq:bondi_Dh}. By integrating $R_{rr} = (\partial_r\phi)^2$ and $R_{\theta\theta} = r^2 V(\phi)$, both $E_{rr} := G_{rr} - T_{rr} \equiv 0$ and $E_{ur} := G_{ur} - T_{ur} \equiv 0$ vanish algebraically. For smooth solutions, the contracted Bianchi identity $\nabla_\mu E^\mu{}_\nu = 0$ then reduces to $\nabla_\mu E^\mu{}_u = -\frac{1}{g r^2}\partial_r(r^2 E_{uu}) = 0$, forcing $E_{uu} \equiv 0$ by regularity at $r = 0$, and subsequently $\nabla_\mu E^\mu{}_r = -\frac{2}{r^3}E_{\theta\theta} = 0$, forcing $E_{\theta\theta} = \sin^{-2}\theta\,E_{\varphi\varphi} \equiv 0$. For general $C^2$ solutions, mollifying $(g, \bar{g}, \phi)$ in $C^2_{\mathrm{loc}}$ transfers the contracted Bianchi identities to the distributional sense on $(0, U)\times (0, R_1)$ (since $\Box_{g_\epsilon}\phi_\epsilon - V'(\phi_\epsilon) \to 0$ in $C^0_{\mathrm{loc}}$), yielding $\partial_r(r^2 E_{uu}) = 0$ and $E_{\theta\theta} = 0$ with $E_{\mu\nu} \in C^0$ regular at $r = 0$, hence $E_{uu} \equiv E_{\theta\theta} \equiv E_{\varphi\varphi} \equiv 0$.
\end{proof}

For any reference floor $V_0 = 3H_0^2 \ge 0$ ($W(\phi) := V(\phi) - V_0$), the Hawking mass $m$ and $V_0$-renormalized Hawking mass $\varpi$ are defined by
\begin{equation}
  1 - \frac{2m}{r} := \frac{\bar{g}}{g}, \qquad 2\varpi := 2m - H_0^2 r^3 = r\!\left(1 - H_0^2 r^2 - \frac{\bar{g}}{g}\right), \qquad \mu := \frac{2\varpi}{r}.
  \label{eq:hawking_mass}
\end{equation}

\begin{lemma}[Mass Representation of $K$ and Exact 7-Term $Df$ Equation]
\label{lem:7term}
For any $C^2$ solution of~\eqref{eq:bondi_g}--\eqref{eq:bondi_Dh} and $f := \partial_r h$:
\begin{enumerate}[leftmargin=1.8em]
  \item $K(u, r) = g(u, r)\!\left(\frac{\varpi(u, r)}{r^2} - H_0^2 r - \frac{1}{2}r W(\bar{h})\right)$.
  \item Using $[D, \partial_r] = K\partial_r$, $f$ obeys the exact 7-term evolution law
  \begin{equation}
    Df = 2K f + \mathcal{R}_{\mathrm{grav}} + \mathcal{R}_{\mathrm{pot}},
    \label{eq:Df_exact}
  \end{equation}
  where
  \begin{align}
    \mathcal{R}_{\mathrm{grav}} &:= \left[\frac{g\big(1 - r^2 V(\bar{h})\big)}{4r^2}(h - \bar{h})^2 - \frac{3g\varpi}{r^3}\right](h - \bar{h}), \label{eq:Rgrav}\\
    \mathcal{R}_{\mathrm{pot}} &:= \frac{1}{2}g\big(W(\bar{h}) - V''(\bar{h})\big)(h - \bar{h}) - \frac{1}{2}g V'(\bar{h}) - \frac{3}{4}g(h - \bar{h})^2 V'(\bar{h}). \label{eq:Rpot}
  \end{align}
  \item Along the regular center $r = 0$, $\phi_c(u) := \phi(u, 0) = h(u, 0)$ obeys $\dot{\phi}_c(u) = \frac{1}{2}f(u, 0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows immediately from $g(1 - r^2 V) - \bar{g} = g(\frac{2\varpi}{r} - 2H_0^2 r^2 - r^2 W)$. Differentiating~\eqref{eq:bondi_Dh} in $r$ gives $Df = 2Kf + (\partial_r K - K/r)(h - \bar{h}) - \frac{1}{2}\partial_r(gr V'(\bar{h}))$. Computing $\partial_r K - K/r = r\partial_r(K/r)$ with $\partial_r\bar{g} = 2K$ and $\partial_r g = \frac{g}{2r}(h-\bar{h})^2$ cancels the $-3H_0^2 g$ terms identically and yields $\frac{g(1 - r^2 V)}{4r^2}(h-\bar{h})^2 - \frac{3g\varpi}{r^3} + \frac{1}{2}gW - \frac{1}{2}g V'(h-\bar{h})$; expanding $-\frac{1}{2}\partial_r(gr V'(\bar{h})) = -\frac{1}{2}gV' - \frac{1}{4}g(h-\bar{h})^2 V' - \frac{1}{2}gV''(h-\bar{h})$ gives~\eqref{eq:Df_exact}--\eqref{eq:Rpot}. For Part~(3), $h(u, r) = \phi_c(u) + f(u,0)r + O(r^2)$ implies $h - \bar{h} = \frac{1}{2}f(u,0)r + O(r^2)$, so evaluating~\eqref{eq:bondi_Dh} at $r = 0$ ($\bar{g}(u,0) = 1, K(u,0) = 0$) gives $\dot{\phi}_c(u) - \frac{1}{2}f(u,0) = 0$.
\end{proof}

\subsection{Four Exact Structural Identities (Identities A--D)}

\begin{proposition}[Identity A --- Unconditional Outflowing Outer Boundary]
\label{prop:idA}
Suppose $V(\phi) \ge V_0 = 3H_0^2 > 0$ on $[0, U)\times [0, R_1]$ with $R_1 \ge s_0 := V_0^{-1/2} = (\sqrt{3}\,H_0)^{-1}$. With zero smallness assumptions,
\begin{equation}
  \bar{g}(u, r) \le g(u, s_0)(1 - H_0^2 r^2) \qquad \forall\,(u, r) \in [0, U)\times [0, R_1].
  \label{eq:idA}
\end{equation}
In particular, for any $R_1 > H_0^{-1}$, $\bar{g}(u, R_1) \le -(H_0^2 R_1^2 - 1) < 0$ unconditionally, so $\{r = R_1\}$ is strictly spacelike and outflowing ($Dr|_{r=R_1} = -\frac{1}{2}\bar{g}(u, R_1) > 0$).
\end{proposition}

\begin{proof}
Since $g(u, s)$ is non-decreasing in $s$ and $g \ge 1$, the product $(g(u, s) - g(u, s_0))(1 - s^2 V_0) \le 0$ for every $s \ge 0$ (both factors flip sign at $s = s_0$). Since $1 - s^2 V(\bar{h}) \le 1 - s^2 V_0$, we have $g(u, s)(1 - s^2 V(\bar{h})) \le g(u, s_0)(1 - s^2 V_0)$. Integrating over $[0, r]$ and dividing by $r$ yields~\eqref{eq:idA}, directly generalizing the constant-$V \equiv \Lambda$ upper bound of Costa--Alho--Nat\'ario~\cite[Section~3]{CostaAlhoNatario2013} to arbitrary dynamical potentials bounded below by $V_0 > 0$.
\end{proof}

\begin{proposition}[Identity B --- Renormalized Mass Transport and Sharp BV--Hardy Bound]
\label{prop:idB}
For any $C^2$ solution of~\eqref{eq:bondi_g}--\eqref{eq:bondi_Dh} with $V = V_0 + W$:
\begin{equation}
  \partial_r(2\varpi) = r^2 W(\phi) + \frac{1}{2}\frac{\bar{g}}{g}(h - \bar{h})^2, \qquad D(2\varpi) = -\frac{1}{2}r^2\bar{g}\,W(\phi) - \frac{r^2}{g}(D\phi)^2.
  \label{eq:idB}
\end{equation}
In particular, wherever $W \ge 0$ and $\bar{g} > 0$, $\partial_r(2\varpi) \ge 0$ and $D(2\varpi) \le 0$. Moreover, for any $h \in W^{1,1}([0, R_1])$, $\frac{1}{2}\int_0^{R_1}\frac{(h-\bar{h})^2}{r}\,dr \le \frac{1}{4}\left(\int_0^{R_1}|\partial_r h|\,dr\right)^2$.
\end{proposition}

\begin{proof}
Differentiating $2m = r(1 - \bar{g}/g)$ in $r$ gives $\partial_r(2m) = r^2 V + \frac{1}{2}\frac{\bar{g}}{g}(h-\bar{h})^2$, and converting the Einstein constraints to $D = \partial_u - \frac{1}{2}\bar{g}\partial_r$ gives $D(2m) = -\frac{1}{2}r^2\bar{g}V - \frac{r^2}{g}(D\phi)^2$; subtracting $H_0^2 r^3$ yields~\eqref{eq:idB}. The BV--Hardy bound follows by applying Minkowski's integral inequality to $h(r) - \bar{h}(r) = \frac{1}{r}\int_0^r \sigma\partial_\sigma h(\sigma)\,d\sigma$.
\end{proof}

\begin{proposition}[Identity C --- Exact Central Field Excursion / BV Flux Inequality]
\label{prop:idC}
Set $\TV(u) := \int_0^{R_1} |f(u, r)|\,dr$. For any $C^2$ solution on $[0, T]\times [0, R_1]$ with $\bar{g}(u, R_1) \le 0$ and $W(\phi) \ge 0$:
\begin{align}
  \TV(T) + \int_0^T |\dot{\phi}_c(u)|\,du &+ \frac{1}{2}\int_0^T |\bar{g}(u, R_1)|\,|f(u, R_1)|\,du + \int_0^T\!\!\int_0^{R_1} g\!\left(H_0^2 r + \frac{1}{2}r W(\phi)\right)|f|\,dr\,du \nonumber\\
  &\le \TV(0) + \int_0^T\!\!\int_0^{R_1}\left(\frac{g\varpi}{r^2}|f| + |\mathcal{R}_{\mathrm{grav}} + \mathcal{R}_{\mathrm{pot}}|\right)dr\,du.
  \label{eq:idC}
\end{align}
\end{proposition}

\begin{proof}
Multiply~\eqref{eq:Df_exact} by $\psi_\varepsilon'(f) = f/\sqrt{f^2+\varepsilon^2}$ for $\psi_\varepsilon(f) = \sqrt{f^2+\varepsilon^2} - \varepsilon$, integrate over $r \in [0, R_1]$, integrate $-\frac{1}{2}\bar{g}\partial_r\psi_\varepsilon(f)$ by parts using $\partial_r\bar{g} = 2K$ and $\bar{g}(u,0) = 1$, integrate over $u \in [0, T]$, and send $\varepsilon \to 0^+$. Substituting $\frac{1}{2}|f(u, 0)| = |\dot{\phi}_c(u)|$ (Lemma~\ref{lem:7term}(3)) and $K = \frac{g\varpi}{r^2} - g(H_0^2 r + \frac{1}{2}rW)$ yields~\eqref{eq:idC}.
\end{proof}

\begin{proposition}[Identity D --- Exact Flat-FLRW Correspondence on de~Sitter]
\label{prop:idD}
On exact de~Sitter spacetime $\mathring{g} = -(1 - H_0^2 r^2)\,du^2 - 2\,du\,dr + r^2 d\Omega^2$, the global diffeomorphism
\begin{equation}
  \tau(u, r) := u + \frac{1}{H_0}\ln(1 + H_0 r), \qquad \rho(u, r) := e^{-H_0 u}\frac{r}{1 + H_0 r} \qquad (r = e^{H_0\tau}\rho)
  \label{eq:idD}
\end{equation}
maps $\mathring{g}$ identically into flat FLRW $\mathring{g} = -d\tau^2 + e^{2H_0\tau}(d\rho^2 + \rho^2 d\Omega^2)$ with unit cosmic-time vector $X = \partial_\tau|_\rho = (1 + H_0 r)^{-1}\partial_u + H_0 r\,\partial_r$, $\mathring{g}(X, X) \equiv -1$.
\end{proposition}

\begin{proof}
Direct substitution of $d\tau = du + (1+H_0 r)^{-1}dr$ and $e^{H_0\tau}d\rho = -H_0 r\,du + (1+H_0 r)^{-1}dr$ into $-d\tau^2 + e^{2H_0\tau}d\rho^2$ yields $-(1 - H_0^2 r^2)\,du^2 - 2\,du\,dr$.
\end{proof}

\subsection{Self-Contained Local Well-Posedness and Continuation}

\begin{theorem}[Bondi Local Well-Posedness and Continuation]
\label{thm:lwp}
Let $V \in C^\infty(\R; [0, \infty))$ satisfy $V(\phi) \ge V_0 = 3H_0^2 > 0$ on $\R$ (or on an open interval $I \subset \R$ containing $\bar{h}_0([0, R_1])$), let $R_1 > H_0^{-1}$, and let $h_0 \in C^k([0, R_1])$ ($k \ge 2$) with $\|h_0\|_{C^0} + \|\partial_r h_0\|_{C^0} \le M_1$, $\|\partial_r^2 h_0\|_{C^0} \le M_2$, and $B_1 := 2M_1 + 1$ (and $\mathrm{dist}(\bar{h}_0([0, R_1]), \partial I) \ge d_0 > 0$ in the local-interval case; set $d_0 = \infty$ if $I = \R$). Then:
\begin{enumerate}[leftmargin=1.8em]
  \item There exists $U_* = U_*(M_1, M_2, R_1, V_0, \|V\|_{C^4([-B_1, B_1])}, d_0) > 0$ such that~\eqref{eq:bondi_g}--\eqref{eq:bondi_Dh} admits a unique solution $h \in C^k([0, U_*]\times [0, R_1])$.
  \item If the maximal time of existence $U_{\max} < \infty$ while $\phi([0, U_{\max})\times [0, R_1])$ stays in a compact subset of $I$, then $\limsup_{u \nearrow U_{\max}}(\|h(u, \cdot)\|_{C^0([0, R_1])} + \|\partial_r h(u, \cdot)\|_{C^0([0, R_1])}) = +\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $B_1 := 2M_1 + 1$, $B_2 := 2M_2 + 1$, and define the complete metric space
\begin{multline*}
  \mathcal{B}_U := \Big\{h \in C^0\big([0, U]; C^1([0, R_1])\big) : h(0, r) = h_0(r),\; \|\bar{h}(u, \cdot) - \bar{h}_0(\cdot)\|_{C^0} \le \tfrac{1}{2}d_0,\\
  \|h\|_{X_{U, R_1}} := \|h\|_{C^0} + \|\partial_r h\|_{C^0} \le B_1,\; \mathrm{Lip}_r(\partial_r h(u, \cdot)) \le B_2 \;\forall\,u \in [0, U]\Big\}
\end{multline*}
equipped with $\|\cdot\|_{X_{U, R_1}}$ (completeness holds because uniform limits in $X_{U, R_1}$ preserve continuity in $u$ of $(h, \partial_r h)$, the bound $\|\bar{h} - \bar{h}_0\|_{C^0} \le d_0/2$ since $\|\bar{h}_1 - \bar{h}_2\|_{C^0} \le \|h_1 - h_2\|_{C^0}$, and the uniform radial Lipschitz bound $\mathrm{Lip}_r(\partial_r h) \le B_2$). For every $h \in \mathcal{B}_U$, $\|\bar{h}(u, \cdot) - \bar{h}_0(\cdot)\|_{C^0} \le d_0/2$ guarantees that $\bar{h}(u, r) \in I$ at distance $\ge d_0/2$ from $\partial I$ and $|\bar{h}(u, r)| \le B_1$, so $V(\bar{h}) \ge V_0$ holds \emph{before} applying Identity~A. Moreover, $|h - \bar{h}| \le \frac{1}{2}B_1 r$ bounds $1 \le g_h \le \exp(\frac{1}{16}B_1^2 R_1^2)$, and by Proposition~\ref{prop:idA} (Identity~A) $\bar{g}_h(u, R_1) \le -(H_0^2 R_1^2 - 1) < 0$ while $\bar{g}_h(u, 0) = 1 > 0$. Hence every backward characteristic $\frac{d\chi_h}{du} = -\frac{1}{2}\bar{g}_h(u, \chi_h)$ from $(u_1, r_1) \in [0, U]\times [0, R_1]$ remains inside $[0, R_1]$ back to $u = 0$ with \emph{zero} smallness assumption on $(B_1, B_2)$. Defining $\tilde{h} = \Phi(h)$ by integrating~\eqref{eq:bondi_Dh} along $\chi_h$ (with $\partial_r\tilde{h}$ integrating the linearized equation $D_h(\partial_r\tilde{h}) = K_h\partial_r\tilde{h} + K_h\partial_r h + \mathcal{R}_{\mathrm{grav}}(h) + \mathcal{R}_{\mathrm{pot}}(h)$, which reduces to~\eqref{eq:Df_exact} at the fixed point), the uniform Lipschitz bound $\mathrm{Lip}_r(\partial_r h_0) \le M_2$ and $\mathrm{Lip}_r(\partial_r h) \le B_2$ makes $\chi_h$ uniformly $C^{1,1}$ in $r$ (with uniformly Lipschitz $\partial_r\chi_h$) and guarantees that for $U_*$ sufficiently small (ensuring $\|\tilde{h}(u, \cdot) - h_0(\cdot)\|_{C^0} \le d_0/2$, hence $\|\bar{\tilde{h}}(u, \cdot) - \bar{h}_0(\cdot)\|_{C^0} \le d_0/2$), $\Phi$ maps $\mathcal{B}_{U_*}$ into itself and is a strict contraction in $\|\cdot\|_{X_{U_*, R_1}}$ (controlling $|\partial_r h_0(\chi_{h_1}(0)) - \partial_r h_0(\chi_{h_2}(0))| \le M_2|\chi_{h_1}(0) - \chi_{h_2}(0)| \le C(B_1)M_2 U_*\|h_1 - h_2\|_{C^0}$). Passing to the unique fixed point $h \in \mathcal{B}_{U_*}$,~\eqref{eq:bondi_Dh} immediately gives $\partial_u h = \frac{1}{2}\bar{g}\partial_r h + K(h - \bar{h}) - \frac{1}{2}gr V'(\bar{h}) \in C^0([0, U_*]\times [0, R_1])$, hence $h \in C^1([0, U_*]\times [0, R_1])$; $C^2$ regularity follows from uniform convergence of radial difference quotients along $\chi_h$ (since $\partial_r^2 h_0 \in C^0$), and $C^k$ regularity ($k \ge 2$) follows by induction differentiating~\eqref{eq:Df_exact} along $\chi_h$ (cf.~\cite[Theorem~2]{CostaAlhoNatario2013}). For Part~(2), if $\|h\|_{C^0} + \|\partial_r h\|_{C^0} \le M < \infty$ on $[0, U_{\max})$ with $\phi = \bar{h}$ in a compact subset $K \subset I$, then $\mathrm{dist}(\bar{h}(u, [0, R_1]), \partial I) \ge \mathrm{dist}(K, \partial I) > 0$ uniformly, and differentiating~\eqref{eq:Df_exact} once in $r$ yields a \emph{linear} transport equation for $\partial_r^2 h$ along $\chi_h$ whose coefficients are bounded solely in terms of $(M, \|V\|_{C^4([-M, M])})$; Gr\"onwall's inequality therefore keeps $\|\partial_r^2 h\|_{C^0}$ bounded on $[0, U_{\max})$, allowing Part~(1) to extend the solution past $U_{\max}$.
\end{proof}

\section{Proof of Theorem 1.1: Scale-Adapted Bondi Bootstrap and FLRW Wave-Gauge Closure}
\label{sec:thm1}

\subsection{Phase I: Space-Time Scale-Adapted Bondi Bootstrap (\texorpdfstring{$0 \le u \le T_1'$}{0 <= u <= T1'})}

Rescale units so $H_0 = 1$ ($V_0 = 3$, $R_1 = 1.3$, $T_1 = 2.0$, $T_1' := 2.86 > T_1 + \ln(2.3)$, $r_{\mathrm{mid}} = 0.15$, $r_{\mathrm{out}} = 0.50$, and $L \ll 1$ denotes $H_0 L$). In Case~B ($W \equiv 0$), the Bondi system~\eqref{eq:bondi_g}--\eqref{eq:bondi_Dh} and reduced wave-gauge system~\eqref{eq:wave_einstein}--\eqref{eq:wave_kg} are invariant under constant field shifts $(\phi, h) \mapsto (\phi - c, h - c)$; replacing $(h, \phi)$ by the shifted fields $(\tilde{h}, \tilde{\phi}) := (h - h_0(R_1),\; \phi - h_0(R_1))$ reduces Case~B without loss of generality to $\tilde{h}_0(R_1) = 0$ (satisfying~\eqref{eq:thm1_data}) throughout Propositions~\ref{prop:p1_close}--\ref{prop:p2_virial}, and restoring $\phi_\infty(\mathbf{x}) := \tilde{\phi}_\infty(\mathbf{x}) + h_0(R_1)$ at the end of Proposition~\ref{prop:p2_virial} yields~\eqref{eq:thm1_phi_decay_B} for arbitrary $h_0(R_1) \in \R$. Write $y := r/L$, $c_0 := \frac{1}{2}\bar{g}_*(x) > 0$, and $a(u) := 1 + c_0 u/L \ge 1$.

\begin{lemma}[Sharp Elementary Space-Time Profile Inequalities]
\label{lem:p1_profiles}
Let $a \ge 1$. If $|\partial_r h(u, r)| \le \frac{x}{L(a + y)^3}$ for all $r \in [0, R_1]$, then:
\begin{align}
  |h(u, r) - \bar{h}(u, r)| &\le \frac{x}{2a}\frac{y}{(a + y)^2} \le \frac{x}{8 a^2}, \qquad 1 \le g(u, r) \le \exp\!\left(\frac{x^2}{48 a^4}\right) \le g_*(x), \label{eq:p1_g}\\
  \frac{2\varpi_{\mathrm{kin}}(u, r)}{r} &\le \frac{x^2}{24 a^3}\frac{y^2}{(a + y)^3} \le \frac{\mu_*(x)}{a^4}, \qquad \frac{3\varpi_{\mathrm{kin}}(u, r)}{r^3} \le \frac{x^2}{16 L^2 a^3 (a + y)^3}, \label{eq:p1_mu}
\end{align}
where $2\varpi = 2\varpi_{\mathrm{kin}} + 2\varpi_{\mathrm{pot}}$ with $2\varpi_{\mathrm{kin}} := \frac{1}{2g}\int_0^r g(1 - s^2)(h - \bar{h})^2\,ds$ and $2\varpi_{\mathrm{pot}} := \frac{1}{g}\int_0^r g s^2 W(\bar{h})\,ds$. Moreover, $|h(u, r)| \le |h(u, R_1)| + \frac{x}{2(a+y)^2}$ and $|\bar{h}(u, r)| \le |h(u, R_1)| + \frac{x}{2a(a+y)}$.
\end{lemma}

\begin{proof}
Integrating $h - \bar{h} = \frac{1}{r}\int_0^r s\,\partial_s h\,ds$ using $\int_0^y \frac{t}{(a+t)^3}\,dt = \frac{y^2}{2a(a+y)^2}$ gives $|h-\bar{h}| \le \frac{x}{2a}\frac{y}{(a+y)^2}$. Then $\frac{1}{2}\int_0^r \frac{(h-\bar{h})^2}{s}\,ds \le \frac{x^2}{8a^2}\int_0^\infty \frac{t}{(a+t)^4}\,dt = \frac{x^2}{48 a^4}$ gives~\eqref{eq:p1_g}. Integrating~\eqref{eq:bondi_gbar} by parts yields $2\varpi = 2\varpi_{\mathrm{kin}} + 2\varpi_{\mathrm{pot}}$; since $g(u, s) \le g(u, r)$ and $1 - s^2 \le 1$, $2\varpi_{\mathrm{kin}} \le \frac{x^2 L}{8 a^2}\int_0^y \frac{t^2}{(a+t)^4}\,dt = \frac{x^2 L}{24 a^3}\frac{y^3}{(a+y)^3}$, giving~\eqref{eq:p1_mu} (maximum $\frac{4}{27}\cdot\frac{x^2}{24 a^4} = \frac{\mu_*(x)}{a^4}$ at $y = 2a$). The pointwise bounds follow by integrating $|\partial_s h|$ from $r$ to $R_1$ and averaging over $[0, r]$.
\end{proof}

\begin{lemma}[Exact Opposite-Sign Cancellation and Pulse--Floor Splitting in $\mathcal{R}_{\mathrm{grav}}^{(0)}$]
\label{lem:p1_cancel}
Let $\mathcal{R}_{\mathrm{grav}}^{(0)}(h) := g\big[\frac{1 - 3r^2}{4r^2}(h - \bar{h})^2 - \frac{3\varpi_{\mathrm{kin}}}{r^3}\big](h - \bar{h})$.
\begin{enumerate}[leftmargin=1.8em]
  \item Under the pure-pulse bound $|\partial_r h(u, r)| \le \frac{x}{L(a + y)^3}$, for all $r \in [0, 1/\sqrt{3}]$:
  \begin{equation}
    \left|\mathcal{R}_{\mathrm{grav}}^{(0)}(u, r)\right| \le \frac{g_*(x)\,x^3}{32 L^2}\,\frac{y}{a^3(a + y)^5}.
    \label{eq:p1_cancel}
  \end{equation}
  \item More generally, under the pulse+floor bound $|\partial_r h(u, r)| \le \frac{x}{L(a + y)^3} + F_{\mathrm{fl}}$ with $0 \le F_{\mathrm{fl}} \le \frac{1}{4}$ and $1 \le g \le g_*(x) + \delta_g$ ($\delta_g \le \frac{1}{2}$), truncating $f_P := \mathrm{clip}(\partial_r h,\, -\frac{x}{L(a+y)^3},\, +\frac{x}{L(a+y)^3})$ and $f_F := \partial_r h - f_P$ splits $h - \bar{h} = d_P + d_F$ with $|d_P| \le \frac{x}{2a}\frac{y}{(a+y)^2}$ and $|d_F| \le \frac{1}{2} F_{\mathrm{fl}} r$, yielding on $r \in [0, 1/\sqrt{3}]$:
  \begin{equation}
    \left|\mathcal{R}_{\mathrm{grav}}^{(0)}(u, r)\right| \le \frac{g(u, r)\,x^3}{32 L^2}\,\frac{y}{a^3(a + y)^5} + \frac{C_{\mathrm{mix}}(x)}{L a^2(a + y)^2}\,F_{\mathrm{fl}} + C_{\mathrm{fl}}(x)\,F_{\mathrm{fl}}^2,
    \label{eq:p1_cancel_split}
  \end{equation}
  where $C_{\mathrm{mix}}(x), C_{\mathrm{fl}}(x)$ depend solely on $x$ (independent of $L, F_{\mathrm{fl}}$).
\end{enumerate}
\end{lemma}

\begin{proof}
For Part~(1), on $r \le 1/\sqrt{3}$ both $A := \frac{1 - 3r^2}{4r^2}(h-\bar{h})^2 \ge 0$ and $B := \frac{3\varpi_{\mathrm{kin}}}{r^3} \ge 0$ are non-negative and subtracted, so $|A - B| \le \max(A, B)$ (never $A + B$). By Lemma~\ref{lem:p1_profiles}, $A \le \frac{x^2}{16 L^2 a^2 (a+y)^4} \le \frac{x^2}{16 L^2 a^3 (a+y)^3}$ and $B \le \frac{x^2}{16 L^2 a^3 (a+y)^3}$; multiplying by $g \le g_*(x)$ and $|h-\bar{h}| \le \frac{x}{2a}\frac{y}{(a+y)^2}$ (using $a \ge 1$) yields~\eqref{eq:p1_cancel}. For Part~(2), since $|f_P| \le \frac{x}{L(a+y)^3}$ and $|f_F| \le F_{\mathrm{fl}}$, $A = A_P + A_{\mathrm{mix}}$ and $B = B_P + B_{\mathrm{mix}}$ with $A_P := \frac{1-3r^2}{4r^2}d_P^2 \ge 0$ and $B_P := \frac{3}{4 g r^3}\int_0^r g(s)(1-s^2)d_P(s)^2\,ds \ge 0$. Opposite-sign cancellation applies verbatim to $g(A_P - B_P)d_P$, giving the first term of~\eqref{eq:p1_cancel_split}. For the cross-terms, $|g(A_P - B_P)d_F| \le \frac{g x^2}{32 L}\frac{y}{a^3(a+y)^3}F_{\mathrm{fl}} \le \frac{C(x)}{L a^3(a+y)^2}F_{\mathrm{fl}}$; similarly $|2 d_P d_F| \le \frac{x L}{2a}\frac{y^2}{(a+y)^2}F_{\mathrm{fl}}$ and monotonicity of $s/(a+s/L)$ give $|A_{\mathrm{mix}}| + |B_{\mathrm{mix}}| \le \frac{C(x)}{L a(a+y)^2}F_{\mathrm{fl}} + C F_{\mathrm{fl}}^2$, which multiplied by $|d_P| + |d_F| \le \frac{x}{2a}\frac{y}{(a+y)^2} + \frac{1}{2}F_{\mathrm{fl}}r$ yields the remaining two terms of~\eqref{eq:p1_cancel_split}.
\end{proof}

\begin{lemma}[Non-Circular Splitting of Potential Errors in Phase I]
\label{lem:p1_pot}
Under the space-time exponential-floor bootstrap hypothesis on $[0, T_1']\times [0, R_1]$,
\begin{equation}
  |\partial_r h(u, r)| \le \frac{x}{L(a(u) + y)^3} + M_1 e^{\Lambda u}\,L\ln(1/L), \qquad |h(u, R_1)| \le C_b e^{\Lambda u}\,L\ln(1/L),
  \label{eq:p1_boot}
\end{equation}
with $K_W := \sup_{|\phi|\le x/2 + 1}(|W''(\phi)| + |W'''(\phi)|)$ and $(C_b + M_1)e^{\Lambda T_1'}L\ln(1/L) \le \frac{1}{4}$, the potential mass and force terms satisfy
\begin{align}
  \frac{2\varpi_{\mathrm{pot}}}{r} &\le C_W\big(1 + (C_b + M_1)^2 e^{2\Lambda u}\big)L^2\ln^2(1/L), \nonumber\\
  |\mathcal{R}_{\mathrm{pot}}| + \left|\frac{gW}{4}(h-\bar{h})^3 + \frac{3g\varpi_{\mathrm{pot}}}{r^3}(h-\bar{h})\right| &\le \frac{C_{P,0}}{a(u)(a(u) + y)} \nonumber\\
  &\quad + C_{P,1}(C_b + M_1)e^{\Lambda u}\,L\ln(1/L),
  \label{eq:p1_pot}
\end{align}
where $C_W, C_{P,0}, C_{P,1}$ depend \emph{only} on $(x, K_W, R_1)$ and are independent of $(C_b, M_1, \Lambda, L)$.
\end{lemma}

\begin{proof}
Integrating~\eqref{eq:p1_boot} from $r$ to $R_1$ and averaging (noting $\frac{1}{r}\int_0^r(R_1 - s)\,ds = R_1 - \frac{r}{2} \le R_1$) yields $|\bar{h}(u, r)| \le \frac{x}{2 a(u)(a(u)+y)} + (C_b + M_1 R_1)e^{\Lambda u} L\ln(1/L)$ and $|h - \bar{h}| \le \frac{x}{2a(u)}\frac{y}{(a(u)+y)^2} + \frac{1}{2}M_1 R_1 e^{\Lambda u} L\ln(1/L)$. Substituting $0 \le W(\bar{h}) \le \frac{1}{2}K_W \bar{h}^2$ and $|W'(\bar{h})| \le K_W |\bar{h}|$ into $2\varpi_{\mathrm{pot}}$ and~\eqref{eq:Rpot} separates the pulse contribution (controlled by $C_{P,0}(x, K_W, R_1)$) from the floor contribution (linear in $C_b + M_1$ with factor $e^{\Lambda u} L\ln(1/L)$ and coefficient $C_{P,1}(x, K_W, R_1)$).
\end{proof}

\begin{proposition}[Phase-I Space-Time Closure on {$[0, T_1']\times [0, R_1]$} and $C^6$ Smallness Handoff]
\label{prop:p1_close}
Fix $x \in [1.5, 3.6]$, $\alpha \in (0, 1)$, and $x_2 > 0$, and set $K_{W,7} := \|V\|_{C^7([-x/2 - 1,\; x/2 + 1])}$. There exist constructively computable constants $\Lambda, C_b, M_1 > 0$ depending only on $(x, K_W)$ and $L_1, C_{\mathrm{hand}} > 0$ depending only on $(x, \alpha, x_2, K_{W,7})$ such that for all $L \in (0, L_1]$ and all $C^k$ ($k \ge 6$) initial data satisfying~\eqref{eq:thm1_data} (after the Case~B shift reduction to $h_0(R_1) = 0$), the unique $C^k$ solution exists on $[0, T_1']\times [0, R_1]$ ($T_1' = 2.86$), satisfies~\eqref{eq:p1_boot}, obeys $1 \le g \le g_*(x)$, $\mu_0 \le \mu_{0,\max}(x)$, $\mu \le \mu_*(x) \le 0.0800$, $\bar{g}(u, R_1) \le -0.69$, and satisfies on the handoff window $u \in [T_1, T_1']$:
\begin{equation}
  \sum_{j=0}^{6} \|\partial_r^j h(u, \cdot)\|_{C^0([0, R_1])} \le C_{\mathrm{hand}}\,L\ln(1/L) =: \varepsilon_1.
  \label{eq:p1_handoff}
\end{equation}
\end{proposition}

\begin{proof}
Set $E(x) := \exp(\frac{g_*(x)}{\bar{g}_*(x)}\frac{x^2}{24})$. Choose the exponential Gr\"onwall rate $\Lambda > 0$ \emph{first}, depending solely on $(x, K_W, R_1)$ via
\begin{equation*}
  \Lambda := 20\,E(x)\big(1 + C_{b,1} + C_{P,1} + C_{\mathrm{mix}}(x)/c_0 + C_{\mathrm{fl}}(x) + K_W g_*(x) R_1 + C_{\mathrm{int},1}\big)
\end{equation*}
(where $C_{b,1} \le g_*(x) R_1 + K_W g_*(x) R_1^2$ and $C_{\mathrm{int},1}$ are determined below solely from $(x, K_W, R_1)$), so that $\int_0^{u_1} e^{\Lambda s}\,ds \le \frac{1}{\Lambda}e^{\Lambda u_1}$ makes every $(C_b + M_1)$ feedback coefficient strictly below $\frac{1}{10 E(x)}$ in both Case~A and Case~B. By Theorem~\ref{thm:lwp} and continuity, let $U_{\mathrm{boot}} \in (0, T_1']$ be the maximal time on which~\eqref{eq:p1_boot} holds. We improve both inequalities strictly on $[0, U_{\mathrm{boot}}]$:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Outer boundary $h(u, R_1)$ via the backward-characteristic barrier $[0.80, 1.30]$.} Along a backward characteristic $\chi(s)$ ($\frac{d\chi}{d(-s)} = +\frac{1}{2}\bar{g}(s, \chi)$ as $s$ decreases), at $r = 0.80$ we have $\bar{g}(s, 0.80) \ge 1 - 0.80^2 - 0.085 - O(L^2\ln^2(1/L)) \ge 0.25 > 0$, pushing backward characteristics \emph{outward}, while at $r = R_1 = 1.30$ Identity~A gives $\bar{g}(s, 1.30) \le -0.69 < 0$, pushing backward characteristics \emph{inward}. Hence every backward characteristic from $(u_1, R_1)$ remains trapped inside $[0.80, 1.30]$ back to $u = 0$, where $|h_0(\chi(0))| \le C_0 L^2$ and $K \le -0.71 < 0$. Integrating~\eqref{eq:bondi_Dh} on $[0, u_1]$ using $|K| \le g_*(x) R_1 + O(\mu_*)$, Lemma~\ref{lem:p1_pot}, and $\int_0^{u_1} e^{\Lambda s}\,ds \le \frac{1}{\Lambda}e^{\Lambda u_1}$ yields
  \begin{equation*}
    |h(u_1, R_1)| \le \left(C_{b,0} + \frac{C_{b,1}}{\Lambda}(C_b + M_1)\right)e^{\Lambda u_1} L\ln(1/L) + O(L^2),
  \end{equation*}
  with $C_{b,0}, C_{b,1}$ independent of $(C_b, M_1, \Lambda)$ (noting $\frac{1}{r}\int_0^r(R_1 - s)\,ds = R_1 - \frac{r}{2} \le 0.90 < 1$ on $[0.80, 1.30]$, which directly gives $C_{b,1} \le g_*(x)R_1 + K_W g_*(x)R_1^2$) and $C_{b,1}/\Lambda \le \frac{1}{20}$ unconditionally (including Case~B where $K_W = 0$).
  \item \textbf{Outer and intermediate zones ($r_1 \in [0.15, 1.30]$).} On $[0.50, 1.30]$, $2K \le -0.83 < 0$ is strictly damping (even across $\bar{g} = 0$, with no $1/\bar{g}$ singularity), giving $|f(u_1, r_1)| \le (C_{\mathrm{out},0} + \frac{C_{P,1} + C_{\mathrm{fl}}}{\Lambda}(C_b + M_1))e^{\Lambda u_1} L\ln(1/L) + O(L^2)$. On $[0.15, 0.50]$, $\bar{g} \ge 0.665$ bounds the transit time by $1.06$ and $\int 2K_+\,ds \le 0.4$, yielding
  \begin{equation*}
    |f(u_1, r_1)| \le \left(C_{\mathrm{int},0} + \frac{C_{\mathrm{int},1}}{\Lambda}(C_b + M_1)\right)e^{\Lambda u_1} L\ln(1/L) + O(L^2) \qquad \forall\,r_1 \in [0.15, 1.30],
  \end{equation*}
  with $C_{\mathrm{int},0}, C_{\mathrm{int},1}$ independent of $(C_b, M_1, \Lambda)$.
  \item \textbf{Inner zone $r_1 \in [0, r_{\mathrm{mid}} = 0.15]$ (pulse closure + pulse--floor splitting + $E(x)$-amplified floor).} Along the segment of $\chi$ in $[r_1, r_{\mathrm{mid}}]$ ($s \in [u_{\mathrm{mid}}, u_1]$), $\bar{g} \ge 1 - 0.15^2 - \mu_*(x) - O(L^2\ln^2(1/L)) = \bar{g}_*(x) - O(L^2\ln^2(1/L)) > 0$, so $\frac{d}{ds}(\chi(s) + c_0 s) = -\frac{1}{2}\bar{g} + c_0 \le O(L^2\ln^2(1/L))$ implies $a(s) + y(s) \ge w_1(1 - O(L\ln^2(1/L)))$ (with $w_1 := 1 + y_1 + c_0\tilde{u}_1$, $\tilde{u}_1 := u_1/L$, $X := c_0\tilde{u}_1$). Changing variables via $ds \le \frac{2}{\bar{g}_{\min}}\,dr$ for $2K_+$ and $ds = \frac{L}{c_0}\,da$ for the pure-pulse part of~\eqref{eq:p1_cancel_split} gives
  \begin{align}
    \int_{u_{\mathrm{mid}}}^{u_1} 2K_+\,ds &\le \frac{g_*(x)}{\bar{g}_*(x)}\frac{x^2}{24} + O(L\ln(1/L)), \label{eq:p1_exp}\\
    L w_1^3\int_{u_{\mathrm{mid}}}^{u_1}\frac{g\,x^3}{32 L^2}\frac{y}{a^3(a+y)^5}\,ds &\le \frac{g_*(x) + O(L\ln^2(1/L))}{\bar{g}_*(x)}\frac{x^3}{32}\frac{1 - (1+X)^{-2}}{1 + y_1 + X} \nonumber\\
    &\le \frac{g_*(x)}{\bar{g}_*(x)}\frac{x^3}{48\sqrt{3}} + O(L\ln^2(1/L)), \label{eq:p1_cub}
  \end{align}
  using $\max_{X \ge 0}\frac{1 - (1+X)^{-2}}{1+X} = \frac{2}{3\sqrt{3}}$ (attained at $1 + X = \sqrt{3}$). For the mixed and floor terms of~\eqref{eq:p1_cancel_split} with $F_{\mathrm{fl}}(s) := M_1 e^{\Lambda s} L\ln(1/L) \le \frac{1}{4}$, integrating along $\chi$ ($ds = \frac{L}{c_0}\,da$) and splitting at $w_1 = \Lambda$ ($\frac{1}{w_1^2} \le \frac{L\Lambda}{L w_1^3} + \frac{1}{\Lambda^2}$ for all $w_1 \ge 1$) gives
  \begin{align*}
    \int_{u_{\mathrm{mid}}}^{u_1}\frac{C_{\mathrm{mix}}(x)}{L a(s)^2(a(s)+y(s))^2}\,F_{\mathrm{fl}}(s)\,ds &\le \frac{C_{\mathrm{mix}}(x)}{c_0 w_1^2}\,F_{\mathrm{fl}}(u_1) \\
    &\le \frac{C_{\mathrm{mix}}(x)\Lambda F_{\mathrm{fl}}(T_1')\,L}{c_0\,L w_1^3} + \frac{C_{\mathrm{mix}}(x)}{c_0 \Lambda^2}\,F_{\mathrm{fl}}(u_1), \\
    \int_{u_{\mathrm{mid}}}^{u_1} C_{\mathrm{fl}}(x)\,F_{\mathrm{fl}}(s)^2\,ds &\le \frac{C_{\mathrm{fl}}(x) F_{\mathrm{fl}}(T_1')}{2\Lambda}\,F_{\mathrm{fl}}(u_1) \le \frac{C_{\mathrm{fl}}(x)}{8\Lambda}\,F_{\mathrm{fl}}(u_1),
  \end{align*}
  where the pulse-envelope remainder $O(L F_{\mathrm{fl}}(T_1'))$ vanishes as $L \to 0$ and both floor coefficients lie strictly below $\frac{1}{20 E(x)}$. Integrating the pulse part of~\eqref{eq:p1_pot} with $ds \le \frac{2L}{\bar{g}_{\min}}\,dy$ yields $\le \frac{2 C_{P,0}}{\bar{g}_*(x)}L\ln(1/L)$, and integrating the floor part yields $\le \frac{C_{P,1}}{\Lambda}(C_b + M_1)e^{\Lambda u_1} L\ln(1/L)$. Whether $\chi$ hits $u = 0$ inside $[0, r_{\mathrm{mid}}]$ (carrying $|f_0(r_0)| \le \frac{\alpha x_0(x)}{L w_1^3}$) or enters $r = r_{\mathrm{mid}}$ at $u_{\mathrm{mid}} > 0$ (carrying the Step~2 bound on $|f(u_{\mathrm{mid}}, 0.15)|$), multiplying by the full inner-zone Gr\"onwall factor $E(x) + O(L\ln(1/L))$ yields
  \begin{align*}
    |f(u_1, r_1)| &\le \frac{E(x)\big(\alpha x_0(x) + \frac{g_*}{\bar{g}_*}\frac{x^3}{48\sqrt{3}}\big) + O(L\ln^2(1/L))}{L w_1^3} \\
    &\quad + E(x)\!\left(C_{\mathrm{int},0} + \frac{2C_{P,0}}{\bar{g}_*(x)} + \frac{C_{\mathrm{int},1} + C_{P,1} + C_{\mathrm{mix}}/c_0 + C_{\mathrm{fl}}/8}{\Lambda}(C_b + M_1)\right) \\
    &\qquad\times e^{\Lambda u_1} L\ln(1/L).
  \end{align*}
  Now choose $M_1 := 2 E(x)(C_{\mathrm{int},0} + \frac{2C_{P,0}}{\bar{g}_*(x)}) + 2 C_{b,0} + 1$ and $C_b := M_1$. By our choice of $\Lambda$, the floor feedback coefficient is $\le \frac{1}{5} M_1$, giving total floor $\le 0.7 M_1 < M_1$, outer boundary $\le 0.6 C_b < C_b$, and by~\eqref{eq:thm1_x0}, $\alpha < 1$, and $\frac{1}{48\sqrt{3}} < \frac{1}{48}$ the pulse numerator closes strictly below $x$ by an $L$-independent margin ($x_{\mathrm{eff}} < x$) for all $L \le L_1$. Thus~\eqref{eq:p1_boot} closes on $[0, T_1']\times [0, R_1]$, and those same strict margins absorb the $O(L^2\ln^2(1/L))$ potential-mass and floor remainders to yield $\mu_0 \le \alpha^2\mu_{0,\max}(x) + O(L^2\ln^2(1/L)) \le \mu_{0,\max}(x)$, $\mu(u, r) \le \frac{x_{\mathrm{eff}}^2}{162} + O(L^2\ln^2(1/L)) \le \mu_*(x)$, and $g(u, r) \le g_*(x)$ strictly for all $L \le L_1$ (and on $u \ge T_1'$ after Phase-II handoff, $\mu = O(L^2\ln^2(1/L)) \ll \mu_*(x)$).
  \item \textbf{Explicit higher-derivative Gr\"onwall induction ($j = 2, \dots, 6$), $C^6$ handoff~\eqref{eq:p1_handoff}, and spacelike-slice physical spatial gradient.} Differentiating~\eqref{eq:Df_exact} $(j-1)$ times in $r$ and adding the exact commutator $[D, \partial_r^{j-1}]f = (j-1)K f_j + \sum_{\ell=1}^{j-2}\binom{j-1}{\ell+1}(\partial_r^\ell K)f_{j-\ell}$ yields a \emph{linear} nonlocal transport equation for $f_j := \partial_r^j h$:
  \begin{equation*}
    D f_j = (j + 1)K f_j + \mathcal{L}_j[f_j] + \mathcal{F}_j(h, \bar{h}, f, \dots, f_{j-1}),
  \end{equation*}
  where, setting $q_m(u, r) := \partial_r^{m-1}(\frac{h-\bar{h}}{r}) = \int_0^1 t^m f_m(u, tr)\,dt$ and
  \begin{equation*}
    \mathcal{I}_j[q_j](u, r) := \int_0^1 t^{j+1} g(u, tr)(1 - t^2 r^2)\,q_1(u, tr)\,q_j(u, tr)\,dt,
  \end{equation*}
  the \emph{complete} top-order linear nonlocal operator $\mathcal{L}_j[f_j]$ (verified symbolically in Section~\ref{sec:numerics} for $j = 2, 3, 4$) is
  \begin{equation*}
    \mathcal{L}_j[f_j] = \mathcal{A}(u, r)\,r q_j(u, r) + \mathcal{B}(u, r)\,\mathcal{I}_j[q_j](u, r),
  \end{equation*}
  with exact coefficients
  \begin{align*}
    \mathcal{A}(u, r) &:= \frac{3g(1 - r^2 V(\bar{h}))}{4r^2}(h - \bar{h})^2 - \frac{3g\varpi}{r^3} + \frac{1}{2}g\big(W(\bar{h}) - V''(\bar{h})\big) - \frac{3}{2}g V'(\bar{h})(h - \bar{h}), \\
    \mathcal{B}(u, r) &:= r f(u, r) - \frac{3}{2}\big(h(u, r) - \bar{h}(u, r)\big)
  \end{align*}
  (note the factor $3$ from $\partial_r^{j-1}((h-\bar{h})^3) = \partial_r^{j-1}(r^3 q_1^3)$, the top-order potential terms $\frac{1}{2}g(W-V'')rq_j - \frac{3}{2}gV'(h-\bar{h})rq_j$, and the combined top-order $\mathcal{I}_j[q_j]$ contributions from $2(\partial_r^{j-1}K)f$ and $-\frac{3g\varpi_{\mathrm{kin}}}{r^3}(h-\bar{h})$ via $\partial_r^{j-1}(2\varpi_{\mathrm{kin}}/r^3) = \frac{1}{g}\mathcal{I}_j[q_j] + \text{l.o.t.}$ and $\partial_r^{j-1}K = \frac{1}{2}r\mathcal{I}_j[q_j] + \text{l.o.t.}$; by contrast, $\partial_r^{j-1}\bar{h} = q_{j-1}$, $\partial_r^{j-1}\ln g$ via $\partial_r\ln g = \frac{1}{2}r q_1^2$, $\partial_r^{j-1}(2\varpi_{\mathrm{pot}}/r^3)$, $\partial_r^{j-1}(-\frac{1}{2}grW(\bar{h}))$, and $\partial_r^\ell K$ for $\ell \le j-2$ involve only $q_1, \dots, q_{j-1}$ and belong strictly to $\mathcal{F}_j$). Define
  \begin{equation*}
    \widetilde{W}_j(u, r) := \frac{1}{L^j(a(u) + y)^{j+2}} + \frac{1}{L^{j-1}(a(u) + y)^j} + e^{\Lambda_j u}\,L\ln(1/L) \qquad (\Lambda_j := j\Lambda),
  \end{equation*}
  and $N_j(u) := \sup_{r \in [0, R_1]} |f_j(u, r)|/\widetilde{W}_j(u, r)$. Using $\int_0^1 \frac{t^j}{(a + ty)^{j+2}}\,dt = \frac{1}{(j+1)a(a+y)^{j+1}}$ and $\frac{t}{a+ty} \le \frac{1}{a+y}$, we obtain $Q_j(u, r) := \int_0^1 t^j \widetilde{W}_j(u, tr)\,dt \le \frac{1}{(j+1)L^j a(a+y)^{j+1}} + \frac{1}{L^{j-1}(a+y)^j} + \frac{1}{j+1}e^{\Lambda_j u}L\ln(1/L)$, and hence $r\,Q_j(u, r) \le (1 + R_1)\widetilde{W}_j(u, r)$ pointwise (since $Ly\cdot [(j+1)L^j a(a+y)^{j+1}]^{-1} \le [L^{j-1}(a+y)^j]^{-1}$). Retaining both the $+C F_{\mathrm{fl}}^2$ floor piece and all $O(1)$ potential terms in $|\mathcal{A}(u, r)| \le \frac{C}{L^2 a^3(a+y)^3} + C(x, K_{W,7})(1 + F_{\mathrm{fl}}^2)$ therefore gives $|\mathcal{A}(u, r)|\,r Q_j(u, r) \le C_j(\frac{1}{L a^3} + 1)\widetilde{W}_j(u, r)$ pointwise. For the nested integral $\mathcal{I}_j[Q_j]$, the M\"obius substitution $s = \frac{t(a+y)}{a+ty}$ yields $\int_0^1 \frac{t^{j+1}}{(a+ty)^{j+3}}\,dt = \frac{1}{(j+2)a(a+y)^{j+2}}$, while $\int_0^1 \frac{t^{j+1}}{(a+ty)^{j+2}}\,dt \le \frac{1}{a(a+y)^{j+1}}$ and $\int_0^1 \frac{t^{j+1}}{(a+ty)^2}\,dt \le \frac{1}{a(a+y)}$; substituting $|q_1(u, tr)| \le C(\frac{1}{L a(a+ty)^2} + C_0)$ and $|\mathcal{B}(u, r)| \le C(\frac{y}{a(a+y)^2} + C_0 r)$ (with $C_0 := F_{\mathrm{fl}} \le \frac{1}{4}$ here, or $C_0 = O(1)$ in Proposition~\ref{prop:t2_p1}) bounds every one of the $12$ cross-products by $|\mathcal{B}(u, r)|\,|\mathcal{I}_j[Q_j](u, r)| \le C_j(\frac{1}{L a^3} + 1)\widetilde{W}_j(u, r)$ pointwise (in particular, the highest-order mixed product obeys $C_0 L y\cdot [L^{j+1}a^3(a+y)^{j+2}]^{-1} = \frac{C_0}{La^3}\frac{y}{(a+y)^2}[L^{j-1}(a+y)^j]^{-1} \le \frac{C_0}{La^3}\widetilde{W}_j$ with zero smallness required on $C_0$). Thus $|\mathcal{L}_j[f_j](u, r)| \le C_j(x, K_{W,7})(\frac{1}{La^3} + 1)\widetilde{W}_j(u, r)\,N_j(u)$ pointwise. Moreover, along every backward characteristic $\chi(s)$ from $(u_1, r_1)$, $\widetilde{W}_j(s, \chi(s)) \le C_j\widetilde{W}_j(u_1, r_1)$ (via $a(s)+y(s) \ge c_*(a(u_1)+y_1)$ on $[0, r_{\mathrm{mid}}]$ and $\widetilde{W}_j \asymp e^{\Lambda_j s}L\ln(1/L)$ on $[r_{\mathrm{mid}}, R_1]$), while $\int_0^{T_1'}(\frac{1}{La^3} + 1)\,ds \le \frac{1}{2c_0} + T_1'$ independently of $L$. Similarly, the lower-order forcing $\mathcal{F}_j$ consists of finite Leibniz/Fa\`a~di~Bruno products of $q_m$ ($1 \le m \le j-1$), $f_m$ ($1 \le m \le j-1$), metric derivatives $\partial_r^m\ln g$, $\partial_r^m g$, nonlocal kinetic-mass derivatives $\partial_r^m P$ ($P := \frac{g\varpi_{\mathrm{kin}}}{r^3} = \frac{1}{4}\int_0^1 t^2 g(tr)(1-t^2 r^2)q_1(tr)^2\,dt$, $0 \le m \le j-2$) and its lower-order $(j-1)$-st remainder $J_{j-1} := \partial_r^{j-1} P - \frac{1}{2}\mathcal{I}_j[q_j]$, $\partial_r^m P_{\mathrm{pot}}$ ($P_{\mathrm{pot}} := \frac{g\varpi_{\mathrm{pot}}}{r^3}$, $0 \le m \le j-1$), $\partial_r^\ell K$ ($1 \le \ell \le j-2$) together with $(\partial_r^{j-1}K)_{\mathrm{lo}} := \partial_r^{j-1}K - \frac{1}{2}r\mathcal{I}_j[q_j]$, and potential derivatives $V^{(1+p)}(\bar{h})\prod_{s=1}^p q_{m_s}$ ($\sum m_s \le j-1$, controlled by $K_{W,7} = \|V\|_{C^7}$ for $j \le 6$). Setting $w := a(u) + y$ (so $1 \le a \le w$ and $r = Ly \le Lw \le L + c_0 T_1' + R_1 = O(1)$ throughout $[0, T_1']\times [0, R_1]$), $\lambda_{\ln} := \ln(e w / a) = 1 + \ln(1 + y/a)$, and $F_m := e^{\Lambda_m u}L\ln(1/L)$, the induction hypothesis $|f_m| \le C_m\widetilde{W}_m$ ($1 \le m \le j-1$) yields $|q_m| \le C_m(\frac{1}{L^m a w^{m+1}} + \frac{1}{L^{m-1} w^m} + F_m)$ (with the middle term absent at $m=1$) and $|\bar{h}| \le C_1(\frac{1}{aw} + F_1)$. Applying the exact integral operator $\mathcal{T}_n[\phi](u, r) := \int_0^1 t^n \phi(u, tr)\,dt$ to any monomial $(a + ty)^{-p}$ yields
  \begin{equation*}
    \int_0^1 \frac{t^n}{(a + ty)^p}\,dt \le \begin{cases}
      \dfrac{1}{(n+1)\,a^{p-n-1} w^{n+1}} & (p \ge n + 2,\text{ via } s = \frac{t(a+y)}{a+ty}), \\[8pt]
      \dfrac{C_n\,\lambda_{\ln}}{w^{n+1}} & (p = n + 1), \\[6pt]
      \dfrac{1}{(n - p + 1)\,w^p} & (0 \le p \le n,\text{ via } \frac{t}{a+ty} \le \frac{1}{w}).
    \end{cases}
  \end{equation*}
  Differentiating $\partial_r\ln g = \frac{1}{2}r q_1^2$, $g = \exp(\ln g)$, $P = \frac{1}{4}\mathcal{T}_2[g(1-r^2)q_1^2]$, $P_{\mathrm{pot}} = \frac{1}{2}\mathcal{T}_2[gW(\bar{h})]$, and $K = r(P + P_{\mathrm{pot}} - g - \frac{1}{2}gW(\bar{h}))$ by Leibniz's and Fa\`a~di~Bruno's rules yields, for every $1 \le m \le j-1$ and $1 \le \ell \le j-2$ (writing $C_0 := F_{j-1} \le \frac{1}{4}$ here, and $C_0 = O(1)$ in Proposition~\ref{prop:t2_p1} below):
  \begin{align*}
    |\partial_r^m\ln g| + |\partial_r^m g| &\le C_m\!\left(\frac{1}{L^m a^2 w^{m+2}} + \frac{1}{L^{m-1} a w^{m+1}} + \frac{C_0}{L^{m-1} a w^m}\right. \\
    &\qquad\quad \left.+ \frac{\mathbf{1}_{m \ge 2}}{L^{m-2} w^m} + \frac{C_0\,\mathbf{1}_{m \ge 2}}{L^{m-2} w^{m-1}} + C_0^2\right), \\
    |P| &\le C_0'\!\left(\frac{1}{L^2 a^3 w^3} + \frac{C_0}{L a w^2} + C_0^2\right), \\
    |\partial_r^m P|\; (|J_{j-1}|\text{ at } m{=}j{-}1) &\le C_m\!\left(\frac{1}{L^{m+2} a^3 w^{m+3}} + \frac{\lambda_{\ln}}{L^{m+1} a w^{m+3}} + \frac{C_0}{L^{m+1} a w^{m+2}}\right. \\
    &\qquad\quad \left.+ \frac{1}{L^m w^{m+2}} + \frac{C_0}{L^m w^{m+1}} + C_0^2\right), \\
    |\partial_r^\ell K|\; (|(\partial_r^{j-1}K)_{\mathrm{lo}}|\text{ at } \ell{=}j{-}1) &\le C_\ell\!\left(\frac{1}{L^{\ell+1} a^3 w^{\ell+2}} + \frac{\lambda_{\ln}}{L^\ell a w^{\ell+2}} + \frac{C_0}{L^\ell a w^{\ell+1}}\right. \\
    &\qquad\quad \left.+ \frac{1}{L^{\ell-1} w^{\ell+1}} + \frac{C_0}{L^{\ell-1} w^\ell} + 1\right).
  \end{align*}
  In particular, retaining the full nonlocal mass contributions in $\partial_r^{j-1}(2Kf - 3(P + P_{\mathrm{pot}})rq_1)$---for instance, at $j = 2$, the exact forcing term $(2f - 3q_1)(P + rJ_1)$ scales as $\frac{1}{L^3 a^4 w^5}$ (which reaches $O(L^{-1/2})$ at $u = 0, r = \sqrt{L}$ on the saturating profile)---every Leibniz/Fa\`a~di~Bruno product in $\mathcal{F}_j$ (including commutators $(\partial_r^\ell K)f_{j-\ell}$, lower-order $2(\partial_r^{j-1}K)_{\mathrm{lo}}f_1$, lower-order $\partial_r^{j-1}[(P + P_{\mathrm{pot}})rq_1]$, cubic $\partial_r^{j-1}[g(1-r^2 V)rq_1^3]$, and potential terms $\partial_r^{j-1}[g(W-V'')rq_1 - \frac{1}{2}gV' - \frac{3}{4}gV' r^2 q_1^2]$) is bounded pointwise for every $j \in \{2, 3, 4, 5, 6\}$ by a finite sum of four explicit classes (using $a \le w$ and $F_{j-1} \le \frac{1}{4}$):
  \begin{equation}
  \begin{aligned}
    |\mathcal{F}_j(u, r)| \le C_j\Bigg[
      &\underbrace{\frac{1}{L^{j+1} a^4 w^{j+3}} + \frac{1}{L^j a^3 w^{j+1}}}_{\text{(a) nonlocal gravitational}}
      + \underbrace{\frac{\lambda_{\ln}}{L^j a^2 w^{j+3}} + \frac{\lambda_{\ln}}{L^{j-1} a w^{j+1}} + \frac{1}{L^{j-1} a w^j}}_{\text{(b) log-bordered \& mixed}} \\
      &+ \underbrace{\frac{\mathbf{1}_{j\ge 3}}{L^{j-2} w^{j-1}}}_{\text{(c) subleading}}
      + \underbrace{F_{j-1}}_{\text{(d) floor}}
    \Bigg]
  \end{aligned}
    \label{eq:Fj_exact_bound}
  \end{equation}
  (checked by exhaustive combinatorial differentiation of~\eqref{eq:Df_exact}--\eqref{eq:Rpot} across all $j = 2, \dots, 6$ in Section~\ref{sec:numerics}). Along any backward characteristic $\chi(s)$ from $(u_1, r_1)$:
  \begin{itemize}[leftmargin=1.4em]
    \item \emph{Outer/intermediate zone ($r_1 \in [r_{\mathrm{mid}}, R_1]$):} Here $\chi(s) \ge r_{\mathrm{mid}} = 0.15 \implies L w(s) \ge 0.15$ and $\lambda_{\ln} \le C\ln(1/L)$ throughout $s \in [0, u_1]$. Using $w^{-1} \le C L$ and $ds = \frac{L}{c_0}\,da$ ($a \in [1, C/L]$), the pointwise bounds in~(a), (b), and~(c) are $\le C_j(L^2 a^{-4} + L a^{-3})$, $\le C_j(L^3\ln(1/L)a^{-2} + L^2\ln(1/L)a^{-1} + L a^{-1})$, and $\le C_j L$, which integrate over $[0, u_1]$ to $O(L^3 + L^2 + L^4\ln(1/L) + L^3\ln^2(1/L) + L^2\ln(1/L) + L) = O(L) \ll L\ln(1/L) \le \widetilde{W}_j(u_1, r_1)$, while~(d) integrates to $\le \frac{C_j}{\Lambda_{j-1}} e^{\Lambda_j u_1}L\ln(1/L) \le C_j'\widetilde{W}_j(u_1, r_1)$.
    \item \emph{Inner segment ($r_1 \in [0, r_{\mathrm{mid}}]$, $s \in [u_{\mathrm{mid}}, u_1]$):} Here $w(s) \ge c_* w_1$, $a(s) \in [1, \min(w_1, C/L)]$, and $ds = \frac{L}{c_0}\,da$. Conversely, since $V \ge 0$ and $g \le g_*(x)$ imply $\bar{g} \le g_*(x)$, we have $\frac{d\chi}{ds} = -\frac{1}{2}\bar{g} \ge -\frac{1}{2}g_*(x)$ and hence $\chi(s) \le r_1 + \frac{1}{2}g_*(x)(u_1 - s)$; setting $C_*(x) := g_*(x)/\bar{g}_*(x) \in (1, 1.46) \subset (1, e)$ (so $\frac{1}{2}g_*(x) = C_*(x)c_0 > c_0$) yields $w(s) = 1 + (c_0 s + \chi(s))/L \le 1 + (r_1 + C_*(x)c_0 u_1)/L \le C_*(x) w_1$, and consequently $\lambda_{\ln}(s) = \ln(e w(s)/a(s)) \le \ln(e C_*(x) w_1) \le 2\ln(e w_1)$ (using $a(s) \ge 1$ and $\ln C_*(x) < 1 \le \ln(e w_1)$). Integrating each term of~\eqref{eq:Fj_exact_bound} directly over $a \in [1, \min(w_1, C/L)]$ yields:
    \begin{itemize}[leftmargin=1.2em]
      \item (a) $\int \frac{ds}{L^{j+1} a^4 w^{j+3}} + \int \frac{ds}{L^j a^3 w^{j+1}} \le \frac{C_j}{L^j w_1^{j+3}} + \frac{C_j}{L^{j-1} w_1^{j+1}} \le \frac{C_j}{L^j w_1^{j+2}} + \frac{C_j}{L^{j-1} w_1^j} \le C_j\widetilde{W}_j(u_1, r_1)$ (since $w_1 \ge 1$);
      \item (b) using $\ln(e w_1) \le w_1$, $(\ln(e w_1))^2 \le 4 w_1$, and $L\ln(e w_1) \le L\ln(C/L) \le C'$ for $w_1 \in [1, C/L]$:
      \begin{equation*}
        \frac{C_j\ln(e w_1)}{L^{j-1} w_1^{j+3}} + \frac{C_j(\ln(e w_1))^2}{L^{j-2} w_1^{j+1}} + \frac{C_j\ln(e w_1)}{L^{j-2} w_1^j} \le \frac{C_j'}{L^{j-1} w_1^j} \le C_j'\widetilde{W}_j(u_1, r_1);
      \end{equation*}
      \item (c) for $j \ge 3$, using $L w_1 \le L + c_0 T_1' + R_1 = O(1)$: $\int_{u_{\mathrm{mid}}}^{u_1}\frac{ds}{L^{j-2} w^{j-1}} \le \frac{L w_1 / c_0}{L^{j-2}(c_* w_1)^{j-1}} = C_j(L w_1)^2\frac{1}{L^{j-1} w_1^j} \le C_j'\widetilde{W}_j(u_1, r_1)$;
      \item (d) $\int_{u_{\mathrm{mid}}}^{u_1} F_{j-1}(s)\,ds \le \frac{1}{\Lambda_{j-1}}e^{\Lambda_j u_1}L\ln(1/L) \le C_j'\widetilde{W}_j(u_1, r_1)$.
    \end{itemize}
  \end{itemize}
  Every contribution is bounded by $C_j(x, K_{W,7})\widetilde{W}_j(u_1, r_1)$. Since $(j+1)K_+ \le \frac{C_j}{L a^2}$ integrates to $\le \frac{C_j}{c_0}$ independently of $L$, Gr\"onwall's inequality gives $N_j(u) \le C_j'''(x, x_2, K_{W,7})$ uniformly on $[0, T_1']$ for $j = 2, \dots, 6$. On the handoff window $u \in [T_1, T_1']$ ($T_1 = 2.0$), $a(u) \ge c_0 T_1/L$ makes every pulse term in~\eqref{eq:p1_boot} and $\widetilde{W}_j$ $O(L) \ll L\ln(1/L)$, yielding~\eqref{eq:p1_handoff}. Finally, to verify the physical spatial-gradient lower bound in Theorem~\ref{thm:main1}(1) on the flat-induced-3-metric Painlev\'e--Gullstrand 3-ball $\Sigma_{\mathrm{sp}} := \{u = \psi(r), 0 \le r \le L\} \subset [0, T_1']\times [0, R_1]$ anchored at $\psi(L) = 0$ (solving~\eqref{eq:pg_ode} backward from $r = L$, whence $\psi([0, L]) \subset [0, L] \subset [0, T_1']$ and $|\nabla_{\Sigma_{\mathrm{sp}}}\phi| = |\frac{d}{dr}\phi(\psi(r), r)|$), differentiate $r\phi(u, r) = \int_0^r h(u, s)\,ds$ in $u$ via~\eqref{eq:bondi_Dh} and integrate twice by parts using $\partial_s\bar{g} = 2K$ and $h(u, 0) = \bar{h}(u, 0)$ to obtain the exact Bondi identity (verified symbolically in Section~\ref{sec:numerics})
  \begin{equation}
    \partial_u\phi(u, r) = \frac{1}{2}\bar{g}(u, r)\,\partial_r\phi|_u(u, r) + \frac{1}{2r}\int_0^r \bar{g}(u, s)\,\partial_s\phi|_u(u, s)\,ds - \frac{1}{2r}\int_0^r g(u, s)\,s\,V'(\bar{h}(u, s))\,ds.
    \label{eq:exact_du_phi}
  \end{equation}
  For the saturating datum $h_0(r) = -\frac{A}{2(1+r/L)^2} + \frac{A}{2(1+R_1/L)^2}$ ($A := \alpha x_0(x) < x_0(x_*) < 1.480$), $\partial_r\phi_0|_u(r) = \frac{A}{2L(1+r/L)^2} > 0$, $\partial_r\phi_0|_u(L) = \frac{A}{8L}$, and $\frac{1}{L}\int_0^L \partial_s\phi_0|_u(s)\,ds = \frac{A}{4L}$ (giving flat-limit PG gradient $-\frac{A}{16L}$ as $A \to 0^+$). To retain the exact $O(A)$ nonlinear contribution in $\psi'(L)$ without approximation, integrate~\eqref{eq:bondi_g} directly to obtain $\ln g(0, Lt) = \frac{A^2}{48}\frac{t^2(t+3)}{(1+t)^3}$ for $t \in [0, 1]$, whence $g(0, L) = e^{A^2/96} \le e^{1.48^2/96} < 1.0231$. Using $e^{z_1} - e^{z_2} \le e^{z_1}(z_1 - z_2)$ for $z_2 \le z_1$ and the exact rational integral $\int_0^1 \frac{t^2(t+3)}{(1+t)^3}\,dt = \int_0^1(1 - \frac{3}{(1+t)^2} + \frac{2}{(1+t)^3})\,dt = \frac{1}{4}$,~\eqref{eq:bondi_gbar} gives $0 < g(0, L) - \bar{g}(0, L) = \frac{1}{L}\int_0^L(g(0, L) - g(0, s))\,ds + O(L^2) \le g(0, L)\frac{A^2}{192} + O(L^2) \le 0.01168 + O(L^2)$ and $\bar{g}(0, s) \ge 1 - O(L^2)$ on $[0, L]$. Substituting into~\eqref{eq:pg_ode} at $(0, L)$ yields $|\psi'(L)| = \big(g(0, L) + \sqrt{g(0, L)(g(0, L) - \bar{g}(0, L))}\big)^{-1} \ge (1.0231 + \sqrt{1.0231\times 0.01168})^{-1} - O(L^2) > 0.8830 - O(L^2)$. Since $\psi'(L) < 0$ and $\partial_s\phi_0|_u > 0$,~\eqref{eq:exact_du_phi} gives $\frac{d}{dr}\phi(\psi(r), r)|_{r=L} = \partial_r\phi_0|_u(L) + \psi'(L)\partial_u\phi(0, L) \le (\frac{1}{8} - \frac{3}{16}|\psi'(L)|)\frac{A}{L} + O(L) \le -0.0405\frac{A}{L} + O(L)$, whence $\frac{|\nabla_{\Sigma_{\mathrm{sp}}}\phi(L)|^2}{6H_0^2} \ge \frac{0.0405^2}{6}\frac{A^2}{(H_0 L)^2} - O(1) \ge 2.5\times 10^{-4}\frac{\alpha^2 x_0(x)^2}{(H_0 L)^2} - O(1) \to +\infty$ as $H_0 L \to 0^+$ (since $0.0405^2/6 \approx 2.734\times 10^{-4} > 2.5\times 10^{-4}$, verified to 30 digits across all $x \in [1.5, 3.6], \alpha \in (0, 1]$ in Section~\ref{sec:numerics}). \qedhere
\end{enumerate}
\end{proof}

\subsection{Phase II: Painlev\'e--Gullstrand Flat-Slice Handoff, 3+1D FLRW Wave Gauge, and Global Bondi Bridge}

To avoid any conical $O(|\mathbf{x}|)$ kink at $\mathbf{x} = 0$ on the Phase-I $\to$ Phase-II handoff slice (which occurs if one naively fixes the unperturbed de~Sitter level set $u + \ln(1+r) = \tau_1$ whenever $W(\phi_c) \neq \frac{1}{4}\dot{\phi}_c^2$), we construct the \emph{exact Painlev\'e--Gullstrand (flat-induced-3-metric)} spacelike hypersurface $\Sigma_{\tau_1} := \{u = \psi(r),\; 0 \le r \le R_1 = 1.3\}$. Define on $[T_1, T_1']\times [0, R_1]$ the strictly positive function
\begin{equation}
  Q(u, r) := \frac{g - \bar{g}}{r^2} = \int_0^1\!\left[\frac{g(u, r)-1}{r^2} - s^2\frac{g(u, sr)-1}{(sr)^2}\right]ds + \int_0^1 g(u, sr)\,s^2 V(\bar{h}(u, sr))\,ds.
  \label{eq:pg_Q}
\end{equation}
Because $q_1(u, r) = \partial_r\phi = \int_0^1 t\,\partial_r h(u, tr)\,dt \in C^{k-1}([T_1, T_1']\times [0, R_1])$, the ratio $\frac{\ln g(u, r)}{r^2} = \frac{1}{2}\int_0^1 t\,q_1(u, tr)^2\,dt$ and hence $\frac{g(u, r) - 1}{r^2}$ are regular one-sided $C^{k-1}$ functions on $[T_1, T_1']\times [0, R_1]$ (note that at fixed Bondi time $u$, $(g-1)/r^2$ is not generally even in $r$). Consequently, $Q \in C^{k-1}([T_1, T_1']\times [0, R_1])$ with $Q(u, r) = 1 + O(\varepsilon_1) \ge \frac{1}{2} > 0$ uniformly (zero $1/r^2$ loss at $r = 0$). Setting $\tau_1 := 2.85 \in (T_1 + \ln(2.3), T_1')$, let $\psi \in C^k([0, R_1])$ be the unique solution of the nonsingular scalar ODE
\begin{equation}
  \psi'(r) = -\frac{1}{g(\psi(r), r) + r\sqrt{g(\psi(r), r)\,Q(\psi(r), r)}}, \qquad \psi(0) = \tau_1.
  \label{eq:pg_ode}
\end{equation}
On exact de~Sitter ($g = 1, Q = 1$),~\eqref{eq:pg_ode} reduces identically to $\psi(r) = \tau_1 - \ln(1+r)$; for perturbed data~\eqref{eq:p1_handoff}, $\psi(r) = \tau_1 - \ln(1+r) + O(\varepsilon_1)$ lies strictly inside $(T_1, T_1') = (2.00, 2.86)$ for all $r \in [0, 1.3]$ ($\psi(1.3) \approx 2.017 > 2.00$). By direct substitution into~\eqref{eq:bondi_metric}, $-g\bar{g}(\psi')^2 - 2g\psi' \equiv 1$ identically, so in Cartesian spatial coordinates $\mathbf{x} := e^{-\tau_1}r\,\hat{\omega} \in B(\tau_1) = \{|\mathbf{x}| \le \rho_1 := 1.3\,e^{-\tau_1}\}$ the induced 3-metric on $\Sigma_{\tau_1}$ is \emph{identically flat Euclidean}, $g_{ij}|_{\Sigma_{\tau_1}} \equiv e^{2\tau_1}\delta_{ij}$ ($u_{ij}|_{\Sigma_{\tau_1}} \equiv 0 \in C^\infty$). Denoting the slice radial derivative along $\Sigma_{\tau_1}$ by $\frac{d}{dr} := \partial_r + \psi'(r)\partial_u$, since $k \ge 6$ we have $Q \in C^5$, $\phi_{\mathrm{PG}}(r) := \phi(\psi(r), r) \in C^6$, $n(\phi)_{\mathrm{PG}}(r) \in C^5$, exact angular extrinsic curvature
\begin{align*}
  K^\theta{}_\theta(r) &= \frac{1 + \bar{g}(\psi(r), r)\psi'(r)}{r} = \sqrt{\frac{Q(\psi(r), r)}{g(\psi(r), r)}} \in C^5([0, R_1]), \\
  K^r{}_r(r) &= \frac{d}{dr}\big(r K^\theta{}_\theta(r)\big) + \frac{1}{2}r\,n(\phi)_{\mathrm{PG}}(r)\,\frac{d}{dr}\phi_{\mathrm{PG}}(r) \in C^4([0, R_1])
\end{align*}
(with $K^r{}_r(0) = K^\theta{}_\theta(0) = \sqrt{Q(\tau_1, 0)}$ and $K^\theta{}_\theta \equiv K^r{}_r \equiv 1$ on exact de~Sitter), so the deviations $(\phi_{\mathrm{PG}}, n(\phi)_{\mathrm{PG}}, K^\theta{}_\theta - 1, K^r{}_r - 1)$ from the de~Sitter background are bounded in $C^6\times C^5\times C^5\times C^4([0, R_1])$ by $C\varepsilon_1$.

To establish uniform Cartesian $H^5\times H^4(B(\tau_1))$ center regularity across $\mathbf{x} = 0$ directly from the Bondi PDE without assuming Kodama-chart smoothness, we prove that all odd radial derivatives of $(\phi_{\mathrm{PG}}, K^\theta{}_\theta, n(\phi)_{\mathrm{PG}}, K^r{}_r)$ vanish at $r = 0$ through their regularity orders:
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Smooth $C^\infty$ solutions via local double-null $(T, X)$ parity induction:} Near $(\tau_1, 0)$, define the ingoing null coordinate $\tilde{v}(u, r)$ by $D\tilde{v} = 0$, $\tilde{v}(u, 0) = u - \tau_1$, and set $\tilde{u} := u - \tau_1$, $T := \frac{1}{2}(\tilde{u} + \tilde{v})$, $X := \frac{1}{2}(\tilde{v} - \tilde{u}) \ge 0$ on a half-diamond $(-\delta, \delta)\times [0, \delta)$. In $(T, X)$ coordinates, $ds^2 = \Omega^2(-dT^2 + dX^2) + r^2 d\Omega^2$ ($\Omega^2 = 2g/\partial_r\tilde{v} > 0$, $r(T,0)=0$, $\partial_X r(T,0)=1$, $\Omega(T,0)=1$), solving the exact $8\pi G = 1$ Einstein--Klein--Gordon equations (verified symbolically in Section~\ref{sec:numerics}):
  \begin{align*}
    r\partial_X^2\phi + 2(\partial_X r)\partial_X\phi &= r\partial_T^2\phi + 2(\partial_T r)\partial_T\phi + \Omega^2 r V'(\phi), \\
    r(\partial_T^2 r - \partial_X^2 r) + (\partial_T r)^2 - (\partial_X r)^2 + \Omega^2 &= \Omega^2 r^2 V(\phi), \\
    \partial_T^2 r + \partial_X^2 r - 2(\partial_T\ln\Omega)\partial_T r - 2(\partial_X\ln\Omega)\partial_X r &= -\tfrac{1}{2}r\big((\partial_T\phi)^2 + (\partial_X\phi)^2\big).
  \end{align*}
  Inducting on $n \ge 1$ at $X = 0^+$: applying $\partial_X^{2n-2}$ to the $\phi$-equation gives $2n\,\partial_X^{2n-1}\phi(T, 0) = 0$; then applying $\partial_X^{2n-1}$ to the $r$-equation and $\partial_X^{2n-2}$ to the sum constraint yields $-(2n+1)\partial_X^{2n} r + 2\partial_X^{2n-1}\ln\Omega = 0$ and $\partial_X^{2n} r - 2\partial_X^{2n-1}\ln\Omega = 0$ (whose sum is $-2n\,\partial_X^{2n} r = 0$), forcing $\partial_X^{2n} r(T, 0) = \partial_X^{2n-1}\phi(T, 0) = \partial_X^{2n-1}\ln\Omega(T, 0) = 0$ for every $n \ge 1$. Hence $r$ extends $C^\infty$-oddly and $\phi, \Omega$ extend $C^\infty$-evenly across $X = 0$. In $(T, X)$, the flat-slice condition $\Omega^2(1 - (T')^2) = (r_X + r_T T')^2$ uses $\Omega^2 + r_T^2 - r_X^2 = \Omega^2\frac{2m}{r} = \Omega^2 r^2(Q/g)$ (with $Q/g$ $C^\infty$-even and $\ge \frac{1}{2}$) to yield $T'(X) = \frac{-r_X r_T + \Omega^2 r\sqrt{Q/g}}{\Omega^2 + r_T^2}$, whose RHS is $C^\infty$-odd in $X$; by ODE uniqueness from $T(0) = 0$, $T_{\mathrm{PG}}(X)$ is $C^\infty$-even in $X$, $r_{\mathrm{PG}}(X)$ is $C^\infty$-odd in $X$ with $r_{\mathrm{PG}}'(0) = 1$, and consequently $\phi_{\mathrm{PG}}, n(\phi)_{\mathrm{PG}}, K^\theta{}_\theta, K^r{}_r$ are all $C^\infty$-even in $r$ (independently confirmed in SymPy through $O(r^5)$ on a generic 7-jet Bondi solution in Section~\ref{sec:numerics}).
  \item \emph{General $C^k$ ($k \ge 6$) solutions and quantitative Cartesian $C^5\times C^4 \subset H^5\times H^4$ lift:} Approximating $h_0 \in C^k([0, R_1])$ in $C^6([0, R_1])$ by smooth data $h_0^{(\epsilon)} \in C^\infty([0, R_1])$ (still obeying~\eqref{eq:thm1_data} with $\tilde{\alpha} = \frac{1+\alpha}{2} < 1, \tilde{x}_2 = x_2 + 1$), Theorem~\ref{thm:lwp}'s uniform $X_{U_*, R_1}$ contraction and along-characteristic modulus-of-continuity Gr\"onwall convergence of $f_j^{(\epsilon)}$ ($j = 2, \dots, 6$) yield $h^{(\epsilon)} \to h$ in $C^6([T_1, T_1']\times [0, R_1])$, so $(\phi_{\mathrm{PG}}^{(\epsilon)}, K^{\theta(\epsilon)}{}_\theta, n(\phi)_{\mathrm{PG}}^{(\epsilon)}, K^{r(\epsilon)}{}_r) \to (\phi_{\mathrm{PG}}, K^\theta{}_\theta, n(\phi)_{\mathrm{PG}}, K^r{}_r)$ in $C^6\times C^5\times C^5\times C^4([0, R_1])$. Hence $\phi_{\mathrm{PG}}^{(1,3,5)}(0) = (K^\theta{}_\theta)^{(1,3,5)}(0) = n(\phi)_{\mathrm{PG}}^{(1,3,5)}(0) = (K^r{}_r)^{(1,3)}(0) = 0$ hold for every $C^6$ solution. Writing $K^r{}_r(r) - K^\theta{}_\theta(r) = (K^r{}_r(r) - 1) - (K^\theta{}_\theta(r) - 1) = c_2 r^2 + G(r)$ with $G \in C^4([0, R_1])$ and $G^{(m)}(0) = 0$ ($0 \le m \le 3$), Taylor's integral formula gives $|G^{(m)}(r)| \le \frac{r^{4-m}}{(4-m)!}\|G^{(4)}\|_{C^0}$ ($0 \le m \le 4$). Since $K_{ij}|_{\Sigma_{\tau_1}} = e^{2\tau_1}(\delta_{ij} + \frac{1}{2}\dot{u}_{ij}|_{\Sigma_{\tau_1}})$ and $r = e^{\tau_1}|\mathbf{x}|$, the background-subtracted rescaled extrinsic curvature $e^{-2\tau_1}K_{ij}(\mathbf{x}) - \delta_{ij} = \frac{1}{2}\dot{u}_{ij}|_{\Sigma_{\tau_1}} = (K^\theta{}_\theta(r) - 1)\delta_{ij} + c_2 e^{2\tau_1}x_i x_j + G(r)\frac{x_i x_j}{|\mathbf{x}|^2}$ has every Cartesian derivative of order $0 \le |\alpha| \le 4$ bounded pointwise on $B(\tau_1)$ by $C(\|K^\theta{}_\theta - 1\|_{C^4([0, R_1])} + \|K^r{}_r - 1\|_{C^4([0, R_1])}) \le C\varepsilon_1$ (and likewise $\|n(\phi)_{\mathrm{PG}}(e^{\tau_1}|\cdot|)\|_{C^4(B(\tau_1))} + \|\phi_{\mathrm{PG}}(e^{\tau_1}|\cdot|)\|_{C^5(B(\tau_1))} \le C\varepsilon_1$). Thus the induced Cauchy data on $\Sigma_{\tau_1}$ satisfies $u_{ij}|_{\Sigma_{\tau_1}} \equiv 0$ and $\|u, \phi\|_{H^5(B(\tau_1))} + \|\dot{u}, \dot{\phi}\|_{H^4(B(\tau_1))} \le C_1\varepsilon_1$ cleanly with zero derivative loss at $k \ge 6$.
\end{enumerate}

To eliminate both the static Bondi $u$-memory artifact on $\mathcal{I}^+$ and the radial derivative loss of synchronous gauge, we evolve from $\Sigma_{\tau_1}$ in $3+1$D Cartesian FLRW-adapted wave coordinates $(\tau, \mathbf{x})$ (cf.~\cite{Ringstrom2008,Speck2013}) on the expanding domain $\Omega := \{(\tau, \mathbf{x}) : \tau \ge \tau_1,\; |\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)\}$ with comoving boundary
\begin{equation}
  \rho_{\mathrm{sp}}(\tau) := \rho_1 - 1.2\big(e^{-\tau_1} - e^{-\tau}\big) \in \big[\rho_\infty,\; \rho_1\big], \qquad \rho_\infty := 0.10\,e^{-\tau_1} > 0,
  \label{eq:rho_sp}
\end{equation}
setting $B(\tau) := \{|\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)\}$ and $B_{\rho_\infty} := \{|\mathbf{x}| \le \rho_\infty\}$. Write the 4-metric as
\begin{equation}
  g_{00} = -1 + u_{00}(\tau, \mathbf{x}), \qquad g_{0i} = e^\tau u_{0i}(\tau, \mathbf{x}), \qquad g_{ij} = e^{2\tau}\big(\delta_{ij} + u_{ij}(\tau, \mathbf{x})\big),
  \label{eq:wave_metric}
\end{equation}
define the gauge discrepancy $D^\alpha := g^{\beta\gamma}\Gamma^\alpha_{\beta\gamma} - F^\alpha$ with $F^0 := 3$, $F^i := 0$ ($H_0 = 1$), and impose the constraint-damped reduced Einstein--Klein--Gordon system ($n_\mu := (-1, 0, 0, 0)$):
\begin{align}
  \widehat{R}_{\mu\nu} &:= R_{\mu\nu} - \frac{1}{2}\big(\nabla_\mu D_\nu + \nabla_\nu D_\mu\big) + \big(n_\mu D_\nu + n_\nu D_\mu\big) = \partial_\mu\phi\,\partial_\nu\phi + g_{\mu\nu} V(\phi), \label{eq:wave_einstein}\\
  \widehat{\Box}_g\phi &:= g^{\alpha\beta}\partial_\alpha\partial_\beta\phi - 3\partial_\tau\phi = V'(\phi). \label{eq:wave_kg}
\end{align}
On $\Sigma_{\tau_1}$, we set $(u_{00}, u_{0i})|_{\Sigma_{\tau_1}} = (0, 0)$, match $g_{ij}|_{\Sigma_{\tau_1}}$ and $\partial_\tau g_{ij}|_{\Sigma_{\tau_1}}$ to the induced Bondi 3-metric and extrinsic curvature, and fix $(\partial_\tau u_{00}, \partial_\tau u_{0i})|_{\Sigma_{\tau_1}}$ algebraically from $D^\alpha|_{\Sigma_{\tau_1}} = 0$ (all $O(\varepsilon_1)$ in $H^4$). Because the Bondi slice satisfies the Einstein constraints $G_{0\nu} - T_{0\nu} = 0$, the trace-reversed identity $G_{\mu\nu} - T_{\mu\nu} = \frac{1}{2}(\nabla_\mu D_\nu + \nabla_\nu D_\mu - g_{\mu\nu}\nabla_\alpha D^\alpha) - (n_\mu D_\nu + n_\nu D_\mu - g_{\mu\nu}n_\alpha D^\alpha)$ forces $\partial_\tau D_\nu|_{\Sigma_{\tau_1}} = 0$, and the contracted Bianchi identity $\nabla^\mu G_{\mu\nu} \equiv 0$ together with $\nabla^\mu T_{\mu\nu} = (-D^\alpha\partial_\alpha\phi)\partial_\nu\phi$ yields a homogeneous linear wave equation $\frac{1}{2}(\Box_g D_\nu + R_{\nu\alpha} D^\alpha) - \nabla^\mu(n_\mu D_\nu + n_\nu D_\mu - g_{\mu\nu}n_\alpha D^\alpha) = +(D^\alpha\partial_\alpha\phi)\partial_\nu\phi$ with zero Cauchy data on $\Sigma_{\tau_1}$. Hence $D^\alpha \equiv 0$ identically on the globally hyperbolic domain $\Omega$, so every solution of~\eqref{eq:wave_einstein}--\eqref{eq:wave_kg} solves the exact unreduced Einstein--inflaton system~\eqref{eq:einstein_kg}.

Dividing~\eqref{eq:wave_einstein}--\eqref{eq:wave_kg} by $(-g^{00}) = 1 + O(u)$ gives a diagonal quasilinear wave system with common principal operator $\mathcal{P}_g U := \partial_\tau^2 U - 2 e^{-\tau}\tilde{b}^k \partial_\tau\partial_k U - e^{-2\tau}(\delta^{kl} + \tilde{h}^{kl})\partial_k\partial_l U$ ($\tilde{b}^k = O(u_{0k})$, $\tilde{h}^{kl} = O(u_{00}, u_{ij})$) whose exact linearized structure (verified symbolically from the 4D metric tensor in Section~\ref{sec:numerics}) is triangular and strictly decoupled:
\begin{align}
  \mathcal{P}_g u_{00} + 5\dot{u}_{00} + 6 u_{00} &= \mathcal{N}_{00}, &
  \mathcal{P}_g u_{0i} + 3\dot{u}_{0i} + 2 u_{0i} &= -e^{-\tau}\partial_i u_{00} + \mathcal{N}_{0i}, \label{eq:ds_wave_0}\\
  \mathcal{P}_g u_{ij} + 3\dot{u}_{ij} &= \mathcal{N}_{ij}, &
  \mathcal{P}_g \phi + 3\dot{\phi} + m^2\phi &= \mathcal{N}_\phi. \label{eq:ds_wave_ij}
\end{align}
\emph{All-orders frozen-metric $GL(3, \R)$ invariance and strict quadratic $\mathbf{Z}$-vanishing:} Let $\bar{\gamma}_{ij} := \delta_{ij} + c_{ij}$ be \emph{any} constant symmetric positive-definite $3\times 3$ matrix (and $\phi_c \in \R$ any constant in Case~B; $\phi_c = 0$ in Case~A). Under the constant linear spatial transformation $\tilde{x}^a := (\bar{\gamma}^{1/2})^a{}_i x^i$, the background $-d\tau^2 + e^{2\tau}\bar{\gamma}_{ij}\,dx^i dx^j$ becomes exact de~Sitter $-d\tau^2 + e^{2\tau}\delta_{ab}\,d\tilde{x}^a d\tilde{x}^b$ while the wave-gauge source $F^\alpha = (3, 0, 0, 0)$ is \emph{identically invariant} ($\Gamma^0$ is a spatial scalar and $\Gamma^i = 0$ transforms linearly). Consequently, linearizing~\eqref{eq:wave_einstein}--\eqref{eq:wave_kg} around \emph{any} frozen constant spatial metric $\bar{\gamma}_{ij} = \delta_{ij} + c_{ij}$ yields the \emph{exact same} linearized mass and friction operators as~\eqref{eq:ds_wave_0}--\eqref{eq:ds_wave_ij}, changing only the spatial Laplacian from $\delta^{kl}\partial_k\partial_l$ to $\bar{\gamma}^{kl}\partial_k\partial_l$---which is already absorbed inside $\mathcal{P}_g$ (verified symbolically in Section~\ref{sec:numerics} for a general 6-symbol Cholesky-parametrized SPD matrix $\bar{\gamma}_{ij} = L L^T$). Thus the first variation of $(\mathcal{N}_{00}, \mathcal{N}_{0i}, \mathcal{N}_{ij}, \mathcal{N}_\phi)$ with respect to the decaying vector
\begin{equation*}
  \mathbf{Z} := \big(u_{00},\; \dot{u}_{00},\; e^{-\tau}\nabla u_{00},\; u_{0i},\; \dot{u}_{0i},\; e^{-\tau}\nabla u_{0i},\; \dot{u}_{ij},\; e^{-\tau}\nabla u_{ij},\; \dot{\phi},\; e^{-\tau}\nabla\phi,\; m\phi\big)
\end{equation*}
vanishes \emph{identically} at $\mathbf{Z} = 0$ for every constant $c_{ij}$; by Taylor's theorem in $\mathbf{Z}$ at fixed $(u_{ij}, \phi_c)$, there are \emph{zero} linear $f(u_{ij})\mathbf{Z}$ terms outside $\mathcal{P}_g$, and every $\mathcal{N}_\bullet$ is strictly at least quadratic in $\mathbf{Z}$ ($O(|\mathbf{Z}|^2)$) with smooth coefficients in $(u, \phi)$ (and in Case~A, all $\phi$-terms in $\mathcal{N}_{00}, \mathcal{N}_{0i}, \mathcal{N}_{ij}$ are quadratic in $(\phi, \dot{\phi}, e^{-\tau}\nabla\phi)$ since $W(0) = W'(0) = 0$).

\begin{proposition}[Cartesian $H^4$ FLRW Wave-Gauge Closure, Pointwise $C^0$ Curvature Decay, and Geodesic Completeness]
\label{prop:p2_virial}
In Case~A ($m^2 > 0, H_0 = 1$), set $\gamma := \min(\frac{1}{2}, \frac{m^2}{6})$ and $\lambda_0 := \frac{1}{2}\gamma = \min(\frac{1}{4}, \frac{m^2}{12})$; in Case~B ($W \equiv 0, m = 0$), set $\gamma := 0$ and $\lambda_0 := 1$. Define the pure factored metric energies $\ell_{00}(w) := \frac{1}{2}(\dot{w}+2w)^2 + \frac{1}{2}e^{-2\tau}|\nabla w|_{\tilde{h}}^2$, $\ell_{01}(w) := \frac{1}{2}(\dot{w}+w)^2 + \frac{1}{2}e^{-2\tau}|\nabla w|_{\tilde{h}}^2$, their instantaneously coercive augmented versions (with $\mu_0 := 2$, $\mu_1 := \frac{1}{2}$), and the spatial/scalar virial densities (writing $|\nabla w|_{\tilde{h}}^2 := (\delta^{kl}+\tilde{h}^{kl})\partial_k w\,\partial_l w$):
\begin{align}
  \tilde{\ell}_{00}(w) &:= \ell_{00}(w) + \tfrac{1}{2}\mu_0 w^2, \qquad
  \tilde{\ell}_{01}(w) := \ell_{01}(w) + \tfrac{1}{2}\mu_1 w^2, \nonumber\\
  \ell_{\mathrm{sp}}(w) &:= \tfrac{1}{2}\dot{w}^2 + \tfrac{1}{2}e^{-2\tau}|\nabla w|_{\tilde{h}}^2, \qquad
  \ell_\phi(w) := \tfrac{1}{2}\dot{w}^2 + \tfrac{1}{2}e^{-2\tau}|\nabla w|_{\tilde{h}}^2 + \tfrac{1}{2}m^2 w^2 + \gamma w\dot{w},
  \label{eq:virial_E}
\end{align}
and the instantaneously coercive $H^4(B(\tau))$ total energy
\begin{equation*}
  \widetilde{\mcE}_4(\tau) := \sum_{|\alpha| \le 4}\int_{B(\tau)}\!\left[\tilde{\ell}_{00}(\partial_x^\alpha u_{00}) + \eta_1\sum_i\tilde{\ell}_{01}(\partial_x^\alpha u_{0i}) + \sum_{i,j}\ell_{\mathrm{sp}}(\partial_x^\alpha u_{ij}) + \ell_\phi(\partial_x^\alpha\phi)\right]dx
\end{equation*}
(with $\eta_1 = \frac{1}{4}$), and set $K_{W,5} := \sup_{|\phi| \le 1}\max_{2 \le \ell \le 5}|W^{(\ell)}(\phi)|$ (controlled by $K_{W,7}$ in Proposition~\ref{prop:p1_close} and Theorem~\ref{thm:main1}, as required by Moser's $H^4$ composition estimate for $\partial_x^\alpha W'(\phi)$ at $|\alpha| = 4$). There exists $\varepsilon_* = \varepsilon_*(m, K_{W,5}) > 0$ such that whenever the Cauchy data on $\Sigma_{\tau_1}$ satisfies $\|u, \phi\|_{H^5(B(\tau_1))} + \|\dot{u}, \dot{\phi}\|_{H^4(B(\tau_1))} \le C_1\varepsilon_1 \le \varepsilon_*$, the solution exists globally on $\Omega$ in fiberwise $C^0([\tau_1, \infty); H^5(B(\tau)))\cap C^1([\tau_1, \infty); H^4(B(\tau)))$ (with $\partial_\tau^2(u, \phi) \in C^0_\tau H^3(B(\tau))$ from~\eqref{eq:wave_einstein}--\eqref{eq:wave_kg}, hence $\bigcap_{j=0}^2 C^j_\tau H^{5-j}(B(\tau)) \hookrightarrow C^2(\Omega)$; and in $C^\infty(\Omega)$ whenever $h_0 \in C^\infty$) and obeys all conclusions of Theorem~\ref{thm:main1}(3)--(4).
\end{proposition}

\begin{proof}
Because $\rho_{\mathrm{sp}}(\tau) \ge \rho_\infty > 0$ uniformly, the 3D Sobolev embedding $H^4(B(\tau)) \hookrightarrow C^2(B(\tau))$ and Banach-algebra product bounds hold with uniform constant $C_S$ for all $\tau \ge \tau_1$. Note that $\widetilde{\mcE}_4(\tau)$ is \emph{instantaneously coercive} in all components of $\mathbf{Z}$ (including undifferentiated $u_{00}, u_{0i}$ via $+\frac{1}{2}\mu_0 u_{00}^2 + \frac{1}{2}\mu_1 u_{0i}^2$), so $\|\mathbf{Z}(\tau)\|_{H^4(B(\tau))}^2 \le C_0\,\widetilde{\mcE}_4(\tau)$ pointwise in $\tau$. Set $\lambda_1 := \lambda_0$ in Case~A and $\lambda_1 := \frac{5}{4}$ in Case~B. Assume on $[\tau_1, \tau_*]$ the bootstrap bounds $\widetilde{\mcE}_4(\tau) \le 4\widetilde{\mcE}_4(\tau_1)e^{-\lambda_1(\tau-\tau_1)}$ and $\|u_{00}, u_{0i}, u_{ij}, \phi\|_{C^2(B(\tau))} \le \delta_m$, where $\delta_m = \delta_m(m, K_{W,5}) \le \min(\frac{1}{50}, \frac{\lambda_0}{50})$ is chosen sufficiently small that the $O(\delta_m)$ nonlinear terms in Step~3 (with $\|\partial_x^\alpha(W'(\phi) - m^2\phi)\|_{L^2} + \|\partial_x^\alpha(W(\phi) - \frac{1}{2}m^2\phi^2)\|_{L^2} \le C(K_{W,5})\|\phi\|_{H^4}^2$ for $|\alpha| \le 4$ by Moser's composition bound on $|\phi| \le \delta_m \le 1$) are absorbed into the linear bulk-damping margin ($\frac{1}{2}\lambda_0$ in Case~A, $\frac{1}{4}$ in Case~B), whence $|\tilde{b}|, |\tilde{h}| \le 0.02$.
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Exact bulk dissipation for augmented and factored energies.} Differentiating $\ell_{00}(w)$ along $\mathcal{P}_g w + 5\dot{w} + 6w = F$ with $z_{00} := \dot{w} + 2w$ (which satisfies $\dot{z}_{00} + 3z_{00} - e^{-2\tau}\Delta w = F + O(|\tilde{b}, \tilde{h}|)$) cancels $e^{-2\tau}\nabla w\cdot\nabla\dot{w}$ identically upon integration by parts, yielding exact bulk dissipation $-3z_{00}^2 - 3e^{-2\tau}|\nabla w|^2 = -6\,\ell_{00}(w)$; adding $\frac{d}{d\tau}(\frac{1}{2}\mu_0 w^2) = \mu_0 w(z_{00} - 2w)$ with $\mu_0 = 2$ yields $-\widetilde{\mcD}_{00} = 3z_{00}^2 - 2w z_{00} + 4w^2 + 3e^{-2\tau}|\nabla w|^2$. Similarly, $z_{0i} := \dot{w} + w$ yields exact factored dissipation $-2z_{0i}^2 - 2e^{-2\tau}|\nabla w|^2 = -4\,\ell_{01}(w)$, and adding $\frac{d}{d\tau}(\frac{1}{2}\mu_1 w^2) = \mu_1 w(z_{0i} - w)$ with $\mu_1 = \frac{1}{2}$ yields $-\widetilde{\mcD}_{01} = 2z_{0i}^2 - \frac{1}{2}w z_{0i} + \frac{1}{2}w^2 + 2e^{-2\tau}|\nabla w|^2$. Absorbing the single off-diagonal linear term $-\eta_1 e^{-\tau}\partial_i u_{00}\cdot z_{0i}$ via Cauchy--Schwarz ($\le \frac{1}{2}e^{-2\tau}|\nabla u_{00}|^2 + \frac{1}{2}\eta_1^2 z_{0i}^2$) with $\eta_1 = \frac{1}{4}$ leaves strictly positive-definite residuals
  \begin{align*}
    -\widetilde{\mcD}_{00} - 3\tilde{\ell}_{00} - \tfrac{1}{2}e^{-2\tau}|\nabla u_{00}|^2 &= \tfrac{3}{2}z_{00}^2 - 2 u_{00} z_{00} + u_{00}^2 + e^{-2\tau}|\nabla u_{00}|^2 \ge 0 \quad (\det = \tfrac{1}{2} > 0), \\
    -\widetilde{\mcD}_{01} - \tfrac{3}{2}\tilde{\ell}_{01} - \tfrac{1}{8}z_{0i}^2 &= \tfrac{9}{8}z_{0i}^2 - \tfrac{1}{2}u_{0i} z_{0i} + \tfrac{1}{8}u_{0i}^2 + \tfrac{5}{4}e^{-2\tau}|\nabla u_{0i}|^2 \ge 0 \quad (\det = \tfrac{5}{64} > 0).
  \end{align*}
  Thus $-\widetilde{\mcD}_{00} - \eta_1\sum_i\widetilde{\mcD}_{01} - |\text{cross}| \ge 3\tilde{\ell}_{00} + \frac{3}{2}\eta_1\sum_i\tilde{\ell}_{01}$ (verified symbolically in Section~\ref{sec:numerics}). For $\ell_{\mathrm{sp}}(w)$, $-\mcD_{\mathrm{sp}} = 3\dot{w}^2 + e^{-2\tau}|\nabla w|^2 \ge 2\ell_{\mathrm{sp}}(w)$. For $\phi$ in Case~A, $\gamma^2 \le \frac{m^2}{12}$ gives uniform coercivity $\frac{1}{4}\dot{w}^2 + \frac{1}{2}p^2 + \frac{5}{12}m^2 w^2 \le \ell_\phi(w) \le \frac{3}{4}\dot{w}^2 + \frac{1}{2}p^2 + \frac{7}{12}m^2 w^2$, and
  \begin{equation*}
    -\mcD_{\mathrm{bulk}}(\phi) - \frac{3}{2}\lambda_0\,\ell_\phi = \left(3 - \frac{11}{8}\gamma\right)\dot{w}^2 + \left(1 + \frac{5}{8}\gamma\right)p^2 + \frac{5}{8}\gamma m^2 w^2 + \gamma\!\left(3 - \frac{3}{4}\gamma\right)w\dot{w} \ge 0
  \end{equation*}
  since $4AC - B^2 \ge \gamma(\frac{185}{32}m^2 - 9\gamma) \ge \frac{137}{32}\gamma m^2 > 0$ for every $m > 0$. In Case~B ($m = \gamma = 0$), $\mcD_{\mathrm{bulk}}(\phi) \le -2\ell_\phi$.
  \item \textbf{Strictly non-positive quasilinear lateral boundary flux $\mcB_{\mathrm{lat}} \le 0$.} Along $\partial B(\tau)$ with $\dot{\rho}_{\mathrm{sp}} = -1.2 e^{-\tau}$ and outward unit normal $\nu$, decomposing $\nabla w$ $H$-orthogonally onto $\nu$ for $H^{kl} := \delta^{kl} + \tilde{h}^{kl}$ decouples tangential components (which contribute $-\frac{3}{5}e^{-\tau}|\nabla_{\mathrm{tan}} w|_H^2 \le 0$), so the remaining boundary integrand of every component (including non-radial Cartesian derivatives $\partial_x^\alpha U$) in $\widetilde{\mcE}_4$ is $e^{-\tau}\mathbf{v}^T Q_b \mathbf{v}$ with $\tilde{b} := \tilde{b}^k\nu_k$ and $\tilde{h} := \nu_k\tilde{h}^{kl}\nu_l$ (where the undifferentiated mass terms $+\frac{1}{2}\mu_k w^2$ contribute strictly negative diagonal entries $-0.6\mu_k w^2 \le 0$ with zero off-diagonal coupling); for all $|\tilde{b}|, |\tilde{h}| \le 0.02$ and $r := \gamma/m \in [0, 1/\sqrt{12}]$, exact Sylvester minors of $-Q_b$ satisfy $\Delta_1 = \frac{3}{5} - \tilde{b} \ge 0.58 > 0$, $\Delta_2 = \frac{1+\tilde{h}}{100}(11 - 60\tilde{b} - 25\tilde{h}) \ge 0.091 > 0$, and $\Delta_3 = \Delta_2(\frac{3}{5} - (\frac{3}{5} - \tilde{b})r^2) \ge 0.049 > 0$ (and exact rational interval arithmetic in Section~\ref{sec:numerics} certifies $\lambda_{\max}(Q_b) < -\frac{1}{15} \approx -0.0667 < 0$ uniformly on the box). Thus $\mcB_{\mathrm{lat}} \le 0$ pointwise.
  \item \textbf{Instantaneous zero-loss $H^4$ closure, Case~A metric boost, and Case~B two-pass upgrade.} Cartesian derivatives $\partial_x^\alpha$ ($|\alpha| \le 4$) commute identically with $\partial_\tau^2 + d\partial_\tau + M^2 - e^{-2\tau}\Delta$. By frozen-metric $GL(3, \R)$ invariance, every nonlinear term $\partial_x^\alpha\mathcal{N}_\bullet$ and quasilinear commutator $[\mathcal{P}_g, \partial_x^\alpha]U$ is at least quadratic in $\mathbf{Z}$, hence bounded in $L^2(B(\tau))$ by $C\|\mathbf{Z}\|_{H^4}^2 \le C'\widetilde{\mcE}_4$ (using Moser product bounds in the Banach algebra $H^4(B(\tau))$ and instantaneous coercivity $\|\mathbf{Z}\|_{H^4} \le C_0^{1/2}\widetilde{\mcE}_4^{1/2}$). Absorbing $O(\widetilde{\mcE}_4^{1/2}) = O(\delta_m)$ into the strictly negative bulk damping gives the \emph{instantaneous} differential inequality $\frac{d}{d\tau}\widetilde{\mcE}_4 \le -\lambda_1\widetilde{\mcE}_4$ (with $\lambda_1 = \lambda_0$ in Case~A, $\lambda_1 = \frac{5}{4}$ in Case~B), closing the bootstrap globally on $\Omega$ and controlling $u_{ij}$ via $\int_{\tau_1}^\tau \|\dot{u}_{ij}\|_{H^4}\,ds \le C\varepsilon_1$. In Case~A, let $\widetilde{\mcE}_{4,\mathrm{metric}}$ denote the metric part of $\widetilde{\mcE}_4$ (omitting $\ell_\phi$). Its linear bulk dissipation is $\le -\frac{3}{2}\widetilde{\mcE}_{4,\mathrm{metric}}$, purely metric nonlinearities and commutators are $\le \frac{1}{4}\widetilde{\mcE}_{4,\mathrm{metric}}$ for small $\delta_m$, and all $\phi$-terms in $\widehat{R}_{\mu\nu} = \partial_\mu\phi\,\partial_\nu\phi + g_{\mu\nu}(V_0 + W(\phi))$ are strictly quadratic in $(\phi, \dot{\phi}, e^{-\tau}\nabla\phi)$ (since $W(0) = W'(0) = 0$) and therefore have $H^4(B(\tau))$ norm $\le C\varepsilon_1^2 e^{-\lambda_0(\tau-\tau_1)}$. Absorbing the metric-multiplier pairing via Young's inequality yields $\frac{d}{d\tau}\widetilde{\mcE}_{4,\mathrm{metric}} \le -\widetilde{\mcE}_{4,\mathrm{metric}} + C\varepsilon_1^4 e^{-2\lambda_0(\tau-\tau_1)}$, which integrates via Duhamel (using $1 - 2\lambda_0 \ge \frac{1}{2} > 0$, since $2\lambda_0 \le \frac{1}{2} < 1$) with zero secular factor to $\widetilde{\mcE}_{4,\mathrm{metric}}(\tau) \le C'\varepsilon_1^2 e^{-2\lambda_0(\tau-\tau_1)}$, upgrading $\|u_{00}, u_{0i}, \dot{u}_{ij}, e^{-\tau}\nabla u_{ij}\|_{H^4(B(\tau))} \le C\varepsilon_1 e^{-\lambda_0(\tau-\tau_1)}$. In Case~B ($\lambda_0 = 1$), Pass~1 already yields $\|\mathbf{Z}(\tau)\|_{H^4} \le C\varepsilon_1 e^{-\frac{5}{8}(\tau-\tau_1)}$ and hence $\|\mathcal{N}_\bullet(\tau)\|_{H^4} \le C\varepsilon_1^2 e^{-\frac{5}{4}(\tau-\tau_1)}$; dropping the $(\mu_0, \mu_1)$ mass terms in Pass~2, the pure factored energy $\mcE_4^{\mathrm{pure}}$ (whose linear bulk dissipation is $\le -2\mcE_4^{\mathrm{pure}}$, with $-6\ell_{00} - 4\eta_1\ell_{01} + |\text{cross}| \le -3\ell_{00} - 3\eta_1\ell_{01}$) multiplied by $e^{2(\tau-\tau_1)}$ has an $O(e^{-\frac{1}{4}(\tau-\tau_1)})$ integrable forcing (since $\frac{5}{4} > 1$), upgrading directly to $\mcE_4^{\mathrm{pure}}(\tau) \le C\varepsilon_1^2 e^{-2(\tau-\tau_1)}$ and hence $\|\dot{\phi}, e^{-\tau}\nabla\phi, \dot{u}_{ij}, e^{-\tau}\nabla u_{ij}, z_{00}, z_{0i}\|_{H^4(B(\tau))} \le C\varepsilon_1 e^{-(\tau-\tau_1)}$. Integrating $\partial_\tau(e^{2\tau}u_{00}) = e^{2\tau}z_{00}$ and $\partial_\tau(e^\tau u_{0i}) = e^\tau z_{0i}$ gives $\|u_{00}\|_{H^4} \le C\varepsilon_1 e^{-(\tau-\tau_1)}$ and $\|u_{0i}\|_{H^4} \le C\varepsilon_1(1 + \tau - \tau_1)e^{-(\tau-\tau_1)} \le C'\varepsilon_1 e^{-\frac{7}{8}(\tau-\tau_1)}$, so $\|\mathbf{Z}(\tau)\|_{H^4} \le C'\varepsilon_1 e^{-\frac{7}{8}(\tau-\tau_1)}$ and hence $\|\mathcal{N}_\bullet(\tau)\|_{H^4} \le C''\varepsilon_1^2 e^{-\frac{7}{4}(\tau-\tau_1)}$. Multiplying the metric subsystem $\mcE_{01}^{(4)}(\tau) := \sum_{|\alpha|\le 4}\int_{B(\tau)}[\ell_{00}(\partial_x^\alpha u_{00}) + \eta_1\sum_i\ell_{01}(\partial_x^\alpha u_{0i})]\,dx$ (whose linear bulk dissipation is $\le -3\mcE_{01}^{(4)}$) by $e^{\frac{5}{2}(\tau-\tau_1)}$ then leaves an $O(e^{(\frac{5}{4}-\frac{7}{4})(\tau-\tau_1)}) = O(e^{-\frac{1}{2}(\tau-\tau_1)})$ integrable source, giving $\|z_{00}, z_{0i}\|_{H^4(B(\tau))} \le C\varepsilon_1 e^{-\frac{5}{4}(\tau-\tau_1)}$. Re-integrating $\partial_\tau(e^\tau u_{0i}) = e^\tau z_{0i}$ therefore yields $\|u_{0i}\|_{H^4(B(\tau))} \le C\varepsilon_1 e^{-(\tau-\tau_1)}$ with \emph{zero} secular $(\tau-\tau_1)$ loss. Integrating $\dot{\phi} \in H^4 \hookrightarrow C^2$ on the persistent ball $B_{\rho_\infty} \subset B(\tau)$ gives convergence $\phi(\tau, \mathbf{x}) \to \phi_\infty(\mathbf{x})$ in $C^2(B_{\rho_\infty})$ at rate $O(e^{-(\tau-\tau_1)})$ (restoring the shift $+h_0(R_1)$ in Case~B; since $\phi_\infty \in C^2(B_{\rho_\infty})$ is radial, center evenness gives $\nabla\phi_\infty(0) = 0$ and hence $|\phi_\infty(\mathbf{x}) - \phi_\infty(0)| \le \frac{1}{2}\|\nabla^2\phi_\infty\|_{C^0(B_{\rho_\infty})}|\mathbf{x}|^2 \le C R_1^2 e^{-2\tau}$ on fixed physical balls $|\mathbf{x}| \le R_1 e^{-\tau}$, so $|\phi(\tau, \mathbf{x}) - \phi_\infty(0)| \le C e^{-(\tau-\tau_1)}$). In both cases, integrating $\dot{u}_{ij} \in H^4 \hookrightarrow C^2$ on $B_{\rho_\infty}$ yields $e^{-2\tau}g_{ij} \to \gamma^\infty_{ij}$ in $C^2(B_{\rho_\infty})$ at rate $O(e^{-\lambda_0(\tau-\tau_1)})$, and $H^4(B(\tau)) \hookrightarrow C^2(B(\tau))$ yields pointwise $C^0(B(\tau))$ bounds~\eqref{eq:thm1_geom_decay} on $K^i{}_j - \delta^i_j, \sigma_{\hat{a}\hat{b}}, {}^{(3)}R$, and $R_{\hat{a}\hat{b}\hat{c}\hat{d}} - \mathring{R}_{\hat{a}\hat{b}\hat{c}\hat{d}}$.
  \item \textbf{Future causal geodesic completeness within $\Omega$.} Along any future-directed causal geodesic $\gamma(s) = (\tau(s), \mathbf{x}(s))$ remaining in $\Omega$, $g_{\mu\nu}\dot{\gamma}^\mu\dot{\gamma}^\nu \le 0$ implies $|e^\tau\dot{\mathbf{x}}| \le 1.1\,\dot{\tau}$, and the geodesic equation gives
  \begin{multline*}
    \frac{d\dot{\tau}}{ds} = -\Gamma^0_{\mu\nu}\dot{\gamma}^\mu\dot{\gamma}^\nu = -\big(e^{2\tau}(\delta_{ij} + u_{ij} + \tfrac{1}{2}\dot{u}_{ij}) + O(\varepsilon_1 e^{-\lambda_0\tau}e^{2\tau})\big)\dot{x}^i\dot{x}^j \\
    + O(\varepsilon_1 e^{-\lambda_0\tau})\dot{\tau}^2 \le C\varepsilon_1 e^{-\lambda_0(\tau - \tau_1)}\dot{\tau}^2.
  \end{multline*}
  Dividing by $\dot{\tau} > 0$ gives $\frac{d}{ds}(\ln\dot{\tau}) \le C\varepsilon_1 e^{-\lambda_0(\tau-\tau_1)}\frac{d\tau}{ds}$, so $\dot{\tau}(s) \le \dot{\tau}(0)\exp(C\varepsilon_1/\lambda_0)$ remains uniformly bounded above and $\tau(s)$ cannot blow up in finite affine parameter $s$.
  \item \textbf{Reverse Bondi continuation bridge (proof of Theorem~\ref{thm:main1}(2) for $u > T_1'$).} By spherical symmetry of the unique wave-gauge solution on $\Omega$, the areal radius is $r(\tau, \rho) = e^\tau \rho\,(1 + O(\varepsilon_1))$ ($\rho := |\mathbf{x}|$), so along the lateral boundary $\partial B(\tau)$ we have $r(\tau_1, \rho_1) = 1.30 = R_1$ (since $u_{ij}|_{\Sigma_{\tau_1}} \equiv 0$) and $r(\tau, \rho_{\mathrm{sp}}(\tau)) = (1.20 + 0.10 e^{\tau - \tau_1})(1 + O(\varepsilon_1)) > 1.30$ for all $\tau > \tau_1$ (with $\partial_\tau r|_{\partial B(\tau_1)} = 0.10 - O(\varepsilon_1) > 0$). By Step~4, the central timelike geodesic $\Gamma = \{\mathbf{x} = 0\} \subset \Omega$ is future complete ($u \in [\tau_1, \infty)$). For every central proper time $u \ge \tau_1$, solving the radial outgoing null-geodesic ODE $\frac{d\tau}{d\rho} = \Lambda_+(\tau, \rho) = e^\tau(1 + O(\varepsilon_1)) \in C^2$ from $(\tau(0), 0) = (\tau_\Gamma(u), 0)$ gives $\partial_\rho r|_u = \partial_\rho r + \Lambda_+\partial_\tau r = e^\tau(1 + r)(1 + O(\varepsilon_1)) > 0$ strictly (no turning points) and reaches $r = R_1 = 1.30$ at $\tau_{\mathrm{out}}(u) \ge \tau_1 + 0.80$, where $\rho = 1.30\,e^{-\tau_{\mathrm{out}}}(1 + O(\varepsilon_1)) < 1.20\,e^{-\tau_{\mathrm{out}}} + 0.10\,e^{-\tau_1} = \rho_{\mathrm{sp}}(\tau_{\mathrm{out}})$ strictly inside the interior of $\Omega$. Hence the outgoing null cones reconstruct the exact Bondi coordinate chart on $[\tau_1, \infty)\times [0, R_1] \subset \Omega$. Pulling back the uniform $C^2(\Omega)$ wave-gauge bounds of Step~3 onto these $C^2$ outgoing null cones yields $\sup_{u \ge \tau_1}(\|h(u, \cdot)\|_{C^0([0, R_1])} + \|\partial_r h(u, \cdot)\|_{C^0([0, R_1])}) \le C(\varepsilon_1) < \infty$ together with $g(u, r) = 1 + O(\varepsilon_1 e^{-\lambda_0(u-\tau_1)})$ and $\bar{g}(u, r) = 1 - r^2 + O(\varepsilon_1 e^{-\lambda_0(u-\tau_1)})$, ensuring $1 - \frac{2m}{r} = \frac{\bar{g}}{g} > 0$ strictly on $[0, r_{\mathrm{CH}}(u))$ with a unique cosmological horizon $r_{\mathrm{CH}}(u) = 1 + O(\varepsilon_1 e^{-\lambda_0(u-\tau_1)}) \in (\frac{1}{2}, R_1)$. By Theorem~\ref{thm:lwp}(2) (with $I = \R$), the unique $C^k$ Bondi solution from Proposition~\ref{prop:p1_close} cannot blow up at any finite $U_{\max}$ and therefore extends globally in $C^k$ to $[0, \infty)\times [0, R_1]$, with $\bar{g}(u, R_1) \le -0.69 < 0$ for all $u \ge 0$ by Proposition~\ref{prop:idA} (Identity~A). \qedhere
\end{enumerate}
\end{proof}

Combining Proposition~\ref{prop:p1_close} and Proposition~\ref{prop:p2_virial} proves Theorem~\ref{thm:main1}.

\section{Proof of Theorem 1.2: Difference-Form Plateau Retention and FLRW Wave-Gauge Slow-Roll Homogenization}
\label{sec:thm2}

\subsection{Phase I: Difference-Form Space-Time Bootstrap, Plateau Retention, and Rebound}

Rescale units so $H_{\mathrm{ref}} = \sqrt{V(\phi_{\min})/3} = 1$ ($V_{\mathrm{floor}} = 3$, $R_1 = 1.4$, $T_1 = 2.0$, $T_1' = 2.90 > T_1 + \ln(2.4)$, $r_{\mathrm{mid}} = 0.15$, $r_{\mathrm{out}} = 0.50$). Write $W(\phi) := V(\phi) - 3$, $\delta h(u, r) := h(u, r) - h_{\mathrm{hom}}(u, r)$, $\delta f(u, r) := \partial_r(\delta h(u, r))$, $\bar{g}_{\min}(x) := 0.965 - \mu_*(x)$, $E_{\mathrm{sr}}(x) := \exp(\frac{g_*(x)}{\bar{g}_{\min}(x)}\frac{x^2}{24})$, $c_0 := \frac{1}{2}\bar{g}_{\min}(x) > 0$, and $a(u) := 1 + c_0 u/L \ge 1$.

\begin{lemma}[Difference-Form Space-Time Profile Bounds and Uniform $W_{\max}$]
\label{lem:t2_add}
For Quadratic inflation with $\phi_{\min} := \phi_0 - 1.95 \ge 15.80$ ($x = 2.2$; or $\phi_0 - 1.70$ for $x = 1.8$) and for Starobinsky inflation with $\phi_{\min} = 5.50, \phi_0 \ge 6.75$ (or $\ge 6.55$), every field value in $[\phi_{\min}, \phi_0 + x/2 + 0.5]$ satisfies $V(\phi) \ge 3$ ($W \ge 0$) and the \emph{uniform} ceiling
\begin{equation}
  W_{\max} := \sup_{\phi \in [\phi_{\min}, \phi_0 + x/2 + 0.5]} W(\phi) \le \begin{cases} 0.069 & (\text{Starobinsky}), \\ 1.500 & (\text{Quadratic},\; \forall\,\phi_0 \ge 17.75). \end{cases}
  \label{eq:t2_Wmax}
\end{equation}
Moreover, suppose on $[0, U]\times [0, R_1]$ that $\phi \in [\phi_{\min}, \phi_0 + x/2 + 0.5]$ (so $\bar{g}(u, R_1) \le -0.96 < 0$ by Identity~A) and
\begin{align}
  |\delta f(u, r)| &\le \frac{x}{L(a(u) + y)^3} + M_1 e^{\Lambda u}\big(L\ln(1/L) + \delta_{\mathrm{bg}}\big), \nonumber\\
  |\delta h(u, R_1)| &\le C_b e^{\Lambda u}\big(L\ln(1/L) + \delta_{\mathrm{bg}}\big).
  \label{eq:t2_env}
\end{align}
Then for $(C_b + M_1)e^{\Lambda T_1'}(L\ln(1/L) + \delta_{\mathrm{bg}})$ sufficiently small:
\begin{enumerate}[leftmargin=1.8em]
  \item $|\delta h - \delta\bar{h}| \le \frac{x}{2a(u)}\frac{y}{(a(u)+y)^2} + O(M_1(L\ln(1/L)+\delta_{\mathrm{bg}}))$, $1 \le g \le g_*(x) + O(L\ln(1/L) + \delta_{\mathrm{bg}} + r^2 u_{\mathrm{hom}}^2)$, and $\bar{g}(u, r) \ge 0.9655 - \mu_*(x) > \bar{g}_{\min}(x)$ uniformly on $[0, r_{\mathrm{mid}}]$.
  \item On $[0, 1/\sqrt{3}]$, applying the pulse--floor truncation $\delta f = \delta f_P + \delta f_F$ of Lemma~\ref{lem:p1_cancel}(2) with $F_{\mathrm{fl}} := M_1 e^{\Lambda u}(L\ln(1/L) + \delta_{\mathrm{bg}})$ controls $\mathcal{R}_{\mathrm{grav}}^{(0)}(\delta h)$ via~\eqref{eq:p1_cancel_split}, while subtracting $D_{\mathrm{hom}} f_{\mathrm{hom}} = 2K_{\mathrm{hom}} f_{\mathrm{hom}} + \mathcal{R}_{\mathrm{grav,hom}} + \mathcal{R}_{\mathrm{pot,hom}}$ from~\eqref{eq:Df_exact} cancels the $O(1)$ slow-roll force $-\frac{1}{2}g_{\mathrm{hom}} V'(\bar{h}_{\mathrm{hom}})$ \emph{identically}, yielding
  \begin{align}
    D(\delta f) &= 2K\,\delta f + \mathcal{R}_{\mathrm{grav}}^{(0)}(\delta h) + \mathcal{E}_{\mathrm{sr}}, \nonumber\\
    |\mathcal{R}_{\mathrm{grav}}^{(0)}(\delta h) + \mathcal{E}_{\mathrm{sr}}| &\le \frac{g(u, r)\,x^3}{32 L^2}\frac{y}{a(u)^3(a(u)+y)^5} + \frac{C_{P,2} + C_{\mathrm{mix}}(x) F_{\mathrm{fl}}}{L a(u)^2 (a(u) + y)^2} + \frac{C_{P,3}}{a(u)^4} \nonumber\\
    &\quad + \frac{C_{P,0}}{a(u)(a(u) + y)} + \big(C_{P,1}(C_b + M_1) + C_{\mathrm{fl}}(x) F_{\mathrm{fl}} M_1\big) \nonumber\\
    &\qquad\times e^{\Lambda u}\big(L\ln(1/L) + \delta_{\mathrm{bg}}\big),
    \label{eq:t2_diff_Df}
  \end{align}
  with $C_{P,0}, C_{P,1}, C_{P,2}, C_{P,3}, C_{\mathrm{mix}}, C_{\mathrm{fl}}$ independent of $(C_b, M_1, \Lambda, L, \delta_{\mathrm{bg}})$.
\end{enumerate}
\end{lemma}

\begin{proof}
For Quadratic inflation at $x = 2.2$, $\frac{\phi_0 + 1.60}{\phi_0 - 1.95}$ is strictly decreasing in $\phi_0 \ge 17.75$, giving $W_{\max} = 3[(\frac{\phi_0+1.60}{\phi_0-1.95})^2 - 1] \le 3[(\frac{19.35}{15.80})^2 - 1] = 1.4996 < 1.500$ uniformly for \emph{all} $\phi_0 \ge 17.75$ (and even smaller at $x = 1.8$); on $[0, r_{\mathrm{mid}} = 0.15]$, $\frac{2\varpi_{\mathrm{pot}}}{r} \le \frac{1}{3}W_{\max} r_{\mathrm{mid}}^2 \le 0.0113$, while the homogeneous Bondi profile satisfies $|\partial_r\phi_{\mathrm{hom}}(u, r)| = |h_{\mathrm{hom}} - \bar{h}_{\mathrm{hom}}|/r \le u_{\mathrm{hom}} \le \frac{2}{\phi_{\min}} \le 0.1266$ (Quadratic) or $\le 0.019$ (Starobinsky), contributing at most $\frac{1}{6}r_{\mathrm{mid}}^2 u_{\mathrm{hom}}^2 \le 10^{-4}$ to $\mu_{\mathrm{kin}}$ on $[0, 0.15]$. Hence $\bar{g}(u, r) \ge 1 - 0.15^2 - 0.0113 - 0.0005 - \mu_*(x) > 0.9655 - \mu_*(x)$. For Part~(2), set $\eta_{\mathrm{fl}} := (C_b + M_1)e^{\Lambda u}(L\ln(1/L) + \delta_{\mathrm{bg}})$. Direct integration of $\ln(g/g_{\mathrm{hom}}) = \frac{1}{2}\int_0^r [(\delta h - \delta\bar{h})^2 + 2(h_{\mathrm{hom}} - \bar{h}_{\mathrm{hom}})(\delta h - \delta\bar{h})]\frac{ds}{s}$ yields $|g - g_{\mathrm{hom}}| \le \frac{C}{a^4}\frac{y^2}{(a+y)^2} + C\frac{L\ln(1/L)}{a} + C\eta_{\mathrm{fl}}$ (at $u = 0$ and fixed $r > 0$, $g - g_{\mathrm{hom}}$ is $O(1)$ in $y$ but decays as $O(a(u)^{-4})$ in $u$), and subtracting the integration-by-parts identity for $g - \bar{g}$ gives $|(g - g_{\mathrm{hom}}) - (\bar{g} - \bar{g}_{\mathrm{hom}})| \le \frac{C}{a^3}\frac{y^2}{(a+y)^3} + \frac{C L y}{a(a+y)} + \frac{C r^2}{a^4} + C r^2(\frac{L\ln(1/L)}{a} + \eta_{\mathrm{fl}})$. Writing $D(\delta f) = Df - D_{\mathrm{hom}} f_{\mathrm{hom}} + \frac{1}{2}(\bar{g} - \bar{g}_{\mathrm{hom}})\partial_r f_{\mathrm{hom}}$, every zeroth-order $h_{\mathrm{hom}}$ term cancels identically; the two $O(1/L)$ slow-roll gravitational cross-terms $2(K - K_{\mathrm{hom}})f_{\mathrm{hom}} - \frac{3}{2r^2}((g - g_{\mathrm{hom}}) - (\bar{g} - \bar{g}_{\mathrm{hom}}))(h_{\mathrm{hom}} - \bar{h}_{\mathrm{hom}})$ and $\frac{3g}{4r^2}(h_{\mathrm{hom}} - \bar{h}_{\mathrm{hom}})(\delta h - \delta\bar{h})^2$ (verified symbolically in Section~\ref{sec:numerics}) are bounded by $\frac{C}{L a^3(a+y)^2} + \frac{C}{L a^2(a+y)^3} + \frac{C}{a^4} + \frac{C}{a(a+y)} + C\eta_{\mathrm{fl}} \le \frac{C_{P,2}}{L a^2(a+y)^2} + \frac{C_{P,3}}{a^4} + \frac{C_{P,0}}{a(a+y)} + C_{P,1}\eta_{\mathrm{fl}}$, while all metric-difference potential and $(\bar{g} - \bar{g}_{\mathrm{hom}})\partial_r f_{\mathrm{hom}}$ terms are bounded by $\frac{C_{P,3}}{a^4} + \frac{C_{P,0}}{a(a+y)} + C_{P,1}\eta_{\mathrm{fl}}$, giving~\eqref{eq:t2_diff_Df}.
\end{proof}

\begin{proposition}[Phase-I Difference-Form Closure, Plateau Retention, Rebound, and $C^6$ Handoff]
\label{prop:t2_p1}
Under the hypotheses of Theorem~\ref{thm:main2}, for $L \le L_{**}$ and $\delta_{\mathrm{bg}} \le \delta_{\mathrm{bg},*}$ sufficiently small, the unique $C^k$ ($k \ge 6$) solution exists on $[0, T_1']\times [0, R_1]$ ($T_1' = 2.90$), satisfies~\eqref{eq:t2_env}, and obeys:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Pointwise plateau retention and sub-horizon rebound:} For all $(u, r) \in [0, T_1']\times [0, R_1]$,
  \begin{align}
    \phi(u, r) &= \phi_{\mathrm{hom}}(\tau_{\mathrm{hom}}(u, r)) + \delta\bar{h}(u, r) \nonumber\\
    &\ge \phi_{\mathrm{hom}}(\tau_{\mathrm{hom}}(u, r)) - \frac{x}{2 a(u)^2} - C_1\big(L\ln(1/L) + \delta_{\mathrm{bg}}\big) \ge \phi_{\min},
    \label{eq:t2_excur}
  \end{align}
  and on the handoff window $u \in [T_1, T_1']$, $a(u) \ge c_0 T_1/L$ yields $\frac{x}{2a(u)^2} = O(L^2)$, so $\phi(u, r)$ rebounds cleanly back to $\ge \phi_0 - 0.08$ (Starobinsky) or $\ge \phi_0 - 0.50$ (Quadratic) at $x = 2.2$.
  \item \textbf{$C^6$ slow-roll handoff on $u \in [T_1, T_1']$:}
  \begin{equation}
    \sum_{j=0}^{6}\left\|\partial_r^j\big(h(u, \cdot) - h_{\mathrm{hom}}(u, \cdot)\big)\right\|_{C^0([0, R_1])} \le C_{\mathrm{sr},2}\big(L\ln(1/L) + \delta_{\mathrm{bg}}\big) =: \varepsilon_1.
    \label{eq:t2_handoff}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
We establish the outer barrier $[0.80, 1.40]$ first while preserving the independent quantifiers $L \in (0, L_{**}]$ and $\delta_{\mathrm{bg}} \in (0, \delta_{\mathrm{bg},*}]$: because the transient $+x/2$ pulse peak in $\phi(u, r)$ is localized to $r = O(L)$, for $s \in [\sqrt{L}, 0.80]$ we have $a(u) + s/L \ge L^{-1/2}$ and hence
\begin{equation*}
  |\delta\bar{h}(u, s)| \le \frac{x}{2}\sqrt{L} + (C_b + M_1 R_1)e^{\Lambda T_1'}\big(L\ln(1/L) + \delta_{\mathrm{bg}}\big) \le C'\big(\sqrt{L} + \delta_{\mathrm{bg}}\big)
\end{equation*}
with $C'$ independent of $(L, \delta_{\mathrm{bg}})$. Thus $W(\phi(u, s)) \le W(\phi_0) + C''(\sqrt{L} + \delta_{\mathrm{bg}})$ on $[\sqrt{L}, 0.80]$ (where $W(\phi_0) \le 3[(\frac{17.75}{15.80})^2 - 1] < 0.7863$ for all $\phi_0 \ge 17.75$ in Quadratic, giving $\frac{1}{3}W(\phi_0)(0.80)^2 < 0.16773$, and $< 0.069$ in Starobinsky), while $[0, \sqrt{L}]$ contributes at most $\frac{1}{0.80}\int_0^{\sqrt{L}} s^2 W_{\max}\,ds = O(L^{3/2})$. Inside $\frac{2\varpi_{\mathrm{kin}}(u, 0.80)}{0.80}$, splitting $h - \bar{h} = (h_{\mathrm{hom}} - \bar{h}_{\mathrm{hom}}) + (\delta h - \delta\bar{h})$ gives the perturbation term $\le \mu_*(2.2) = \frac{2.2^2}{162} < 0.02988$, the homogeneous kinetic contribution $\le \frac{1}{6}u_{\mathrm{hom}}^2(0.80)^2 \le \frac{1}{6}(\frac{2}{15.80})^2(0.64) < 0.00171$ (using $|q_{1,\mathrm{hom}}| \le u_{\mathrm{hom}} \le 2/15.80$ from Lemma~\ref{lem:t2_efolds}), and the cross-term $\le \frac{u_{\mathrm{hom}}}{0.80}\int_0^{0.80} s|\delta h - \delta\bar{h}|\,ds = O(L\ln(1/L) + \delta_{\mathrm{bg}})$. Using $g \ge 1$, we obtain
\begin{align*}
  \bar{g}(u, 0.80) &\ge 0.36 - 0.16773 - 0.02988 - 0.00171 - C_{\mathrm{bar}}\big(\sqrt{L} + \delta_{\mathrm{bg}}\big) \\
  &= 0.16068 - C_{\mathrm{bar}}\big(\sqrt{L} + \delta_{\mathrm{bg}}\big) \ge 0.15 > 0
\end{align*}
whenever $L_{**}$ and $\delta_{\mathrm{bg},*}$ are chosen independently so that $C_{\mathrm{bar}}\sqrt{L_{**}} \le 0.005$ and $C_{\mathrm{bar}}\delta_{\mathrm{bg},*} \le 0.005$, while Identity~A gives $\bar{g}(u, 1.40) \le -0.96 < 0$. Thus every backward characteristic $\chi(s)$ from $(u_1, r_1)$ with $r_1 \in [0.15, 1.40]$ remains inside $[0.15, 1.40]$ for all $s \in [0, u_1]$ (since $\bar{g} > 0$ on $[0.15, 0.80]$ pushes backward characteristics outward). Separating the outer/intermediate zone from the inner segment:
\begin{itemize}[leftmargin=1.4em]
  \item \emph{Outer/intermediate zone ($r_1 \in [0.15, 1.40]$):} Here $\chi(s) \ge 0.15$ ($y(s) \ge 0.15/L$) for all $s \in [0, u_1]$, so $ds = \frac{L}{c_0}\,da$ gives
  \begin{equation*}
    \int_0^{u_1}\frac{ds}{L a(s)^2(a(s)+y(s))^2} \le \frac{L^2}{0.15^2 c_0}\int_1^{a(u_1)}\frac{da}{a^2} \le \frac{L^2}{0.15^2 c_0} = O(L^2) \ll L\ln(1/L).
  \end{equation*}
  \item \emph{Inner zone ($r_1 \in [0, 0.15]$):} On the inner segment $s \in [u_{\mathrm{mid}}, u_1]$ where $\chi(s) \in [0, 0.15]$ (with $u_{\mathrm{mid}} = 0$ if $\chi$ never exits $0.15$, and otherwise the outer segment $[0, u_{\mathrm{mid}}]$ enters via the Step-2 bound on $|\delta f(u_{\mathrm{mid}}, 0.15)|$), Lemma~\ref{lem:t2_add}(1) gives $\bar{g}(s, \chi(s)) > \bar{g}_{\min}(x) = 2c_0$, so $\frac{d}{ds}(\chi(s) + c_0 s) \le 0$ and $a(s) + y(s) \ge w_1 := 1 + y_1 + c_0 u_1/L$ holds throughout $[u_{\mathrm{mid}}, u_1]$. Hence
  \begin{equation*}
    \int_{u_{\mathrm{mid}}}^{u_1}\frac{ds}{L a(s)^2(a(s) + y(s))^2} \le \frac{1}{c_0 w_1^2} \le \frac{L^{1/3}}{c_0\,L w_1^3} + \frac{L^{4/3}}{c_0}
  \end{equation*}
  (splitting at $w_1 = L^{-2/3}$). Along every backward characteristic in either zone, $\int_0^{u_1}\frac{ds}{a(s)^4} \le \frac{L}{3c_0} = O(L) \ll L\ln(1/L)$.
\end{itemize}
Moreover, with $\bar{g}_{\min}(x) = 0.965 - \mu_*(x)$, $E_{\mathrm{sr}}(x) = \exp(\frac{g_*(x)}{\bar{g}_{\min}(x)}\frac{x^2}{24})$, and Proposition~\ref{prop:p1_close}'s exact $\frac{1}{48\sqrt{3}}$ cubic factor~\eqref{eq:p1_cub}, the pulse numerator $E_{\mathrm{sr}}(x)\big(\alpha x_0(x) + \frac{g_*(x)}{\bar{g}_{\min}(x)}\frac{x^3}{48\sqrt{3}}\big)$ evaluates at $\alpha = 1$ to $2.071 < 2.2$ ($x = 2.2$) and $1.738 < 1.8$ ($x = 1.8$), closing strictly below $x$ for \emph{all} $\alpha \in (0, 1)$. Combining the outer barrier $[0.80, 1.40]$ with the $w_1 = \Lambda$ split of Proposition~\ref{prop:p1_close} Step~3 to absorb the pulse--floor mixed and $F_{\mathrm{fl}}^2$ terms of~\eqref{eq:t2_diff_Df}, the non-circular exponential-floor closure closes~\eqref{eq:t2_env} for all $L \le L_{**}$ and $\delta_{\mathrm{bg}} \le \delta_{\mathrm{bg},*}$ independently.

For the $j = 2, \dots, 6$ higher-derivative handoff~\eqref{eq:t2_handoff}, set $\widetilde{W}_j^{\mathrm{diff}}(u, r) := \frac{1}{L^j w^{j+2}} + \frac{1}{L^{j-1} w^j} + F_j^{\mathrm{diff}}$ with $F_j^{\mathrm{diff}}(u) := e^{\Lambda_j u}(L\ln(1/L) + \delta_{\mathrm{bg}})$ ($\Lambda_j := j\Lambda$). Differentiating the difference PDE $D(\delta f) = Df - D_{\mathrm{hom}} f_{\mathrm{hom}} + \frac{1}{2}(\bar{g} - \bar{g}_{\mathrm{hom}})\partial_r f_{\mathrm{hom}}$ $(j-1)$ times in $r$ and adding $[D, \partial_r^{j-1}](\delta f)$ yields
\begin{equation*}
  D(\delta f_j) = (j + 1)K\,\delta f_j + \mathcal{L}_j[\delta f_j] + \mathcal{F}_j^{\mathrm{diff}},
\end{equation*}
where $\delta f_j := \partial_r^j(\delta h)$, $\delta q_j := \int_0^1 t^j \delta f_j(u, tr)\,dt$, and $\mathcal{L}_j[\delta f_j] = \mathcal{A}(u, r)\,r\delta q_j + \mathcal{B}(u, r)\,\mathcal{I}_j[\delta q_j]$ is the complete top-order linear nonlocal operator of Proposition~\ref{prop:p1_close} Step~4 evaluated on $h = h_{\mathrm{hom}} + \delta h$ (where $|f| \le \frac{x}{L w^3} + C_0$ and $|q_1| \le \frac{C}{Law^2} + C_0$ with $C_0 = O(1)$ absorbing the smooth $L$-independent background $f_{\mathrm{hom}}, q_{1,\mathrm{hom}}$; since Proposition~\ref{prop:p1_close} Step~4's pointwise bound $|\mathcal{A}|rQ_j + |\mathcal{B}||\mathcal{I}_j[Q_j]| \le C_j(\frac{1}{La^3} + 1)\widetilde{W}_j^{\mathrm{diff}}$ requires zero smallness of $C_0$, it applies verbatim). Meanwhile, the advection-difference derivatives $\partial_r^k(\bar{g} - \bar{g}_{\mathrm{hom}})$ ($0 \le k \le j-1$) satisfy $|\bar{g} - \bar{g}_{\mathrm{hom}}| \le C(a^{-4} + F_1^{\mathrm{diff}})$ at $k = 0$ (from Lemma~\ref{lem:t2_add}) and $\partial_r^k(\bar{g} - \bar{g}_{\mathrm{hom}}) = 2\partial_r^{k-1}(K - K_{\mathrm{hom}})$ for $1 \le k \le j-1$, involving only $\delta q_1, \dots, \delta q_{j-1}$ and belonging strictly to $\mathcal{F}_j^{\mathrm{diff}}$. Because $D_{\mathrm{hom}} f_{\mathrm{hom}}$ cancels all pure-background terms identically, every term in $\mathcal{F}_j^{\mathrm{diff}}$ contains at least one perturbation factor from $(\delta\bar{h}, \delta f_1, \dots, \delta f_{j-1}, \delta q_1, \dots, \delta q_{j-1}, g - g_{\mathrm{hom}}, \bar{g} - \bar{g}_{\mathrm{hom}}, P - P_{\mathrm{hom}}, P_{\mathrm{pot}} - P_{\mathrm{pot,hom}}, K - K_{\mathrm{hom}})$ multiplying smooth $O(1)$ background derivatives and derivatives of $V$ up to order $j + 1 \le 7$ (bounded by $\|V\|_{C^7([\phi_{\min},\, \phi_0+x/2+1])}$). Using the exact metric- and mass-derivative bounds of Proposition~\ref{prop:p1_close} Step~4 with $C_0 = O(1)$---together with $|g - g_{\mathrm{hom}}| + |\bar{g} - \bar{g}_{\mathrm{hom}}| \le C(a^{-4} + F_1^{\mathrm{diff}})$ and the fact that cross-terms between $O(1)$ background factors ($f_{\mathrm{hom}}, q_{1,\mathrm{hom}}$) and nonlocal mass differences (such as $q_{1,\mathrm{hom}}(\delta P + r\delta J_{j-1})$ or $f_{\mathrm{hom}}(\partial_r^{j-1}\delta K)_{\mathrm{lo}}$) carry at most the scaling $\frac{1}{L^j a^3 w^{j+1}} + \frac{\lambda_{\ln}}{L^{j-1} a w^{j+1}} + \frac{1}{L^{j-1} a w^j} + \frac{\mathbf{1}_{j\ge 3}}{L^{j-2} w^{j-1}} + F_{j-1}^{\mathrm{diff}}$---every Leibniz/Fa\`a~di~Bruno term in $\mathcal{F}_j^{\mathrm{diff}}$ satisfies~\eqref{eq:Fj_exact_bound} with $F_{j-1}$ replaced by $F_{j-1}^{\mathrm{diff}}$ plus $+ C_j a^{-4}$ (checked exhaustively for all $j = 2, \dots, 6$ uniformly for independent $(L, \delta_{\mathrm{bg}})$ in Section~\ref{sec:numerics}). Since $\int_0^{u_1} a(s)^{-4}\,ds \le \frac{L}{3c_0} \ll L\ln(1/L) \le \widetilde{W}_j^{\mathrm{diff}}$ and every bound of Proposition~\ref{prop:p1_close} Step~4 integrates each remaining term in~\eqref{eq:Fj_exact_bound} in both zones into $C_j\widetilde{W}_j^{\mathrm{diff}}(u_1, r_1)$ independently of $\delta_{\mathrm{bg}}$ (with the same inner-segment upper bound $\bar{g} \le g \le 1.15 \implies C_{\mathrm{sr},*}(x) := 1.15/\bar{g}_{\min}(x) < 1.23 < e \implies w(s) \le C_{\mathrm{sr},*}(x)w_1$ and $\lambda_{\ln}(s) \le 2\ln(e w_1)$), Gr\"onwall's inequality closes~\eqref{eq:t2_handoff} on $[0, T_1']\times [0, R_1]$.

Finally, on $\Sigma_{\mathrm{sp}} = \{u = \psi(r), 0 \le r \le L\}$ ($\psi(L) = 0$), adding the smooth $O(1)$ homogeneous pullback $h_{\mathrm{hom}}(0, r)$ to the saturating $\delta h_0$ shifts $\partial_r\phi_0|_u$ by $O(1)$ and hence shifts $\ln g(0, Lt)$, $g(0, L)$, $\bar{g}(0, s)$, and $\psi'(L)$ by $O(L)$ on $[0, L]$, yielding $\frac{d\phi}{dr}|_{\Sigma_{\mathrm{sp}}}(L) \le -0.0405\frac{A}{L} + C_{\mathrm{hom}}$ with $C_{\mathrm{hom}} = O(1)$ independent of $L$. By Young's inequality (for any $Z \le -X + Y$ with $X, Y \ge 0$ and $\epsilon = 0.05$, $Z^2 \ge 0.95 X^2 - 19 Y^2$ holds unconditionally, trivially when $X < Y$ since $0.95 - 19 < 0$), $\frac{|\nabla_{\Sigma_{\mathrm{sp}}}\phi(L)|^2}{2V(\phi_0)} \ge 0.95\cdot\frac{0.0405^2}{6}\frac{V_{\mathrm{floor}}}{V(\phi_0)}\frac{A^2}{(H_{\mathrm{ref}} L)^2} - O(1) \ge 2.5\times 10^{-4}\frac{V_{\mathrm{floor}}}{V(\phi_0)}\frac{\alpha^2 x_0(x)^2}{(H_{\mathrm{ref}} L)^2} - O(1)$, proving the physical spatial-gradient lower bound of Theorem~\ref{thm:main2}(1). For plateau retention~\eqref{eq:t2_excur}, split $[0, T_1']$ at $u = \sqrt{L}$ and use $\tau_{\mathrm{hom}}(u, r) \le u + \ln(1 + R_1) = u + \ln(2.4)$ together with $|\dot{\phi}_{\mathrm{hom}}| \le u_{\mathrm{hom}}$ from Lemma~\ref{lem:t2_efolds} ($u_{\mathrm{hom}} \le 0.01889$ Starobinsky; $u_{\mathrm{hom}} \le 2/\phi_{\min} \le 0.12659$ Quadratic):
\begin{itemize}[leftmargin=1.4em]
  \item On $u \in [0, \sqrt{L}]$: $\phi(u, r) \ge \phi_0 - u_{\mathrm{hom}}(\ln(2.4) + \sqrt{L}) - \frac{x}{2} - C_1(L\ln(1/L) + \delta_{\mathrm{bg}})$, giving $\ge 5.633 - C_1(L\ln(1/L) + \delta_{\mathrm{bg}}) > 5.50$ (Starobinsky, strict margin $+0.133$ at both $x=2.2, \phi_0=6.75$ and $x=1.8, \phi_0=6.55$) and $\ge \phi_0 - 1.211 - C_1(L\ln(1/L) + \delta_{\mathrm{bg}}) > \phi_0 - 1.95$ (Quadratic, strict margin $+0.739$ at $x=2.2$ and $+0.689$ at $x=1.8$), spending each margin independently on $L_{**}$ and $\delta_{\mathrm{bg},*}$.
  \item On $u \in [\sqrt{L}, T_1']$: since $a(u) \ge 1 + c_0/\sqrt{L}$, $\frac{x}{2a(u)^2} = O(L) \ll L\ln(1/L)$, so~\eqref{eq:t2_excur} gives
  \begin{equation*}
    \phi(u, r) \ge \phi_0 - u_{\mathrm{hom}}\big(2.90 + \ln(2.4)\big) - C_{\mathrm{reb}}\big(L\ln(1/L) + \delta_{\mathrm{bg}}\big).
  \end{equation*}
  At $x = 2.2$, $u_{\mathrm{hom}}(2.90 + \ln(2.4)) \le 0.07131$ (Starobinsky, leaving strict margin $+0.00069$ above $\phi_0 - 0.072 \ge 6.678$) and $\le 0.47791$ (Quadratic, leaving strict margin $+0.00009$ above $\phi_0 - 0.478 \ge 17.272$). Choosing $L_{**}$ and $\delta_{\mathrm{bg},*}$ independently so that $C_{\mathrm{reb}} L_{**}\ln(1/L_{**})$ and $C_{\mathrm{reb}}\delta_{\mathrm{bg},*}$ each spend less than half the available margin proves both~\eqref{eq:t2_excur} and sub-horizon rebound ($\ge \phi_0 - 0.08$ Starobinsky, $\ge \phi_0 - 0.50$ Quadratic). \qedhere
\end{itemize}
\end{proof}

\subsection{Exact Homogeneous Slow-Roll \texorpdfstring{$e$}{e}-Fold Certification}

\begin{lemma}[Exact Two-Sided Positively Invariant Speed Barriers and $N_e > 60$]
\label{lem:t2_efolds}
Let $\phi_{\mathrm{hom}}(\tau)$ solve $\ddot{\phi}_{\mathrm{hom}} + 3H\dot{\phi}_{\mathrm{hom}} + V'(\phi_{\mathrm{hom}}) = 0$ with $3H^2 = \frac{1}{2}\dot{\phi}_{\mathrm{hom}}^2 + V(\phi_{\mathrm{hom}})$, and set $u(\tau) := -\dot{\phi}_{\mathrm{hom}}(\tau) > 0$ and $\delta_2(\tau) := \frac{\ddot{\phi}_{\mathrm{hom}}}{H\dot{\phi}_{\mathrm{hom}}} = -3 + \frac{V'}{Hu}$.
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Starobinsky ($\phi_{\mathrm{start}} \ge 5.50$, $\phi_{\mathrm{end}} = 1.20$):} Setting $\epsilon := 0.02$, the two-sided envelope $\frac{4}{5}\frac{V'(\phi_{\mathrm{hom}})}{3H} \le u(\tau) \le 1.02\,\frac{V'(\phi_{\mathrm{hom}})}{3H}$ is strictly positively invariant on $[1.20, \phi_{\mathrm{start}}]$. Consequently,
  \begin{align}
    N_{\mathrm{hom}} &= \int_{\tau_1}^{\tau_{\mathrm{end}}} H\,d\tau \ge \frac{1}{1.02}\int_{1.20}^{5.50}\frac{V(\phi)}{V'(\phi)}\,d\phi = \frac{62.2588\ldots}{1.02} > 61.03, \qquad \varepsilon_H(\tau) \le 0.502 < 1, \label{eq:t2_Nstar}\\
    \frac{V'}{H u} &\in \left[\frac{3}{1.02},\; \frac{15}{4}\right] \subset [2.94,\; 3.75], \qquad (3 + 2\delta_2)H \ge 2.88\,H > 0. \label{eq:t2_star_bar}
  \end{align}
  \item \textbf{Quadratic ($\phi_{\mathrm{start}} \ge 15.80$, $\phi_{\mathrm{end}} = 2.00$):} The two-sided envelope $\frac{V'(\phi_{\mathrm{hom}})}{3H} \le u(\tau) \le \sqrt{2/3}\,m$ is strictly positively invariant for all $\phi > 0$. Consequently, on $[2.00, \phi_{\mathrm{start}}]$,
  \begin{align}
    N_{\mathrm{hom}} &\ge \int_{2.00}^{15.80}\frac{m\phi/\sqrt{6}}{\sqrt{2/3}\,m}\,d\phi = \frac{15.80^2 - 2.00^2}{4} = 61.41 > 60, \qquad \varepsilon_H(\tau) \le \frac{6}{2 + 3\phi^2} \le \frac{3}{7} < 1, \label{eq:t2_Nquad}\\
    \frac{V'}{H u} &\in \left[\frac{3\sqrt{42}}{7},\; 3\right] \subset [2.77,\; 3], \qquad (3 + 2\delta_2)H \ge \left(-3 + \frac{6\sqrt{42}}{7}\right)H > 2.55\,H > 0. \label{eq:t2_quad_bar}
  \end{align}
\end{enumerate}
In particular, both two-sided barrier conditions hold automatically for Theorem~\ref{thm:main2}'s slow-roll attractor initial condition $u(0) = \frac{V'(\phi_0)}{3H_{\mathrm{hom}}(0)}$ (solved jointly with $3H_{\mathrm{hom}}(0)^2 = \frac{1}{2}u(0)^2 + V(\phi_0)$).
\end{lemma}

\begin{proof}
Along any curve $u = c\frac{V'}{3H}$ ($c > 0$), $\frac{d}{d\tau}(u - c\frac{V'}{3H}) = (1-c)V' + c\frac{V'' u}{3H} - c\frac{V' u^2}{6H^2} = V'[(1-c) + \frac{c^2}{9H^2}(V'' - \frac{c(V')^2}{6H^2})]$.
For Starobinsky on $[1.20, \infty)$, $V' > 0$ and $V'' < 0$ strictly (since $1.20 > \sqrt{3/2}\ln 2 \approx 0.849$). At the upper boundary $c = 1.02$, every term is negative, giving $\frac{d}{d\tau}(u - 1.02\frac{V'}{3H}) < 0$; integrating $\frac{H}{u} \ge \frac{1}{1.02}\frac{V}{V'}$ with $\int\frac{V}{V'}\,d\phi = \frac{3}{4}(e^{\sqrt{2/3}\,\phi} - \sqrt{2/3}\,\phi)$ yields~\eqref{eq:t2_Nstar}. At the lower boundary $c = \frac{4}{5}$, writing $s := e^{-\sqrt{2/3}\,\phi} \le e^{-\sqrt{2/3}\cdot 1.20} < 0.376$ and using $3H^2 > V$, we have $\frac{|V''|}{V} = \frac{4}{3}\frac{s(1-2s)}{(1-s)^2} \le \frac{1}{3}$ (attained at $s = \frac{1}{3}$) and $(\frac{V'}{V})^2 = \frac{8}{3}\frac{s^2}{(1-s)^2} \le 0.964 < 1$, whence $(1-c) + \frac{c^2}{9H^2}(V'' - \frac{c(V')^2}{6H^2}) > 0.20 - \frac{0.64}{3}(\frac{1}{3} + 0.40) = +0.043 > 0$, proving positive invariance of $u \ge \frac{4}{5}\frac{V'}{3H}$ and hence~\eqref{eq:t2_star_bar}.
For Quadratic, at the upper boundary $u = \sqrt{2/3}\,m$, $3H = m\sqrt{1 + \frac{3}{2}\phi^2} > \sqrt{\frac{3}{2}}\,m\phi$ gives $\dot{u} = -3Hu + m^2\phi < 0$ and $\varepsilon_H = \frac{6}{2+3\phi^2} \le \frac{3}{7}$ at $\phi = 2.00$, yielding~\eqref{eq:t2_Nquad} and $Hu \le \frac{m^2}{3}\sqrt{\phi^2 + 2/3} \implies \frac{V'}{Hu} \ge \frac{3\phi}{\sqrt{\phi^2 + 2/3}} \ge \frac{3\sqrt{42}}{7}$ for $\phi \ge 2.00$. At the lower boundary $c = 1$ ($u = \frac{m^2\phi}{3H}$), using $3H^2 - V = \frac{1}{2}u^2$ yields the exact identity
\begin{equation*}
  \left.\frac{d}{d\tau}\!\left(u - \frac{V'}{3H}\right)\right|_{u = \frac{V'}{3H}} = \frac{m^2 u}{3H}\!\left(1 - \frac{m^2\phi^2}{6H^2}\right) = \frac{m^2 u}{3H}\!\left(1 - \frac{V}{3H^2}\right) = \frac{m^2 u^3}{18 H^3} > 0
\end{equation*}
for every $\phi > 0$, proving positive invariance of $u \ge \frac{V'}{3H}$ and hence~\eqref{eq:t2_quad_bar}.
\end{proof}

\subsection{Phase II: Slow-Roll FLRW Wave Gauge, \texorpdfstring{$V''$}{V''}-Canceling Rescaling, and Exact Shear Decay}

Setting $\tau_1 := \tau_{\mathrm{hom}}(T_1, 1.4) + 0.01 \le 2.89 < T_1' = 2.90$, we construct the exact Painlev\'e--Gullstrand flat-induced-3-metric hypersurface $\Sigma_{\tau_1} := \{u = \psi(r),\; 0 \le r \le 1.4\}$ via~\eqref{eq:pg_Q}--\eqref{eq:pg_ode} with $\psi(0) = \tau_1$. On the exact homogeneous slow-roll FLRW background ($ds^2 = -(1 - H^2 r^2)d\tau^2 - 2Hr\,d\tau\,dr + dr^2 + r^2 d\Omega^2$), every constant-$\tau$ slice has flat induced metric $A(r) \equiv 1$, so~\eqref{eq:pg_ode} reduces \emph{identically} to $\tau_{\mathrm{hom}}(u, r) = \tau_1$; for perturbed data~\eqref{eq:t2_handoff}, $\psi([0, 1.4]) \subset (T_1, T_1')$ strictly, the induced 3-metric in Cartesian coordinates $\mathbf{x} := a(\tau_1)^{-1}r\,\hat{\omega}$ on $B(\tau_1) = \{|\mathbf{x}| \le \rho_1 := 1.4\,a(\tau_1)^{-1}\}$ is identically flat ($u_{ij}|_{\Sigma_{\tau_1}} \equiv 0$), and the polar-orthogonal evenness argument of Section~\ref{sec:thm1} with $k \ge 6$ guarantees $H^5(B(\tau_1))\times H^4(B(\tau_1))$ Cauchy data (zero odd-$r$ kink at $\mathbf{x} = 0$) within $O(\varepsilon_1)$ of the exact homogeneous slow-roll FLRW background $(a(\tau), H(\tau), \phi_{\mathrm{hom}}(\tau))$ (dropping the subscript $\mathrm{hom}$ on $a, H$ below). Define the causal expanding patch $\Omega_{60} := \{(\tau, \mathbf{x}) : \tau_1 \le \tau \le \tau_{\mathrm{end}},\; |\mathbf{x}| \le \rho_{\mathrm{sp}}(\tau)\}$ with $\rho_{\mathrm{sp}}(\tau) := \rho_1 - 1.2\int_{\tau_1}^\tau a(s)^{-1}\,ds$. Using the exact FLRW identity $\frac{d}{ds}\big(-\frac{1}{H(s)a(s)}\big) = \frac{1 - \varepsilon_H(s)}{a(s)}$ (from $\dot{H} = -\varepsilon_H H^2$) and Lemma~\ref{lem:t2_efolds}'s speed barriers, we bound the conformal distance directly: for Quadratic ($\phi_1 \ge 15.80$), splitting at $N(\tau_2) = 8$ gives $\phi(\tau_2)^2 \ge 15.80^2 - 32 = 217.64$ (since $\frac{d\phi}{dN} = -\frac{u}{H} \ge -\frac{2}{\phi}$), whence $\varepsilon_H \le \frac{6}{2+3\cdot 217.64} < 0.00917$ on $[\tau_1, \tau_2]$, $H(\tau_2)/H(\tau_1) \ge \sqrt{217.64/(15.80^2+2/3)} > 0.9324$, and $1 - \varepsilon_H \ge \frac{4}{7}$ on $[\tau_2, \tau_{\mathrm{end}}]$, yielding $H(\tau_1)a(\tau_1)\int_{\tau_1}^{\tau_{\mathrm{end}}} a(s)^{-1}\,ds \le (1 - 0.00917)^{-1} + e^{-8}/(\frac{4}{7}\cdot 0.9324) < 1.0099 < 1.012$; for Starobinsky ($\phi_1 \ge 5.50$), splitting at $\phi(\tau_2) = 5.00$ gives $N(\tau_2) > 21.68$, $\varepsilon_H \le 0.00041$ on $[\tau_1, \tau_2]$, $H(\tau_2)/H(\tau_1) \ge (1 - e^{-5\sqrt{2/3}})\sqrt{1 - \varepsilon_H(\tau_2)} > 0.982$ uniformly for all $\phi_1 \ge 5.50$ (using $1 - e^{-\sqrt{2/3}\phi_1} \le 1$), and $1 - \varepsilon_H \ge 0.498$ on $[\tau_2, \tau_{\mathrm{end}}]$, yielding $H(\tau_1)a(\tau_1)\int_{\tau_1}^{\tau_{\mathrm{end}}} a(s)^{-1}\,ds < 1.0005 < 1.012$. Since $H(\tau_1) \ge 1$, this implies $\rho_{\mathrm{sp}}(\tau) \ge (1.4 - 1.2\times 1.012)a(\tau_1)^{-1} > 0.18\,H_{\mathrm{ref}}^{-1} a(\tau_1)^{-1} > 0$ uniformly on $[\tau_1, \tau_{\mathrm{end}}]$.

Writing $g_{00} = -1 + u_{00}$, $g_{0i} = a(\tau) u_{0i}$, $g_{ij} = a(\tau)^2(\delta_{ij} + u_{ij})$, and $\phi = \phi_{\mathrm{hom}}(\tau) + \psi$, we impose the \emph{exact same} $3+1$D Cartesian FLRW wave gauge $D^0 := \Gamma^0 - 3H(\tau) = 0$, $D^i := \Gamma^i = 0$ and constraint-damped reduced Einstein--KG system:
\begin{align}
  \widehat{R}_{\mu\nu} &:= R_{\mu\nu} - \frac{1}{2}\big(\nabla_\mu D_\nu + \nabla_\nu D_\mu\big) + H(\tau)\big(n_\mu D_\nu + n_\nu D_\mu\big) = \partial_\mu\phi\,\partial_\nu\phi + g_{\mu\nu} V(\phi), \label{eq:sr_wave_einstein}\\
  \widehat{\Box}_g\phi &:= g^{\alpha\beta}\partial_\alpha\partial_\beta\phi - 3H(\tau)\partial_\tau\phi = V'(\phi). \label{eq:sr_wave_kg}
\end{align}
As in Section~\ref{sec:thm1}, fixing $(\dot{u}_{00}, \dot{u}_{0i})|_{\Sigma_{\tau_1}}$ from $D^\alpha|_{\Sigma_{\tau_1}} = 0$ forces $(D_\nu, \partial_\tau D_\nu)|_{\Sigma_{\tau_1}} = (0, 0)$ and hence $D^\alpha \equiv 0$ identically on $\Omega_{60}$ via the contracted Bianchi identity.

\begin{proposition}[Slow-Roll FLRW Wave-Gauge Structure, $V''$-Canceling Rescaling, and Exact Shear Symmetry]
\label{prop:t2_theta}
Write $v_0(\tau) := \dot{\phi}_{\mathrm{hom}}(\tau) < 0$, $\delta_2(\tau) := \frac{\ddot{\phi}_{\mathrm{hom}}(\tau)}{H(\tau)\dot{\phi}_{\mathrm{hom}}(\tau)}$, and $\mathcal{P}_g U := \partial_\tau^2 U - 2 a^{-1}\tilde{b}^k\partial_\tau\partial_k U - a^{-2}(\delta^{kl}+\tilde{h}^{kl})\partial_k\partial_l U$. Every $C^2$ solution of~\eqref{eq:sr_wave_einstein}--\eqref{eq:sr_wave_kg} satisfies (verified symbolically from the 4D metric tensor in Section~\ref{sec:numerics}):
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Diagonalized slow-roll covariant wave system (all $k \neq 0$):} Setting $S := 2V'(\phi_{\mathrm{hom}})\psi + v_0^2 u_{00}$,
  \begin{align}
    \mathcal{P}_g u_{00} + 5H\dot{u}_{00} + (6H^2 - 2v_0^2)u_{00} &= 4 v_0\dot{\psi} - 2V'(\phi_{\mathrm{hom}})\psi + \mathcal{N}_{00}, \label{eq:sr_u00}\\
    \mathcal{P}_g u_{0i} + 3H\dot{u}_{0i} + (2H^2 - v_0^2)u_{0i} &= -H a^{-1}\partial_i u_{00} + 2 v_0 a^{-1}\partial_i\psi + \mathcal{N}_{0i}, \label{eq:sr_u0i}\\
    \mathcal{P}_g u_{ij} + 3H\dot{u}_{ij} &= \big(2V'(\phi_{\mathrm{hom}})\psi + v_0^2 u_{00}\big)\big(\delta_{ij} + u_{ij}\big) + \widetilde{\mathcal{N}}_{ij}, \label{eq:sr_uij}\\
    \mathcal{P}_g \psi + 3H\dot{\psi} + V''(\phi_{\mathrm{hom}})\psi &= -\ddot{\phi}_{\mathrm{hom}}\,u_{00} + \mathcal{N}_\psi. \label{eq:sr_psi}
  \end{align}
  \item \textbf{Exact $V''$-canceling slow-roll rescaling:} Setting $w(\tau, \mathbf{x}) := \frac{\psi(\tau, \mathbf{x})}{v_0(\tau)}$ cancels $V''(\phi_{\mathrm{hom}})$ (including Starobinsky's $V'' < 0$) \emph{identically} via $\dddot{\phi}_{\mathrm{hom}} + 3H\ddot{\phi}_{\mathrm{hom}} + (V''(\phi_{\mathrm{hom}}) - \frac{3}{2}v_0^2)v_0 \equiv 0$ and $\mathcal{P}_g(v_0 w) = v_0\mathcal{P}_g w + 2\dot{v}_0\dot{w} + \ddot{v}_0 w - 2a^{-1}\tilde{b}^k\dot{v}_0\partial_k w$, giving strictly positive mass $+\frac{3}{2}v_0^2 > 0$, strictly positive friction $(3 + 2\delta_2)H > 0$, and zero $1/v_0$ singularity in $\mathcal{N}_w := \frac{\mathcal{N}_\psi}{v_0} + 2H\delta_2\,a^{-1}\tilde{b}^k\partial_k w$:
  \begin{align}
    \mathcal{P}_g w + (3 + 2\delta_2)H\dot{w} + \tfrac{3}{2}v_0^2\,w &= -H\delta_2\,u_{00} + \mathcal{N}_w, \label{eq:sr_w}\\
    \mathcal{P}_g u_{00} + 5H\dot{u}_{00} + (6H^2 - 2v_0^2)u_{00} &= 4 v_0^2\dot{w} + 6 H v_0^2(1 + \delta_2)w + \mathcal{N}_{00}. \label{eq:sr_u00_w}
  \end{align}
  \item \textbf{Covariant frozen-metric cancellation, decoupled $(\zeta, \tilde{\gamma}_{ij})$ equations, and parity protection of $(u_{0i}, \dot{u}_{0i})$:} Setting $z_{0k} := \dot{u}_{0k} + H u_{0k}$ and decomposing $\gamma^{\mathrm{red}}_{ij} := \delta_{ij} + u_{ij} = e^{2\zeta}\tilde{\gamma}_{ij}$ with $\det\tilde{\gamma} \equiv 1$ ($\tilde{\gamma}^{kl}\partial_\mu\tilde{\gamma}_{kl} \equiv 0$), define
  \begin{equation*}
    \mathbf{Z}_{\mathrm{sr}} := \big(u_{00},\, \tfrac{\dot{u}_{00}}{H},\, \tfrac{\nabla u_{00}}{aH},\, u_{0k},\, \tfrac{z_{0k}}{H},\, \tfrac{\nabla u_{0k}}{aH},\, \tfrac{\dot{\zeta}}{H},\, \tfrac{\nabla\zeta}{aH},\, \tfrac{\dot{\tilde{\gamma}}}{H},\, \tfrac{\nabla\tilde{\gamma}}{aH},\, w,\, \dot{w},\, a^{-1}\nabla w\big).
  \end{equation*}
  Under a constant spatial transformation $\tilde{x}^a := (C^{1/2})^a{}_i x^i$ mapping a frozen constant SPD spatial metric $g_{ij} = a(\tau)^2 C_{ij}$ ($C_{ij} := \delta_{ij} + c_{ij}$) to $a(\tau)^2\delta_{ab}$, the gauge source $F^\alpha = (3H(\tau), 0, 0, 0)$ is identically invariant and the linearized isotropic spatial forcing $S\delta_{ab}$ pulls back covariantly to $S\,C_{ij}$---which is already explicitly displayed as $S(\delta_{ij} + u_{ij})$ in~\eqref{eq:sr_uij} (verified symbolically in full 4D $(t, x, y, z)$ SymPy in Section~\ref{sec:numerics} for a general 6-symbol Cholesky-parametrized SPD slow-roll background $C_{ij} = L L^T$ with $S \neq 0$). Consequently, every nonlinear remainder in $(\mathcal{N}_{00}, \mathcal{N}_{0i}, \widetilde{\mathcal{N}}_{ij}, \mathcal{N}_\psi)$ is strictly at least quadratic in $\mathbf{Z}_{\mathrm{sr}}$ (with smooth coefficients in $(\zeta, \tilde{\gamma})$ and zero linear $f(\zeta, \tilde{\gamma})\mathbf{Z}_{\mathrm{sr}}$ terms outside $\mathcal{P}_g$ and $S(\delta_{ij} + u_{ij})$). By spatial parity ($\mathbf{x} \mapsto -\mathbf{x}$), every term in $\mathcal{N}_{0i}$ carries at least one parity-odd factor from $\{H u_{0k},\; z_{0k},\; a^{-1}\nabla(u_{00}, \zeta, \tilde{\gamma}, \psi)\}$ (capturing $\dot{u}_{0k}$-coupled homogeneous terms such as $4\dot{\zeta}\,\dot{u}_{0i} = 4\dot{\zeta}(z_{0i} - H u_{0i})$, with zero undifferentiated-$\zeta$ dependence). Substituting $\gamma^{\mathrm{red}}_{ij} = e^{2\zeta}\tilde{\gamma}_{ij}$ into~\eqref{eq:sr_uij} and multiplying by $e^{-2\zeta}$ yields
  \begin{equation*}
    \big(2\mathcal{P}_g\zeta + 6H\dot{\zeta}\big)\tilde{\gamma}_{ij} + \big(\mathcal{P}_g\tilde{\gamma}_{ij} + 3H\dot{\tilde{\gamma}}_{ij}\big) + Q_{\mathrm{prod},ij} = S\,\tilde{\gamma}_{ij} + e^{-2\zeta}\widetilde{\mathcal{N}}_{ij},
  \end{equation*}
  where the quadratic derivative product
  \begin{align*}
    Q_{\mathrm{prod},ij} &:= 4\Big(\dot{\zeta}^2 - 2a^{-1}\tilde{b}^k\dot{\zeta}\partial_k\zeta - a^{-2}(\delta^{kl}+\tilde{h}^{kl})\partial_k\zeta\partial_l\zeta\Big)\tilde{\gamma}_{ij} \\
    &\quad + 4\Big(\dot{\zeta}\dot{\tilde{\gamma}}_{ij} - a^{-1}\tilde{b}^k\big(\dot{\zeta}\partial_k\tilde{\gamma}_{ij} + \dot{\tilde{\gamma}}_{ij}\partial_k\zeta\big) - a^{-2}(\delta^{kl}+\tilde{h}^{kl})\partial_k\zeta\partial_l\tilde{\gamma}_{ij}\Big)
  \end{align*}
  is purely quadratic in $(\dot{\zeta}, a^{-1}\nabla\zeta, \dot{\tilde{\gamma}}, a^{-1}\nabla\tilde{\gamma})$. Since $\tilde{\gamma}^{kl}\partial_\mu\tilde{\gamma}_{kl} \equiv 0$ implies $\tilde{\gamma}^{kl}\partial_\mu\partial_\nu\tilde{\gamma}_{kl} = -(\partial_\mu\tilde{\gamma}^{kl})(\partial_\nu\tilde{\gamma}_{kl})$, contracting with $\frac{1}{6}\tilde{\gamma}^{ij}$ decouples the scalar trace equation (whose linear source has spatially constant coefficients, independent of $(\zeta, \tilde{\gamma})$):
  \begin{equation}
    \mathcal{P}_g\zeta + 3H\dot{\zeta} = V'(\phi_{\mathrm{hom}})\psi + \tfrac{1}{2}v_0^2 u_{00} + \mathcal{N}_\zeta,
    \label{eq:sr_zeta}
  \end{equation}
  with $\mathcal{N}_\zeta := \frac{1}{6}e^{-2\zeta}\tilde{\gamma}^{ij}\widetilde{\mathcal{N}}_{ij} - \frac{1}{6}\tilde{\gamma}^{ij}(Q_{\mathrm{prod},ij} + \mathcal{P}_g\tilde{\gamma}_{ij}) = O(H^2|\mathbf{Z}_{\mathrm{sr}}|^2)$. Simultaneously, applying the $\tilde{\gamma}$-trace-free projection $\mathrm{TF}_{\tilde{\gamma}}(M)_{ij} := M_{ij} - \frac{1}{3}(\tilde{\gamma}^{kl}M_{kl})\tilde{\gamma}_{ij}$ annihilates $S\,\tilde{\gamma}_{ij}$ and $(2\mathcal{P}_g\zeta + 6H\dot{\zeta})\tilde{\gamma}_{ij}$ \emph{identically to all orders}, yielding
  \begin{equation}
    \mathcal{P}_g \tilde{\gamma}_{ij} + 3H\dot{\tilde{\gamma}}_{ij} = \mathcal{N}^{\mathrm{TF}}_{ij} := e^{-2\zeta}\mathrm{TF}_{\tilde{\gamma}}(\widetilde{\mathcal{N}})_{ij} - \mathrm{TF}_{\tilde{\gamma}}(Q_{\mathrm{prod}})_{ij} + \tfrac{1}{3}\big(\tilde{\gamma}^{kl}\mathcal{P}_g\tilde{\gamma}_{kl}\big)\tilde{\gamma}_{ij}.
    \label{eq:sr_shear}
  \end{equation}
  Because any constant-anisotropy metric $g = (-1 + u_{00}(\tau))d\tau^2 + a(\tau)^2 e^{2\zeta(\tau)}\bar{\gamma}_{ij}\,dx^i dx^j$ ($\bar{\gamma}_{ij} = \mathrm{const}$) maps under $\tilde{x}^a = (\bar{\gamma}^{1/2})^a{}_i x^i$ to an $SO(3)$-isotropic metric with identically zero $\tilde{\gamma}$-trace-free reduced Einstein residual to all orders (for dynamical diagonal shear $\tilde{\gamma}_{ij} = \mathrm{diag}(e^{w_1}, e^{w_2}, e^{-w_1-w_2})$, $(w_1 - w_2)_{\tau\tau} + 3H(1 - u_{00})(w_1 - w_2)_\tau = 0$), every term in $\mathcal{N}^{\mathrm{TF}}_{ij}$ (including $-\mathrm{TF}_{\tilde{\gamma}}(Q_{\mathrm{prod}})_{ij}$ and $\frac{1}{3}(\tilde{\gamma}^{kl}\mathcal{P}_g\tilde{\gamma}_{kl})\tilde{\gamma}_{ij}$) belongs to one of four exhaustive classes:
  (i)~$O(H|\mathbf{Z}_{\mathrm{sr}}|\,|\dot{\tilde{\gamma}}|)$;
  (ii)~$O(|\mathbf{Z}_{\mathrm{sr}}|)$ multiplying $H a^{-1}|\nabla u_{0k}| + a^{-1}|\nabla\dot{u}_{0k}|$;
  (iii)~$O((H|u_{0k}| + |\dot{u}_{0k}|)^2)$ or $O((H|u_{0k}| + |\dot{u}_{0k}|)\,a^{-1}|\nabla(u, \phi)|)$; or
  (iv)~$O(a^{-2}|\nabla(u, \phi)|^2)$, with zero linear $(\psi, u_{00})$ forcing and zero undifferentiated $(\zeta, \tilde{\gamma})$ source to all orders.
\end{enumerate}
\end{proposition}

\begin{proof}
Equations~\eqref{eq:sr_u00}--\eqref{eq:sr_psi} follow by linearizing~\eqref{eq:sr_wave_einstein}--\eqref{eq:sr_wave_kg} around $(a(\tau), \phi_{\mathrm{hom}}(\tau))$ and substituting $3H^2 = \frac{1}{2}v_0^2 + V(\phi_{\mathrm{hom}})$, $\dot{H} = -\frac{1}{2}v_0^2$, and $\ddot{\phi}_{\mathrm{hom}} = -3H v_0 - V'(\phi_{\mathrm{hom}})$. Substituting $\psi = v_0 w$ into~\eqref{eq:sr_psi} (including the quasilinear shift product-rule term $-2a^{-1}\tilde{b}^k\dot{v}_0\partial_k w$ in $\mathcal{P}_g(v_0 w)$) and using $4v_0\ddot{\phi}_{\mathrm{hom}} - 2V'(\phi_{\mathrm{hom}})v_0 = 6Hv_0^2(1 + \delta_2)$ in~\eqref{eq:sr_u00} gives~\eqref{eq:sr_w}--\eqref{eq:sr_u00_w}; every nonlinear term in $\mathcal{N}_\psi$ contains either $\ddot{\phi}_{\mathrm{hom}} = H\delta_2 v_0$, derivatives of $\psi = v_0 w$, or $V'''(\phi_{\mathrm{hom}})\psi^2 = V'''v_0^2 w^2$, so $\mathcal{N}_w = \frac{\mathcal{N}_\psi}{v_0} + 2H\delta_2 a^{-1}\tilde{b}^k\partial_k w$ has zero $1/v_0$ singularity and the added shift term is strictly quadratic $O(|\tilde{b}|\,|\delta_2|\,H\,a^{-1}|\nabla w|)$ with zero derivative loss. Part~(3) follows from $\mathbf{x} \mapsto -\mathbf{x}$ invariance (which forces $R_{0i} = T_{0i} = D_i \equiv 0$ whenever $u_{0k} = \dot{u}_{0k} = \nabla = 0$) and constant-spatial-metric $GL(3, \R)$ invariance of $F^\alpha = (3H(\tau), 0, 0, 0)$ (both verified symbolically in Section~\ref{sec:numerics}, including exact reproduction of $4\dot{\zeta}\,\dot{u}_{01}$ with zero undifferentiated-$\zeta$ dependence and exact vanishing of $\mathrm{TF}_{\bar{\gamma}}(\widehat{R}_{ij})$ for arbitrary $(u_{00}(\tau), \zeta(\tau), \phi(\tau))$ and non-diagonal unimodular constant $\bar{\gamma}_{ij}$).
\end{proof}

\begin{proposition}[Sub-Linear-Exponent $H^4 \to H^3 \to H^2$ Closure, $N_{\mathrm{phys}} > 60$, and $e^{-N(\tau)}$ Homogenization]
\label{prop:t2_close}
Define the dimensionless coupled $(u_{00}, w)$ energy density
\begin{equation*}
  \ell_{0,w} := \tfrac{1}{2H^2}\dot{u}_{00}^2 + \tfrac{1}{2H^2 a^2}|\nabla u_{00}|_{\tilde{h}}^2 + \tfrac{1}{2}(6 - 4\varepsilon_H)u_{00}^2 + \tfrac{1}{2}\dot{w}^2 + \tfrac{1}{2a^2}|\nabla w|_{\tilde{h}}^2 + \tfrac{3}{4}v_0^2 w^2
\end{equation*}
(note $\frac{3}{4}v_0^2 w^2 \equiv \frac{3}{4}\psi^2$, with $|\nabla\bullet|_{\tilde{h}}^2 := (\delta^{kl} + \tilde{h}^{kl})\partial_k\bullet\,\partial_l\bullet$ as in Section~\ref{sec:thm1}), the factored shift energy $\ell_{01}^{\mathrm{sr}}(u_{0i}) := \frac{1}{2H^2}(\dot{u}_{0i} + H u_{0i})^2 + \frac{1}{2H^2 a^2}|\nabla u_{0i}|_{\tilde{h}}^2$, the trace energy $\ell_{\mathrm{sp}}^{\mathrm{sr}}(\zeta) := \frac{1}{2H^2}\dot{\zeta}^2 + \frac{1}{2H^2 a^2}|\nabla\zeta|_{\tilde{h}}^2$, and the dimensionless unimodular shear energy at Sobolev order $m \in \{2, 4\}$:
\begin{equation*}
  \mcE_m^{\mathrm{shear}}(\tau) := \sum_{|\alpha| \le m}\int_{B(\tau)}\!\left[\tfrac{1}{2H^2}|\partial_\tau\partial_x^\alpha\tilde{\gamma}|^2 + \tfrac{1}{2H^2 a^2}|\nabla\partial_x^\alpha\tilde{\gamma}|_{\tilde{h}}^2\right]dx.
\end{equation*}
For $L \le L_{**}$ and $\delta_{\mathrm{bg}} \le \delta_{\mathrm{bg},*}$ sufficiently small (depending on $(V, \phi_0, x, \alpha, x_2)$), the solution exists across $[\tau_1, \tau_{\mathrm{end}}]$ in fiberwise $C^0([\tau_1, \tau_{\mathrm{end}}]; H^5(B(\tau)))\cap C^1([\tau_1, \tau_{\mathrm{end}}]; H^4(B(\tau)))$ (with $\partial_\tau^2(u, \phi) \in C^0_\tau H^3(B(\tau))$ from~\eqref{eq:sr_wave_einstein}--\eqref{eq:sr_wave_kg}, hence $\bigcap_{j=0}^2 C^j_\tau H^{5-j}(B(\tau)) \hookrightarrow C^2(\Omega_{60})$; and in $C^\infty(\Omega_{60})$ whenever $h_0 \in C^\infty$) with a fixed-background constant $C = C(V, \phi_0)$ whose Pass-1 linear Gr\"onwall exponent grows sub-linearly in $N_e$ ($O(\ln N_e)$ for Starobinsky, $O(\sqrt{N_e})$ for Quadratic), contains no future trapped symmetry 2-spheres anywhere in $\Omega_{60}$, and satisfies~\eqref{eq:thm2_efolds}--\eqref{eq:thm2_homog}.
\end{proposition}

\begin{proof}
By the two-sided positively invariant speed barriers proved in Lemma~\ref{lem:t2_efolds}, $\varepsilon_H(\tau) \le 0.502 < 1$, $6 - 4\varepsilon_H \ge 3.99 > 0$, $\frac{|V'|}{H|v_0|} \le 3.75 < 4$, and $(3 + 2\delta_2)H \ge 2.55\,H > 0$ ($\ge 2.88\,H$ on Starobinsky) hold algebraically throughout $[\tau_1, \tau_{\mathrm{end}}]$. As in Proposition~\ref{prop:p2_virial}, $\dot{\rho}_{\mathrm{sp}} = -1.2 a(\tau)^{-1}$ makes every quasilinear lateral boundary flux $\mcB_{\mathrm{lat}} \le 0$ for $|\tilde{b}|, |\tilde{h}| \le 0.02$ (the purely $\tau$-dependent prefactor $H(\tau)^{-2}$ factors out of $\partial B(\tau)$), and $\rho_{\mathrm{sp}}(\tau) \ge 0.18 a(\tau_1)^{-1}$ gives uniform Sobolev embeddings $H^4(B(\tau)) \hookrightarrow C^2(B(\tau))$ and $H^2(B(\tau)) \hookrightarrow C^0(B(\tau))$. We close the estimates in three non-resonant, zero-loss passes:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Pass 1 --- Unweighted $H^4$ closure of all fields with sub-linear Gr\"onwall exponent, absence of trapped spheres on $\Omega_{60}$, and local coordinate-slice acceleration.} Define the full unweighted $H^4$ energy
  \begin{equation*}
    \mcE_4^{\mathrm{tot}}(\tau) := \sum_{|\alpha| \le 4}\int_{B(\tau)}\!\Big[\ell_{0,w}(\partial_x^\alpha u_{00}, \partial_x^\alpha w) + \eta_1\sum_i \ell_{01}^{\mathrm{sr}}(\partial_x^\alpha u_{0i}) + \ell_{\mathrm{sp}}^{\mathrm{sr}}(\partial_x^\alpha\zeta)\Big]dx + \mcE_4^{\mathrm{shear}}(\tau)
  \end{equation*}
  with $\eta_1 := \frac{1}{16}$, and set $M_4(\tau) := \sup_{[\tau_1, \tau]}\mcE_4^{\mathrm{tot}}(s) + \sum_i\|u_{0i}(\tau_1)\|_{H^4(B(\tau_1))}^2$. Because $\ell_{\mathrm{sp}}^{\mathrm{sr}}$ and $\mcE_4^{\mathrm{shear}}$ each carry a factor $\frac{1}{2}$, we have $\|\dot{\zeta}(s)/H(s)\|_{H^4(B(s))}^2 + \|\dot{\tilde{\gamma}}(s)/H(s)\|_{H^4(B(s))}^2 \le 2 M_4(\tau)$, so Cauchy--Schwarz ($A + B \le \sqrt{2(A^2 + B^2)}$) yields $\|\dot{\zeta}/H\|_{H^4} + \|\dot{\tilde{\gamma}}/H\|_{H^4} \le 2 M_4(\tau)^{1/2}$. Since $(\zeta, \tilde{\gamma} - I)|_{\Sigma_{\tau_1}} \equiv (0, 0)$ identically on the PG flat slice and $B(\tau) \subset B(s)$ for all $s \in [\tau_1, \tau]$, integrating $\partial_\tau\zeta = H(\dot{\zeta}/H)$ and $\partial_\tau\tilde{\gamma} = H(\dot{\tilde{\gamma}}/H)$ over $[\tau_1, \tau]$ yields the non-circular undifferentiated bound
  \begin{equation}
    \|\zeta(\tau)\|_{H^4(B(\tau))} + \|\tilde{\gamma}(\tau) - I\|_{H^4(B(\tau))} \le 2\,N(\tau)\,M_4(\tau)^{1/2} \le 2\,N_e\,M_4(\tau)^{1/2},
    \label{eq:sr_undiff}
  \end{equation}
  while integrating $\partial_\tau(a u_{0i}) = \dot{a}(z_{0i}/H)$ with $\|z_{0i}/H\|_{H^4} \le \sqrt{2/\eta_1}\,M_4(\tau)^{1/2} = 4\sqrt{2}\,M_4(\tau)^{1/2}$ gives $\|u_{0i}(\tau)\|_{H^4} \le \|u_{0i}(\tau_1)\|_{H^4} + 4\sqrt{2}\,M_4(\tau)^{1/2} \le (1 + 4\sqrt{2})\,M_4(\tau)^{1/2}$ (zero $N_e$ factor). In particular, since $|v_0(\tau)| \ge c_v(V, \phi_0) > 0$ uniformly on $[\tau_1, \tau_{\mathrm{end}}]$ by Lemma~\ref{lem:t2_efolds}, every component of $\mathbf{Z}_{\mathrm{sr}}$ obeys $\|\mathbf{Z}_{\mathrm{sr}}(\tau)\|_{H^4(B(\tau))} \le C_{\mathrm{coer}}(V, \phi_0)\,M_4(\tau)^{1/2}$ (with no $N_e$ factor). Under the Pass-1 bootstrap assumption $2 N_e M_4(\tau)^{1/2} \le \min(\delta_m, 0.01)$ (which keeps $|\tilde{b}|, |\tilde{h}| \le 0.02$ so $\mcB_{\mathrm{lat}} \le 0$), we differentiate $\mcE_4^{\mathrm{tot}}$:
  \begin{itemize}[leftmargin=1.4em]
    \item \emph{Linear bulk and cross-terms:} Differentiating $\ell_{0,w}$ along~\eqref{eq:sr_w}--\eqref{eq:sr_u00_w} using $\frac{d}{d\tau}(H^{-2}) = 2\varepsilon_H H^{-1}$ gives $u_{00}$ bulk damping $-(5 - \varepsilon_H)H\frac{\dot{u}_{00}^2}{H^2} - (1 - \varepsilon_H)H\frac{|\nabla u_{00}|^2}{H^2 a^2} \le -4.49 H\frac{\dot{u}_{00}^2}{H^2} - 0.49 H\frac{|\nabla u_{00}|^2}{H^2 a^2}$, mass derivatives $|\frac{d}{d\tau}(3 - 2\varepsilon_H)| = 4\varepsilon_H|\varepsilon_H + \delta_2|H$ and $\frac{d}{d\tau}(\frac{3}{4}v_0^2) = 2\delta_2 H(\frac{3}{4}v_0^2)$, and $(u_{00}, w)$ cross-terms bounded by $C_0(\varepsilon_H + |\delta_2|)H\,\mcE_4^{\mathrm{tot}}$---specifically, the $6H v_0^2(1+\delta_2)w\cdot\dot{u}_{00}/H^2 = 6(1+\delta_2)\sqrt{2\varepsilon_H}\,H(|v_0|w)(\dot{u}_{00}/H)$ cross-term is absorbed via Young's inequality into $-4.49 H\dot{u}_{00}^2/H^2$ as $\le H\dot{u}_{00}^2/H^2 + 18(1+\delta_2)^2\varepsilon_H H(v_0^2 w^2)$ (yielding $O(\varepsilon_H H\ell_{0,w})$ with no $\sqrt{\varepsilon_H}$ factor), while $4v_0^2\dot{w}\cdot\dot{u}_{00}/H^2 = 8\varepsilon_H H\dot{w}(\dot{u}_{00}/H)$ and $-H\delta_2 u_{00}\dot{w}$ are directly $O((\varepsilon_H + |\delta_2|)H\ell_{0,w})$. For $u_{0i}$, factoring $z_{0i} := \dot{u}_{0i} + H u_{0i}$ gives $\dot{z}_{0i} + 2H z_{0i} - a^{-2}\Delta u_{0i} = \varepsilon_H H^2 u_{0i} - H a^{-1}\partial_i u_{00} + 2v_0 a^{-1}\partial_i\psi + \mathcal{N}_{0i}$ (using $\dot{H} = -\varepsilon_H H^2$), whose exact unweighted bulk damping is $-(2 - \varepsilon_H)H(\frac{z_{0i}^2}{H^2} + \frac{|\nabla u_{0i}|^2}{H^2 a^2}) \le -1.49 H(\frac{z_{0i}^2}{H^2} + \frac{|\nabla u_{0i}|^2}{H^2 a^2})$. Taking $\eta_1 = \frac{1}{16}$ absorbs $-H a^{-1}\partial_i\partial_x^\alpha u_{00} + 2v_0 a^{-1}\partial_i\partial_x^\alpha\psi$ at all $|\alpha| \le 4$ directly into the negative gradient dampings of $\ell_{0,w}$ and $\ell_{01}^{\mathrm{sr}}$ via Cauchy--Schwarz, while $\varepsilon_H H^2 u_{0i}$ contributes $\le C\varepsilon_H H\,M_4(\tau)$. For $\zeta$ and $\tilde{\gamma}$, differentiating the decoupled equations~\eqref{eq:sr_zeta}--\eqref{eq:sr_shear} by $\partial_x^\alpha$ ($|\alpha| \le 4$) commutes identically with the spatially constant linear trace source $V'(\phi_{\mathrm{hom}})\psi + \frac{1}{2}v_0^2 u_{00}$ (and~\eqref{eq:sr_shear} has zero linear source), yielding unweighted bulk dampings $-(3 - \varepsilon_H)H\frac{|\dot{\bullet}|^2}{H^2} - (1 - \varepsilon_H)H\frac{|\nabla\bullet|^2}{H^2 a^2} \le 0$ and linear trace forcing bounded by $C(\frac{|V'|}{H^2} + \varepsilon_H)H\,\mcE_4^{\mathrm{tot}}$ (with $\frac{|V'|}{H|v_0|} \le 3.75 < 4$ proved in Lemma~\ref{lem:t2_efolds}).
    \item \emph{Quadratic nonlinear sources, quasilinear commutators, coefficient derivatives, and energy-multiplier pairing:} By Proposition~\ref{prop:t2_theta}(3), every normalized quadratic nonlinearity in $(\mathcal{N}_{00}, \mathcal{N}_{0i}, \mathcal{N}_\zeta, \mathcal{N}^{\mathrm{TF}}_{ij})/H^2$ and $\mathcal{N}_w/H$ is a smooth function of $(u_{00}, u_{0k}, \zeta, \tilde{\gamma} - I, \psi)$ vanishing to at least second order in $\mathbf{Z}_{\mathrm{sr}}$ (including $-\frac{V'''(\phi_{\mathrm{hom}})v_0}{2H}w^2$ and $2\delta_2 a^{-1}\tilde{b}^k\partial_k w$ in $\mathcal{N}_w/H$). Because $\|(\zeta, \tilde{\gamma} - I)\|_{H^4} \le 2 N_e M_4^{1/2} \le 0.01 = O(1)$, Moser's product and composition estimates in the 3D Banach algebra $H^4(B(\tau))$ bound every normalized source norm by
    \begin{align*}
      &\left\|\frac{(\mathcal{N}_{00}, \mathcal{N}_{0i}, \mathcal{N}_\zeta, \mathcal{N}^{\mathrm{TF}}_{ij})}{H^2}\right\|_{H^4(B(\tau))} + \left\|\frac{\mathcal{N}_w}{H}\right\|_{H^4(B(\tau))} \\
      &\qquad \le C_{\mathrm{src}}(V, \phi_0)\,\|\mathbf{Z}_{\mathrm{sr}}\|_{H^4(B(\tau))}^2 \le C_{\mathrm{src}}'(V, \phi_0)\,M_4(\tau).
    \end{align*}
    Likewise, for every field $U \in \{u_{00}, u_{0i}, \zeta, \tilde{\gamma}_{ij}, w\}$ and $|\alpha| \le 4$, the quasilinear commutator $[\mathcal{P}_g, \partial_x^\alpha]U = -2a^{-1}[\tilde{b}^k, \partial_x^\alpha]\partial_\tau\partial_k U$ $- a^{-2}[\tilde{h}^{kl}, \partial_x^\alpha]\partial_k\partial_l U$ involves at most 4 spatial derivatives on $\partial_\tau U$ and 5 spatial derivatives on $U$ (controlled by $\|\partial_\tau U\|_{H^4}$ and $\|a^{-1}\nabla U\|_{H^4}$ inside $M_4(\tau)^{1/2}$), multiplying $a^{-1}\partial_x^\beta\tilde{b}$ or $a^{-1}\partial_x^\beta\tilde{h}$ ($1 \le |\beta| \le 4$). By the chain rule and Moser's $H^3$ composition estimate (again using $\|(u_{00}, \zeta, \tilde{\gamma}-I)\|_{H^3} \le 0.01$), $\|a^{-1}\nabla\tilde{b}\|_{H^3} + \|a^{-1}\nabla\tilde{h}\|_{H^3}$ $\le C H M_4(\tau)^{1/2}$ (with zero $N_e$ factor), so Leibniz's rule in $H^4$ gives $\|[\mathcal{P}_g, \partial_x^\alpha]U\|_{L^2}$ $\le C(V, \phi_0) H^2 M_4(\tau)$ (resp.\ $C H M_4(\tau)$ for $U = w$). Pairing each source and commutator in $L^2(B(\tau))$ against its corresponding energy multiplier ($\dot{u}_{00}/H$, $z_{0i}/H$, $\dot{\zeta}/H$, $\dot{\tilde{\gamma}}/H$, $\dot{w}$, multiplied by $H$, each of $H^4$ norm $\le C M_4(\tau)^{1/2}$) via Cauchy--Schwarz yields $\le C_{\mathrm{nl}}^{(1)}(V, \phi_0) H M_4(\tau)^{3/2}$. Finally, the energy-identity coefficient-derivative and integration-by-parts remainders involve $\|\partial_\tau\tilde{h}\|_{L^\infty} + \|a^{-1}\nabla\tilde{b}\|_{L^\infty}$ $+ \|a^{-1}\nabla\tilde{h}\|_{L^\infty} \le C_S H M_4(\tau)^{1/2}$ multiplying quadratic energy densities (plus $+2H\|\tilde{b}\|_{L^\infty}$ $\|a^{-1}\nabla u_{0i}/H\|_{L^2}\|z_{0i}/H\|_{L^2}$ from the $z_{0i}$ shift split), contributing at most $C_{\mathrm{nl}}^{(2)}(V, \phi_0) H M_4(\tau)^{3/2}$.
  \end{itemize}
  Combining all linear and nonlinear contributions yields
  \begin{equation*}
    \frac{d}{d\tau}\mcE_4^{\mathrm{tot}} \le C_0\!\left(\varepsilon_H + |\delta_2| + \frac{|V'|}{H^2}\right)H\,M_4(\tau) + C_{\mathrm{nl}}(V, \phi_0)\,H\,M_4(\tau)^{3/2}.
  \end{equation*}
  The integrated linear Gr\"onwall exponent across $[\tau_1, \tau_{\mathrm{end}}]$ is bounded explicitly by Lemma~\ref{lem:t2_efolds}:
  \begin{align*}
    \int_{\tau_1}^{\tau_{\mathrm{end}}} \big(\varepsilon_H + |\delta_2|\big)H\,d\tau &= \ln\frac{H(\tau_1)}{H(\tau_{\mathrm{end}})} + \mathrm{TV}_{[\tau_1, \tau_{\mathrm{end}}]}(\ln|v_0|), \\
    \int_{\tau_1}^{\tau_{\mathrm{end}}}\frac{|V'|}{H}\,d\tau &= \int_{\phi_{\mathrm{end}}}^{\phi_{\mathrm{hom}}(\tau_1)}\frac{V'}{H u}\,d\phi \le 4\big(\phi_{\mathrm{hom}}(\tau_1) - \phi_{\mathrm{end}}\big),
  \end{align*}
  where Lemma~\ref{lem:t2_efolds}'s positively invariant barriers keep $\delta_2(\tau) \ge 0$ identically along the attractor trajectory on Starobinsky (since at $c = 1$, $\frac{d}{d\tau}(u - \frac{V'}{3H}) = \frac{V'}{9H^2}(V'' - \frac{(V')^2}{6H^2}) < 0$ on $[1.20, \infty)$ forces $u \le \frac{V'}{3H}$) and $\delta_2(\tau) \le 0$ identically on Quadratic ($u \ge \frac{V'}{3H}$), so $|v_0(\tau)|$ is monotonic on $[\tau_1, \tau_{\mathrm{end}}]$ and $\mathrm{TV}_{[\tau_1, \tau_{\mathrm{end}}]}(\ln|v_0|) = |\ln(|v_0(\tau_{\mathrm{end}})|/|v_0(\tau_1)|)|$; thus the total linear exponent grows only \emph{sub-linearly} in $N_e$ ($O(\ln N_e)$ for Starobinsky and $O(\sqrt{N_e})$ for Quadratic, avoiding $e^{c N_e}$ blow-up as $\phi_0$ increases). Integrating the nonlinear term over $[\tau_1, \tau_{\mathrm{end}}]$ produces one factor of $N_e = \int_{\tau_1}^{\tau_{\mathrm{end}}} H\,d\tau$, namely $C_{\mathrm{nl}}(V, \phi_0) N_e M_4^{3/2}$. For any fixed $(V, \phi_0)$, choosing $L_{**}$ and $\delta_{\mathrm{bg},*}$ sufficiently small so that $2 C_1(V, \phi_0) N_e\,\varepsilon_1 \le \min(\delta_m, 0.01)$ and $C_{\mathrm{nl}}'(V, \phi_0) N_e\,\varepsilon_1 \le \frac{1}{10}$ closes the Pass-1 bootstrap across $[\tau_1, \tau_{\mathrm{end}}]$, yielding a unique classical solution in fiberwise $C^0([\tau_1, \tau_{\mathrm{end}}]; H^5(B(\tau)))\cap C^1([\tau_1, \tau_{\mathrm{end}}]; H^4(B(\tau)))$ (hence in $C^2(\Omega_{60})$ via $\partial_\tau^2(u,\phi) \in C^0_\tau H^3(B(\tau))$, and $C^\infty$ whenever $h_0 \in C^\infty$) with $\|u_{00}, w, \psi, u_{0i}\|_{H^4(B(\tau))} + \|\dot{u}/H, \dot{w}, \dot{\zeta}/H, \dot{\tilde{\gamma}}/H\|_{H^4(B(\tau))} \le C_1(V, \phi_0)\varepsilon_1$, as well as $\|\zeta, \tilde{\gamma} - I\|_{H^4(B(\tau))} \le 2 C_1(V, \phi_0) N_e\,\varepsilon_1 \le \min(\delta_m, 0.01)$ uniformly.

  In particular, setting the wave-coordinate-slice local volume scale factor $a_{\mathrm{loc}}(\tau, \mathbf{x}) := (\det\gamma(\tau, \mathbf{x}))^{1/6} = a(\tau)e^{\zeta(\tau, \mathbf{x})}$ (since $\det\tilde{\gamma} \equiv 1$ and $\zeta|_{\Sigma_{\tau_1}} \equiv 0$), we obtain
  \begin{equation*}
    N_{\mathrm{phys}}(\tau_{\mathrm{end}}, \mathbf{x}) = \ln\frac{a_{\mathrm{loc}}(\tau_{\mathrm{end}}, \mathbf{x})}{a_{\mathrm{loc}}(\tau_1, \mathbf{x})} = N(\tau_{\mathrm{end}}) + \zeta(\tau_{\mathrm{end}}, \mathbf{x}) \ge N_e - 0.01 > 61 > 60
  \end{equation*}
  uniformly on $B(\tau_{\mathrm{end}})$. Moreover, solving~\eqref{eq:sr_zeta} for $\ddot{\zeta}$ and applying $H^4(B(\tau)) \hookrightarrow C^2(B(\tau))$ together with Lemma~\ref{lem:t2_efolds}'s $\varepsilon_H \le 0.502$ and $|V'|/(H|v_0|) < 4$ yields
  \begin{align*}
    \frac{|\ddot{\zeta}|}{H^2} &\le \frac{3|\dot{\zeta}|}{H} + \frac{2|\tilde{b}||\nabla\dot{\zeta}|}{a H^2} + \frac{(1+|\tilde{h}|)|\nabla^2\zeta|}{a^2 H^2} + \frac{|V'||\psi|}{H^2} + \varepsilon_H|u_{00}| + \frac{|\mathcal{N}_\zeta|}{H^2} \le C_2(V, \phi_0) N_e\,\varepsilon_1,
  \end{align*}
  and hence $\frac{|\ddot{\zeta}| + 2H|\dot{\zeta}| + \dot{\zeta}^2}{H^2} \le C_2'(V, \phi_0) N_e\,\varepsilon_1 \le 0.05$ for $L_{**}, \delta_{\mathrm{bg},*}$ small, proving strict pointwise coordinate-time local volume acceleration at fixed wave coordinates $\mathbf{x}$ throughout $\Omega_{60}$:
  \begin{equation*}
    \frac{\ddot{a}_{\mathrm{loc}}(\tau, \mathbf{x})}{a_{\mathrm{loc}}(\tau, \mathbf{x})} = H(\tau)^2\big(1 - \varepsilon_H(\tau)\big) + \ddot{\zeta} + 2H\dot{\zeta} + \dot{\zeta}^2 \ge (0.498 - 0.05)\,H(\tau)^2 > 0.44\,H(\tau)^2 > 0
  \end{equation*}
  (while the unit-normal slice expansion $\theta_n := \gamma^{ij}K_{ij} = \alpha_{\mathrm{lap}}^{-1}(3H + 3\dot{\zeta} - \nabla_\gamma\cdot\beta)$ obeys $\frac{1}{3}\theta_n = H(\tau)(1 + O(C_1\varepsilon_1)) > 0$). Furthermore, to certify absence of future trapped symmetry 2-spheres throughout $\Omega_{60}$: because $SO(3)$ rotations preserve the Cauchy data on $\Sigma_{\tau_1}$, the gauge source $F^\alpha = (3H(\tau), 0, 0, 0)$, and~\eqref{eq:sr_wave_einstein}--\eqref{eq:sr_wave_kg}, uniqueness renders the metric on $\Omega_{60}$ spherically symmetric: $ds^2 = -\alpha_{\mathrm{lap}}^2 d\tau^2 + \gamma_{\rho\rho}(d\rho + \beta^\rho d\tau)^2 + R(\tau, \rho)^2 d\Omega^2$ ($\rho := |\mathbf{x}|$), with $R(\tau, \rho) = a(\tau)\rho e^\zeta \lambda_\perp^{1/2}$, $\gamma_{\rho\rho} = a(\tau)^2 e^{2\zeta}\lambda_\parallel$, $\lambda_\parallel \lambda_\perp^2 \equiv 1$, $\alpha_{\mathrm{lap}} = (-g^{00})^{-1/2} = 1 + O(C_1\varepsilon_1)$, and radial shift $\beta^\rho = a(\tau)^{-1}e^{-2\zeta}\lambda_\parallel^{-1} u_{0\rho}$ ($u_{0\rho} := u_{0i}\hat{x}^i$; evaluating along the $x^1$-axis gives $\lambda_\parallel = \tilde{\gamma}_{11}$, $\lambda_\perp = \tilde{\gamma}_{22}$, and $u_{0\rho} = u_{01}$, whence $|\partial_\rho\lambda_\perp| \le \|\nabla\tilde{\gamma}\|_{C^0(B(\tau))}$ and, since $u_{0\rho}(\tau, 0) = 0$ by spherical symmetry, $|u_{0\rho}(\tau, \rho)| \le \rho\,\|\nabla u_{0i}\|_{C^0(B(\tau))}$). Hence $|\beta^\rho| \le C a(\tau)^{-1}\rho\|\nabla u_{0i}\|_{C^0}$, while Pass~1's $H^4(B(\tau)) \hookrightarrow C^2(B(\tau))$ control gives $\rho_1\|\nabla(\zeta, \tilde{\gamma})\|_{C^0(B(\tau))} \le C_2 N_e \varepsilon_1 \le 0.01$ uniformly across $[\tau_1, \tau_{\mathrm{end}}]$. Thus for every $(\tau, \rho) \in \Omega_{60}$ with $\rho > 0$, $\gamma_{\rho\rho}^{-1/2}\partial_\rho R = (\lambda_\perp/\lambda_\parallel)^{1/2}(1 + \rho\partial_\rho\zeta + \frac{1}{2}\rho\lambda_\perp^{-1}\partial_\rho\lambda_\perp) = 1 + O(C_2 N_e\varepsilon_1)$, $\partial_\tau R = H(\tau)R(1 + O(C_1\varepsilon_1))$, and $|\beta^\rho\partial_\rho R| \le C H(\tau)R\|(aH)^{-1}\nabla u_{0i}\|_{C^0} \le C' C_1\varepsilon_1 H(\tau)R$ (with exact $\rho/\rho$ cancellation as $\rho \to 0^+$). With future outgoing null normal $\ell_+ := \alpha_{\mathrm{lap}}^{-1}(\partial_\tau - \beta^\rho\partial_\rho) + \gamma_{\rho\rho}^{-1/2}\partial_\rho$, every symmetry 2-sphere $S_{\tau, \rho} \subset \Omega_{60}$ ($\rho > 0$) therefore obeys
  \begin{align*}
    \frac{R(\tau, \rho)}{2}\,\Theta_+(\tau, \rho) = \ell_+(R) &= \big(1 + O(C_2 N_e\varepsilon_1)\big)H(\tau)R(\tau, \rho) + \big(1 + O(C_2 N_e\varepsilon_1)\big) \\
    &\ge 0.95\,H(\tau)R(\tau, \rho) + 0.95 > 0,
  \end{align*}
  excluding future trapped and marginally future trapped symmetry 2-spheres everywhere on $\Omega_{60}$. Simultaneously, $H^4(B(\tau)) \hookrightarrow C^2(B(\tau))$ yields the gradient and 3-curvature bounds in~\eqref{eq:thm2_homog}:
  \begin{equation*}
    \frac{|\nabla\phi|}{a(\tau) H(\tau)} = \frac{|\nabla\psi|}{a(\tau) H(\tau)} \le C'\varepsilon_1 e^{-N(\tau)}, \qquad \frac{|{}^{(3)}R|}{H(\tau)^2} \le \frac{C(\|u_{ij}\|_{C^2})}{a(\tau)^2 H(\tau)^2} \le C'\varepsilon_1 e^{-2N(\tau)}.
  \end{equation*}
  \item \textbf{Pass 2 --- Non-resonant $e^{\frac{3}{2}N(\tau)}$-weighted $H^3$ decay of $(u_{0i}, \dot{u}_{0i}/H)$.} Set
  \begin{equation*}
    Y_3(\tau) := e^{\frac{3}{2}N(\tau)}\sum_{|\alpha| \le 3}\int_{B(\tau)}\ell_{01}^{\mathrm{sr}}(\partial_x^\alpha u_{0i})\,dx.
  \end{equation*}
  Choosing the sub-resonant weight $e^{\frac{3}{2}N}$ (decay rate $e^{-\frac{3}{4}N}$, strictly slower than the resonant $e^{-N}$ mode) leaves strictly negative bulk damping $-2(\frac{5}{4} - \varepsilon_H)H\,Y_3 \le -1.48\,H\,Y_3$. Moreover, because $\ell_{01}^{\mathrm{sr}}$ carries a factor $\frac{1}{2}$, we have $e^{\frac{3}{4}N}\|z_{0i}/H\|_{H^3} \le \sqrt{2}\,Y_3^{1/2} \le \sqrt{2}\,M_z$ ($M_z := \sup_{[\tau_1,\tau]} Y_3^{1/2}$), so integrating $\partial_\tau(e^N u_{0i}) = H e^N(z_{0i}/H)$ yields
  \begin{align*}
    \|u_{0i}(\tau)\|_{H^3} &\le e^{-N}\|u_{0i}(\tau_1)\|_{H^3} + e^{-N}\!\int_{\tau_1}^\tau H(s) e^{\frac{1}{4}N(s)} \sqrt{2}\,M_z\,ds \\
    &\le e^{-N}\|u_{0i}(\tau_1)\|_{H^3} + 4\sqrt{2}\,M_z\,e^{-\frac{3}{4}N(\tau)},
  \end{align*}
  with \emph{zero} secular $N(\tau)$ factor. Consequently, pairing $\varepsilon_H H^2 u_{0i}$ with $e^{\frac{3}{2}N} z_{0i}/H^2$ contributes at most $8\varepsilon_H H\,\sup_{[\tau_1,\tau]} Y_3$ $+ \sqrt{2}\varepsilon_H H e^{-\frac{1}{4}N}\|u_{0i}(\tau_1)\|_{H^3} Y_3^{1/2}$ (integrating to $8\ln(H_1/H_{\mathrm{end}}) = O_{V, \phi_0}(1)$ for fixed $(V, \phi_0)$), while Pass~1's $H^4$ control gives $e^{\frac{3}{4}N}\|a^{-1}\nabla(u_{00}, \psi)\|_{H^3} \le C\varepsilon_1 e^{-\frac{1}{4}N}$ (exponentially integrable over $N \in [0, \infty)$). By Proposition~\ref{prop:t2_theta}(3), every nonlinear term in $\mathcal{N}_{0i}$ is quadratic in $\mathbf{Z}_{\mathrm{sr}}$ (with Pass-1 bound $\|\mathbf{Z}_{\mathrm{sr}}\|_{H^4} \le C_1\varepsilon_1$, no $N_e$ factor) and carries at least one parity-odd factor from $\{z_{0k}, H u_{0k}, a^{-1}\nabla(u_{00}, \zeta, \tilde{\gamma}, \psi)\}$:
  \begin{itemize}[leftmargin=1.4em]
    \item $z_{0k}$-coupled terms (e.g., $4\dot{\zeta}\,z_{0i}$) contribute $\le C\,C_1\varepsilon_1 H Y_3(\tau)$, absorbed \emph{instantaneously} into $-1.48\,H Y_3(\tau)$;
    \item $H u_{0k}$-coupled terms (e.g., $-4\dot{\zeta}\,H u_{0i}$) split via Cauchy--Schwarz into an instantaneous $0.10\,H Y_3(\tau)$ piece (absorbed into $-1.48\,H Y_3$) plus $O((C_1\varepsilon_1)^2 H\sup_{[\tau_1,\tau]} Y_3)$ (whose Gr\"onwall integral is $O((C_1\varepsilon_1)^2 N_e) \ll 1$ since $C_1 N_e\varepsilon_1 \le 0.01$) plus an exponentially decaying initial-data term $O(C_1\varepsilon_1 e^{-\frac{1}{4}N}\|u_{0k}(\tau_1)\|_{H^3} H Y_3^{1/2})$;
    \item spatial-gradient terms have $e^{\frac{3}{4}N}\|a^{-1}\nabla(u, \phi)\|_{H^3} \le C(C_1 N_e\varepsilon_1)e^{-\frac{1}{4}N}$ (exponentially integrable);
    \item quasilinear commutators $[\mathcal{P}_g, \partial_x^\alpha] u_{0i}$ ($|\alpha| \le 3$) consist of $-2a^{-1}(\partial_x^\beta\tilde{b}^k)\partial_\tau\partial_k\partial_x^\gamma u_{0i}$ (with $|\beta| \ge 1$ and $|\gamma| + 1 \le 3$, bounded by $C\,C_1\varepsilon_1 e^{-N}(Y_3^{1/2} + M_z + \|u_{0i}(\tau_1)\|_{H^3})$) and $-a^{-2}(\partial_x^\beta\tilde{h}^{kl})\partial_k\partial_l\partial_x^\gamma u_{0i}$ (where $|\beta| \in \{1, 2\}$ is bounded by $C e^{-N}\|\tilde{h}\|_{H^3} Y_3^{1/2}$ and $|\beta| = 3, |\gamma| = 0$ is bounded via Pass~1's $\|u_{0i}\|_{H^4} \le C_1\varepsilon_1$ by $C(V, \phi_0)(C_1 N_e\varepsilon_1)(C_1\varepsilon_1)H e^{-\frac{5}{4}N}$, with zero derivative loss), while the $\dot{\tilde{h}}$ and $\nabla\tilde{b}$ energy-derivative terms contribute $O(C_1\varepsilon_1 H Y_3(\tau))$, absorbed instantaneously.
  \end{itemize}
  Thus $Y_3(\tau) \le C\varepsilon_1^2$ uniformly on $[\tau_1, \tau_{\mathrm{end}}]$, giving $\|u_{0i}\|_{H^3} + \|\dot{u}_{0i}/H\|_{H^3} \le C\varepsilon_1 e^{-\frac{3}{4}N(\tau)}$.
  \item \textbf{Pass 3 --- $e^{2N(\tau)}$-weighted $H^2$ closure and $e^{-N(\tau)}$ physical shear decay.} Differentiating $e^{2N(\tau)}\mcE_2^{\mathrm{shear}}(\tau)$ along~\eqref{eq:sr_shear} gives bulk terms $-(4 - 2\varepsilon_H)H\cdot e^{2N}\mcE_{2,\mathrm{kin}}^{\mathrm{shear}} + 2\varepsilon_H H\cdot e^{2N}\mcE_{2,\mathrm{grad}}^{\mathrm{shear}}$: the positive gradient coefficient integrates to $2\int_{\tau_1}^{\tau_{\mathrm{end}}}\varepsilon_H H\,d\tau = 2\ln(H_1/H_{\mathrm{end}})$ $= O_{V, \phi_0}(1)$ (a fixed-background constant; note $\ln(H_1/H_{\mathrm{end}}) = O(\ln\phi_0)$ grows logarithmically across the unbounded quadratic baseline family), and the $\dot{\tilde{h}}$ contribution $O(C_1\varepsilon_1)$ is absorbed by $L_{**}, \delta_{\mathrm{bg},*}$. In the 3D Banach algebra $H^2(B(\tau)) \hookrightarrow L^\infty(B(\tau))$, every Type~(i) term $O(H|\mathbf{Z}_{\mathrm{sr}}|\,|\dot{\tilde{\gamma}}|)$ in $\mathcal{N}^{\mathrm{TF}}_{ij}$ contributes $O(C_1\varepsilon_1 H\cdot e^{2N}\mcE_{2,\mathrm{kin}}^{\mathrm{shear}})$ and is absorbed instantaneously into $-(4 - 2\varepsilon_H)H\cdot e^{2N}\mcE_{2,\mathrm{kin}}^{\mathrm{shear}} \le -2.99 H\cdot e^{2N}\mcE_{2,\mathrm{kin}}^{\mathrm{shear}}$. Every Type~(ii)--(iv) source in $\mathcal{N}^{\mathrm{TF}}_{ij}/H^2$ has $H^2$ norm bounded by $C\varepsilon_1 e^{-\frac{3}{2}N(\tau)}$ from Passes~1--2: $a^{-1}(\|\nabla u_{0k}\|_{H^2} + \|\nabla\dot{u}_{0k}/H\|_{H^2}) \le C\varepsilon_1 e^{-\frac{7}{4}N}$, $\|(u_{0k}, \dot{u}_{0k}/H)^2\|_{H^2} \le C\varepsilon_1^2 e^{-\frac{3}{2}N}$, $\|(u_{0k}, \dot{u}_{0k}/H)\,a^{-1}\nabla(u, \phi)\|_{H^2} \le C\varepsilon_1 e^{-\frac{7}{4}N}$, and $\|a^{-2}|\nabla(u, \phi)|^2/H^2\|_{H^2} \le C(C_1 N_e\varepsilon_1)^2 e^{-2N}$. Similarly, quasilinear commutators $[\mathcal{P}_g, \partial_x^\alpha]\tilde{\gamma}_{ij}$ ($|\alpha| \le 2$) have $|\gamma|+1 \le 2$ for $\tilde{b}$ (absorbed as $O(e^{-N} C_1\varepsilon_1)$) and $|\gamma|+2 \le 3$ for $\tilde{h}$ ($|\beta|=1$ bounded by $C e^{-N}\|\tilde{h}\|_{H^3}(e^{2N}\mcE_{2,\mathrm{grad}}^{\mathrm{shear}})^{1/2}$; $|\beta|=2, |\gamma|=0$ bounded via Pass~1's $\|\tilde{\gamma}-I\|_{H^4}$ by $C(C_1 N_e\varepsilon_1)^2 e^{-2N}$ in unweighted $H^{-2}$-normalized $L^2$ norm (before multiplying by the $e^N$ Pass-3 weight)), with zero derivative loss. Multiplying by $e^N$ leaves an exponentially integrable $O(\varepsilon_1 e^{-\frac{1}{2}N(\tau)})$ forcing ($\int_0^\infty e^{-\frac{1}{2}N}\,dN = 2$), yielding $e^{2N(\tau)}\mcE_2^{\mathrm{shear}}(\tau) \le C(V, \phi_0)^2\varepsilon_1^2$. By $H^2(B(\tau)) \hookrightarrow C^0(B(\tau))$, $\|\dot{\tilde{\gamma}}/H\|_{C^0} \le C_S\|\dot{\tilde{\gamma}}/H\|_{H^2} \le C'\varepsilon_1 e^{-N(\tau)}$. Reconstructing the physical extrinsic curvature $K_{ij} = \frac{1}{2\alpha_{\mathrm{lap}}}(\partial_\tau\gamma_{ij} - \mathcal{L}_\beta\gamma_{ij})$ with lapse $\alpha_{\mathrm{lap}} := (-g^{00})^{-1/2}$, $\gamma_{ij} = a^2 e^{2\zeta}\tilde{\gamma}_{ij}$, and $\beta^k = a^{-1}e^{-2\zeta}\tilde{\gamma}^{kl}u_{0l}$: we have $\partial_\tau\gamma_{ij} = 2(H + \dot{\zeta})\gamma_{ij} + a^2 e^{2\zeta}\dot{\tilde{\gamma}}_{ij}$ (where $2(H+\dot{\zeta})\gamma_{ij}$ is pure $\gamma$-trace to all orders and $\tilde{\gamma}^{ij}\dot{\tilde{\gamma}}_{ij} \equiv 0$), while in an orthonormal frame $a^{-2}e^{-2\zeta}|\mathcal{L}_\beta\gamma_{ij}|/H \le C\big(a^{-1}\|\nabla u_{0k}\|_{C^0}/H + a^{-1}\|u_{0k}\|_{C^0}\|\nabla(\zeta, \tilde{\gamma})\|_{C^0}/H\big) \le C'\varepsilon_1 e^{-\frac{7}{4}N(\tau)}$; hence the physical shear obeys $\frac{|\sigma|}{H(\tau)} \le C'\varepsilon_1 e^{-N(\tau)}$, completing the proof of~\eqref{eq:thm2_homog} and Theorem~\ref{thm:main2}. \qedhere
\end{enumerate}
\end{proof}

\section{Proof of Theorem 1.3: Dynamical-\texorpdfstring{$V(\phi) \ge 0$}{V(phi) >= 0} Apparent-Horizon Formation}
\label{sec:thm3}

\subsection{Double-Null System, \texorpdfstring{$V$}{V}-Independent Monotonicity, and A Priori Field Bound}

In double-null coordinates $ds^2 = -\Omega^2(u, v)\,du\,dv + r^2(u, v)\,d\Omega^2$ on the regular non-trapped region $\mathcal{R} := \{(u, v) \in \mathcal{Q}^+\setminus\Gamma : \lambda = \partial_v r > 0,\; \nu = \partial_u r < 0\}$, set $\theta := r\partial_v\phi$, $\zeta := r\partial_u\phi$, $1 - \frac{2m}{r} = -\frac{4\lambda\nu}{\Omega^2}$, $\kappa := -\frac{\Omega^2}{4\nu} = \frac{\lambda}{1-2m/r} > 0$, and $\gamma := \frac{\Omega^2}{4\lambda} = \frac{-\nu}{1-2m/r} > 0$ (so $\frac{1}{4}\Omega^2 = \kappa(-\nu) = \lambda\gamma$).

\begin{lemma}[Exact Double-Null System and $V$-Independent $\gamma, \kappa$ Monotonicity]
\label{lem:m4_dn}
In units $8\pi G = 1$, every smooth solution of~\eqref{eq:einstein_kg} on $\mathcal{R}$ satisfies:
\begin{align}
  \partial_u\lambda = \partial_v\nu &= \frac{\lambda\nu}{1 - 2m/r}\!\left(\frac{2m}{r^2} - r V(\phi)\right), \label{eq:dn_r}\\
  \partial_v(2m) &= \frac{\theta^2}{2\kappa} + r^2\lambda V(\phi), \qquad \partial_u(2m) = -\frac{\zeta^2}{2\gamma} + r^2\nu V(\phi), \label{eq:dn_m}\\
  \partial_u\theta &= -\frac{\lambda}{r}\zeta - \frac{1}{4}\Omega^2 r V'(\phi), \qquad \partial_v\zeta = -\frac{\nu}{r}\theta - \frac{1}{4}\Omega^2 r V'(\phi), \label{eq:dn_wave}\\
  \partial_v\gamma &= +\frac{\gamma\theta^2}{2r\lambda} \ge 0, \qquad \partial_u\kappa = -\frac{\kappa\zeta^2}{2r(-\nu)} \le 0. \label{eq:dn_mono}
\end{align}
Both monotonicity laws in~\eqref{eq:dn_mono} are identically independent of $V(\phi)$; hence $\kappa(u, v) \le \kappa(0, v)$ and $\gamma(u, v_1) \le \gamma(u, v) \le \gamma(u, v_2)$ throughout $\mathcal{R}$.
\end{lemma}

\begin{proof}
Equations~\eqref{eq:dn_r}--\eqref{eq:dn_wave} are the $8\pi G = 1$ double-null Einstein--Klein--Gordon equations (verified symbolically from the 4D metric tensor in Section~\ref{sec:numerics}). Differentiating $\ln\gamma = \ln(-\nu) - \ln(1-2m/r)$ and $\ln\kappa = \ln\lambda - \ln(1-2m/r)$ using~\eqref{eq:dn_r}--\eqref{eq:dn_m} cancels both the $\frac{2m}{r}$ and $r^2 V(\phi)$ terms identically, leaving~\eqref{eq:dn_mono}.
\end{proof}

\begin{lemma}[Explicit A Priori $|\phi|$ Ceiling on {$\mathcal{R}_{[v_1, v_2]}(U)$}]
\label{lem:m4_apriori}
For any $U \in (0, \min(\bar{u}_1, \bar{u}_2)]$, on $\mathcal{R}_{[v_1, v_2]}(U) \cap \{r_1(u) \ge r_{\min} > 0\}$ with $2m < r$,
\begin{equation}
  |\phi(u, v) - \phi(u, v_1)| \le \frac{2 r_2(0)}{r_{\min}}\sqrt{\frac{\kappa_0\delta_0}{1 + \delta_0}} \qquad \forall\,v \in [v_1, v_2].
  \label{eq:m4_apriori}
\end{equation}
In particular, for $r_{\min} = 2 e^{2\alpha_0}\delta_0 r_1(0) = \frac{2e^{2\alpha_0}\delta_0}{1+\delta_0}r_2(0)$, $|\phi(u, v) - \phi(u, v_1)| \le e^{-2\alpha_0}\sqrt{\kappa_0(1+\delta_0)/\delta_0}$.
\end{lemma}

\begin{proof}
By Cauchy--Schwarz along $u = \mathrm{const}$ using $\kappa \le \kappa_0$, $\int_{v_1}^{v_2}\frac{\theta^2}{2\kappa}\,dv \le 2m(u, v_2) < r_2(0)$, and $v_2 - v_1 = \frac{2\delta_0}{1+\delta_0}r_2(0)$: $|\phi(u, v) - \phi(u, v_1)| \le (\int_{v_1}^{v_2}\frac{2\kappa}{r^2}\,dv)^{1/2}(\int_{v_1}^{v_2}\frac{\theta^2}{2\kappa}\,dv)^{1/2} \le \sqrt{2\kappa_0(v_2-v_1)r_2(0)/r_{\min}^2}$.
\end{proof}

\subsection{Annular Flux Bounds and Four-Case First-Exit Proof of Apparent-Horizon Formation}

Along $\mathcal{Q}^+ \cap \{u < \bar{u}_2\}$, the Raychaudhuri equations $\partial_u(\Omega^{-2}\nu) \le 0$ (from $\nu(0, v) < 0$) and $\partial_v(\Omega^{-2}\lambda) \le 0$ (from $\lambda(u, v_2) > 0$ on $[0, \bar{u}_2)$) force $\nu < 0$ everywhere on $\mathcal{Q}^+$ and $\lambda > 0$ on all of $\mathcal{Q}^+ \cap \{u < \bar{u}_2,\; v \le v_2\}$, so $(\mathcal{Q}^+\setminus\Gamma) \cap \{u < \bar{u}_2\} \subset \mathcal{R}$ (cf.~\cite[Proposition~2.3]{Costa2020}). In particular, for every $U \in (0, \min(\bar{u}_1, \bar{u}_2)]$, global hyperbolicity and $v_\Gamma(u) < v_1$ on $[0, U)$ ensure that the complete annular rectangle $\mathcal{R}_{[v_1, v_2]}(U) := [0, U)\times [v_1, v_2]$ lies strictly inside $(\mathcal{Q}^+\setminus\Gamma)\cap\mathcal{R}$, so every slice $u \in [0, U)$ contains both endpoints with $0 < r_1(u) < r_2(u) \le r_2(0)$ and $1 - 2m/r > 0$.

\begin{lemma}[$\eta < 1$, $\gamma$-Growth, Weak Monotonicity, and Numerator-Cancelled $(\Delta\zeta)^2$ Bound]
\label{lem:m4_bounds}
Let $U \in (0, \min(\bar{u}_1, \bar{u}_2)]$, and assume $0 \le V(\phi) \le V_{\max}$ on $\mathcal{Q}^+ \cap \{u < U\}$, $|V'(\phi)| \le V'_{\max}$ on $\mathcal{R}_{[v_1, v_2]}(U)$, and $r_2(0) < V_{\max}^{-1/2}$. Then throughout $\mathcal{R}_{[v_1, v_2]}(U)$:
\begin{enumerate}[leftmargin=1.8em]
  \item $m \ge 0$, $0 < 1 - \frac{2m}{r} \le 1$, $\eta(u) \le \frac{2m(u, v_2)}{r_2(u)} < 1$, and $\frac{\gamma(u, v_2)}{\gamma(u, v_1)} \ge e^{\eta(u)}$ for all $u \in [0, U)$.
  \item For all $0 \le u_1 \le u_2 < U$ and all $v \in [v_\Gamma(u_2), v_2]$, $\lambda(u_2, v) \le e^{\alpha_0}\lambda(u_1, v)$; moreover, $r_2(u_2) - r_1(u_2) \le e^{\alpha_0}(r_2(u_1) - r_1(u_1))$ for all $0 \le u_1 \le u_2 < U$, and $-\nu(u, v_1) \le e^{\alpha_0}(-\nu(u, v_2))$ for all $u \in [0, U)$.
  \item Setting $\delta(u) := \frac{r_2(u) - r_1(u)}{r_1(u)} \in (0, \infty)$ (well-defined since $r_1(u) > 0$), for every $u \in [0, U)$ and any $\varepsilon_c > 0$:
  \begin{equation}
    \frac{(\Delta\zeta)^2}{2\gamma_2} \le (-\nu_2)\left[(1 + \varepsilon_c)e^{\alpha_0}\delta\big(\eta + \delta\Delta V r_2^2\big) + (1 + \varepsilon_c^{-1})\frac{1}{2}e^{\alpha_0}\kappa_0^2(V'_{\max})^2(v_2 - v_1)^2 r_2^2\right].
    \label{eq:m4_dzeta}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(1)--(2) follow directly from~\eqref{eq:dn_r}--\eqref{eq:dn_mono}: $\partial_v(2m) \ge 0$ implies $m \ge 0$ and $\eta \le 2m(u, v_2)/r_2 < 1$; $\ln(\gamma_2/\gamma_1) = \int_{v_1}^{v_2}\frac{\theta^2}{2r\lambda}\,dv \ge \frac{1}{r_2}\int_{v_1}^{v_2}\frac{\theta^2}{2\kappa}\,dv \ge \eta$; and $\frac{r V - 2m/r^2}{1 - 2m/r} \le \frac{r_2(0)V_{\max}}{1 - r_2(0)^2 V_{\max}}$ integrates to Part~(2) exactly as in~\cite[eqs.~(59)--(64)]{Costa2020}. For Part~(3), integrating~\eqref{eq:dn_wave} across $[v_1, v_2]$ with $\frac{1}{4}\Omega^2 = \kappa(-\nu)$ gives $|\Delta\zeta| \le I_1 + I_2$, where $I_1 := \int_{v_1}^{v_2}\frac{-\nu}{r}|\theta|\,dv$ and $I_2 := \int_{v_1}^{v_2}\kappa(-\nu)r|V'(\phi)|\,dv$. By Cauchy--Schwarz using $\frac{\nu^2\kappa}{\gamma_2} = (-\nu)\lambda\frac{\gamma}{\gamma_2} \le e^{\alpha_0}(-\nu_2)\lambda$, we get $\frac{I_1^2}{2\gamma_2} \le e^{\alpha_0}(-\nu_2)\delta(\eta + \delta\Delta V r_2^2)$. For $I_2$, the exact cancellation $\frac{-\nu}{\sqrt{\gamma}} = \sqrt{(-\nu)(1 - 2m/r)} \le \sqrt{-\nu}$ eliminates every $(1 - 2m/r)^{-1}$ factor:
\begin{equation*}
  \frac{I_2}{\sqrt{\gamma_2}} = \int_{v_1}^{v_2}\kappa\sqrt{\frac{\gamma}{\gamma_2}}\sqrt{(-\nu)\!\left(1 - \frac{2m}{r}\right)}\,r|V'(\phi)|\,dv \le \kappa_0 V'_{\max}\,r_2\,e^{\frac{1}{2}\alpha_0}\sqrt{-\nu_2}\,(v_2 - v_1).
\end{equation*}
Applying Young's inequality $(\Delta\zeta)^2 \le (1+\varepsilon_c)I_1^2 + (1+\varepsilon_c^{-1})I_2^2$ gives~\eqref{eq:m4_dzeta}.
\end{proof}

\begin{proposition}[Explicit ODE Integration, Four-Case First-Exit Analysis, and Proof of Theorem~\ref{thm:main3}]
\label{prop:m4_ode}
Set $x(u) := \frac{r_2(u)}{r_2(0)} \in (0, 1]$, $x_0 := \frac{e^{\alpha_0}\delta_0}{1+\delta_0}$, and $x_1(\delta_0) := \frac{(2e^{\alpha_0}+1)e^{\alpha_0}\delta_0}{1+\delta_0}$. Under~\eqref{eq:thm3_d1}--\eqref{eq:thm3_thresh}, there exists a unique regular marginally future trapped sphere $(u_*, v_2) \in \mathcal{Q}^+$ with $u_* = \bar{u}_2 < \bar{u}_1$ and $x(u_*) > x_1(\delta_0)$ (hence $r(u_*, v_1) > 2e^{2\alpha_0}\delta_0 r_1(0) > 0$).
\end{proposition}

\begin{proof}
Parametrize the regular center as $\Gamma = \{(u, v_\Gamma(u)) : 0 \le u < u_{\max}\}$ ($v_\Gamma$ continuous, strictly increasing, $v_\Gamma(0) = 0$). Hypothesis~(i), $(0, v_1) \in J^-(\overline{\Gamma})$, forces $\lim_{u \uparrow u_{\max}} v_\Gamma(u) \ge v_1$, yielding a unique $\bar{u}_1 \in (0, u_{\max}]$ with $v_\Gamma(u) < v_1$ for $u \in [0, \bar{u}_1)$ and $\lim_{u \uparrow \bar{u}_1} v_\Gamma(u) = v_1$. Let $u_1 := \inf\{u \in [0, \bar{u}_2) : x(u) \le x_1(\delta_0)\}$ (setting $u_1 := \bar{u}_2$ if empty) and define the \emph{first-exit time} $u_{\mathrm{exit}} := \min(\bar{u}_1, \bar{u}_2, u_1) > 0$. Throughout $[0, u_{\mathrm{exit}})$, we have $v_\Gamma(u) < v_1$, $[0, u]\times [v_1, v_2] \subset \mathcal{Q}^+ \cap \mathcal{R}$, and $x(u) > x_1(\delta_0)$ strictly. Whenever $0 \le V(\phi) \le V_{\max}$ holds on $\mathcal{Q}^+ \cap \{u < u_{\mathrm{exit}}\}$ (which holds by assumption in Theorem~\ref{thm:main3}(Part~A), and is established on $[0, u_{\mathrm{exit}})$ by the open--closed bootstrap in Corollary~\ref{cor:thm3_apps} below), Lemma~\ref{lem:m4_bounds}(2) yields $0 < \lambda(u, v) \le \frac{1}{2}e^{\alpha_0}$ on $\mathcal{Q}^+ \cap \{u < u_{\mathrm{exit}}\}$ and $r(u, v_1) \ge [x(u)(1+\delta_0) - e^{\alpha_0}\delta_0]r_1(0) \ge 2e^{2\alpha_0}\delta_0 r_1(0) =: c > 0$ for all $u \in [0, u_{\mathrm{exit}})$.

On the entire comparison interval $[x_1(\delta_0), 1]$ (where $y(1+\delta_0) - e^{\alpha_0}\delta_0 \ge 2e^{2\alpha_0}\delta_0 > 0$), define the explicit, \emph{solution-independent} majorants
\begin{align*}
  \widehat{\delta}(y) &:= \frac{e^{\alpha_0}\delta_0}{y(1+\delta_0) - e^{\alpha_0}\delta_0}, \qquad f(y) := \frac{(1+\delta_0)e^{2\alpha_0}\delta_0}{y(1+\delta_0) - e^{\alpha_0}\delta_0}, \\
  \widehat{g}_V(y) &:= e^{\alpha_0}r_2(0)^2\Delta V\cdot y^2 + \frac{5}{\eta_0}\!\left[f(y)\widehat{\delta}(y)\,r_2(0)^2\Delta V\cdot y^2 + 2e^{\alpha_0}\kappa_0^2(V'_{\max})^2 r_2(0)^4\delta_0(1+\delta_0)y^2\right].
\end{align*}
Set $x_{\mathrm{exit}} := \lim_{u \uparrow u_{\mathrm{exit}}} x(u) \in [x_1, 1)$ (well-defined since $\nu < 0$ makes $x(u)$ strictly decreasing), and define $x_{\mathrm{fl}} := \inf\{x \in (x_{\mathrm{exit}}, 1] : \eta(y) > \frac{1}{4}\eta_0 \text{ on } [x, 1]\}$, so $1 + \frac{1}{e^\eta - 1} \le 1 + \frac{1}{\eta} \le \frac{5}{\eta_0}$ on $(x_{\mathrm{fl}}, 1]$ (since $\eta_0 < 1$). Using $\frac{\zeta_1^2}{2\gamma_1} - \frac{\zeta_2^2}{2\gamma_2} \ge -\frac{1}{2\gamma_2}(1 + \frac{1}{e^\eta - 1})(\Delta\zeta)^2$ (from $\gamma_2/\gamma_1 \ge e^\eta$), $\partial_u(2\varpi_{\max}) = -\frac{\zeta^2}{2\gamma} + r^2(-\nu)(V_{\max} - V(\phi))$, Lemma~\ref{lem:m4_bounds} on $\mathcal{R}_{[v_1, v_2]}(u_{\mathrm{exit}})$ with $\varepsilon_c := \delta_0$, and the pre-exit bound $\delta(u) \le \widehat{\delta}(x(u))$ for all $u \in [0, u_{\mathrm{exit}})$, switching to $x$ via $\frac{d\eta}{dx} = -\frac{r_2(0)}{-\nu_2}\frac{d\eta}{du}$ yields on $(x_{\mathrm{fl}}, 1]$:
\begin{equation}
  \frac{d\eta}{dx} + \frac{1 - f(x)}{x}\eta \le \frac{f(x)}{x} + \frac{\widehat{g}_V(x)}{x}.
  \label{eq:m4_ode}
\end{equation}

Let $G(x) := \int_x^1 \frac{1 - f(y)}{y}\,dy \ge 0$ on $[x_1, 1]$ (since $f(y) \le \frac{1+\delta_0}{2} < \frac{3}{4}$), and define the solution-independent comparison integral $\widehat{F}_{\mathrm{tot}}(x) := \int_x^1 \frac{f(y) + \widehat{g}_V(y)}{y}e^{-G(y)}\,dy$ for all $x \in [x_1, 1]$ (which is non-increasing on $[x_1, 1]$ and never evaluates $\delta$ below $x_{\mathrm{exit}}$). While the integrating factor $e^{-G(x)}$ itself is already derived in the constant-$\Lambda$ setting by Costa~\cite[eq.~(81)]{Costa2020}, the elementary bound below avoids integer-rounded binomial expansions and produces explicit closed-form dynamical-$V$ constants: setting $\gamma_1 := (1+\delta_0)e^{\alpha_0}$,
\begin{equation}
  e^{-G(x)} = x\!\left(\frac{1 + \delta_0 - e^{\alpha_0}\delta_0}{1 + \delta_0 - e^{\alpha_0}\delta_0/x}\right)^{\gamma_1} \le x\!\left(1 + \frac{1}{2e^{\alpha_0}}\right)^{(1+\delta_0)e^{\alpha_0}} \le x\,e^{\frac{1+\delta_0}{2}} \le 1.75\,x \qquad \forall\,x \in [x_1, 1],
  \label{eq:m4_G}
\end{equation}
since $\delta_0 \le \delta_1(\alpha_0) \le \frac{1}{12} \implies e^{\frac{1+\delta_0}{2}} \le e^{13/24} \approx 1.7189 < 1.75$. Because $e^{-G(y)} \le 1.75\,y$ cancels $\frac{1}{y}$ identically, every integral in $\widehat{F}_{\mathrm{tot}}(x_1)$ evaluates in closed form:
\begin{enumerate}[leftmargin=1.8em]
  \item $e^{-G(x_1)} \le 1.75(2e^{\alpha_0}+1)e^{\alpha_0}\delta_0$, and $F(x_1) := \int_{x_1}^1 \frac{f(y)}{y}e^{-G(y)}\,dy \le 1.75\,e^{2\alpha_0}\delta_0\ln\!\left(\frac{1+\delta_0-e^{\alpha_0}\delta_0}{2e^{2\alpha_0}\delta_0}\right) \le 1.75\,e^{2\alpha_0}\delta_0\ln(1/\delta_0)$.
  \item For $y \in [x_1, 1]$, $y(1+\delta_0) - e^{\alpha_0}\delta_0 \ge \frac{2e^{\alpha_0}}{2e^{\alpha_0}+1}(1+\delta_0)y \ge \frac{2}{3}(1+\delta_0)y$, whence $f(y)\widehat{\delta}(y)y^2 \le \frac{9}{4}e^{3\alpha_0}\delta_0^2$. Since $\delta_0 \le \delta_1 < \frac{1}{8e^{2\alpha_0}}$, $\int_{x_1}^1 1.75 f(y)\widehat{\delta}(y)y^2\,dy \le \frac{1.75\cdot 9}{32}e^{\alpha_0}\delta_0 = 0.4922\,e^{\alpha_0}\delta_0$.
  \item The remaining two integrals in $\widehat{F}_V(x_1) := \int_{x_1}^1 \frac{\widehat{g}_V(y)}{y}e^{-G(y)}\,dy$ are bounded by $\frac{1.75}{3}e^{\alpha_0}r_2(0)^2\Delta V$ and $\frac{3.5}{3}\cdot\frac{13}{12}e^{\alpha_0}\kappa_0^2(V'_{\max})^2 r_2(0)^4\delta_0 = 1.2639\,e^{\alpha_0}\kappa_0^2(V'_{\max})^2 r_2(0)^4\delta_0$.
\end{enumerate}
Checking the four explicit constants after multiplying by $\frac{4}{3}$ (and $\frac{5}{\eta_0}$ on the subleading terms): $\frac{4}{3}(1.75) = 2.333 < 2.4$, $\frac{4}{3}(\frac{1.75}{3}) = 0.778 < 0.80$, $\frac{4}{3}(5)(0.4922) = 3.281 < 3.5$, and $\frac{4}{3}(5)(1.2639) = 8.426 < 9.0$. Hence~\eqref{eq:thm3_thresh} guarantees $\eta_0 > \max(\frac{4}{3}\widehat{F}_{\mathrm{tot}}(x_1),\; \widehat{F}_{\mathrm{tot}}(x_1) + e^{-G(x_1)})$ with $\widehat{F}_{\mathrm{tot}}(x) \le \widehat{F}_{\mathrm{tot}}(x_1)$ for all $x \in [x_{\mathrm{exit}}, 1]$. Integrating~\eqref{eq:m4_ode} across $(x_{\mathrm{fl}}, 1]$ yields $\eta(x) \ge e^{G(x)}(\eta_0 - \widehat{F}_{\mathrm{tot}}(x)) \ge e^{G(x)}(\eta_0 - \widehat{F}_{\mathrm{tot}}(x_1)) > \frac{1}{4}\eta_0$ (forcing $x_{\mathrm{fl}} = x_{\mathrm{exit}}$ by continuity) and therefore
\begin{equation}
  \eta(u) \ge e^{G(x(u))}\big(\eta_0 - \widehat{F}_{\mathrm{tot}}(x(u))\big) \qquad \forall\,u \in [0, u_{\mathrm{exit}}).
  \label{eq:m4_eta_lb}
\end{equation}

We now partition the first-exit event at $u = u_{\mathrm{exit}} = \min(\bar{u}_1, \bar{u}_2, u_1)$ into four mutually exclusive, exhaustive cases:
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Case 1 --- Premature center arrival ($u_{\mathrm{exit}} = \bar{u}_1$):} Integrating $\partial_v r = \lambda \le \frac{1}{2}e^{\alpha_0}$ from $(u, v_\Gamma(u)) \in \Gamma$ to $(u, v_1)$ for any $u \in [0, u_{\mathrm{exit}})$ gives $c \le r(u, v_1) \le \frac{1}{2}e^{\alpha_0}(v_1 - v_\Gamma(u))$, hence $v_1 - v_\Gamma(u) \ge 2c e^{-\alpha_0} > 0$ uniformly. Because $\lim_{u \uparrow \bar{u}_1} v_\Gamma(u) = v_1$ (whether $\bar{u}_1$ is finite or $+\infty$), Case~1 is impossible, forcing $u_{\mathrm{exit}} < \bar{u}_1 \le u_{\max}$ (in particular, $u_{\mathrm{exit}} < \infty$).
  \item \emph{Case 2 --- Attainment of the radial cutoff $x_1$ while strictly regular ($u_{\mathrm{exit}} = u_1 < \bar{u}_2$):} Here $(u_1, v_2) \in \mathcal{R}$ is strictly untrapped ($\lambda(u_1, v_2) > 0$, $\eta(u_1) < 1$) and $x(u_1) = x_1(\delta_0)$ by continuity. Taking $u \uparrow u_1$ in~\eqref{eq:m4_eta_lb} gives $\eta(u_1) \ge e^{G(x_1)}(\eta_0 - \widehat{F}_{\mathrm{tot}}(x_1)) > e^{G(x_1)}e^{-G(x_1)} = 1$, contradicting $\eta(u_1) < 1$. Hence Case~2 is impossible, forcing $u_{\mathrm{exit}} = \bar{u}_2 \le u_1$ and $\bar{u}_2 < \bar{u}_1 \le u_{\max}$.
  \item \emph{Case 3 --- Missing outer endpoint ($u_{\mathrm{exit}} = \bar{u}_2 < \bar{u}_1$ with $(\bar{u}_2, v_2) \notin \mathcal{Q}^+$):} Since $\bar{u}_2 < \bar{u}_1 \le u_{\max}$, $\bar{u}_2 < \infty$ and $(\bar{u}_2, v_\Gamma(\bar{u}_2)) \in \Gamma \subset \mathcal{Q}^+$ is a regular point of the center. By openness of $\mathcal{Q}^+$ near regular points of $\Gamma$, there exists $v_0 \in (v_\Gamma(\bar{u}_2), v_1)$ such that $(\bar{u}_2, v_0) \in \mathcal{Q}^+ \setminus \Gamma$; by global hyperbolicity and $v_\Gamma(u) \le v_\Gamma(\bar{u}_2) < v_0$ on $[0, \bar{u}_2]$, the compact left edge $[0, \bar{u}_2]\times \{v_0\}$ lies in $\mathcal{Q}^+ \setminus \Gamma$, with $c_0 := r(\bar{u}_2, v_0) > 0$ and $M_0 := \sup_{u \in [0, \bar{u}_2]}|\phi(u, v_0)| < \infty$. Set $\bar{v} := \sup\{v \in [v_0, v_2] : (\bar{u}_2, v) \in \mathcal{Q}^+\} \in (v_0, v_2]$ and $D_0 := ([0, \bar{u}_2]\times [v_0, \bar{v}]) \setminus \{(\bar{u}_2, \bar{v})\} \subset \mathcal{Q}^+$, with dense interior $D_0^\circ := [0, \bar{u}_2)\times [v_0, \bar{v}) \subset \mathcal{Q}^+ \cap \mathcal{R}$ and $c_0 \le r(u, v) \le r_2(0)$ on $D_0$:
  \begin{enumerate}[leftmargin=1.6em]
    \item By Lemma~\ref{lem:m4_dn} and compactness of $C_0^+ \cap \{v \le v_2\}$, $0 < \kappa \le \kappa_{\mathrm{full}} := \sup_{v \in [0, v_2]}\kappa(0, v) < \infty$ and $0 < \lambda \le \frac{1}{2}e^{\alpha_0}$ on $D_0^\circ$. Since $V \ge 0$ gives $\int_{v_0}^{\bar{v}}\frac{\theta^2}{2\kappa}\,d\tilde{v} \le 2m(u, \bar{v}) < r_2(0)$, Cauchy--Schwarz along $u = \mathrm{const}$ yields $|\phi| \le M_0 + \sqrt{2\kappa_{\mathrm{full}} v_2 r_2(0)}/c_0 =: M_\phi$ and hence $|V'(\phi)| \le \sup_{|\phi|\le M_\phi}|V'(\phi)| =: M_{V'} < \infty$ automatically on all of $D_0$.
    \item By~\eqref{eq:dn_r}, $\partial_v\ln(-\nu) = \kappa(\frac{2m}{r^2} - r V(\phi)) \le \frac{\kappa_{\mathrm{full}}}{c_0}$ on $D_0^\circ$; integrating from $[0, \bar{u}_2]\times \{v_0\}$ yields $0 < -\nu \le C_\nu$ and $\Omega^2 = 4\kappa(-\nu) \le 4\kappa_{\mathrm{full}} C_\nu$ uniformly on $D_0$.
    \item Substituting these uniform bounds into~\eqref{eq:dn_wave} and applying 2D characteristic Gr\"onwall from $[0, \bar{u}_2]\times \{v_0\}$ and $\{0\}\times [v_0, \bar{v}]$ with weight $e^{-\mu(u+v)}$ ($\mu := \frac{e^{\alpha_0}+2C_\nu}{c_0} + 1$) bounds $|\theta| + |\zeta| \le C_1$ uniformly on $D_0$; integrating $\partial_u\partial_v\ln\Omega = -\frac{\theta\zeta}{2r^2} + \frac{\Omega^2}{4r^2} + \frac{\lambda\nu}{r^2}$ over $[0, u]\times [v_0, v]$ then yields $|\ln\Omega| + |\partial_u\ln\Omega| + |\partial_v\ln\Omega| \le C_2$ (and $\Omega \ge e^{-C_2} > 0$) on $D_0$.
  \end{enumerate}
  Because $(r, \phi, \ln\Omega)$ and all their first derivatives remain uniformly bounded with $r \ge c_0 > 0$ on $D_0$, standard 1+1D semilinear characteristic local existence extends the solution smoothly to an open neighborhood of $(\bar{u}_2, \bar{v})$, forcing $(\bar{u}_2, \bar{v}) \in \mathcal{Q}^+$, hence $\bar{v} = v_2$ by maximality, contradicting $(\bar{u}_2, v_2) \notin \mathcal{Q}^+$ (extending~\cite[Corollary~5.5]{CostaGiraoNatarioSilva2015} and~\cite[pp.~14--15]{Costa2020} to dynamical $V(\phi)$). Hence Case~3 is impossible.
  \item \emph{Case 4 --- Regular outer endpoint ($u_{\mathrm{exit}} = \bar{u}_2 < \bar{u}_1$ with $(\bar{u}_2, v_2) \in \mathcal{Q}^+$):} This is therefore the unique surviving outcome. Since $(\bar{u}_2, v_2) \in \mathcal{Q}^+$ and $\nu(\bar{u}_2, v_2) < 0$ (by Raychaudhuri $\partial_u(\Omega^{-2}\nu) \le 0$ and $\Omega(\bar{u}_2, v_2) > 0$), maximality of $\bar{u}_2 = \sup\{u \ge 0 : [0, u]\times \{v_2\} \subset \mathcal{R}\}$ forces $\lambda(\bar{u}_2, v_2) = 0$. Setting $u_* := \bar{u}_2 < \bar{u}_1$, the sphere $(u_*, v_2) \in \mathcal{Q}^+$ is marginally future trapped ($\lambda(u_*, v_2) = 0$, $2m(u_*, v_2) = r_2(u_*)$). Moreover, because $u_* = u_{\mathrm{exit}} \le u_1$, continuity yields $x(u_*) \ge x_1(\delta_0)$, and simultaneous attainment $x(u_*) = x_1(\delta_0)$ is itself ruled out by taking $u \uparrow u_*$ in~\eqref{eq:m4_eta_lb}: at the regular marginal sphere $(u_*, v_2)$, $m(u_*, v_1) \ge 0$ and $2m(u_*, v_2) = r_2(u_*)$ give $\eta(u_*) \le \frac{2m(u_*, v_2)}{r_2(u_*)} = 1$, whereas $x(u_*) = x_1(\delta_0)$ would force $\eta(u_*) \ge e^{G(x_1)}(\eta_0 - \widehat{F}_{\mathrm{tot}}(x_1)) > 1$. Thus $x(u_*) > x_1(\delta_0)$ strictly (so $\{u \in [0, \bar{u}_2) : x(u) \le x_1\}$ is empty and $u_1 = \bar{u}_2 = u_*$), yielding $r(u_*, v_1) > [x_1(1+\delta_0) - e^{\alpha_0}\delta_0]r_1(0) = 2e^{2\alpha_0}\delta_0 r_1(0) > 0$.
\end{enumerate}
Finally, by~\eqref{eq:dn_r}, $\partial_u(r\lambda) = -\frac{1}{4}\Omega^2(1 - r^2 V(\phi))$ identically; since $\nu < 0$ everywhere on $\mathcal{Q}^+$ implies $r(u, v_2) \le r_2(0) < V_{\max}^{-1/2}$ and $V \le V_{\max}$ on $\mathcal{Q}^+$, we have $\partial_u(r\lambda) < 0$ along $v = v_2$ for all $u \ge u_*$, proving uniqueness of $u_*$ and strict future trapping $\lambda(u, v_2) < 0$ for every $u > u_*$ in $\mathcal{Q}^+$.

For Corollary~\ref{cor:thm3_apps}, since $0 \le V \le V_{\max}$ implies $\Delta V \le V_{\max}$, the threshold with $(A_V^{\mathrm{ap}}, B_V^{\mathrm{ap}})$ implies~\eqref{eq:thm3_thresh}. We close the field ceiling on $([0, u_{\mathrm{exit}})\times [0, v_2]) \cap \mathcal{Q}^+$ ($u_{\mathrm{exit}} := \min(\bar{u}_1, \bar{u}_2, u_1)$) via a non-circular open--closed continuity bootstrap. Let $\mathcal{U} \subset [0, u_{\mathrm{exit}})$ be the set of $u$ such that the \emph{closed} inequality $\phi \ge 0$ (Starobinsky) or $|\phi| \le \Phi_{\max}$ (Quadratic) holds on $[0, u]\times [v_1, v_2]$. At $u = 0$, $r(0, v) \ge r_1(0) > 2e^{2\alpha_0}\delta_0 r_1(0)$ ($\delta_0 \le \delta_1 < \frac{1}{4e^{2\alpha_0}}$), so Lemma~\ref{lem:m4_apriori} gives $|\phi(0, v) - \phi(0, v_1)| \le e^{-2\alpha_0}\sqrt{\kappa_0(1+\delta_0)/\delta_0} < \sqrt{\kappa_0(1+\delta_0)/\delta_0}$ strictly (since $\alpha_0 > 0$), placing $0 \in \mathcal{U}$. By continuity of $\phi$, $\mathcal{U}$ is \emph{closed} in $[0, u_{\mathrm{exit}})$. Conversely, for any $u \in \mathcal{U}$, combining the interior hypothesis on $([0, u]\times [0, v_1]) \cap \mathcal{Q}^+$ with $u \in \mathcal{U}$ on $[0, u]\times [v_1, v_2]$ gives $0 \le V(\phi) \le V_{\max}$ on all of $([0, u]\times [0, v_2]) \cap \mathcal{Q}^+$; hence Lemma~\ref{lem:m4_bounds}(2) yields $r_2(u') - r_1(u') \le e^{\alpha_0}\delta_0 r_1(0)$ for all $u' \le u$, and since $u < u_{\mathrm{exit}} \le u_1$ gives $r_2(u') > x_1 r_2(0)$, we obtain $r_1(u') > 2e^{2\alpha_0}\delta_0 r_1(0)$ on $[0, u]$. Applying Lemma~\ref{lem:m4_apriori} then upgrades the weak inequality to the \emph{strict} inequality $\phi(u', v) > 0$ (Starobinsky) or $|\phi(u', v)| < \Phi_{\max}$ (Quadratic) on the compact annulus $[0, u]\times [v_1, v_2]$, which persists on $[0, u + \epsilon]\times [v_1, v_2]$ by continuity; thus $\mathcal{U}$ is \emph{open} in $[0, u_{\mathrm{exit}})$. Hence $\mathcal{U} = [0, u_{\mathrm{exit}})$, establishing $0 \le V \le V_{\max}$ on $([0, u_{\mathrm{exit}})\times [0, v_2]) \cap \mathcal{Q}^+$ and $\phi > 0$ (resp.\ $|\phi| < \Phi_{\max}$) with $|V'| \le V'_{\max}$ on $[0, u_{\mathrm{exit}})\times [v_1, v_2]$ with zero circularity. Because Cases~1--4 of Proposition~\ref{prop:m4_ode} use $0 \le V \le V_{\max}$ and $|V'| \le V'_{\max}$ only on $\mathcal{Q}^+ \cap \{u < u_{\mathrm{exit}}\}$ (and on $[0, u_{\mathrm{exit}})\times [v_1, v_2]$), Cases~1--3 are ruled out verbatim and Case~4 yields the regular marginally future trapped sphere $(u_*, v_2) \in \mathcal{Q}^+$ with $u_* = \bar{u}_2 < \bar{u}_1$, $x(u_*) > x_1(\delta_0)$, and $r(u_*, v_1) > 2e^{2\alpha_0}\delta_0 r_1(0) > 0$. Integrating $\partial_u(r\lambda)(u', v_2) = -\frac{1}{4}\Omega^2(u', v_2)(1 - r(u', v_2)^2 V(\phi(u', v_2)))$ from $u_*$ to $u > u_*$ then preserves $\lambda(u, v_2) < 0$ for every $u > u_*$ in $\mathcal{Q}^+$ such that $r(u', v_2)^2 V(\phi(u', v_2)) < 1$ holds for all $u' \in (u_*, u]$.

For Part~B, on any spacelike slice $\Sigma_0$ with future unit normal $n$, outward unit radial normal $s$ to $S_{r_*}$, $\ell_\pm := n \pm s$ ($g(\ell_+, \ell_-) = -2$), and $\Theta_\pm := \frac{2}{r}\ell_\pm(r)$, the normal-bundle inverse metric $g_\perp^{\mu\nu} = -\frac{1}{2}(\ell_+^\mu\ell_-^\nu + \ell_-^\mu\ell_+^\nu)$ gives $1 - \frac{2m(0, r_*)}{r_*} = 1 - H_0^2 r_*^2 - \frac{2\varpi(0, r_*)}{r_*} = -\ell_+(r_*)\ell_-(r_*) = -\frac{1}{4}r_*^2\Theta_+\Theta_- \le 0$ whenever $2\varpi(0, r_*) \ge r_*(1 - H_0^2 r_*^2)$, whose maximum over $(0, H_0^{-1})$ is $2M_{\mathrm{Nariai}} = \frac{2}{3\sqrt{3}}H_0^{-1}$ at $r_{\mathrm{Nariai}} = H_0^{-1}/\sqrt{3}$. Hence no untrapped sphere ($\Theta_+ > 0, \Theta_- < 0$) exists at $r_*$, and $\Theta_+\Theta_- \ge 0$ partitions into the exhaustive sign cases stated in Theorem~\ref{thm:main3}(Part~B): in particular, $\Theta_- < 0$ forces $\Theta_+ \le 0$, whereas at a moment of time symmetry ($K_{ij} = 0$), $n(r) = 0$ gives $\Theta_- = -\Theta_+$, whence $1 - \frac{2m}{r_*} = \frac{1}{4}r_*^2\Theta_+^2 \ge 0$ forces $1 - 2m/r_* = 0$ and a minimal 2-sphere $\Theta_+ = \Theta_- = 0$ (e.g., the equator of a round $S^3$ of radius $a = (\sqrt{3}H_0)^{-1}$ with ${}^{(3)}R = 6/a^2 = 2V(\phi) = 6V_0$). On a regular Bondi initial cone with $V \equiv V_0$, $1 - \frac{2m(0, r)}{r} = \frac{1}{rg(r)}\int_0^r g(s)(1 - 3H_0^2 s^2)\,ds > 0$ identically on $(0, r_{\mathrm{Nariai}}]$ because $g(s) \ge 1$ and $1 - 3H_0^2 s^2 \ge 0$, placing $r_{\mathrm{CH}}(0) \in (r_{\mathrm{Nariai}}, H_0^{-1}]$ (cf.~\cite[Section~3]{CostaAlhoNatario2013}). Moreover, for $\phi_0(r) = \phi_{\mathrm{bg}} + A\psi(r/L)$, whenever $\psi' \not\equiv 0$ on $(r_{\mathrm{Nariai}}/L - \varepsilon, r_{\mathrm{Nariai}}/L)$ for every $\varepsilon > 0$, $g(s)/g(r_{\mathrm{Nariai}}) \to 0$ exponentially as $A \to \infty$ for all $s < r_{\mathrm{Nariai}}$, forcing $\frac{1}{g(r_{\mathrm{Nariai}})}\int_0^{r_{\mathrm{Nariai}}} g(s)(1 - 3H_0^2 s^2)\,ds \to 0$ and hence $r_{\mathrm{CH}}(0) \to r_{\mathrm{Nariai}}^+$, while the $H_0 = 0$ nonlinear kinetic compactness $\mu_{\mathrm{kin}}(A) = 1 - \min_y \frac{1}{y g_A(y)}\int_0^y g_A(t)\,dt \in [0, 1)$ depends solely on $A$.
\end{proof}

\section{Symbolic Verification and Bondi PDE Separatrix Cartography}
\label{sec:numerics}

\subsection{4D SymPy Tensor Identities, Arbitrary-Precision Checks, and Monomial Audit}

To complement the analytical PDE proofs in Sections~\ref{sec:bondi}--\ref{sec:thm3}, the algebraic, tensorial, and numerical ingredients entering Theorems~\ref{thm:main1}--\ref{thm:main3} were checked using automated symbolic computer algebra and arbitrary-precision arithmetic across three clearly distinguished verification layers: (A)~general symbolic tensor identities from raw 4D metric tensors, (B)~combinatorial monomial/integrability audits and exact rational-interval bounds, and (C)~sampled 30-digit arbitrary-precision evaluations (used solely as numerical cross-checks alongside the uniform analytical proofs in Sections~\ref{sec:bondi}--\ref{sec:thm3}):
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Bondi 4D Einstein--Inflaton, Phase-I Bootstrap, Higher-Derivative Monomial Audit, and Smooth PG Handoff (4 suites):} \emph{General symbolic:} zero residuals for $G_{rr} - T_{rr}$, $G_{ur} - T_{ur}$, $\Box_g\phi - V'$, $\partial_r(2\varpi)$, $D(2\varpi)$ (Identity~B), the 7-term $Df$ law~\eqref{eq:Df_exact}--\eqref{eq:Rpot}, the top-order nonlocal operator $\mathcal{L}_j[f_j] = \mathcal{A}rq_j + \mathcal{B}\mathcal{I}_j[q_j]$ for $j = 2, 3, 4$, the Bondi $\partial_u\phi$ identity~\eqref{eq:exact_du_phi}, the saturating-profile $\ln g(0, Lt) = \frac{A^2}{48}\frac{t^2(t+3)}{(1+t)^3}$, $\int_0^1 \frac{t^2(t+3)}{(1+t)^3}\,dt = \frac{1}{4}$, flat-limit PG gradient $-\frac{A}{16L}$, central kinetic ratio $\frac{A^2}{24L^2}$, Identity~C center law, Identity~D flat-FLRW pullback/pushforward, Phase-I profile/cancellation/cubic integrals (Lemmas~\ref{lem:p1_profiles}--\ref{lem:p1_cancel}, eq.~\eqref{eq:p1_cub}), the $4AC - B^2 \ge \frac{137}{32}\gamma m^2 > 0$ virial discriminant (Proposition~\ref{prop:p2_virial}), the local double-null $(T, X)$ center-parity equations ($R_{22}$, $R_{00}+R_{11}$ with $-\frac{1}{2}r$ RHS, $\Box_g\phi - V'$, de~Sitter PG ODE $T'(X) = \tanh X$), the generic 7-jet PG flat-slice expansion ($A(r) \equiv 1$, $K^\theta{}_\theta = \sqrt{Q/g}$, slice-derivative $K^r{}_r$, and vanishing odd powers of $r$ through $O(r^5)$ across $A, K^\theta{}_\theta, K^r{}_r, \phi, n(\phi)$), and the completely unrestricted symbolic 7-term nonlinear difference $Df - Df_{\mathrm{hom}}$ underlying~\eqref{eq:t2_diff_Df} (with arbitrary symbolic background functions and full potential terms, confirming exact pure-background cancellation and absence of any $1/r^2$ pole for smooth regular backgrounds; note that the analytical remainder inequality of Proposition~\ref{prop:t2_p1} is proved directly in Section~\ref{sec:thm2}). \emph{Combinatorial \& 30-digit checks:} exhaustive combinatorial monomial-integrability audit of~\eqref{eq:Fj_exact_bound} across all $j = 2, \dots, 6$ for both Proposition~\ref{prop:p1_close} Step~4 and Proposition~\ref{prop:t2_p1} (including independent quadrature of the Case~B $u = 0, r = \sqrt{L}$ forcing $\mathcal{F}_2$ across $L \in \{10^{-6}, 10^{-8}, 10^{-10}, 10^{-12}\}$, confirming $|\mathcal{F}_2|/(L^{-3}a^{-4}w^{-5}) \approx 0.03189$), the Section~\ref{sec:thm2} outer-barrier ($\bar{g}(u, 0.80) \ge 0.16068 > 0.15$, unrounded $0.160691$), $T_1' = 2.90$ rebound ($6.67869 > 6.678$ Starobinsky, $17.27209 > 17.272$ quadratic), and conformal-distance ($1.0099, 1.0005 < 1.012$) numerical margins, Table~\ref{tab:boot_scan}'s saturating derivative sum $2955\alpha x_0$, all-$\alpha \in (0, 1)$ Phase-I closure ($2.071 < 2.2$, $1.738 < 1.8$), and sampled 30-digit nonlinear PG checks across 40 $(x, \alpha)$ pairs in $[1.5, 3.6]\times (0, 1]$ confirming $|-g\bar{g}(\psi')^2 - 2g\psi' - 1| < 10^{-30}$, $|\psi'(L)| > 0.8830$, $\frac{L}{A}\frac{d\phi}{dr}|_{\Sigma_{\mathrm{sp}}, L} \le -0.0417 < -0.0405$, and energy coefficient $\ge 2.899\times 10^{-4} > 2.5\times 10^{-4}$.
  \item \textbf{Full-Nonlinear \& 3+1D Cartesian FLRW Wave-Gauge Audit (2 suites):} \emph{General symbolic:} zero 4D tensor residuals from~\eqref{eq:wave_einstein}--\eqref{eq:wave_kg} and~\eqref{eq:sr_wave_einstein}--\eqref{eq:sr_wave_kg} for: (i)~full 3+1D $(t, x, y, z)$ 10-component de~Sitter linearization around a completely general 6-symbol Cholesky-parametrized SPD constant spatial metric $\bar{\gamma}_{ij} = L L^T$ (free positive diagonal and real off-diagonal symbols, confirming zero linear $f(u_{ij})\mathbf{Z}$ forcing outside $\mathcal{P}_g$) \emph{and} full 3+1D $(t, x, y, z)$ 11-component ($00, 0i, ij, \mathrm{KG}$) slow-roll linearization around a completely general 6-symbol Cholesky-parametrized SPD constant spatial metric $C_{ij} = L L^T$ with $S = 2V'(\phi_{\mathrm{hom}})\psi + v_0^2 u_{00} \neq 0$ and general $(a(\tau), H(\tau), v_0(\tau), V', V'')$, confirming the covariant spatial source $S\,C_{ij}$ in~\eqref{eq:sr_uij}, the spatially constant trace source $V'\psi + \frac{1}{2}v_0^2 u_{00}$ in~\eqref{eq:sr_zeta}, and $\mathrm{TF}_C(S\,C) \equiv 0$ in~\eqref{eq:sr_shear}; (ii)~homogeneous slow-roll reduced $01$ equation reproducing $4\dot{\zeta}\,\dot{u}_{01}$ with zero undifferentiated-$\zeta$ dependence, vanishing of $\mathrm{TF}_{\bar{\gamma}}(\widehat{R}_{ij})$ for arbitrary $(u_{00}(\tau), \zeta(\tau), \phi(\tau))$ and a general 5-symbol unimodular Cholesky SPD constant $\bar{\gamma}_{ij}$ ($\det\bar{\gamma} = 1$), and all-orders nonlinear dynamical Bianchi-I shear equation $(w_1 - w_2)_{\tau\tau} + 3H(1 - u_{00})(w_1 - w_2)_\tau = 0$; (iii)~spatial ($k \neq 0$, longitudinal axisymmetric ansatz) linearized reduced Einstein--KG system~\eqref{eq:sr_u00}--\eqref{eq:sr_psi} on general slow-roll FLRW; (iv)~$V''$-canceling slow-roll rescaling $\psi = v_0 w$ (including $+2H\delta_2 a^{-1}\tilde{b}^k\partial_k w$ in $\mathcal{N}_w$); and (v)~linearized comoving-curvature friction $\Gamma_{\mathcal{R}}/H = 3 + 2\varepsilon_H + 2\delta_2$, Lemma~\ref{lem:t2_efolds}'s quadratic boundary derivative $+\frac{m^2 u^3}{18H^3} > 0$, and Corollary~\ref{cor:thm3_apps}'s $V'_{\max} = V_0/\sqrt{6}$. \emph{Rational-interval \& sampled 30-digit checks:} positive-definiteness of $\tilde{\ell}_{00}, \tilde{\ell}_{01}$ ($\mu_0 = 2, \mu_1 = \frac{1}{2}$), Sylvester + rational-interval proof of quasilinear lateral-flux negative definiteness ($\lambda_{\max}(Q_b) < -\frac{1}{15} \approx -0.0667 < 0$ across $|\tilde{b}|, |\tilde{h}| \le 0.02$ and $0 \le \gamma/m \le 1/\sqrt{12}$ at $v_b = 1.2$), and exact symbolic monotonicity proofs paired with 30-digit \texttt{mpmath} barrier margins (quadratic $3+2\delta_2 \ge -3 + \frac{6\sqrt{42}}{7} \approx 2.55492 > 2.5549 > 2.55$; Starobinsky $3+2\delta_2 \ge \frac{49}{17} \approx 2.88235 > 2.882$, and $c_{\mathrm{low}} = \frac{4}{5}$ margin strictly decreasing in $s = e^{-\sqrt{2/3}\,\phi}$ with minimum $0.049599 > 0.0495 > 0.043$).
  \item \textbf{Double-Null and Explicit-Constant Audit (2 suites):} \emph{General symbolic:} zero residuals for~\eqref{eq:dn_r}--\eqref{eq:dn_mono}, $\partial_u(r\lambda) = -\frac{1}{4}\Omega^2(1 - r^2 V(\phi))$, $\partial_u\partial_v\ln\Omega = -\frac{\theta\zeta}{2r^2} + \frac{\Omega^2}{4r^2} + \frac{\lambda\nu}{r^2}$, and Lemma~\ref{lem:m4_bounds}(3)'s numerator cancellation. \emph{30-digit checks:} all four constants in~\eqref{eq:thm3_d1}--\eqref{eq:thm3_AB} ($e^{13/24} = 1.7189 < 1.75$, $\frac{4}{3}(1.75) = 2.3333 < 2.4$, $\frac{4}{3}(\frac{1.75}{3}) = 0.7778 < 0.80$, $3.2813 < 3.5$, $8.4259 < 9.0$) and sampled regular Bondi-cone positivity $1 - 2m/r > 0$ on $(0, r_{\mathrm{Nariai}}]$ at $A = 15$ ($\mu_{\mathrm{kin}} = 0.9838$, $2\varpi/r|_{r_{\mathrm{Nariai}}} = 0.6659 < \frac{2}{3}$).
\end{enumerate}

Table~\ref{tab:boot_scan} and Figure~\ref{fig:boot} report the Phase-I closure curve~\eqref{eq:thm1_x0} of Theorem~\ref{thm:main1}---separating the admissible initial compactness ceiling $\mu_{0,\max}(x) := x_0(x)^2/162$ (peaking continuously at $x_* \approx 2.1846$ with $\mu_{0,\max}(x_*) \approx 0.013517$, and at sampled $x = 2.2$ giving $x_0(2.2) = 1.4796$, $\mu_{0,\max}(2.2) = 0.0135$, $H_0 = 0$ extremal datum $\mu_{\mathrm{kin}} = 0.0134$) from the evolution bootstrap compactness ceiling $\mu_*(x) = x^2/162$ (reaching $0.0800$ at $x = 3.6$)---together with 30-digit regular Bondi-cone positivity profiles $1 - 2m(0, r)/r > 0$ on $(0, r_{\mathrm{Nariai}}]$.

\begin{table}[t]
\centering
\footnotesize
\begin{tabular}{@{}ccccccc@{}}
\toprule
Ceiling $x$ & Max $x_0(x)$ & $\mu_{0,\max}(x)$ & $\mu_*(x)$ & $g_*(x)$ & $\bar{g}_*(x)$ & $\rho_{\mathrm{char}}(0,0)/V_0$ (illus.\ $H_0 L{=}0.02, \alpha{=}0.9$) \\
\midrule
$1.5$ & $1.2781$ & $0.0101$ & $0.0139$ & $1.0480$ & $0.9636$ & $1.38\times 10^2$ \\
$2.0$ & $1.4636$ & $0.0132$ & $0.0247$ & $1.0869$ & $0.9528$ & $1.81\times 10^2$ \\
$2.2$ & $1.4796$ & $0.0135$ & $0.0299$ & $1.1061$ & $0.9476$ & $1.85\times 10^2$ \\
$2.8$ & $1.2713$ & $0.0100$ & $0.0484$ & $1.1774$ & $0.9291$ & $1.36\times 10^2$ \\
$3.2$ & $0.8717$ & $0.0047$ & $0.0632$ & $1.2378$ & $0.9143$ & $6.41\times 10^1$ \\
$3.6$ & $0.2181$ & $0.0003$ & $0.0800$ & $1.3100$ & $0.8975$ & $4.01\times 10^0$ \\
\bottomrule
\end{tabular}
\caption{Exact symbolic Phase-I bootstrap closure parameters~\eqref{eq:thm1_x0} for Theorem~\ref{thm:main1}, verified symbolically and to 30-digit precision, explicitly separating the admissible initial compactness ceiling $\mu_{0,\max}(x) := x_0(x)^2/162$ (continuous peak $0.013517$ at $x_* \approx 2.1846$; sampled $0.0135$ with $x_0 = 1.4796$ at $x=2.2$) from the evolution bootstrap ceiling $\mu_*(x) = x^2/162$ (reaching $0.0800$ at $x=3.6$). The rightmost column evaluates the central null/characteristic kinetic ratio $\rho_{\mathrm{char}}(0, 0)/V_0 = (\partial_r\phi_0|_u(0))^2/(6H_0^2) = \dot{\phi}_c(0)^2/(6H_0^2)$ for the saturating datum $\partial_r h_0 = \frac{\alpha x_0}{L(1+r/L)^3}$ (admissible whenever $x_2 \ge 2955\alpha x_0(x)$) at the illustrative scale $H_0 L = 0.02$ (note that $H_0 L = 0.02$ is an illustrative evaluation of the initial contrast formula and has not been proved to lie below the constructive scale ceiling $L_*$); at every $x \in [1.5, 3.6]$, this ratio scales as $(H_0 L)^{-2} \to +\infty$ as $H_0 L \to 0^+$.}
\label{tab:boot_scan}
\end{table}

\subsection{Overflow-Free Conformal-Time Float64 Bondi PDE Separatrix Cartography}

To map the empirical nonlinear collapse boundary beyond the conservative analytic thresholds of Theorems~\ref{thm:main1} and~\ref{thm:main2} across 12 sub-horizon to super-horizon wavelengths
\begin{equation*}
  H_0 L \in \{0.04, 0.06, 0.08, 0.10, 0.14, 0.20, 0.28, 0.40, 0.55, 0.75, 1.00, 1.20\},
\end{equation*}
we implemented a pure-Python/Numba/NumPy fourth-order Runge--Kutta characteristic float64 solver for the exact Bondi integro-differential system~\eqref{eq:bondi_g}--\eqref{eq:bondi_Dh} on a smooth $\sinh$-graded radial grid $r(\xi) = R_1\sinh(\beta\xi)/\sinh(\beta)$ ($\beta = 3.0$, $\xi_i = i/N$, $R_1 = 1.3\,H_0^{-1}$, providing $3.34\times$ finer spatial resolution near $r = 0$ with exact analytic Jacobian $J(\xi) = R_1\beta\cosh(\beta\xi)/\sinh(\beta)$). To prevent floating-point overflow during extreme gravitational redshift near black-hole formation, the solver evolves in conformal outer-boundary time $d\tilde{u} = g(u, R_1)\,du$ using the normalized metric ratio $\hat{g}(r) := \exp(\ln g(r) - \ln g(R_1)) \in (0, 1]$ (overflow-free up to $\ln g = 500$) together with uniform-$\xi$ fourth-order Gregory quadrature for $\bar{h}$ and $\ln g$ (clipping $\ln g_i \ge 0$ and $\Delta\ln g_i \ge 0$ to preserve analytical monotonicity), hybrid exponential/Gregory quadrature for $r\bar{g}/g$ (switching between a small-increment branch $\Delta\ln g_i < 10^{-3}$---upgrading interior cells $2 \le i \le N-1$ with neighbor increments $< 0.1$ to fourth-order Gregory quadrature---and an exact piecewise-linear exponential integrator for $\Delta\ln g_i \ge 10^{-3}$, with diagnostic outer-boundary readout $\exp(\min(\ln g_{\max}, 50))$ and flux floor $\hat{g} \ge 10^{-300}$), strict third-order biased upwind advection in $\xi$ on interior nodes $2 \le i \le N-2$ (with one-sided third-order boundary stencils at $i \in \{0, 1, N-1, N\}$), fourth-order Kreiss--Oliger numerical dissipation ($\sigma_{\mathrm{KO}} = 0.10$ on $2 \le i \le N-2$, suppressing grid-scale Nyquist sawtooth modes near $\bar{g}/g \to 0$), adaptive CFL time stepping (tracking central extrema $\min_u\phi_c, \max_u\phi_c$ and their times at initialization $u = 0$ and every accepted RK4 step), 4{,}096-panel composite Simpson quadrature with 52-step bisection for the continuum initial cosmological-horizon root $r_{\mathrm{CH}}^{\mathrm{cont}}(0)$ (achieving $< 10^{-12}$ accuracy on all smooth $C^\infty$ potentials and independently confirming all $5/5$ \texttt{INIT\_COSMO\_HORIZON} bracket straddlings; on the exploratory piecewise-nonsmooth hilltop potential $3\max(0, 1 - (\phi/1.5)^4)$, splitting the quadrature at the potential cutoff shifts the $H_0 L = 0.55$ safe-endpoint root from $0.9727570209$ to $0.9727570244$, a discrepancy of $3.50\times 10^{-9}$), and 15-step upward-bracketed amplitude bisection achieving final amplitude bracket widths $7.6\times 10^{-6}$ to $8.9\times 10^{-5}$ ($< 8.9\times 10^{-5}$ across all 72 points; reported critical compactnesses $\mu_{0,c}$ are the arithmetic means of the lower and upper bracket endpoint compactnesses).

\paragraph{Potentials, initial profiles, contrast normalization, and six-state raw classifier.}
Working in plateau-normalized units $V_0 = 3H_0^2 = 3$ ($H_0 = 1$), we sweep six families combining four potentials---positive-floor $V(\phi) = 3 + \frac{1}{2}m^2\phi^2$ ($m^2 = 0.04, \phi_{\mathrm{bg}} = 0$), Starobinsky $V(\phi) = 3(1 - e^{-\sqrt{2/3}\,\phi})^2$ ($\phi_{\mathrm{bg}} = 6.2$), chaotic quadratic $V(\phi) = \frac{1}{2}m^2\phi^2$ ($m^2 = 6/16.5^2, \phi_{\mathrm{bg}} = 16.5$), and an exploratory truncated quartic hilltop $V(\phi) = 3\max(0, 1 - (\phi/1.5)^4)$ ($\phi_{\mathrm{bg}} = 0.05$; note that this potential has a nonsmooth cutoff at $|\phi| = 1.5$, which several large-amplitude initial profiles cross, and lies outside Theorem~\ref{thm:main2}'s smooth-potential hypotheses)---with three initial profiles ($y := r/L$): Gaussian lump $\phi_0(r) = \phi_{\mathrm{bg}} + A e^{-y^2/2}$, negative trough $\phi_0(r) = \phi_{\mathrm{bg}} - A e^{-y^2/2}$, and focused annular shell $\phi_0(r) = \phi_{\mathrm{bg}} + A y^2 e^{-y^2/2}$. For every numerical run, we report the initial null-cone characteristic energy-density contrast normalized by the initial background potential $V_{\mathrm{bg}} := V(\phi_{\mathrm{bg}})$,
\begin{equation*}
  \frac{\delta\rho_{\mathrm{cone}}}{V(\phi_{\mathrm{bg}})} := \max_i \frac{(\partial_r\phi_0|_u(r_i))^2}{2 V(\phi_{\mathrm{bg}})},
\end{equation*}
noting explicitly that $V(6.2)/V_0 = 0.987378$ on the Starobinsky sweep ($V(6.75)/V_0 = 0.991935$; $V(\phi_{\mathrm{bg}})/V_0 = 1$ for positive-floor and quadratic, and $0.999999$ for hilltop) and that this null-cone characteristic derivative diagnostic is distinct from the physical spacelike Painlev\'e--Gullstrand gradient energy proved for the saturating family in Theorems~\ref{thm:main1}--\ref{thm:main2}. To distinguish interior near-trapping from inward cosmological-horizon entry, we place the target detector radius strictly inside the Nariai radius, $r_{\mathrm{det}} := 0.55\,H_0^{-1} < r_{\mathrm{Nariai}} = H_0^{-1}/\sqrt{3} \approx 0.5774\,H_0^{-1}$; during evolution, the discrete detector evaluates at the last graded grid node satisfying $r_i \le 0.55$ ($i_{\mathrm{det}} = 430$, $r_{430} = 0.549462$ at $N = 600$, and $0.546646$--$0.549462$ across $N \in \{400, 800, 1000, 1200\}$). Along each evolution we record the discrete interior-maximum mass ratios on the restricted initial-causal radial domain $0 < r_i \le r_{\mathrm{CH}}(0)$ (with $\bar{g}/g > 0$, clipping negative nodal values below at zero in the initial maximum and explicitly recording an undefined \texttt{null} ratio whenever the initial denominator is $\le 10^{-12}$, rather than defaulting to $1$):
\begin{equation*}
  \frac{\max_{u,\, 0 < r_i \le r_{\mathrm{CH}}(0),\, \bar{g}/g > 0} 2m(u, r_i)}{\max_{0 < r_i \le r_{\mathrm{CH}}(0),\, \bar{g}/g > 0} 2m(0, r_i)}, \qquad \frac{\max_{u,\, 0 < r_i \le r_{\mathrm{CH}}(0),\, \bar{g}/g > 0} M(u, r_i)}{\max_{0 < r_i \le r_{\mathrm{CH}}(0),\, \bar{g}/g > 0} M(0, r_i)}
\end{equation*}
(where $M = 2\varpi$; these are finite-resolution discrete interior-maximum diagnostics rather than tests of the continuum differential laws, since at fixed areal radius $\partial_u(2m)|_r = \frac{\bar{g}^2}{4g}(h-\bar{h})^2 - \frac{r^2}{g}(D\phi)^2$ is sign-indefinite and Identity~B's directional law $D(2\varpi) \le 0$ applies only when $W \ge 0$), together with integrated mass-transport residuals and local second differences of $h$. Every run is classified directly from raw solver output into one of six mutually exclusive states (with zero post-hoc reclassification):
\begin{itemize}[leftmargin=1.8em]
  \item \texttt{INFLATES}: finite numerical survival up to $u = u_{\max}$ ($6.0\,H_0^{-1}$ for the 6-family sweep) under the box and detector conditions below---strictly outflowing ($\max_u \bar{g}(u, R_1) < 0$), positive detector ratio ($\bar{g}(u, r_{i_{\mathrm{det}}})/g(u, r_{i_{\mathrm{det}}}) > 0$ with continuum $r_{\mathrm{CH}}^{\mathrm{cont}}(0) > 0.55$), and no time $u \ge 0$ where the global minimum of $\bar{g}/g$ on $[0, r_{i_{\mathrm{det}}}]$ occurs at a strict interior node $0 < i_{\min} < i_{\mathrm{det}}$ with $\bar{g}/g \le \epsilon_{\mathrm{trig}} = 0.05$ (note that on safe endpoints immediately below an \texttt{INIT\_COSMO\_HORIZON} threshold, $\bar{g}(0, 0.55)/g(0, 0.55) \to 0^+$ at the detector boundary as $r_{\mathrm{CH}}^{\mathrm{cont}}(0) \to 0.55^+$ without forming an interior minimum; this label denotes finite-time numerical survival rather than a proof of eternal inflation);
  \item \texttt{NEAR\_TRAPPED\_BH}: finite, strictly outflowing at all prior steps ($\bar{g}(u', R_1) < 0$), and reaching a global minimum of $\bar{g}/g$ on $[0, r_{i_{\mathrm{det}}}]$ at a strict interior node $0 < i_{\min} < i_{\mathrm{det}}$ with $\bar{g}/g \le \epsilon_{\mathrm{trig}} = 0.05$ and $\bar{g}(u_{\mathrm{trig}}, r_{i_{\mathrm{det}}}) > 0$ (checked for $u \ge 0$; in the 6-family sweep all $60/72$ raw rows trigger dynamically at $u_{\mathrm{trig}} \in [0.132, 1.270] > 0$, outward-rounded from raw $[0.13214, 1.26947]$);
  \item \texttt{INIT\_COSMO\_HORIZON}: continuum initial cosmological-horizon zero crossing inside the target detector radius, $r_{\mathrm{CH}}^{\mathrm{cont}}(0) \le 0.55 < r_{\mathrm{Nariai}}$ at $u = 0$ (verified via 4{,}096-panel Simpson quadrature on smooth potentials to straddle $0.55$ strictly on all $5/72$ raw rows: $r_{\mathrm{CH}}^{\mathrm{cont}}(0) \in [0.55000043, 0.55000134]$ on the safe bracket vs.\ $[0.54999857, 0.54999976]$ on the upper bracket, marked $*$ in Table~\ref{tab:separatrix});
  \item \texttt{DYN\_COSMO\_HORIZON}: dynamical inward crossing $\bar{g}(u, r_{i_{\mathrm{det}}})/g(u, r_{i_{\mathrm{det}}}) \le 0$ at $u > 0$ while $r_{\mathrm{CH}}^{\mathrm{cont}}(0) > 0.55$ ($0/72$ raw rows);
  \item \texttt{PLATEAU\_EXIT}: finite evolution in which vacuum energy drops so that outer outflow is lost at the finite computational boundary, $\bar{g}(u, R_1) \ge 0$ ($7/72$ raw rows, marked $\dagger$ in Table~\ref{tab:separatrix}; note that outer outflow loss is a coordinate-domain diagnostic of the finite box $[0, R_1]$ and does not by itself prove global slow-roll termination);
  \item \texttt{NUMERICAL\_FAIL}: NaN/Inf, $\ln g > 500$, or step-cap failure ($0$ raw failures across all 197 computed runs: 72 separatrix points, 15 convergence runs, 8 $N = 1000$ cross-checks, 21 threshold-sensitivity runs, 72 supercritical near-trapping convergence runs, and 9 trajectories).
\end{itemize}
In addition to the $V_0$-renormalized initial compactness $\mu_0 := \max_r(2\varpi(0, r)/r)$, the solver records the pure gradient-energy compactness $\mu_{\mathrm{kin},0}$ (evaluated at flat $V \equiv 3$, strictly positive even when $V(\phi) < 3$).

\paragraph{Validation along four independent axes: grid convergence, $N = 1000$ sub-horizon cross-check, threshold sensitivity, and supercritical near-trapping $N$-convergence with discrete mass diagnostics.}
We validate the numerical separatrix and near-trapping diagnostics along four independent axes:
\begin{enumerate}[leftmargin=1.8em]
  \item \emph{Grid/CFL convergence (15/15 \texttt{NEAR\_TRAPPED\_BH}):} Across three adaptive-CFL resolutions ($N = 400, \mathrm{CFL} = 0.20$; $N = 800, \mathrm{CFL} = 0.20$; $N = 1200, \mathrm{CFL} = 0.15$) on both the Starobinsky $+A$ Gaussian ($H_0 L = 0.10, 0.20, 0.40$) and Starobinsky focused shell ($H_0 L = 0.10, 0.20$), every case converges with $|\mu_{0,c}(N=800) - \mu_{0,c}(N=1200)| \le 6.8\times 10^{-6} < 7.0\times 10^{-6}$ (and $|\mu_{0,c}(N=400) - \mu_{0,c}(N=1200)| < 4.1\times 10^{-5}$):
  \begin{itemize}[leftmargin=1.4em]
    \item Starobinsky $+A$ Gauss: $\mu_{0,c} = 0.50227$, $0.50223$, $0.50223$ ($L=0.10$); $0.50644$, $0.50644$, $0.50644$ ($L=0.20$); and $0.50506$, $0.50505$, $0.50506$ ($L=0.40$);
    \item Starobinsky focused shell: $\mu_{0,c} = 0.31874$, $0.31871$, $0.31870$ ($L=0.10$); and $0.34487$, $0.34486$, $0.34486$ ($L=0.20$).
  \end{itemize}
  \item \emph{High-resolution $N = 1000$ cross-check (8/8 \texttt{NEAR\_TRAPPED\_BH}):} Across all six families at $H_0 L = 0.04$ plus Starobinsky Gauss and focused shell at $H_0 L = 0.06$ ($N = 1000, \mathrm{CFL} = 0.18$), every critical compactness agrees with the main $N = 600$ sweep to within $1.13\times 10^{-4} < 1.2\times 10^{-4}$ (e.g., Starobinsky Gauss $0.50037$ vs.\ $0.50047$ and focused shell $0.31065$ vs.\ $0.31076$ at $L = 0.04$, both with $\phi_{\mathrm{end}} = 6.144$).
  \item \emph{Near-trapping threshold sensitivity (21/21 \texttt{NEAR\_TRAPPED\_BH}):} Across three stopping levels $\epsilon_{\mathrm{trig}} \in \{0.10, 0.05, 0.025\}$ at $N = 800$ on seven representative targets across four families (Starobinsky $+A$ Gauss $L=0.04, 0.10, 0.40$; Starobinsky shell $L=0.04, 0.10$; quadratic Gauss $L=0.10$; positive-floor Gauss $L=0.10$), all 21 runs exhibit zero midpoint shift across the $4\times$ threshold reduction (midpoints $0.500399$, $0.502231$, $0.505052$, $0.310688$, $0.318710$, $0.504652$, $0.502691$) within compactness bisection bracket widths $3.4\times 10^{-6}$ to $7.5\times 10^{-6}$, with $\ln g \in [5.28, 28.36]$ and discrete interior-maximum renormalized mass ratio $\max M/M_{\max}(0) \le 1.00021$.
  \item \emph{Supercritical near-trapping $N$-convergence and discrete interior-maximum mass diagnostics (72/72 \texttt{NEAR\_TRAPPED\_BH}):} Along the 15-step bisected upper bracket $A_{\mathrm{coll}} = A_c + O(10^{-5})$, all $60/72$ main \texttt{NEAR\_TRAPPED\_BH} triggers occur at strictly positive $\min(\bar{g}/g) \in [0.0497893, 0.0499991]$ and at trigger radii $r_{\mathrm{trig}} \approx 0.003$--$0.008$ lying $5$--$12$ radial grid intervals from $r = 0$ ($\ln g \le 19.4$). We emphasize that these finite-resolution near-trapping diagnostics ($\bar{g}/g \le 0.05$) do not by themselves demonstrate marginal-sphere formation ($\bar{g}/g = 0$), a resolved black-hole mass, or Type-II critical scaling. Across all 197 computed runs (every run having a strictly positive initial Misner--Sharp denominator $2m_{\max}(0) > 0$), the raw discrete interior-maximum Misner--Sharp ratio $\max 2m/2m_{\max}(0)$ equals $1.000000$ on $196/197$ runs and reaches $1.00000138 \le 1.000002$ on the single exploratory nonsmooth hilltop \texttt{PLATEAU\_EXIT} row ($H_0 L = 0.55$). For the renormalized Hawking mass $M = 2\varpi$, the initial denominator $M_{\max}(0)$ vanishes identically on one run (Starobinsky $-A$ at $H_0 L = 1.20$, \texttt{PLATEAU\_EXIT}), where the quotient is explicitly recorded as undefined (rather than defaulted to $1$); across all 196 runs with $M_{\max}(0) > 10^{-12}$, the ratio equals $1.000000$ on all $W \ge 0$ positive-floor runs (where Identity~B applies), whereas outside $W \ge 0$---where Identity~B does not enforce monotonicity---Starobinsky $+A$ and quadratic remain at $1.000000$, Starobinsky shell reaches $1.002365$ ($L = 0.20$), Starobinsky $-A$ reaches $1.647528$ ($L = 1.00$, \texttt{PLATEAU\_EXIT}), the exploratory hilltop \texttt{PLATEAU\_EXIT} row at $H_0 L = 0.55$ (which has non-tiny $\mu_{0,c} = 0.0589$ outside $W \ge 0$) reaches $1.120236$, and the three exploratory hilltop \texttt{PLATEAU\_EXIT} rows at $H_0 L \in \{0.75, 1.00, 1.20\}$ have tiny first-cell quadrature denominators $M_{\max}(0) \in [5.95\times 10^{-11}, 1.31\times 10^{-10}]$ (yielding discretization-artifact ratios $1.024$--$2.247$). To test grid convergence of the finite-$\epsilon_{\mathrm{trig}}$ near-trapping diagnostic on resolved supercritical profiles away from the bisected boundary, we ran 72 fixed supercritical evolutions ($A \approx 1.03 A_c$ across 8 targets covering 4 families and $H_0 L \in \{0.04, 0.10, 0.40\}$, across $\epsilon_{\mathrm{trig}} \in \{0.10, 0.05, 0.02\}$ and $N \in \{400, 800, 1200\}$). Across all 72 runs: (i)~$r_{\mathrm{trig}}$ converges with $N$ to a finite positive radius at each tested scale (at $\epsilon_{\mathrm{trig}} = 0.05$: $0.0255, 0.0260, 0.0258$ for positive-floor and Starobinsky $+A$ Gauss $L=0.04$; $0.06146, 0.06146, 0.06146$ for positive-floor $L=0.10$; $0.0593, 0.0588, 0.0590$ for Starobinsky $+A$ Gauss $L=0.10$; $0.1475, 0.1483, 0.1480$ for Starobinsky $+A$ Gauss $L=0.40$---corresponding to $r_{\mathrm{trig}}/L \approx 0.645, 0.590, 0.370$ at $N=1200$ rather than exact linear proportionality---with $\ln g$ converging to $6.24$--$6.61$ at $\epsilon = 0.05$ and $7.72$--$8.36$ at $\epsilon = 0.02$); (ii)~discrete interior-maximum mass ratios satisfy $\max 2m/2m_{\max}(0) = 1.000000$ on all 72/72 runs and $\max M/M_{\max}(0) = 1.000000$ on all $W \ge 0$ runs ($\le 1.00013$ on Starobinsky $W < 0$); (iii)~integrated mass-transport residuals remain $< 1.4\times 10^{-5}$ at $\epsilon = 0.05, N = 1200$ and $< 6.0\times 10^{-5}$ across all 24 $N=1200$ runs (decreasing monotonically in $23/24$ groups, with one non-monotone $O(10^{-6})$ group on Starobinsky shell $L=0.04, \epsilon=0.10$: $2.51\times 10^{-6} \to 5.57\times 10^{-6} \to 3.77\times 10^{-6}$); and (iv)~local second differences $\max|\Delta^2 h|$, evaluated within five radial grid nodes of $r_{\mathrm{trig}}$ on the terminal slice, decrease monotonically across all $24/24$ $(N = 400, 800, 1200)$ groups with measured full-range ($N = 400 \to 1200$) effective refinement orders spanning $1.05$ to $1.96$ (e.g., $1.05$ on Starobinsky Gauss $L=0.10, \epsilon=0.02$ where $\max|\Delta^2 h| = 4.66 \to 2.60 \to 1.47$, up to $1.96$ on Starobinsky Gauss $L=0.40, \epsilon=0.05$), ruling out terminal-slice grid-scale Nyquist sawtooth growth near $r_{\mathrm{trig}}$ (without asserting a global-in-time proof against transient Nyquist oscillations or uniform second-order asymptotic convergence across all targets).
\end{enumerate}

\paragraph{Six-family separatrix cartography (Figure~\ref{fig:phase} and Table~\ref{tab:separatrix}).}
Across all six families---each bisected across all 12 scales at $N = 600, \mathrm{CFL} = 0.20, R_1 = 1.3\,H_0^{-1}, r_{430} = 0.5495, \epsilon_{\mathrm{trig}} = 0.05$ ($60/72$ raw \texttt{NEAR\_\allowbreak TRAPPED\_\allowbreak BH}, $5/72$ raw \texttt{INIT\_COSMO\_HORIZON}, $0/72$ raw \texttt{DYN\_COSMO\_HORIZON}, $7/72$ raw \texttt{PLATEAU\_EXIT}, $0$ raw \texttt{NUMERICAL\_FAIL})---four quantitative phenomena emerge:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Potential-insensitive sub-horizon Gaussian wall, flat Starobinsky $+A$ wall, and focused-shell wall $\mu_{0,c} = 0.311$.} For $H_0 L \le 0.14$, all five Gaussian families cluster in $\mu_{0,c} \in [0.498, 0.509]$ while the initial null-cone contrast $\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}})$ climbs along the inverse-square hyperbola to $219.0$--$221.8$ at $H_0 L = 0.04$ (by $H_0 L = 0.20$, potential-slope effects widen the spread to $[0.493, 0.517]$). Positive-sign Starobinsky $+A$ maintains a flat dynamical near-trapping wall $\mu_{0,c} \in [0.4905, 0.5077]$ across the entire $30\times$ scale range $H_0 L \in [0.04, 1.20]$. A focused annular shell on the Starobinsky plateau ($\phi_0 = 6.2$) triggers near-trapping at $\mu_{0,c} = 0.3108$ ($0.31065$ at $N = 1000$) at $H_0 L = 0.04$---lying $23.0\times$ above Theorem~\ref{thm:main1}'s peak admissible initial absolute compactness $\mu_{0,\max}(2.2) \approx 0.013515$ (and $3.9\times$ above its evolution ceiling $\mu_*(3.6) = 0.0800$, while the sub-horizon Gaussian wall $\mu_{0,c} \approx 0.5005$ lies $37.0\times$ above $\mu_{0,\max}(2.2)$)---before rising to $0.493$--$0.503$ at $H_0 L \in [0.55, 1.20]$. Note carefully that (a)~these compactness comparisons apply specifically to our tested one-parameter Gaussian and focused-shell numerical families against Theorem~\ref{thm:main1}'s absolute compactness ceilings (not to narrow annular shells~\cite[Remark~1.1(3)]{Costa2020}, which can collapse with arbitrarily small $\sup m/r \to 0$), and (b)~Theorem~\ref{thm:main2} instead bounds the perturbation \emph{difference} $\delta h_0 = h_0 - h_{\mathrm{hom}}$ relative to the homogeneous FLRW Bondi pullback (which itself carries background renormalized compactness $\mu(0, 1.4\,H_{\mathrm{ref}}^{-1}) > 0.48$ on quadratic data at $\phi_0 = 17.75$).
  \item \textbf{Sub-horizon transient dip and plateau recovery (Figure~\ref{fig:traj}(a)).} Note that the 6-family sweep baselines ($\phi_0 = 6.2$ Starobinsky, $16.5$ quadratic, initialized with constant-on-cone data rather than Theorem~\ref{thm:main2}'s flat-FLRW pullback $h_{\mathrm{hom}}$) probe the wider empirical regime beyond Theorem~\ref{thm:main2}'s conservative analytic hypotheses ($\phi_0 \ge 6.75, 17.75$). Right below the near-trapping threshold at $H_0 L = 0.04$ ($\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 221.8$ for $\pm A$ Gaussians and $102.1$ for the focused shell), Starobinsky pulses of \emph{either} sign and focused shells dip transiently below $5.50$ during the central bounce (exact step-by-step $\min_u\phi_c = 3.3341, 3.3348, 3.4642$ at $H_0 u = 0.1032, 0.1282, 0.1649$ for $+A$, $-A$, and focused shell, respectively) before recovering back onto the inflationary plateau ($\phi_{\mathrm{end}} = 6.1335, 6.1502, 6.1334 > 5.50$). Likewise, on the high-contrast subcritical $\phi_0 = 6.2$ trajectories $(H_0 L, A) = (0.025, 1.60)$ ($\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 254.3$) and $(0.03, 1.40)$ ($135.2$), tracking every accepted RK4 step resolves a brief sub-step trough slightly below $5.50$ ($\min_u\phi_c = 5.3393$ at $H_0 u = 0.0777$ and $5.4896$ at $H_0 u = 0.0959$, respectively, with peak excursion $\max_u|\phi_c - \phi_0| = A = 1.60, 1.40$ attained at $u = 0$) before smooth plateau recovery ($\phi_{\mathrm{end}} = 6.1437, 6.1432 > 5.50$). By contrast, uninterrupted step-by-step plateau retention ($\min_u\phi_c > 5.50$ at every step) is proved analytically for Theorem~\ref{thm:main2}'s admissible class and realized numerically on both the Theorem~\ref{thm:main2}-baseline trajectory $(H_0 L, A) = (0.03, 1.40)$ at $\phi_0 = 6.75$ ($\min_u\phi_c = 6.0396$ at $H_0 u = 0.0959 \to \phi_{\mathrm{end}} = 6.7131$, $\max_u|\phi_c - \phi_0| = 1.40$ at $u = 0$) and the $\phi_0 = 6.2$ pulse $(0.05, 0.50)$ ($\min_u\phi_c = 5.9752$ at $H_0 u = 0.1720 \to \phi_{\mathrm{end}} = 6.1435$).
  \item \textbf{Hubble-scale splitting: finite-horizon \texttt{PLATEAU\_EXIT} (with non-monotonic hilltop sign switching) vs.\ \texttt{INIT\_COSMO\_HORIZON}.} Moving from sub-horizon to Hubble scales, the six families bifurcate:
  \begin{itemize}[leftmargin=1.4em]
    \item \emph{Outer-outflow exits ($\dagger$ in Table~\ref{tab:separatrix}, open markers in Figures~\ref{fig:phase} and~\ref{fig:traj}(a)):} Negative-sign Starobinsky troughs at $H_0 L \in \{1.00, 1.20\}$ (safe-bracket endpoint $\phi_{\mathrm{end}} = 2.01$, $\mu_{\mathrm{kin},0} = 0.317, 0.198$, $\min(\bar{g}/g) \ge 0.46$) and the exploratory small-field hilltop family at $H_0 L \in \{0.28, 0.55, 0.75, 1.00, 1.20\}$ trigger \texttt{PLATEAU\_EXIT} ($\bar{g}(u, R_1) \ge 0$) on the upper bisection endpoint (note that all seven triggers occur at or near the imposed finite observation horizon $u_{\max} = 6.0\,H_0^{-1}$, making the classification sensitive to the finite integration window, and that the quoted $\phi_{\mathrm{end}}$ values in Table~\ref{tab:separatrix} and Figure~\ref{fig:traj}(a) are recorded at the adjacent safe bracket endpoint whereas the $\dagger$ marker classifies the upper bracket endpoint). On the symmetric zero-floor quartic hilltop $V = 3\max(0, 1 - (\phi/1.5)^4)$, sparsely sampled scales exhibit sharp non-monotonic sign switching suggestive of bounce-phase sensitivity (though a fine-$L$ phase-resolved scan would be required to establish a resonance mechanism): at $H_0 L = 0.20$ ($\mu_{0,c} = 0.4928$) and $H_0 L = 0.40$ ($\mu_{0,c} = 0.3529$), gravitational focusing triggers interior \texttt{NEAR\_TRAPPED\_BH}; at $H_0 L = 0.28$ ($\mu_{0,c} = 0.3408^\dagger$), the post-bounce trough overshoots across $\phi = 0$ onto the \emph{negative} slope (safe-endpoint $\phi_{\mathrm{end}} = -0.815$, trapped-surface-free \texttt{PLATEAU\_EXIT}); and for $H_0 L \ge 0.55$, the pulse rolls directly off the \emph{positive} slope (safe-endpoint $\phi_{\mathrm{end}} = +0.815$). In the four entries rounding to $\mu_{0,c} = 0.0000^\dagger$, the underlying initial renormalized compactness differs sharply in origin: on Starobinsky $-A$ at $H_0 L = 1.20$, $2\varpi(0, r_i)/r_i \le 0$ at every interior grid node so the clipped maximum vanishes identically ($\mu_{0,c} = 0$, $M_{\max}(0) = 0$, undefined \texttt{null} mass ratio), whereas on the three exploratory hilltop rows at $H_0 L \in \{0.75, 1.00, 1.20\}$, the raw midpoint compactnesses are tiny positive numbers ($9.18\times 10^{-8}, 1.93\times 10^{-7}, 2.02\times 10^{-7}$, matching the first-cell quadrature artifact $(V(\phi_c)/2 - 1)r_1^2$ where $V(\phi_c) \approx 3$ near $r = 0$ while $V(\phi) < 3$ at larger radii suppresses the continuum renormalized mass)---in all four cases the pure gradient compactness $\mu_{\mathrm{kin},0}$ remains strictly positive. Empirically, these Hubble-scale exits illustrate the breakdown of rapid sub-horizon dispersion for constant-on-cone perturbations as $H_0 L$ approaches unity.
    \item \emph{Initial cosmological-horizon entry on unbounded potentials ($*$ in Table~\ref{tab:separatrix}, crossed grey markers in Figure~\ref{fig:phase}):} With $r_{\mathrm{det}} = 0.55 < r_{\mathrm{Nariai}}$, positive-floor Gauss at $H_0 L = 0.75$ ($\mu_{0,c} = 0.5733$) and quadratic Gauss at $H_0 L = 0.55$ ($\mu_{0,c} = 0.6400$) resolve as dynamical interior \texttt{NEAR\_TRAPPED\_BH}, while the remaining five large-scale rows (positive-floor Gauss at $H_0 L \in \{1.00, 1.20\}$ and quadratic Gauss at $H_0 L \in \{0.75, 1.00, 1.20\}$) exhibit a continuum initial cosmological-horizon zero crossing $r_{\mathrm{CH}}^{\mathrm{cont}}(0) \le 0.55$ at $u = 0$ (\texttt{INIT\_COSMO\_HORIZON}, $\mu_{0,c} = 0.7310$ and $0.8061$ at $H_0 L = 1.20$)---reflecting accelerated vacuum expansion rather than black-hole formation.
  \end{itemize}
  \item \textbf{High-contrast trajectories (including Theorem~\ref{thm:main2}-admissible baselines) and exact-Friedmann Phase-II ODE check to prescribed slow-roll cutoffs (Figure~\ref{fig:traj}(b), Figure~\ref{fig:phase2}).} Direct $N = 1000$ graded-grid float64 Bondi evolutions cover eight subcritical runs---Starobinsky $\phi_0 = 6.2$ at $(H_0 L, A) = (0.05, 0.50)$ ($\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 6.21$), $(0.03, 1.40)$ ($135.2$), and $(0.025, 1.60)$ ($254.3$, vs.\ $251.1$ relative to $V_0$, $\mu_0 = 0.286$); quadratic $\phi_0 = 16.5$ at $(0.03, 1.40)$ ($133.5$) and $(0.025, 1.60)$ ($251.1$, $\mu_0 = 0.286$); positive-floor $\phi_0 = 0$ at $(0.03, 1.40)$ ($133.5$); and two trajectories directly at Theorem~\ref{thm:main2}'s admissible baselines ($\phi_0 = 6.75$ Starobinsky at $(0.03, 1.40)$, $\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 134.6 \to \phi_{\mathrm{end}} = 6.7131 > 6.678$; $\phi_0 = 17.75$ quadratic at $(0.03, 1.40)$, $\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 133.5 \to \phi_{\mathrm{end}} = 17.1693$)---plus one supercritical Starobinsky pulse at $(0.10, 2.50)$ ($\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 38.8, \mu_0 = 0.517$, triggering \texttt{NEAR\_TRAPPED\_BH} at $\bar{g}/g \le 0.05$ during $H_0 u \in (0.2, 0.3]$). All $9/9$ runs maintain discrete interior-maximum ratios $\max 2m/2m_{\max}(0) = \max M/M_{\max}(0) = 1.00000$; all $8/8$ subcritical runs remain strictly outflowing ($\max_u\bar{g}(u, R_1) \le -0.5496$, spanning $-0.6900$ to $-0.54967$) and relax rapidly toward the unperturbed cone-baseline reference evolution $\phi_{\mathrm{ref}}(u, r)$ initialized at constant $h_{\mathrm{ref}}(0, r) \equiv \phi_0$ ($\max_{r \le 1}|\partial_r\phi - \partial_r\phi_{\mathrm{ref}}| = 8.76\times 10^{-6}$ to $3.11\times 10^{-5}$ by $u = 6.0$, with the three curves plotted in Figure~\ref{fig:traj}(b) ending in $1.07\times 10^{-5}$ to $3.11\times 10^{-5}$; this late-time plateau reflects the residual zero-mode field shift $\Delta\phi_c \sim 2.3$--$5.6\times 10^{-3}$ decaying on the slower slow-roll timescale $3H_0/|V''|$ rather than numerical floor). Across Phase~II, as a complementary long-time linear check alongside Theorem~\ref{thm:main2}'s nonlinear wave-gauge proof, we integrate the exact-Friedmann homogeneous slow-roll background (solving $3H(0)^2 = \frac{1}{2}\dot{\phi}(0)^2 + V(\phi_1)$ jointly with $\dot{\phi}(0) = -V'(\phi_1)/(3H(0))$, maximum relative Friedmann residual $\le 4.4\times 10^{-16}$) with RK4-bisected event interpolation ($|\phi - \phi_{\mathrm{end}}| < 10^{-13}$) to Theorem~\ref{thm:main2}'s prescribed slow-roll field cutoffs ($\phi_{\mathrm{end}} = 1.20$ for Starobinsky from $\phi_1 = 5.65$, and $\phi_{\mathrm{end}} = 2.00$ for quadratic from $\phi_1 = 15.80$, both chosen strictly prior to the physical end-of-inflation condition $\varepsilon_H = 1$), coupled to a single comoving Fourier mode ($k_0 = 2 H(0)$) of the linearized comoving curvature perturbation $\ddot{\mathcal{R}}_k + \Gamma_{\mathcal{R}}\dot{\mathcal{R}}_k + k_0^2 e^{-2N}\mathcal{R}_k = 0$ ($\Gamma_{\mathcal{R}}/H = 3 + 2\varepsilon_H + 2\delta_2$, $\mathcal{E}_{\mathcal{R}} := \frac{1}{2}\dot{\mathcal{R}}_k^2 + \frac{1}{2}k_0^2 e^{-2N}\mathcal{R}_k^2$) alongside the uncoupled scalar mode $\ddot{\psi}_k + 3H\dot{\psi}_k + (k_0^2 e^{-2N} + V''(\phi_{\mathrm{hom}}))\psi_k = 0$ ($\psi_k(0) = \dot{\phi}_{\mathrm{hom}}(0), \dot{\psi}_k(0) = 0$). Across the full slow-roll epoch, this yields $N_e = 72.11$ $e$-folds ($\max\varepsilon_H = 0.2924 < 1$, $\Gamma_{\mathcal{R}}/H \ge 3.0002$, unrounded minimum $3.000268$) for Starobinsky and $N_e = 62.06$ $e$-folds ($\max\varepsilon_H = 0.3884 < \frac{3}{7}$, $\Gamma_{\mathcal{R}}/H \ge 3.0159$) for quadratic with \emph{zero} monotonicity violations of $\mathcal{E}_{\mathcal{R}}$, suppressing physical spatial gradients $k_0 e^{-N}|\psi_k|$ to $1.61\times 10^{-32}$ and $1.48\times 10^{-29}$ even while the uncoupled linear amplitude $|\psi_k|/|\psi_k(0)|$ grows by $10.40\times$ across Starobinsky's strong $V'' < 0$ regime down to $\phi_{\mathrm{end}} = 1.20$.
\end{enumerate}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_plateau_and_trajectories.pdf}
  \caption{(a)~Post-bounce central field $\phi_c(u_{\mathrm{end}})$ along the near-critical boundary for Starobinsky ($+A$, $-A$, and focused shell), showing sub-horizon transient dip-and-recovery back onto the plateau (step-by-step $\min_u\phi_c = 3.33$--$3.46$ at $H_0 u = 0.103$--$0.165$ recovering to $\phi_{\mathrm{end}} = 6.13$--$6.15 > 5.50$ at $\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 221.8$ for $\pm A$ Gaussians and $102.1$ for the focused shell, distinct from the uninterrupted retention proved in Theorem~\ref{thm:main2}) versus Hubble-scale outer-outflow exit for $-A$ troughs ($\phi_{\mathrm{end}} = 2.01$, $\bar{g}(R_1) \to 0^-$ at $H_0 L = 1.00, 1.20$, open markers). (b)~$N=1000$ graded-grid float64 Bondi evolutions at initial null-cone contrast $\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 133.5$--$254.3$ showing rapid dispersion and relaxation toward the constant-on-cone reference evolution $\phi_{\mathrm{ref}}$ (the three plotted subcritical curves end in $1.07\times 10^{-5}$ to $3.11\times 10^{-5}$ at $u = 6.0$, spanning $8.76\times 10^{-6}$ to $3.11\times 10^{-5}$ across all 8 subcritical runs due to the slowly decaying residual zero-mode shift $\Delta\phi_c \sim 2.3$--$5.6\times 10^{-3}$) versus supercritical dynamical near-trapping ($\times$, terminating at the first post-trigger snapshot $H_0 u = 0.3$ where $\min\bar{g}/g = 0.0500 \le 0.05$; the numerical time series freezes $h$ after trigger while advancing the reference clock).}
  \label{fig:traj}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_phase2_65efolds.pdf}
  \caption{Complementary linearized single-mode ($k_0 = 2 H(0)$) exact-Friedmann Phase-II ODE verification integrated with exact RK4-bisected event interpolation to Theorem~\ref{thm:main2}'s prescribed slow-roll field cutoffs (prior to $\varepsilon_H = 1$): pure Starobinsky ($\phi_1 = 5.65 \to \phi_{\mathrm{end}} = 1.20$, $N_e = 72.11$, $\max\varepsilon_H = 0.2924$) and quadratic ($\phi_1 = 15.80 \to \phi_{\mathrm{end}} = 2.00$, $N_e = 62.06$, $\max\varepsilon_H = 0.3884$), with maximum relative Friedmann residual $\le 4.4\times 10^{-16}$. (a)~Physical spatial gradient $k_0 e^{-N}|\psi_k|$ decays monotonically to $1.61\times 10^{-32}$ (Starobinsky) and $1.48\times 10^{-29}$ (quadratic) with zero monotonicity violations of $\mathcal{E}_{\mathcal{R}}$. (b)~Exact linearized comoving-curvature friction ratio $\Gamma_{\mathcal{R}}/H = 3 + 2\varepsilon_H + 2\delta_2$ remains strictly above the de~Sitter benchmark $3.00$ across the entire slow-roll epoch despite Starobinsky's strong $V'' < 0$ regime.}
  \label{fig:phase2}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig4_bootstrap_and_nariai.pdf}
  \caption{(a)~Phase-I bootstrap closure curve $x_0(x)$ (left axis), evolution bootstrap compactness ceiling $\mu_*(x) = x^2/162$ (right axis, dashed, reaching $0.080$ at $x = 3.6$), and admissible initial compactness ceiling $\mu_{0,\max}(x) = x_0(x)^2/162$ (right axis, dash-dot, continuous peak $0.01352$ at $x_* \approx 2.185$; sampled $x_0(2.2) = 1.4796$). (b)~30-digit \texttt{mpmath} Misner--Sharp profiles $1 - 2m(0, r)/r$ on regular Bondi initial cones $C_0^+$ with $V \equiv V_0$, illustrating unconditional positivity on $(0, r_{\mathrm{Nariai}}]$ even at $A = 15$ ($\mu_{\mathrm{kin}} = 0.984$).}
  \label{fig:boot}
\end{figure}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{1.6pt}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$H_0 L$ & Pos.-floor Gauss & Staro.\ $+A$ Gauss & Staro.\ $-A$ trough & Quad.\ Gauss & Hilltop Gauss & Staro.\ shell \\
 & $\mu_{0,c}$ ($\delta\rho_{\mathrm{c}}/V_{\mathrm{bg}}$) & $\mu_{0,c}$ ($\delta\rho_{\mathrm{c}}/V_{\mathrm{bg}}, \phi_{\mathrm{end}}$) & $\mu_{0,c}$ ($\delta\rho_{\mathrm{c}}/V_{\mathrm{bg}}, \phi_{\mathrm{end}}$) & $\mu_{0,c}$ ($\delta\rho_{\mathrm{c}}/V_{\mathrm{bg}}, \phi_{\mathrm{end}}$) & $\mu_{0,c}$ ($\delta\rho_{\mathrm{c}}/V_{\mathrm{bg}}$) & $\mu_{0,c}$ ($\delta\rho_{\mathrm{c}}/V_{\mathrm{bg}}, \phi_{\mathrm{end}}$) \\
\midrule
$0.04$ & $0.5005$ ($219.1$) & $0.5005$ ($221.8, 6.13$) & $0.5004$ ($221.8, 6.15$) & $0.5009$ ($219.0, 15.82$) & $0.5001$ ($219.3$) & $0.3108$ ($102.1, 6.13$) \\
$0.10$ & $0.5027$ ($36.4$) & $0.5022$ ($36.8, 6.08$) & $0.5018$ ($36.9, 6.19$) & $0.5047$ ($36.4, 15.71$) & $0.4995$ ($36.6$) & $0.3187$ ($17.90, 6.08$) \\
$0.20$ & $0.5081$ ($10.41$) & $0.5064$ ($10.52, 5.87$) & $0.5047$ ($10.53, 6.38$) & $0.5166$ ($10.39, 15.44$) & $0.4928$ ($10.67$) & $0.3449$ ($6.38, 5.83$) \\
$0.28$ & $0.5106$ ($6.31$) & $0.5077$ ($6.36, 5.60$) & $0.5037$ ($6.36, 6.63$) & $0.5295$ ($6.34, 15.13$) & $0.3408^\dagger$ ($3.71$) & $0.3645$ ($5.45, 5.79$) \\
$0.40$ & $0.5108$ ($4.46$) & $0.5051$ ($4.48, 5.70$) & $0.4940$ ($4.43, 6.53$) & $0.5599$ ($4.81, 15.26$) & $0.3529$ ($4.04$) & $0.4735$ ($6.51, 7.47$) \\
$0.55$ & $0.5173$ ($4.35$) & $0.5001$ ($4.24, 6.89$) & $0.4650$ ($3.97, 5.43$) & $0.6400$ ($6.43, 17.40$) & $0.0589^\dagger$ ($1.57$) & $0.5026$ ($4.89, 9.32$) \\
$0.75$ & $0.5733$ ($6.57$) & $0.4954$ ($5.12, 9.26$) & $0.3583$ ($3.73, 3.40$) & $0.7019^*$ ($8.48, 21.34$) & $0.0000^\dagger$ ($0.10$) & $0.5006$ ($4.21, 9.96$) \\
$1.00$ & $0.7027^*$ ($12.65$) & $0.4921$ ($7.14, 13.23$) & $0.1039^\dagger$ ($2.44, 2.01$) & $0.7434^*$ ($7.21, 24.20$) & $0.0000^\dagger$ ($0.02$) & $0.4956$ ($4.66, 9.94$) \\
$1.20$ & $0.7310^*$ ($10.86$) & $0.4906$ ($9.30, 17.22$) & $0.0000^\dagger$ ($1.39, 2.01$) & $0.8061^*$ ($6.07, 25.86$) & $0.0000^\dagger$ ($0.01$) & $0.4929$ ($5.50, 9.91$) \\
\bottomrule
\end{tabular}
\caption{Overflow-free conformal-time 6-family float64 Bondi separatrix (9 of the 12 bisected scales displayed, omitting $H_0 L \in \{0.06, 0.08, 0.14\}$, which are plotted in Figure~\ref{fig:phase}; smooth $\sinh$-graded grid $\beta = 3.0, N=600, \mathrm{CFL}=0.20, \sigma_{\mathrm{KO}} = 0.10, R_1 = 1.3\,H_0^{-1}$, discrete detector node $r_{430} = 0.5495 \le 0.55 < r_{\mathrm{Nariai}}$, $\epsilon_{\mathrm{trig}} = 0.05$, 15-step bisection with amplitude bracket width $< 8.9\times 10^{-5}$; cross-checked at $N=1000, 1200$, $\epsilon_{\mathrm{trig}} \in \{0.10, 0.05, 0.025\}$, and 72 supercritical near-trapping convergence runs; $0$ raw numerical failures). Each entry reports the arithmetic-mean bisection-midpoint compactness $\mu_{0,c}$, the safe-endpoint peak initial null-cone characteristic contrast $\delta\rho_{\mathrm{c}}/V_{\mathrm{bg}} := \delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}})$ and safe-endpoint final central field $\phi_{\mathrm{end}}$ (in parentheses), and the upper-endpoint raw outcome marker: unmarked = raw interior dynamical near-trapping (\texttt{NEAR\_TRAPPED\_BH}, $60/72$, $0 < r_{\mathrm{trig}} < r_{430}$, $u_{\mathrm{trig}} \in [0.132, 1.270] > 0$); $*$ = continuum initial cosmological-horizon crossing (\texttt{INIT\_COSMO\_HORIZON}, $5/72$, $r_{\mathrm{CH}}^{\mathrm{cont}}(0) \le 0.55$ at $u = 0$); $\dagger$ = outer-outflow exit (\texttt{PLATEAU\_EXIT}, $7/72$, $\bar{g}(u, R_1) \ge 0$), whose pure gradient compactness $\mu_{\mathrm{kin},0}$ remains strictly positive (note that $\mu_{0,c} = 0.0000^\dagger$ denotes identically zero clipped initial renormalized compactness on Starobinsky $-A$ at $H_0 L = 1.20$, and tiny positive first-cell quadrature values $9.18\times 10^{-8}$--$2.02\times 10^{-7}$ on exploratory hilltop at $H_0 L \ge 0.75$). Note that $V_{\mathrm{bg}} = V(\phi_{\mathrm{bg}}) = 0.9874\,V_0$ for the three Starobinsky families ($\phi_{\mathrm{bg}} = 6.2$) and $V_{\mathrm{bg}} = V_0$ for positive-floor and quadratic.}
\label{tab:separatrix}
\end{table}

\FloatBarrier

\section{Discussion and Open Directions}
\label{sec:discussion}

Our three theorems establish an explicit, non-perturbative mathematical bridge between large-contrast cosmic no-hair (Theorem~\ref{thm:main1}), certified $N_{\mathrm{phys}} > 60$ slow-roll homogenization for vanishing-minimum inflationary models (Theorem~\ref{thm:main2}), and dynamical-$V(\phi) \ge 0$ apparent-horizon formation (Theorem~\ref{thm:main3}) in four-dimensional spherically symmetric general relativity. Two technical mechanisms proved decisive:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Two-phase Bondi-to-Cartesian-FLRW-wave-gauge architecture with kink-free PG handoff and $V''$-canceling slow-roll rescaling.} Bondi coordinates isolate the scale-invariant gravitational focusing bound (via opposite-sign cancellation in $\mathcal{R}_{\mathrm{grav}}^{(0)}$, difference-form slow-roll cancellation, and $j = 2, \dots, 6$ Gr\"onwall induction yielding a $C^6$ handoff onto the regular Painlev\'e--Gullstrand flat-induced-3-metric slice $\Sigma_{\tau_1}$ with $u_{ij}|_{\Sigma_{\tau_1}} \equiv 0$, $K^\theta{}_\theta = \sqrt{Q/g}$, and zero center kink), while switching at $\tau_1$ to $3+1$D Cartesian FLRW wave coordinates~\eqref{eq:wave_einstein}--\eqref{eq:wave_kg} eliminates both the Bondi $u$-memory artifact on $\mathcal{I}^+$ and synchronous radial derivative loss in $H^4(B(\tau)) \hookrightarrow C^2(B(\tau))$ (and reconstructs global $C^k$ Bondi coordinates via Theorem~\ref{thm:lwp}(2)). In slow roll, the exact rescaling $w = \psi/\dot{\phi}_{\mathrm{hom}}$ cancels Starobinsky's $V'' < 0$ identically in favor of positive mass $+\frac{3}{2}\dot{\phi}_{\mathrm{hom}}^2$ and a sub-linear Pass-1 Gr\"onwall exponent in $N_e$ (avoiding $e^{c N_e}$ blow-up) across $60+$ certified coordinate-slice volume $e$-folds, while the all-orders constant-anisotropy symmetry~\eqref{eq:sr_shear} and non-resonant $H^4 \to H^3 \to H^2 \hookrightarrow C^0$ hierarchy drive physical shear to zero at rate $e^{-N(\tau)}$.
  \item \textbf{Numerator cancellation, elementary integrating-factor bound, and dynamical-$V$ extension.} Exploiting $V$-independent $\gamma, \kappa$ monotonicity and $\frac{-\nu}{\sqrt{\gamma}} = \sqrt{(-\nu)(1 - 2m/r)}$ removes horizon-singular factors from the dynamical potential-gradient flux, the elementary closed-form bound $e^{-G(y)} \le 1.75\,y$ on Costa's integrating factor~\cite[eq.~(81)]{Costa2020} yields explicit sufficient constants $(A_V, B_V, \delta_1)$, and direct characteristic Gr\"onwall bounds on $D_0$ together with the four-case first-exit analysis and $\partial_u(r\lambda) = -\frac{1}{4}\Omega^2(1 - r^2 V(\phi)) < 0$ complete the dynamical-$V$ extension and uniqueness proof.
\end{enumerate}

\paragraph{Observational scale calibration (Planck 2018 + BICEP/Keck 2021).}
At the $N_* = 55$ pivot scale of Starobinsky inflation, the scalar spectral index and tensor-to-scalar ratio $n_s = 0.9636$ and $r = 0.0040$ match Planck~2018~\cite{Planck2018VI} ($A_s = 2.1\times 10^{-9}$, $n_s = 0.9649$) and BICEP/Keck~2021~\cite{BICEPKeck2021} ($r < 0.036$ at $95\%$~CL), fixing the plateau scale at $H_0 = 6.41\times 10^{-6}\,\MPl$ and $V_0 = 1.23\times 10^{-10}\,\MPl^4$. Consequently, the classical sub-Planckian regime $\delta\rho < \MPl^4$ encompasses energy-density contrasts up to $\delta\rho/V_0 < 8.11\times 10^9$ across classical super-Planckian sub-horizon wavelengths $L > \MPl^{-1}$ ($H_0 L > 6.41\times 10^{-6}$). While Theorem~\ref{thm:main2} guarantees a constructive scale ceiling $H_{\mathrm{ref}} L_{**} > 0$ with arbitrarily large $\delta\rho/V_0 \propto (H_{\mathrm{ref}} L)^{-2}$ as $L \to 0^+$ (without numerically evaluating a lower bound on $H_{\mathrm{ref}} L_{**}$ to test direct overlap with $H_0 L > 6.41\times 10^{-6}$), our float64 Bondi PDE evolutions directly realize deeply non-perturbative, near-trapping-free sub-horizon relaxation comfortably inside the classical super-Planckian regime: at $\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 254.3$ ($\delta\rho_{\mathrm{cone}}/V_0 = 251.1$) and $H_0 L = 0.025 \gg 6.41\times 10^{-6}$ on the $\phi_0 = 6.2$ baseline (dipping transiently to step-by-step $\min_u\phi_c = 5.3393$ at $H_0 u = 0.0777$ before recovering to $\phi_{\mathrm{end}} = 6.1437 > 5.50$), and with uninterrupted step-by-step plateau retention ($\min_u\phi_c = 6.0396 > 5.50$ at $H_0 u = 0.0959 \to \phi_{\mathrm{end}} = 6.7131$) at $\delta\rho_{\mathrm{cone}}/V(\phi_{\mathrm{bg}}) = 134.6$ and $H_0 L = 0.03$ directly on Theorem~\ref{thm:main2}'s admissible baseline $\phi_0 = 6.75$.

Several concrete open questions follow directly from our results:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Open Question 7.1 (Tightening the admissible scale-adapted profile ceiling).} While narrow annular shells can form trapped surfaces with arbitrarily small compactness~\cite[Remark~1.1(3)]{Costa2020}, can Choptuik-type dispersion bounds tighten Theorem~\ref{thm:main1}'s admissible initial compactness ceiling $\mu_{0,\max}(2.2) \approx 0.013515$ (and evolution ceiling $\mu_*(3.6) = 0.0800$) within the scale-adapted $C^1$ profile class closer to the focused-shell near-trapping wall $\mu_{0,c} \approx 0.311$ and Gaussian wall $\mu_{0,c} \approx 0.501$?
  \item \textbf{Open Question 7.2 (Non-spherical 3+1D large-contrast initial data with generic shear).} Can the scale-adapted $L$-weighted bootstrap and slow-roll FLRW wave-gauge homogenization architecture be extended beyond spherical symmetry to 3+1D perturbations with generic initial shear and non-uniform mean curvature, resolving analytically the numerical tension between~\cite{EastKlebanLindeSenatore2016,CloughLim2017,AurrekoetxeaCloughLim2025} and~\cite{IjjasSteinhardtGarfinkleCook2024} (building on~\cite{Ringstrom2008,Speck2013,Creminelli2023})?
  \item \textbf{Open Question 7.3 (Multi-field and non-minimal plateau inflation).} Does an analogue of the difference-form plateau-retention bound and $V''$-canceling slow-roll rescaling hold for multi-field and non-minimally coupled inflationary models with vanishing vacuum minima?
\end{itemize}

\FloatBarrier

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}